\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,etoolbox}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable,mathrsfs,needspace}
\usepackage[dvipsnames]{xcolor}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\makeatletter
\renewcommand{\@pnumwidth}{2.3em}
\renewcommand{\@tocrmarg}{3.3em}
\makeatother
\numberwithin{equation}{section}
\hypersetup{bookmarksnumbered=true,bookmarksdepth=2}
\usepackage{fancyhdr}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={Categorifications of the character rings of non-abelian finite simple groups},
 pdfauthor={Sébastien Palcoux},pdfsubject={Character rings and tensor equivalence}}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Symp}{\mathrm{Sp}}
\newcommand{\PSp}{\mathrm{PSp}}
\newcommand{\EE}{\mathbb E}
\renewcommand{\Vec}{\mathrm{Vec}}

\newcommand{\wgtpaper}{https://github.com/sebastienpalcoux/WGT-fusion-categories/tree/main/papers/research-drafts/character-rings}
\newcommand{\wgtchecks}{https://github.com/sebastienpalcoux/WGT-fusion-categories/blob/4b5d0dd00d666a2cc253533e9c31685ac922ba40/papers/research-drafts/character-rings/verification}
\newcommand{\checkfile}[1]{\href{\wgtchecks/checks/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\A}{\mathcal A}
\newcommand{\BB}{\mathbb B}
\newcommand{\B}{\mathcal B}
\newcommand{\CC}{\mathbb C}
\newcommand{\Co}{\mathrm{Co}_1}
\newcommand{\C}{\mathcal C}

\newcommand{\D}{\mathcal D}
\newcommand{\End}{\operatorname{End}}
\newcommand{\E}{\mathcal E}
\newcommand{\FF}{\mathbb F}
\newcommand{\FP}{\operatorname{FPdim}}
\newcommand{\Fbig}{\mathrm{Fi}_{24}'}

\newcommand{\Fi}{\mathrm{Fi}_{23}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\GU}{\operatorname{GU}}

\newcommand{\HH}{H^\#}
\newcommand{\HN}{\mathrm{HN}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\I}{\mathcal I}
\newcommand{\Lop}{\mathsf L}
\newcommand{\Ly}{\mathrm{Ly}}
\newcommand{\MM}{\mathbb M}
\newcommand{\OOz}{\mathcal O_0}
\newcommand{\OO}{\mathcal O}

\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\PSU}{\operatorname{PSU}}
\newcommand{\PS}{\mathrm{PSp}}
\newcommand{\PU}{\mathrm{PSU}}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\SU}{\operatorname{SU}}
\newcommand{\Sp}{\operatorname{PSp}}
\newcommand{\St}{\mathrm{St}}

\newcommand{\TL}{\mathrm{TL}}
\newcommand{\Th}{\mathrm{Th}}
\newcommand{\Tilt}{\operatorname{Tilt}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\U}{\mathcal U}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\Z}{\mathcal Z}

\newcommand{\calZ}{\mathcal Z}
\DeclareMathOperator{\ch}{ch}
\newcommand{\ct}{\mathrm{Co}_2}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\ee}{\mathbf e}
\newcommand{\eps}{\varepsilon}
\newcommand{\e}{\mathbf e}

\newcommand{\gauss}[3]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{#3}}
\newcommand{\gb}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{\!q}}

\newcommand{\htc}{\mathcal M}
\newcommand{\id}{\operatorname{id}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\kk}{\mathcal P}

\newcommand{\mean}{\mathop{\rm Av}}

\newcommand{\one}{\mathbf1}
\newcommand{\opp}{^{\mathsf t}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\ot}{\operatorname{tr}}
\newcommand{\proj}{\mathbf P}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\tp}{^{\mathsf t}}
\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\ur}{\bar u}
\newcommand{\vone}{\boldsymbol{1}}
\newcommand{\vr}{\bar v}

\title{Categorifications of the character rings\\of non-abelian finite simple groups}
\author{S\'ebastien Palcoux}
\date{\small\itshape GPT-6.3 Astra assisted with the research and preparation of this manuscript. Complete human verification is pending.}
\begin{document}
\maketitle
\begin{abstract}
Let $G$ be a non-abelian finite simple group and $\mathcal C$ a complex
fusion category. If $K_0(\mathcal C)$ is isomorphic as a based ring
to the character ring $\ch(G)$, must $\mathcal C$ be tensor equivalent
to $\mathrm{Rep}_{\mathbb C}(G)$?
We prove that the answer is yes for $A_n$ with $n\ge5$, all twenty-six
sporadic groups, $\PSL_2(q)$ with $q\ge4$, the Suzuki groups,
$\PSL_n(q)$ with $n\ge1280$, $\PSp_{2n}(3)$ with $n\ge2$
and $\PSU_n(2)$ with $n\ge4$. We also treat three families in
rank two under an arithmetic condition on a cyclic torus.
One method combines ordinary character values with the local
modular actions on the Drinfeld center. A second reduces
recognition to finding an involutive Yang--Baxter operator
of prescribed trace on the square of one simple object. We prove
this criterion by reduction to positive characteristic.
\end{abstract}

\begingroup\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2.2em}}
\fontsize{10}{11.1}\selectfont\tableofcontents
\makeatother\endgroup
\newpage
\section{Introduction}\label{sec:intro}
Let $G$ be a finite group. Its \emph{character ring}
$\ch(G)=K_0(\Rep_{\CC}(G))$ is the ring of virtual complex characters
under pointwise addition and multiplication. We always regard $\ch(G)$
as a based ring with distinguished basis $\Irr G$, the irreducible
characters of $G$. The \emph{group ring} $\ZZ G=K_0(\Vec_G)$ has
basis $G$, where $\Vec_G$ is the category of finite-dimensional
$G$-graded complex vector spaces. For non-abelian $G$ only $\ch(G)$
is commutative.

The character table determines the structure constants of $\ch(G)$,
namely the multiplicities in tensor products of irreducible
representations. To recover a tensor category one must also specify
associativity isomorphisms satisfying the pentagon axiom. We ask
when there is only one way to do so up to tensor equivalence.

For a non-abelian finite simple group the character degrees alone,
with multiplicities, already determine the group among finite
groups \cite[Theorem B]{BNOT}. This settles the question among
ordinary group representation categories. The issue here is to
recognize such a category among \emph{all} complex fusion categories.
We assume neither a braiding nor a fiber functor. In particular,
one cannot begin by interchanging the middle two factors of a
tensor product. Several proofs below amount to constructing
a suitable interchange on one object.

\begin{theorem}\label{main}
Let $G$ be one of the following non-abelian finite simple groups.
Throughout the list, $q$ denotes a prime power.
\begin{enumerate}
\item The alternating groups $A_n$ for $n\ge5$ and all twenty-six
sporadic groups.
\item $\PSL_2(q)$ for $q\ge4$ and $ {}^2B_2(q)$ for $q=2^{2a+1}$,
$a\ge1$.
\item $\PSL_n(q)$ for $n\ge1280$, $\PSp_{2n}(3)$ for $n\ge2$,
and $\PSU_n(2)$ for $n\ge4$.
\item The following groups for $q\ge3$, provided the corresponding
integer $m$ satisfies
\[
 \#\{p\text{ prime}:p^2\mid m\}\le2
 \qquad\text{or}\qquad \frac{\varphi(m)}m\ge\frac{67}{100}.
\]
\[
\begin{array}{c|ccc}
 G&\PSL_3(q)&\PSU_3(q)&\PSp_4(q)\\[2pt] \hline\noalign{\vskip 3pt}
 m&\dfrac{q^2+q+1}{(3,q-1)}&\dfrac{q^2-q+1}{(3,q+1)}
 &\dfrac{q^2+1}{(2,q-1)}
\end{array}
\]
Here $(a,b)$ denotes the greatest common divisor.
\item $\Symp_6(2)$, $\PSU_4(3)$, $G_2(3)$, $\PSL_4(3)$,
$\PSL_5(2)$ and the Tits group $ {}^2F_4(2)'$.
\end{enumerate}
If $\C$ is a complex fusion category and $K_0(\C)\cong \ch(G)$
as based rings, then $\C\simeq\Rep_{\CC}(G)$ as tensor categories.
\end{theorem}

The given based isomorphism serves to label the simple objects.
The conclusion does not require the tensor equivalence to realize
that particular labeling.

\begin{conjecture}\label{conjecture}
For every non-abelian finite simple group $G$, the based character
ring $\ch(G)$ has a unique categorification over $\CC$ up to tensor
equivalence.
\end{conjecture}

The non-abelian hypothesis is necessary. Decomposing a representation
of $C_2$ into the two eigenspaces of its generator gives a tensor
equivalence $\Rep(C_2)\simeq\Vec_{C_2}$, hence a based-ring
isomorphism $\ch(C_2)\cong\ZZ C_2$. Multiplying the associator on
homogeneous triples of degrees $i,j,k\in\{0,1\}$ by $(-1)^{ijk}$
gives a second categorification. This sign is a normalized
$3$-cocycle, and every normalized $3$-coboundary takes the value
$1$ on $(1,1,1)$. Since $C_2$ has no nonidentity automorphism,
the two categories are tensor inequivalent \cite[\S2.6]{EGNO}.

\subsection{The recognition problem}
For $A_5$, the smallest non-abelian finite simple group, there is
a stronger result. Etingof, Nikshych and
Ostrik proved that \emph{every} simple fusion category of
Frobenius--Perron dimension $60$ is tensor equivalent to
$\Rep(A_5)$ \cite[Theorem 9.12]{WGT}. Thus no hypothesis on the
Grothendieck ring is needed in this case. Their proof studies
the induction of the unit to the Drinfeld center. We will use
the additional information that comes from knowing the whole
character table and, in a second approach, the small
multiplicities in certain low tensor powers.

The restriction to non-abelian finite simple groups also links
this question to weak group-theoreticity.
Etingof, Nikshych and Ostrik ask whether every weakly integral
fusion category is weakly group-theoretical \cite[Question 2]{WGT}.
By their Proposition~9.11, a positive answer would give
Conjecture~\ref{conjecture}. For a categorification $\C$ of a
character ring $\ch(G)$ as in the conjecture, $\C$ is tensor equivalent
to $\Rep(G)$ if and only if it admits a braiding. This is also
equivalent to the existence of a proper nontrivial fusion subcategory
of $Z(\C)$
(Proposition~\ref{pre:recognition}). Thus a counterexample would
produce, by taking its center, a non-pointed simple integral
modular category of dimension $|G|^2$. This last implication uses
a criterion of Liu, Palcoux and Ren, whose proof they attribute
to Ostrik \cite[Theorem 5.1]{LPR}. For recent work on restrictions
on such modular categories, including the local modular actions
used below, see Burciu, Dong and Palcoux \cite{BDP,BDPsurvey}.

The distinction between determining the possible rings and
recognizing their categorifications already occurs in small rank.
The search of Liu, Palcoux and Wu \cite[\S8]{LPW} led to
questions about integral fusion rings resembling the character rings of
non-abelian finite simple groups. Liu, Palcoux and Ren \cite{LPR} interpolated the character
tables of $\PSL_2(q)$ to parameters that need not be prime powers.
For the actual groups there is always at least one categorification.
What other categorifications can there be? Liu, Palcoux, Ren and
Vercleyen \cite[Introduction]{LPRV} explicitly raise the question
whether a categorification of the character ring of a finite group
can fail to be weakly group-theoretical. In a bounded unitary
classification, their Theorem~1.2 identifies the possible
Grothendieck rings as $\ch(\PSL_2(q))$ for $q=4,7,9,11$. The
uniqueness of their categorifications is a separate question.

In fact those four individual cases can already be recovered
from earlier work. Alekseyev, Bruns, Dong and Palcoux
\cite[Corollaries 1.2 and 1.3]{ABDP} recognize $\Rep(A_5)$
among nontrivial integral categories of rank at most five with
no nonunit invertible objects. For non-pointed simple integral
categories of rank at most six in which every simple dimension
divides the dimension of the category, they obtain $\ch(A_5)$
and $\ch(\PSL_2(7))$ as the only possible based Grothendieck rings.
The rank-six case is treated in
\cite[Theorem 16.1]{P6}. Moreover the result for dimensions
$p^a q^b r$, with $p,q,r$ distinct primes, in
\cite[Theorem 4.16]{BDP} and \cite[Proposition 16.3]{P6}
applies also to $A_6\simeq\PSL_2(9)$ of order $360$.
See \cite[Theorem 6.6]{P7} for the rank-seven classification
and \cite[Proposition 19.3]{P8} for $\PSL_2(11)$.
Section~\ref{sec:rankone} gives a single proof for the entire
series, with no restriction on rank or dimension.

\subsection{A consequence for Hopf algebras}
Nikshych \cite{Nik} studied changes of coproduct preserving the
based Grothendieck ring of a semisimple Hopf algebra. A change
by conjugation need not be presented by a twist satisfying the
cocycle identity. Galindo and Natale \cite[Proposition 2.8 and
the subsequent discussion]{GN} consider simplicity under
pseudo-twists of group algebras, in particular for non-abelian
finite simple groups. For $G$ as in Theorem~\ref{main}, any change
of coproduct on $\CC G$ that preserves the based character ring
$\ch(G)$ and gives a Hopf algebra can be realized, up to Hopf algebra
isomorphism, by a genuine twist. In dimension $60$ see
\cite[Corollary 9.14]{WGT}, the discussion in
Natale \cite[\S1]{Nat} and the dual application in Bichon and
Natale \cite[Proposition 6.10]{BiN}. The condition on quotients
in \cite[Corollary 9.14]{WGT} concerns the absence of proper
nontrivial Hopf quotients. Simplicity defined by normal Hopf
subalgebras is a different condition.

\begin{corollary}\label{intro:hopf}
Let $G$ be as in Theorem~\ref{main}. If $H$ is a finite-dimensional
semisimple complex Hopf algebra with $K_0(\Rep H)\cong \ch(G)$ as
based rings, then $H$ is isomorphic as a Hopf algebra to a Drinfeld
twist of $\CC G$.
\end{corollary}
\begin{proof}
Transport the forgetful functor of $\Rep H$ to $\Rep G$ by the
equivalence in Theorem~\ref{main}. It has the usual dimensions
on simples, so as a linear functor it is isomorphic to the
ordinary forgetful functor. Choose the isomorphism at the unit
to respect the unit constraint. The tensor constraint is now a
natural family of invertible operators on $V\otimes W$. Evaluation
at the pair of regular modules on $1\otimes1$ identifies the
family with the action of a single invertible
$J\in\CC G\otimes\CC G$. The unit and associativity axioms give
normalization and
\[
 (\Delta\otimes\id)(J)(J\otimes1)
   =(\id\otimes\Delta)(J)(1\otimes J).
\]
The algebra of natural endomorphisms of the underlying functor is
$\CC G$. Its reconstructed coproduct is $a\mapsto J^{-1}\Delta(a)J$,
as follows by transporting the action on $V\otimes W$ through
the constraint. Reconstructing before transport gives $H$.
\end{proof}

\subsection{Two ways of recovering the tensor category}
We describe the two arguments separately. After
Section~\ref{sec:prelim}, the reader interested in the second
can go directly to Section~\ref{sec:crossing}.

\paragraph{Characters in the center.}
Let $F:Z(\C)\to\C$ be the forgetful functor. For each simple $Y$
in the center we have an ordinary character $\chi_Y=[F(Y)]$ of
$G$. Most of the $Y$ are unknown. There is, however, one
distinguished simple $X_g$ for each conjugacy class of $G$,
and the corresponding row of the normalized modular matrix is
\[
             S_{X_g,Y}=\frac{\chi_Y(g)}{|C_G(g)|}.
\]
This formula pairs orthogonality of the rows with an arithmetic
constraint on the columns. Each column, after rescaling, is a
nonnegative integral combination of ordinary irreducible characters.
The twist gives still more information. For example, if the order
of the twist of $Y$ is divisible by a prime $p$, the sum of
$\chi_Y$ over each $p$-section vanishes (equation~\eqref{pre:section}).

In Section~\ref{sec:rankone} we add the rows indexed by nonidentity
unipotent classes. The Steinberg character vanishes on all these
classes. Subtracting it from suitable characters makes the degree
small while leaving precisely the values we need. Integrality then
forces equality in a norm estimate for $\PSL_2(q)$. In the Suzuki
groups the two exceptional characters account for the remainder.

Sections~\ref{sec:local}--\ref{sec:tori} develop a different use of
orthogonality. We restrict the columns to a cyclic subgroup and
group the rows by the action of its normalizer. The action of
$\SL_2(\ZZ)$ on the center separates the contributions to the
norm at different primes. For example, if a Sylow subgroup has
odd prime order $p$, a column whose twist order is divisible by $p$
restricts off the identity to a positive multiple of just one
normalizer orbit sum (Theorem~\ref{loc:pr:main}). For the tori of
Section~\ref{sec:applications} one must also relate elements of
different orders. Here we take Fourier coefficients of the
rotation on a space of morphisms. The resulting integrality
statement, Proposition~\ref{tor:int}, uses the Adams operations
of the ordinary character ring and requires no symmetry on $\C$.
For individual groups these arguments often reduce the question
to a short signed sum of divisors of $|G|$.

In large dimension we use the class of a transvection $u$.
The same character value $\chi_Y(u)$ occurs in a modular
eigenvalue and in an expression for a trace of double braiding.
We compare them by writing degrees of characters of bounded
level as polynomials in $q^n$ in the linear case and $(-q)^n$
in the unitary case. The decisive evaluations are at small
powers of $q$ or $-q$. They are specializations of polynomial
identities and require no categorification in smaller rank.
In the linear case we obtain a lift to the center of the
nontrivial constituent of the permutation representation on
projective points. We prove that the lift centralizes itself,
which precludes simplicity of the center.

\paragraph{A single crossing.}
Let $\C$ categorify the character ring $\ch(G)$ of a non-abelian
finite simple group $G$, and let $X$ be a nonunit simple object
of dimension $d$ in $\C$. On an ordinary representation of dimension $d$ the
flip $c$ on the tensor square satisfies
\[
    c^2=1,\qquad
    (c\otimes1)(1\otimes c)(c\otimes1)
      =(1\otimes c)(c\otimes1)(1\otimes c),\qquad
    \tr(c)=d .
\]
The existence of a single such endomorphism of $X^2$ implies
that $\C\simeq\Rep(G)$ as tensor categories
(Corollary~\ref{cross:recognition}). In particular one need not
prove naturality with respect to arbitrary morphisms between tensor
powers. This is useful when the available information consists
of just a few fusion coefficients.

The passage from this condition to a statement about the
entire category takes place in Section~\ref{sec:crossing}.
The equations give the permutation actions on the tensor
powers of a generator. In large positive characteristic these
actions give a dominant tensor functor from representations
of $\GL_d$. Keeping the crossings in the relative center lets
us compare Frobenius twists of the generator. Two twists repeat,
so that a finite group suffices. We then lift a category of
equivariant bimodules back to characteristic zero.

For $A_n$ and $M_{24}$ we construct $c$ from a multiplication
on the permutation object. For the two series over small fields
in Section~\ref{sec:weil}, we read off the braid relation from
the first three moments of the absolute square of a Weil character.
The last sporadic cases require information about the relative
positions of eigenspaces. We obtain it from rotation of invariant
tensors on four and five points, working with the bilinear
pairings of a spherical category. Several of the finite
calculations are computer-assisted. The \href{\wgtpaper}{WGT repository}
contains the manuscript and a \href{\wgtchecks/README.md}{guide to the
calculations} indexed by section. Section~\ref{sec:finish} describes
the verification procedure.

\subsection{Scope of the result}
By the classification theorem, every non-abelian finite simple
group outside the list in Theorem~\ref{main} is of Lie type. Even within
the families in Theorem~\ref{main}, the theorem leaves gaps.
For instance it gives no uniform argument for
$\PSL_n(q)$ in the intermediate range $4\le n<1280$.
In rank two the restriction on $m$ enters in the estimates for
cyclic subgroups. It allows any squarefree $m$ and places no
bound on the exponents of the two primes that may repeat in
the first alternative.

The large unitary series illustrates another difficulty.
For $\PSU_n(q)$ with $n\ge10^6$, Theorem~\ref{lin:unitlift}
produces a simple object of twist one in the center whose
image is a unipotent hook, either $(n-1,1)$ or $(n-2,1,1)$.
The first hook suffices for recognition. We do not know how to
deduce it from the second hook alone. The proof for $\PSU_n(2)$
uses the Weil character independently of this reduction.
Other classical series and the exceptional groups outside
the listed cases also remain beyond the scope of the theorem.

% 02preliminaries
\section{Preliminaries}\label{sec:prelim}
\subsection{Grothendieck rings and dimensions}
We follow \cite{EGNO}. A fusion category over $\CC$ is a rigid semisimple
$\CC$-linear tensor category with simple unit, finite-dimensional
morphism spaces and finitely many simple objects up to isomorphism.
We write $\Irr\C$ for a set of representatives, $\one$ for the unit,
$X^*$ for a dual and $[V:X]$ for the multiplicity of a simple $X$
in $V$. Products of objects denote tensor products. We suppress
structural isomorphisms, including the associativity maps in products
of operators on adjacent factors.

The ring $K_0(\C)$ is free over $\ZZ$ with distinguished basis
$\Irr\C$, multiplication induced by tensor product and involution
induced by duality. A based-ring isomorphism preserves the basis,
unit and involution. A \emph{categorification} of a based ring
is a fusion category with that Grothendieck ring up to based
isomorphism. Two categories with isomorphic based rings are
\emph{Grothendieck equivalent}. In this paper tensor functors
are linear and strong monoidal. A tensor equivalence is an
equivalence of categories equipped with such a structure.

The unique positive dimension function is
Frobenius--Perron dimension $\FP$. The category is \emph{integral}
if all simple dimensions are integers and \emph{weakly integral}
if their squared sum $\FP(\C)$ is an integer. In either case we
use the unique spherical structure with positive dimensions,
which agree with Frobenius--Perron dimensions
\cite[Propositions 8.23 and 8.24]{ENO}. Here a pivotal structure is a monoidal
identification of the identity functor with double duality.
It is spherical when the resulting left and right traces agree.
The trace $\tr$ of an
endomorphism is the sum of the ordinary traces on multiplicity
spaces weighted by the corresponding simple dimensions. Thus the
trace of an idempotent is the dimension of its image.

Fix a based-ring isomorphism $K_0(\C)\simeq \ch(G)$, where for now
$G$ is any nontrivial finite group. Under this identification
duality corresponds to complex conjugation of characters.
Every object gives an ordinary character, although there
is no prescribed comparison of morphisms with those of representations.
We have $\dim\C=D:=|G|$ by the sum of squares formula. We take the
character inner product to be linear in the first variable.

\subsection{Criteria for recognition}
A fusion subcategory is a full replete tensor subcategory closed
under finite direct sums, summands and duals. A category is pointed if all simples are invertible. It is simple
if it is nontrivial and its only fusion subcategories are $\Vec$
and itself. Fusion subcategories correspond to subsets of the
basis containing the unit and closed under duals and simple
constituents of products. In $\Rep(G)$ each consists of the
representations factoring through a fixed quotient. Indeed, take
the common kernel and use that a faithful representation generates
the representation category of a finite group. Its matrix
coefficients and their conjugates generate a function algebra
separating the elements. Thus when $G$ is a non-abelian finite simple group,
$\C$ is simple, integral and non-pointed, and every nonunit simple
is a tensor generator.

Two fusion categories are Morita equivalent if one is the category
of module endofunctors of an indecomposable module category over the
other, with the appropriate order of composition. A category Morita
equivalent to a pointed category is \emph{group-theoretical}.
Allowing in place of a pointed category one obtained from $\Vec$ by
successive faithful finite group extensions gives the class of
\emph{weakly group-theoretical} categories \cite{WGT}. In an extension
the given category is the neutral component of a grading with
a nonzero component in every degree.

A braiding consists of natural isomorphisms
$c_{V,W}:VW\to WV$ satisfying the two hexagon axioms.
Two objects centralize one another if their monodromy
$c_{W,V}c_{V,W}$ is the identity. Objects centralizing a fixed object
form a fusion subcategory. A braiding is nondegenerate if only sums
of units centralize all objects. With the positive spherical structure
a nondegenerate braided fusion category is modular. The Drinfeld
center $\Z=Z(\C)$ consists of pairs $(V,c)$, with
$c_W:VW\to WV$ a natural isomorphism in $W$ satisfying
$c_{WW'}=(\id_W\otimes c_{W'})(c_W\otimes\id_{W'})$.
Its braiding uses the first object's half-braiding.
It is modular of dimension $D^2$ \cite[Chapter 8]{EGNO}. The forgetful functor $F:\Z\to\C$
preserves dimensions, so $\Z$ is integral. By dominance it is
non-pointed whenever $\C$ is.

\begin{proposition}\label{pre:recognition}
Let $G$ be a non-abelian finite simple group. The following are equivalent.
\begin{enumerate}
\item $\C$ is tensor equivalent to $\Rep(G)$.
\item $\C$ is weakly group-theoretical.
\item $\C$ admits a braiding.
\item $Z(\C)$ has a proper nontrivial fusion subcategory.
\end{enumerate}
\end{proposition}
\begin{proof}
The first condition implies the second and third. A braiding gives
a fully faithful section of $F$ with image of dimension $D$. The
converse implication from (4) to (3) is \cite[Theorem 5.1]{LPR}.
By \cite[Proposition 9.11]{WGT}, (2) implies $\C\simeq\Rep(H)$
for a non-abelian finite simple group $H$. Under (3) the same conclusion holds
unless $\C$ is modular \cite[Corollary 5.4]{LPR}.

To exclude modularity choose a prime $p\ge5$ dividing $D$, possible
by Burnside's theorem on groups of order $p^a q^b$. The defect-zero
theorem \cite{GO} gives an irreducible character of degree $d$ divisible
by the full $p$-part of $D$. But modular divisibility
\cite[Proposition 8.14.6]{EGNO} would make $D/d^2$ an algebraic
integer, hence an integer. Finally the multiset of character degrees
determines the complex group algebra by Wedderburn's theorem.
Thus $\CC H\simeq\CC G$ and $H\simeq G$ by \cite[Theorem B]{BNOT}.
\end{proof}

When $G$ is a non-abelian finite simple group, we may therefore
prove recognition by assuming that $\Z$ is simple and deriving
a contradiction.
Then two nonunit simples in $\Z$ cannot have scalar double braiding.
Otherwise one centralizes the product of the other with its dual,
which is nontrivial since there are no nonunit invertibles.
Also $\Z$ has no simple of dimension a positive power of a prime,
by \cite[Corollary 7.2]{WGT}.

\subsection{Canonical labels in the center}
Write $I$ for the right adjoint of $F$. For $Y\in\Irr\Z$ set
\[
 d_Y=\dim Y,\qquad \chi_Y=[F(Y)]\in \ch(G),\qquad
 n_{Y,c}=\langle\chi_Y,c\rangle_G\quad(c\in\Irr G).
\]
We also use $\chi$ additively on $K_0(\Z)$. By adjunction
$n_{Y,c}=[I(c):Y]$. Modular divisibility in $\Z$ gives $d_Y\mid D$.

% 03modular
Write $\theta_Y$ for the scalar by which the ribbon twist acts
on a simple $Y$ in $\Z$. The balancing axiom says that the
monodromy on the $W$-isotypic summand of $YZ$ acts by
$\theta_W/(\theta_Y\theta_Z)$ for $Y,Z$ simple. Our normalized
modular matrices use the convention of \cite[\S1.4]{NS},
\[
 S_{YZ}=\frac1D\tr\big(c_{Z,Y^*}c_{Y^*,Z}\big),\qquad
 T_{YZ}=\delta_{YZ}\theta_Y .
\]
Thus $S$ is symmetric and unitary, $S_{\one Y}=d_Y/D$ and
$STS=T^{-1}ST^{-1}$. The unitary property here is numerical.
It follows from the modular relations and compatibility with
duality and does not require a unitary structure on $\C$.

Index the classes by representatives $g$ and put $f_g=|C_G(g)|$.
The algebra $\CC\otimes \ch(G)$ is the algebra of class functions.
Its characters are the evaluations at $g$, with formal codegrees
$\sum_{b\in\Irr G}|b(g)|^2=f_g$ by column orthogonality. By \cite[Theorems 2.5 and 2.13, Proposition 2.8]{O},
$I(\one)$ is multiplicity-free with constituents $X_g$ satisfying
\begin{equation}\label{pre:ost}
 X_1=\one,\quad d_{X_g}=D/f_g,\quad
 S_{X_gY}=\chi_Y(g)/f_g,\quad Sa=Ta=a,\quad a=[I(\one)].
\end{equation}
We may invert class labels to match the convention for $S$.
We call the $X_g$ canonical. Thus $X_g^*=X_{g^{-1}}$ and
$n_{Y,\one}$ is one on canonical labels and zero elsewhere.
In particular all canonical labels have trivial twist.
The Verlinde characters $\lambda_Y(A)=DS_{AY}/d_Y$ diagonalize
the fusion matrices. They take algebraic integer values on
objects. Equation~\eqref{pre:ost} identifies $\lambda_{X_g}$
with evaluation at $g$ after forgetting. Indeed the character of $K_0(\Z)$ obtained
by composing evaluation at $g$ with $F$ is the one used to
select $X_g$ in \cite[Theorem 2.13]{O}. Multiplying
$\lambda_{X_g}(Y)=\chi_Y(g)$ by $d_{X_g}/D$ gives the stated
row of $S$.
By Verlinde, $DS_{YZ}$ is divisible by $d_Y$ and $d_Z$ in the
ring of algebraic integers. In particular
\begin{equation}\label{pre:van}
 \operatorname{lcm}(d_Y,d_Z)=D\quad\Longrightarrow\quad S_{YZ}=0 .
\end{equation}
Indeed $S_{YZ}$ is then an algebraic integer. Neither label is the
unit as no simple has dimension $D$. In every cyclotomic conjugate
of the row norm the unit entry contributes a strictly positive term.
Hence all conjugates of $S_{YZ}$ have modulus less than one.

For a virtual character $b$ of $G$ we also have
\begin{equation}\label{pre:pair}
 \sum_{Y\in\Irr\Z} S_{X_gY}\langle\chi_Y,b\rangle_G=b(g).
\end{equation}
Indeed $\langle\chi_Y,b\rangle_G$ is real and equals
$\sum_{[h]}b(h)\overline{S_{X_hY}}$. Now use row orthogonality.

\subsection{Local modular actions}
The generators of $\SL_2(\ZZ)$ are the Weyl element
$\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ and
the upper translation $\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$,
acting by $S,T$ respectively. Since $\Z$ is a center this gives
a linear representation. It factors through $\SL_2(\ZZ/N)$
for $N=\ord(T)$, so one can separate the action of each prime.
For a prime set $L$ write $S_L,T_L$ for the operators given by
the Weyl element and upper translation at those primes, acting trivially
at the remaining primes. Use the Chinese remainder theorem at the
order of $T$, as permitted by \cite[Theorem 6.7]{NS}.
An integer subscript denotes its set of prime divisors, and a prime
on a set denotes the complement. Use $v_0$ for the unit basis vector.
At $p$ a block groups labels whose Verlinde characters
$DS_{-Y}/d_Y$ agree in the residue field at a fixed place over $p$.

For generalized Frobenius--Schur indicators we follow \cite{NS}.
For a central simple $Y$ and $m>0$, rotation acts on
$\Hom(F(Y),V^{\otimes m})$ by bending one output around the input
using duality and the half-braiding. Its $l$th power has trace
$\nu_{m,l}^Y(V)$ and its $m$th power acts by $\theta_Y^{-1}$.
When $\gcd(m,l)=1$ the indicator is additive in $V$.

For results on block orthogonality and local Weyl operators
see \cite{BDP}, \cite[Lemma 4.2 and Corollary 4.3]{P6},
\cite[Proposition 3.2 and Lemmas 3.5--3.7]{P7} and
\cite[Theorem 2.1, Corollary 2.2 and Lemma 2.4]{P8}.
We include the arguments needed here.
\begin{lemma}\label{pre:modlem}
The $p$-local action preserves each block. The complementary
operator $S_{p'}$ is integral at $p$. If $p\nmid D/d_Y$, the
$p$-local action fixes $\e_Y$. For a set $L$ of primes occurring
to exponent one in $D$, with product $l$, the vector $l S_L v_0$
has rational integer entries.
\end{lemma}
\begin{proof}
We first justify a test for a spectral idempotent $e$ of the
fusion ring of a modular category $\mathcal B$ over a completed
splitting field at $p$. Then $e$ is locally integral in the simple
basis if and only if its multiplication matrix commutes with the
$p$-part of the twist. Indeed the matrix entries are the
multiplicities of $I_{\mathcal B}(e)$ in
$\mathcal B\boxtimes\mathcal B^{\rm rev}$, indexing by $(i,j^*)$.
The commutation asserts vanishing on all simples of this center
with nontrivial $p$-part of twist.

Here is the large power argument for the forward implication.
For any actual object $V$ and any such central simple $Y$, the
multiplicity of $Y$ in $I_{\mathcal B}(V^{p^j})$ tends to zero
$p$-adically. On $\operatorname{Hom}(F(Y),V^{p^j})$ the generalized
indicator rotation has $p^j$-th power $\theta_Y^{-1}$. All power
traces are in a fixed cyclotomic field. Divide the indicator pair
by its gcd, replacing $V$ by a tensor power, and use modular
equivariance to reduce a primitive pair to an integer multiplicity
\cite[Lemmas 2.5 and 2.7, Proposition 2.8 and Theorem 5.4]{NS}.
If $p^a$ is the $p$-part of the conductor of a fixed cyclotomic
field containing these traces and the twists, and $p^u$ that of
$\ord(\theta_Y)$, the eigenvalues have $p$-part of order $p^{j+u}$.
Their prime-to-$p$ parts belong to the field. Power traces imply
invariance of their multiset over that field. Hence $p^{j+u-a}$
divides the dimension for $j$ large.

Reduce the Verlinde characters modulo the chosen place.
Along multiples of the residue degree, the powers $V^{p^j}$
converge in character coordinates to the Teichm\"uller lifts of
their residues. These limiting functions span all functions
constant on residue blocks. Indeed for one maximal ideal of the
fusion ring over $\mathbb F_p$ with residue field $\mathbb F_{p^h}$,
prescribe a nonzero residue $a$ there and zero at all other maximal
ideals. Such a class lifts to an actual object. The resulting values
at the conjugate characters are $[a]^{p^i}$, $0\le i<h$, with brackets
denoting Teichm\"uller lifts. They are distinct multiplicative
characters of $a$, hence independent. A locally integral idempotent
is constant on blocks. Conversely each block idempotent is locally
integral, by lifting the special-fiber idempotents over the completed
splitting ring. This proves the implication.

For the converse, if some coefficient has negative valuation,
scale $e$ to $H_0=\pi^b e$ with integral coefficients and nonzero
reduction, where $\pi$ is a uniformizer and $b>0$. Then $H_0^2$
vanishes on reduction. Choose $j$ large with $p^j$ acting trivially
on residue coefficients and $p^j\equiv1$ modulo the prime-to-$p$
part of the twist order of the center of $\mathcal B$.
By \cite[Corollaries 5.5 and 5.6]{NS}, in that center the vector
of indicators $\nu_{p^j,1}(H_0)=S T^{p^j} I_{\mathcal B}(H_0)$
equals $\nu_{1,1}(H_0)$ by the support condition.
Yet its reduction is zero. Indeed, raise each entry to
$p^j$ in the residue field. On a simple input this gives the trace
of the $p^j$-th power of rotation, hence the corresponding entry
of $I_{\mathcal B}(H_0^{p^j})$ times the inverse twist after linear
extension. This vanishes. Since $\nu_{1,1}(H_0)=T^{-1}I_{\mathcal B}(H_0)$,
the entries indexed by $(i,\one)$ contradict the nonzero reduction.

Apply the test to $\mathcal B=\Z$. For a block projector $E$ in
the simple basis it gives $[SES^{-1},T_p]=0$, so $E$ commutes
with the local upper and lower translations. These generate the
local group. A label with $p\nmid D/d_Y$ forms a singleton block
by the primitive idempotent formula. Its $S$-column is supported
on labels of trivial $p$-twist, since the rank-one projector commutes
with $T_p$ and the unit entry is nonzero. Thus the local lower
translations fix $\e_Y$ and so does the whole local group by
conjugacy on this invariant line.

Conversely the diagonal projector $E$ to any individual eigenvalue
of $T_{p'}$ commutes with the local group at $p$. The reverse test
gives local integrality of $SES^{-1}$. Consequently $ST_{p'}S^{-1}$
and then $S_{p'}$ are integral at $p$, since the complementary Weyl
element is a product of the corresponding upper and lower translations.
Now $lS_L$ is integral at all finite places by factoring $S$ into
its commuting local parts and using $DS$ integral.
Finally, the cyclotomic action of a unit $a$ sends $T$ to $T^a$
and $S$ to the product of a diagonal-torus permutation with $S$
\cite[Theorem II]{DLN}. Equivalently it acts on the matrix group
by conjugation by $\operatorname{diag}(a,1)$.
There are no signs by the positive rational unit column. Diagonal
torus permutations fix $v_0$ and are normalized by each $S_L$.
This proves rationality and also invariance of $S_L v_0$ under
all these permutations. In particular the Galois permutation
$\widehat{\sigma}_a$ takes $X_g$ to $X_{g^a}$ by \eqref{pre:ost}
(take $a$ prime to the group exponent as well), and
$\chi_{\widehat{\sigma}_a Y}=\sigma_a(\chi_Y)$, by applying
the symmetry on the other index of $S$.
\end{proof}

For a class function $f$ on $G$ put $X(f)=\sum_{[g]} f(g) \e_{X_g}$.
Call $f$ constant on $p$-sections if it depends only on the
prime-to-$p$ part of its argument.
\begin{lemma}\label{pre:sections}
If $f$ is constant on $p$-sections then $X(f)$ is fixed by the
$p$-local group.
\end{lemma}
\begin{proof}
The large power argument above applies to $I$ for $\C$.
The residue characters of $\ch(G)$ have the same values within a
$p$-section, and distinguish distinct sections. For the latter assertion,
if all character values agree on reduction at two $p$-regular elements,
the same is true of the coefficients of the characteristic polynomials
in each representation, by taking exterior powers. The roots have
order prime to $p$ and remain distinct under reduction whenever
originally distinct. Thus the eigenvalue multisets agree already
before reduction, so the two elements are conjugate.
The limiting functions above therefore span the $p$-section functions.
It follows from \eqref{pre:ost} that $SX(f)$, the vector of multiplicities
for the inverted class function, is supported on the labels fixed
by $T_p$. This argument first applies to algebraic class functions
and extends by linearity. Since $T$ fixes $X(f)$, this suffices.
\end{proof}

Taking the indicator function of one section in Lemma~\ref{pre:sections}
and applying $S$ gives, for $s$ of order prime to $\ell$,
\begin{equation}\label{pre:section}
 \ell\mid\ord(\theta_Y)\ \Longrightarrow\
 \sum_{\substack{x\in C_G(s)\\x\ \ell\text{-element}}}\chi_Y(sx)=0.
\end{equation}
Indeed the local group at $\ell$ is normalized by $S$ and the
$Y$-coordinate is the sum divided by $|C_G(s)|$, since two elements
$sx$ are conjugate precisely when the $\ell$-parts are conjugate
under $C_G(s)$.

\begin{lemma}\label{pre:boundtheta}
Suppose $\ell$ divides the order of
$\theta_Y$. Then $\ell\mid D$ and $D/m_\ell$ divides $d_Y$, where
$m_\ell$ is the least common multiple of the centralizer orders of
the elements of order $\ell$ in $G$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{pre:sections} to the indicator of the
$\ell$-elements, including the identity. Its image by $SX$ has
zero entry at $Y$, giving
\[
 d_Y+\sum_{\substack{[g]\ne[1]\\ |g|\ \text{an }\ell\text{-power}}}
       (D/f_g)\chi_Y(g)=0 .
\]
The sum cannot be empty. Each such $g$ powers to an element of order
$\ell$, so $f_g\mid m_\ell$. This proves the assertion.
\end{proof}

% 10rankone
\section{Unipotent classes in rank one}\label{sec:rankone}
This section treats $\PSL_2(q)$ and the Suzuki groups. The sum of the
rows of $S$ indexed by nonidentity unipotent classes has prescribed
norm. Pairing it with ordinary characters and reducing modulo the defining
characteristic accounts for the entire norm in the linear case. For
the Suzuki groups a small remainder detects the exceptional characters.

\subsection{A common norm identity}
Let $Q$ be the Sylow order at the defining prime $p$, $D=QM$ and
$U$ a set of representatives of the nonidentity unipotent classes.
In both applications $f_g\mid Q$ for $g\in U$ and $f_g\mid M$ for
every other nonidentity class. Put
\[
 w_g=Q/f_g\ (g\in U),\quad t=\sum_{g\in U}w_g,\quad
 \eps(\chi)=\sum_{g\in U}w_g\chi(g),\quad
 \eps_Y=\eps(\chi_Y),\quad \ell_Y=M\eps_Y/d_Y.
\]
The tables below give $\eps_Y\in\ZZ$, $\eps_Y\equiv t d_Y\pmod Q$
and $Mt\equiv-1\pmod Q$. Since
$\eps_Y=Q\sum_{g\in U}S_{X_gY}$, Verlinde integrality implies
$\ell_Y\in\ZZ$.
Write $L=\{X_g\}$ and $\OO=\Irr\Z\setminus L$. The entries of $S$
between the unipotent labels and the other nonunit labels of $L$
vanish by \eqref{pre:van}. Thus $Sa=a$ gives
\[
 \eps_{\one}=t,\qquad
 \eps_{X_g}=Q-w_g\quad(g\in U),\qquad
 \eps_{X_g}=0\quad(g\ne1,\ g\notin U).
\]
By row orthogonality, $\sum_Y\eps_Y^2=|U|Q^2$ and
$\sum_Y d_Y\eps_Y=0$. Subtracting the contributions of $L$ and using
$d_{X_g}=Mw_g$ for $g\in U$ gives
\begin{equation}\label{rk:norm}
 \sum_{Y\in\OO} H_Y=Qt-t^2-\frac tM,\qquad
 H_Y:=\eps_Y(\eps_Y+d_Y/M)
       =\left(\frac{d_Y}{M}\right)^2\ell_Y(\ell_Y+1)\ge0.
\end{equation}

Let $\St$ denote the Steinberg character of degree $Q$, zero on $U$.
For a virtual character $\psi$ orthogonal to $\one$ with
$\psi(1)=Q+s$ and $\psi(g)=s$ on $U$, set
$n_Y(\psi)=\langle\chi_Y,\psi\rangle_G$.
If $M\mid d_Y$, then $\chi_Y$ vanishes outside $\{1\}\cup U$
by \eqref{pre:ost} and \eqref{pre:van}. Hence
\[
 n_Y(\psi-\St)=s(d_Y/M+\eps_Y)/Q .
\]
This equals $s$ at the unipotent labels and vanishes for $\ell_Y=-1$,
since then $d_Y=-M\eps_Y$. By \eqref{pre:pair}, summing against
$\eps_Y$ over all labels gives $|U|Qs$. Subtracting the canonical
contribution yields
\begin{equation}\label{rk:sum}
 \sum_{Y\in\OO}\eps_Y n_Y(\psi-\St)=ts .
\end{equation}
Modulo $p$ we may discard terms with $p\mid d_Y$. In the others
$\ell_Y\equiv -1\pmod Q$. The tables will put $\ell_Y$ in the interval
$[-Q-1,Q-1]$ for $Y\in\OO$, so that only the endpoints matter in
this congruence. Write $\OO_\pm$ for the labels in $\OO$ of dimension
prime to $p$ with $\ell_Y=\pm Q-1$, and $k_Y=|\eps_Y|$.
Then $H_Y=Qk_Y^2/(Q\mp1)$ on $\OO_\pm$.

\subsection{The projective linear groups of degree two}\label{sec:psl}
Let $p$ be prime. Put
\[
 G=\PSL_2(q),\qquad q=p^e\ge4,\qquad h=\gcd(2,q-1),\qquad
 M=(q^2-1)/h,\qquad D=qM .
\]
Let $U$ index the nonidentity unipotent classes. We recall the needed
character data from \cite[Tables 3.1--3.3]{LPR}. There are $h$ classes
in $U$, all with $f_u=q$. All other nonidentity classes have
$f_g\mid M$. For even $q$ the possible nonidentity centralizer orders
are $q,q-1,q+1$. For odd $q$, put $\sigma=(-1)^{(q-1)/2}$.
The nonidentity centralizer orders belong to the three sets
\[
 \{q\},\qquad \{(q-\sigma)/2,\,q-\sigma\},\qquad \{(q+\sigma)/2\}.
\]
The least common multiples within the three groups of classes are
pairwise coprime. Hence Lemma~\ref{pre:boundtheta} gives
\begin{equation}\label{psl:bound}
 \theta_Y\ne1\quad\Longrightarrow\quad d_Y\ge\frac{D}{q+1}
       =\frac{q(q-1)}{h}.
\end{equation}

Here $Q=q$ and $t=h$. Besides $\one$ and the Steinberg character $\St$ of degree $q$, group
the irreducible characters into sets $B\in\B$ as follows. Each ordinary
degree $q+s$ character, $s=\pm1$, forms a singleton. For odd $q$ the
two exceptional characters of degree $(q+\sigma)/2$ form one set of
sign $\sigma$. Write $r_B=|B|$, $s_B$ for the sign, and $\chi_B$ for
the sum of the members of $B$. The numbers of singletons are
\[
\begin{array}{c|cc|c}
 &s=1&s=-1&\text{sign of exceptional pair}\\ \hline
 q\text{ even}&(q-2)/2&q/2&\text{none}\\
 q\equiv1\pmod4&(q-5)/4&(q-1)/4&1\\
 q\equiv3\pmod4&(q-3)/4&(q-3)/4&-1
\end{array}
\]
In particular,
\begin{equation}\label{psl:count}
 h^2\sum_{s_B=s}\frac1{r_B}=\frac h2(q-s-h).
\end{equation}
For $u\in U$ we have $\St(u)=0$, $\chi_B(1)=q+s_B$ and
$\chi_B(u)=s_B$. Each member $b\in B$ satisfies
$\sum_{u\in U} b(u)=h s_B/r_B$.
This verifies the congruences used above. Put $n_Y(B)=n_Y(\chi_B)$.
\begin{proposition}\label{psl:small}
There is a simple $Y$ in $\Z$ for which $F(Y)$ is simple of dimension
$q-1$ if $q$ is even, and $(q+\sigma)/2$ if $q$ is odd.
\end{proposition}
\begin{proof}
For $Y\in\OO$, the character $\chi_Y$ has no trivial constituent, by
adjunction. Thus $\ell_Y$ is a dimension-weighted average of the
numbers
\[
 0\quad(\St),\qquad
 M\,\frac{h s_B/r_B}{(q+s_B)/r_B}
      =\begin{cases} q-1&s_B=1,\\-(q+1)&s_B=-1\end{cases}
 \quad(b\in B).
\]
If $p\nmid d_Y$, then $\ell_Y\equiv Mh\equiv-1\pmod q$ by the degree congruence.
Only $-(q+1),-1,q-1$ are possible. At either endpoint every constituent
has the corresponding sign. For $s=\pm1$, let $\OO_s$ consist of the
$Y\in\OO$ with $p\nmid d_Y$ and $\ell_Y=sq-1$. Putting $k_Y=|\eps_Y|$,
we obtain
\begin{equation}\label{psl:pure}
 d_Y=\frac{q+s}{h}k_Y,\qquad
 k_Y=\sum_{s_B=s}\frac{h}{r_B}n_Y(B)\quad(Y\in\OO_s).
\end{equation}

For $\psi=\chi_B$ terms with
$\ell_Y=-1$ vanish in \eqref{rk:sum}. Reducing \eqref{rk:sum} modulo $p$
and multiplying by $s_B$ now gives
\begin{equation}\label{psl:sharp}
 \sum_{Y\in\OO_{s_B}} k_Y n_Y(B)\equiv h\pmod p,\qquad
 \sum_{Y\in\OO_{s_B}} k_Y n_Y(B)\ge h .
\end{equation}
The inequality holds because the summands are nonnegative integers
and $1\le h<p$. Multiplying by $h/r_B$ and summing over $B$ of a fixed
sign, we get from \eqref{psl:count} and \eqref{psl:pure}
\begin{equation}\label{psl:lower}
 \sum_{Y\in\OO_s} k_Y^2\ge\frac h2(q-s-h).
\end{equation}

In the notation of \eqref{rk:norm} the sum is $h(q-h)-h/M$.
For $Y\in\OO_s$ $H_Y$ equals $q k_Y^2/(q-s)$. But \eqref{psl:lower} implies
\[
 \sum_{s=\pm1}\frac q{q-s}\sum_{Y\in\OO_s} k_Y^2
 \ \ge\ \sum_{s=\pm1}\frac{q}{q-s}\frac h2(q-s-h)
 =h(q-h)-\frac hM .
\]
This is the entire sum in \eqref{rk:norm}. Since all the weights are
positive, equality holds in \eqref{psl:sharp} for every $B$.

If $q$ is even, choose a negative singleton $B$. Equality with $h=1$
forces a term with $k_Y=n_Y(B)=1$. If $q$ is odd, take the exceptional
pair $B$. The sum in \eqref{psl:sharp} is now $2$. By \eqref{psl:pure},
$k_Y\ge n_Y(B)$ and $k_Y\equiv n_Y(B)\pmod 2$. Thus every nonzero
term has $k_Y=n_Y(B)=1$. In both cases \eqref{psl:pure} shows that $F(Y)$ is
a single member of $B$.
\end{proof}

For $Y$ as in Proposition~\ref{psl:small}, we have $1<d_Y$ and
$d_Y^2<q(q-1)/h$. In the odd case this uses
$(q+1)^2/4<q(q-1)/2$ for $q\ge5$. By \eqref{psl:bound}, $Y$, its dual
and all constituents of $Y\otimes Y^*$ have trivial twist. Balancing
shows that $Y$ centralizes $Y^*$. Thus $Y^*$ cannot generate the
modular category $\Z$, so $\Z$ is not simple.

Proposition~\ref{pre:recognition} proves the assertion for $\PSL_2(q)$.

\subsection{The Suzuki groups}\label{sec:suzuki}
Let $G={}^2B_2(q)$ with $q=2^{2m+1}$ and $m\ge1$.
Set
\[
\begin{gathered}
 r=2^m,\qquad q=2r^2,\qquad Q=q^2,\qquad t=q+1,\qquad A=q-1,\\
 b=t-2r,\qquad c=t+2r,\qquad bc=Q+1,\qquad
 M=A(Q+1),\qquad D=QM.
\end{gathered}
\]
We use the character table of Suzuki \cite{Su}, also reproduced in
\cite[Table 12]{Br}. The nonidentity unipotent classes
$U=\{u,v,v^{-1}\}$ have orders $2,4,4$ and centralizer orders
$Q,2q,2q$, respectively. Every other nonidentity centralizer order is
$A,b$ or $c$. These three odd numbers are pairwise coprime and less
than $Q$. Grouping the unipotent classes together and the remaining
nonidentity classes by centralizer order, Lemma~\ref{pre:boundtheta} yields
\begin{equation}\label{sz:bound}
 \theta_Y\ne1 \quad\Longrightarrow\quad d_Y\ge M.
\end{equation}

The weights $w_g$ are $1,q/2,q/2$ and sum to $t$.
The relevant entries of the character table are as follows, where
$i^2=-1$ in the two exceptional rows.
\[
\begin{array}{c|c|c|rrr|r}
 \text{character}&\text{number}&\text{degree}&u&v&v^{-1}&\eps\\ \hline
 \one&1&1&1&1&1&t\\
 \St&1&Q&0&0&0&0\\
 P_j&(q-2)/2&Q+1&1&1&1&t\\
 B_j&(c-1)/4&Ab&2r-1&-1&-1&-b\\
 C_j&(b-1)/4&Ac&-2r-1&-1&-1&-c\\
 W&1&Ar&-r& ir&-ir&-r\\
 \overline W&1&Ar&-r&-ir&ir&-r
\end{array}
\]
The displayed values verify $\eps_Y\equiv t d_Y\pmod Q$.
When $Y\in\OO$, the character $\chi_Y$ has no trivial constituent by
adjunction. Thus $\ell_Y$ is a dimension-weighted average of the values
$Q-1$ on the $P_j$, $0$ on $\St$, and $-Q-1$ on the $B_j,C_j,W,\overline W$.
If $d_Y$ is odd, then $\ell_Y\equiv Mt\equiv-1\pmod Q$ by the degree congruence.
The only possibilities are $Q-1,-1,-Q-1$. Denote by $\OO_+$ and
$\OO_-$ the odd-dimensional labels in $\OO$ with $\ell_Y=Q-1$ and
$\ell_Y=-Q-1$, respectively. At each endpoint all constituents achieve
that same endpoint.

Put $E=W+\overline W$.
\begin{lemma}\label{sz:forced}
Every $P_j$ occurs in some $\chi_Y$ with $Y\in\OO_+$, and every
$B_j,C_j$ occurs in some $\chi_Y$ with $Y\in\OO_-$.
\end{lemma}
\begin{proof}
Choose $\psi=P_j,B_j+E$ or $C_j-E$. In all three cases $\psi(1)=Q+s$
and $\psi(g)=s$ for $g\in U$, where $s=1,-1,-1$, respectively.
Apply \eqref{rk:sum} and reduce modulo two. Since $\eps_Y$ is even for even $d_Y$, only
$\OO_+\cup\OO_-$ contributes, and $\St$ occurs in neither set.
The total contribution of $E$ vanishes modulo two, since duality
permutes the labels in each set, preserves $\eps_Y$, and interchanges
the multiplicities of $W$ and $\overline W$. As $t$ is odd, the
remaining character $P_j,B_j$ or $C_j$ must occur.
\end{proof}

Put $k_Y=|\eps_Y|$. On $\OO_+$ it is $t$ times the number of
constituents, counted with multiplicity. On $\OO_-$ it is the sum of
the weights $b,c,r,r$ on $B_j,C_j,W,\overline W$, respectively.
Since $H_Y=Q k_Y^2/(Q\mp1)$ on $\OO_\pm$, Lemma~\ref{sz:forced} gives
\[
 \sum_{Y\in\OO_+\cup\OO_-}H_Y\ \ge\
 \frac{Q}{Q-1}\frac{q-2}{2}t^2+
 \frac{Q}{Q+1}\left(\frac{c-1}{4}b^2+\frac{b-1}{4}c^2\right).
\]
To evaluate the remainder, note that
\[
 (c-1)b^2+(b-1)c^2=2t(Q+1)-4t^2+2(Q+1).
\]
Using $Q-1=At$ and $M=A(Q+1)$, we obtain
\begin{align*}
 &Qt-t^2-\frac{t}{M}-\frac{Q(q-2)t^2}{2(Q-1)}
 -\frac{Q}{4(Q+1)}\left((c-1)b^2+(b-1)c^2\right)
 =\frac{qQ}{Q+1}.
\end{align*}

In fact the lower bound is attained. Every odd-dimensional $\chi_Y$
in the two sets contains at least one of the listed odd-degree
characters. A repeated occurrence of any of them, or two such
constituents in a single $\chi_Y$, would increase the bound by at least
$Qb^2/(Q+1)$. Adding either exceptional character would cost at least
$Q(2br+r^2)/(Q+1)$. Both increments exceed the remainder, since
$b=r^2+(r-1)^2$ and $q=2r^2$ with $r\ge2$.

\subsubsection{The exceptional characters}

Since $\ell_Y=-1$ gives $H_Y=0$, the positive remainder must come
from even-dimensional labels in $\OO$. Choose such a $Y$ with $H_Y>0$.
Then $\ell_Y\notin\{0,-1\}$, so
\[
 \frac{\eps_Y^2}{2}\le\eps_Y^2(1+1/\ell_Y)=H_Y
      \le\frac{qQ}{Q+1}<q.
\]
Thus $0<|\eps_Y|<2r$. By the degree congruence, $g=\gcd(d_Y,Q)=\gcd(|\eps_Y|,Q)$
is at most $r$, and $g\,|\eps_Y|\le r^2$. Indeed, if $g=r$ then
$|\eps_Y|=r$, and otherwise $g\le r/2$. Also $Q/g$ divides $\ell_Y+1$
by the degree congruence and $Mt=Q^2-1$. This nonzero multiple gives
$|\ell_Y|\ge Q/g-1$. It follows that
\[
 \frac{d_Y}{A}=\frac{(Q+1)|\eps_Y|}{|\ell_Y|}
 \le \frac{(Q+1)r^2}{Q-r}
 =r^2+\frac{r^2(r+1)}{Q-r}<r^2+1\le b.
\]
The only nontrivial irreducibles of degree less than $Ab$ are $W$
and $\overline W$. Both have weight $-r$, so $|\eps_Y|<2r$ forces
$\chi_Y$ to be one of these two irreducibles.

Now $d_Y^2=A^2r^2<M$. By \eqref{sz:bound}, $Y$, its dual, and all simple
constituents of $Y\otimes Y^*$ have trivial twist. By balancing, $Y$
centralizes $Y^*$, so $Y^*$ cannot generate the modular category $\Z$.
Proposition~\ref{pre:recognition} completes the Suzuki case.

% 40local
\section{Sylow subgroups of prime order}\label{sec:local}
In this section $G$ can be any finite group. We retain the notation
of the preliminaries, using $0$ for the unit as a matrix index.
Our first aim is to control the $p$-part of the twist. The main
point is that the local modular action determines two weighted sums
of squares, one for the unit column and one for columns indexed by
elements of order $p$. An inequality from ordinary character theory
relates these sums. Its equality case will identify the restrictions
of the characters in question.

Suppose that a Sylow subgroup $H$ of $G$ has odd prime order $p$.
Write
\[
 C_G(H)=H\times L,\qquad m=|L|,\quad
 r=[N_G(H):C_G(H)],\qquad k=(p-1)/r,\qquad P=D/(pm).
\]
A complement exists by Schur--Zassenhaus, and the product is
direct since $H$ is central in its centralizer. There are $k$ classes on
$H^\#=H\setminus\{1\}$. Write $x$ for their representatives and
$\rho_i$ for the $k$ normalizer orbit sums of nontrivial linear
characters of $H$. For $R=(\rho_i(x))_{x,i}$ and $J$ the all-ones
matrix, ordinary orthogonality gives
\begin{equation}\label{loc:pr:R}
 R^*R=RR^*=p\Id-rJ,\qquad R\vone=R^*\vone=-\vone.
\end{equation}

Call $Y$ active if $p\mid\ord(\theta_Y)$.
Denote the $p$-part of the twist by $\tau_Y$.
For any nontrivial $p$-power root $u$ put
$E(u)=1-\mu(\ord(u))/\varphi(\ord(u))$.
This is $p/(p-1)$ at order $p$ and one at higher orders.

\begin{theorem}\label{loc:pr:main}
Each active $Y$ has
\[
 d_Y=P a_Y,\quad a_Y\mid m,\qquad
 \chi_Y|_{H^\#}=a_Y\rho_{i(Y)}|_{H^\#}
\]
for a unique $i(Y)$. For every $i$,
\[
 \sum_{Y\ {\rm active},\ i(Y)=i} E(\tau_Y)a_Y^2=p m^2 .
\]
If also $r\ge3$, every nontrivial $\tau_Y$ has order $p$ and
for each $\zeta\ne1$ with $\zeta^p=1$ one has
\[
 \sum_{\tau_Y=\zeta,\ i(Y)=i} a_Y^2=m^2 .
\]
\end{theorem}

\subsection{Local operators and the norm comparison}
Recall from Lemma~\ref{pre:modlem} that the $p$-local action
preserves the blocks at $p$ and fixes $e_Y$ if $p\mid d_Y$.
The matrix $S_{p'}$ is integral at $p$, and $pS_p$ is integral
everywhere by $S_p=S_{p'}^{-1}S$ and integrality of $DS$.
The local Weyl operators are symmetric. Indeed the Weyl element
is a product of an upper, a lower and an upper translation with
equal outer factors. The upper translations act diagonally, and
the lower translations have symmetric matrices since $S^2$ commutes
with $T$. The entries of $S_{p'}$ lie in a cyclotomic field of
conductor prime to $p$, by the Galois formula in the proof of
Lemma~\ref{pre:modlem}. The column $pS_pe_0$ has rational integer entries
since every diagonal torus permutation fixes the unit.

More generally, $p(S_p)_{X_x,Y}$ lies in $\ZZ[\zeta_p]$ and is invariant
under the subgroup giving the normalizer action on $H$. Indeed
Galois conjugation on $S_p$ can be effected by the permutation
on its first index, which powers $x$ by the local unit.
All powers may be taken prime to the group exponent as well.

By Lemma~\ref{pre:sections}, for a class function $f$ constant on $p$-sections, the vector
$\sum_{[g]} f(g)e_{X_g}$ is fixed by the $p$-local group.
Here a $p$-section consists of the classes with prescribed conjugacy
class of the prime-to-$p$ part. In particular
\begin{equation}\label{loc:pr:fixed}
 e_0+\sum_x e_{X_x}\quad\text{is fixed.}
\end{equation}
A class function of the $p$-part alone similarly gives a vector
fixed by the complementary group.

Put $w=pS_p e_0$. By Galois symmetry and \eqref{loc:pr:fixed}
there is an integer $c$ such that
\[
 w_0=p-kc,\qquad w_{X_x}=c.
\]
It is positive. Indeed $\|w\|^2=p^2$ gives $c\ge0$. If $c=0$ then
$S_p e_0=e_0$ and $S e_0=S_{p'}e_0$ would be integral at $p$,
contrary to $S_{00}=1/D$.

\begin{lemma}\label{loc:pr:mass}
One has
\begin{align}
 \sum_{Y\ {\rm active}} E(\tau_Y)|w_Y|^2 &=pkc,\label{loc:pr:m0}\\
 \sum_{Y\ {\rm active}} E(\tau_Y)
     \sum_x |p(S_p)_{Y,X_x}|^2 &=p\bigl(p(k-1)+c\bigr).\label{loc:pr:mx}
\end{align}
Both identities hold with $S_p$ replaced throughout the left hand
sides by $S$.
\end{lemma}
\begin{proof}
For a unit $t$ modulo the local level, use the upper triangular
double coset of the Weyl element to compute $S_p^*T_p^t S_p$.
On rows and columns fixed by $T_p$, its entries are those of $S_p$
with one index acted on by a diagonal torus element. For example,
with the Weyl element $\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$
one has the factorization
\[
 \begin{pmatrix}1&0\\-t&1\end{pmatrix}
 =
 \begin{pmatrix}1&-1/t\\0&1\end{pmatrix}
 \begin{pmatrix}0&-1\\1&0\end{pmatrix}
 \begin{pmatrix}-t&0\\0&-1/t\end{pmatrix}
 \begin{pmatrix}1&-1/t\\0&1\end{pmatrix}.
\]
Thus the unit coefficient is $1-kc/p$.
On the $X_x$ coordinates the permuted index is uniform
on the $k$ positions when $t$ runs over the units.
The row sums of this submatrix of $S_p$ are $1-c/p$ by
\eqref{loc:pr:fixed}. Its mean permuted trace is therefore $1-c/p$.
Subtract the mean coefficients from those of the identity and
multiply by $p^2$. This gives the formulas. The replacement follows
since $S_{p'}$ is unitary and commutes with $T_p$.
\end{proof}

\subsection{A matrix indexed by sections}
The norm comparison alone does not determine $c$ when $k=1$.
To cover this case, we keep track of the contribution from every
$p$-section meeting a $p$-singular class. The same matrix will
later locate the labels $X_g$ in the principal block.

Write $s$ for a representative of a $p$-regular class such that
$p\mid f_s$, chosen to centralize $H$. Such representatives are
exactly representatives for the $N_G(H)$-orbits on $L$.
Indeed if two are conjugate, the two resulting Sylow subgroups
in the centralizer of the second element are conjugate there.
Put
\[
 r_s=[N_{C_G(s)}(H):C_{C_G(s)}(H)],\qquad
 k_s=(p-1)/r_s,\qquad l_s=[L:C_L(s)].
\]
The $p$-section of $s$ contains $s$ and $k_s$ classes $sx$,
now taking $x$ up to the action of $N_{C_G(s)}(H)$.
Each such class has size $P l_s$.
For $s=1$ use $k_1=k$. All labels $X_g$ within a $p$-section
are in the same block by reduction of \eqref{pre:ost}.

\begin{proposition}\label{loc:pr:matrixsec}
Index a real symmetric matrix by these $s$, setting
\[
 M_{s,t}=p\bigl(\delta_{s,t}-(S_p)_{X_s,X_t}\bigr),\qquad
 B=\operatorname{diag}\bigl(\sqrt{1+1/k_s}\bigr).
\]
The entries of $M$ are integers and
\[
 0\le B M B\le(p+1)\Id,\quad
 M_{1,s}=k_s c_s,\quad c_s=w_{X_{sx}}\in\ZZ,\quad
 \sum_s(k_s/k)c_s=1.
\]
In particular $c_s$ is independent of the choice of $x\in H^\#$, and $c_1=c$. If $X_s$ belongs to the principal block, then
$c_s\equiv c l_s\pmod p$. Otherwise $c_s=0$.
\end{proposition}
\begin{proof}
The vectors $e_{X_s}$ are fixed by the local upper triangular
subgroup, since their twists are one and the elements $s$ are
$p$-regular. Thus the corresponding rows of $p S_p$ are rational
by local Galois symmetry, proving integrality.
The compression of $S_p$ onto upper triangular invariants has
spectrum in $[-1/p,1]$. To see this, take a unit vector $v$ fixed
by the upper triangular group. The $p+1$ vectors $v,T_p^j S_p v$
for $0\le j<p$ have all off-diagonal inner products equal to
$\langle v,S_p v\rangle$. The ratios of distinct matrices have
unit lower left entry and hence belong to the same upper triangular
double coset. Positivity of this Gram matrix gives the bound.

The sum of the $k_s+1$ coordinate vectors in each section is
fixed by the local group. Subtract this sum divided by $k_s+1$
from $e_{X_s}$ and normalize. The resulting vectors are orthonormal
and upper triangular invariant. The compression of $p(\Id-S_p)$
on them is $B M B$, proving the matrix inequalities.
Pairing the section sum with $w$ gives $M_{1,s}=k_s c_s$ by
the transitive power action on the $k_s$ positions. For a fixed
class of nonidentity $p$-parts, the vector summing the corresponding
class labels is fixed by $S_{p'}$. Pairing with $w$ therefore
gives its pairing with $pSe_0$, which is one. In fact
$\sum_s(k_s/k)l_s=m$ by counting elements in the $N_G(H)$-orbits
on $L$. This proves the claimed sum of the $c_s$.
Finally block invariance gives the vanishing, and the congruence
follows by applying $S_{p'}^{-1}$ to the principal block congruence
$pS_{-,X_{sx}}\equiv P l_s\,pS_{-,0}$ at the chosen place.
This gives $w_{X_{sx}}\equiv(p-kc)P l_s$. Now $P\equiv r\pmod p$
by Sylow counting, and $rk=p-1$.
\end{proof}

\subsection{The case of one class}\label{loc:pr:oneclass}
We now prove $c=1$ when $k=1$, independently of the action on $L$.
In this case $M_{1,1}=c$ and
$\sum_s M_{1,s}=1$ by Proposition~\ref{loc:pr:matrixsec}.
Moreover $c\le(p+1)/2$. Equality forces every off-diagonal
entry in that row to vanish, by the positive semidefiniteness
of $(p+1)\Id-B M B$. This would give $c=1$, so in fact
$c\le(p-1)/2$.

For an active label $Y$ put $v_s(Y)=p(S_p)_{X_s,Y}\in\ZZ$.
In particular $v_1=w$ on these labels. The double coset calculation
of Lemma~\ref{loc:pr:mass} on the upper triangular invariants $e_{X_s}$
gives, for every integer $u$ prime to $p$,
\[
 \sum_{\rm active\ } (1-\tau_Y^u)v_s(Y)v_t(Y)=p M_{s,t}.
\]
The sum is over $Y$. Averaging replaces $1-\tau_Y^u$ by
$E(\tau_Y)$. Each local twist value that occurs has a nonzero
entry of $w$ on its eigenspace, since $S_{p'}w=pSe_0$.
If any twist has $p$-part of order at least $p^2$, its orbit
under the square action has size at least $p(p-1)/2$.
This uses the entire allowance $pc$ in \eqref{loc:pr:m0}.
Thus $c=(p-1)/2$, and on the active labels $w$ is supported
on exactly one local Galois orbit with constant value $1$ or $-1$.
Each $v_s$ is constant there as well, by local Galois symmetry.
The averaged formula gives $c\mid M_{1,s}$ for every $s$.
Their sum gives $c=1$.

It remains to consider level $p$ at this prime. Fix a nontrivial
$p$-th root $\zeta$ and restrict $v_s$ to $\tau_Y=\zeta$, calling
the resulting integer vector $u_s$. Fourier inversion in the
displayed formula gives
\[
 u_s^{\mathsf t}u_t=M_{s,t}.
\]
If $X_s$ belongs to the principal block, then
$u_s\equiv d_{X_s}u_1\pmod p$. Indeed this is the block
congruence on the two columns of $pS$, followed by multiplication
by the locally integral $S_{p'}^{-1}$. Every two-row minor of
$(u_1,u_s)$ is thus divisible by $p$. By the Gram determinant
bound its absolute value is at most
\[
 \sqrt{c M_{s,s}}\le \sqrt{(p-1)(p+1)/2}<p .
\]
All these minors vanish. Write $u_1=h v$ with $h>0$ and $v$
a primitive integer vector. Each $u_s$ in the principal block
is an integral multiple of $v$. Outside the block $M_{1,s}=0$.
Consequently $h(v^{\mathsf t}v)$ divides every $M_{1,s}$, hence
is one. This proves $c=h^2(v^{\mathsf t}v)=1$ as required.

\subsection{The restrictions to the Sylow subgroup}
\begin{proof}[Proof of Theorem~\ref{loc:pr:main}]
For active $Y$, one has $p\nmid d_Y$ and
\[
 0=S_{Y,0}+\sum_x S_{Y,X_x}
   =\frac{d_Y}{D}+\sum_x \frac{\chi_Y(x)}{pm}
\]
by \eqref{loc:pr:fixed}. Thus $a_Y=d_Y/P=-\sum_x\chi_Y(x)$ is a positive
integer dividing $m$. By \eqref{pre:ost} and Verlinde divisibility,
$\chi_Y(x)/a_Y$ is an algebraic integer. On $H^\#$ it has
a unique expansion $\sum_i n_i\rho_i$ with $n_i\in\ZZ$.
In fact the nonconstant powers $\zeta_p,\ldots,\zeta_p^{p-1}$
give an integral basis and normalizer invariance groups them
into the indicated sums. We have $\sum n_i=1$. Hence
\begin{equation}\label{loc:pr:crucial}
 \sum_x|pS_{Y,X_x}|^2
  = (a_Y/m)^2\left(p\sum_i n_i^2-r\right)
  \ge (p-r)|pS_{Y,0}|^2 .
\end{equation}
Sum with the positive weights $E(\tau_Y)$. Lemma~\ref{loc:pr:mass} gives
\[
 p(k-1)+c\ \ge\ (p-r)kc=\bigl(p(k-1)+1\bigr)c .
\]
For $k>1$ this gives $c=1$. For $k=1$ the same conclusion follows from the independent
argument in \S\ref{loc:pr:oneclass}.
In both cases every estimate is an equality, so each
integer vector $n$ is a standard basis vector.

There is also a matrix version of the computation. Let $B$ be the
$X_x$ submatrix of $S_p$. Averaging as in Lemma~\ref{loc:pr:mass}
replaces it by $(1-1/p)J/k=rJ/p$. Thus
\[
 \overline R\,\operatorname{diag}(b_i)\,R^{\mathsf t}
 =p^2\Id-prJ,\qquad
 b_i=\frac1{m^2}\sum_{Y\ {\rm active},\ i(Y)=i}E(\tau_Y)a_Y^2 .
\]
By \eqref{loc:pr:R}, all $b_i=p$.

Now suppose $r\ge3$. Every nonempty $T_p$-eigenspace has nonzero
projection of $w$, since $S_{p'} w=p S e_0$ has no zero entries.
If a twist has $p$-part of order at least $p^2$, the Galois square
action gives at least $p(p-1)/2$ such distinct eigenvalues.
Each contributes at least one to \eqref{loc:pr:m0} by integrality,
contradicting $pk=p(p-1)/r$. The local level is therefore $p$.

For a single unit $t$, the matrix of
$\Id-S^* T_p^t S$ on the $X_x$ coordinates still has row sum $1/p$.
After multiplication by $p^2$ it has the preceding form
$\overline R\,\operatorname{diag}(b_i(t)) R^{\mathsf t}$, now with
$1-\tau_Y^t$ in place of $E(\tau_Y)$. Applying it to $\vone$
and using \eqref{loc:pr:R} gives $b_i(t)=p$ for each $i$. It follows
that $B=rJ/p$, by the same double coset formula before averaging.
The individual twist sums in the theorem follow by Fourier inversion
on $\ZZ/p$, or by the minimal polynomial of a primitive $p$-th root.
\end{proof}

\subsection{The principal block}
In the remainder of the prime-order calculation assume $r\ge3$, unless otherwise specified.
Write $\mathcal P$ for the principal block at $p$. It contains
the $X_x$ since $\chi_Y(x)\equiv d_Y$ modulo any prime over $p$.
For $Y\in\mathcal P$ we have $p\nmid d_Y$, since the other labels
are singleton blocks. By the block congruence and $p$-integrality
of $S_{p'}^{-1}$ we have, at the chosen place,
\begin{equation}\label{loc:pr:wc}
 p(S_p)_{Z,Y}\equiv w_Zd_Y,\qquad w_Y\equiv-kd_Y .
\end{equation}
Thus $\mathcal P$ is exactly the support of the integer vector $w$.
In particular it is independent of the place, and all its labels
have trivial prime-to-$p$ twist since $T_{p'}w=w$.

For every label $Y$ define a column $b_Y\in\ZZ^k$ by
\[
 (p(S_p)_{X_x,Y})_x=R b_Y .
\]
The integral expansion follows from Galois symmetry as in the proof
of Theorem~\ref{loc:pr:main}. These columns vanish outside $\mathcal P$,
and $b_0=-\vone$, $b_{X_x}=-r\vone$. Equation~\eqref{loc:pr:fixed}
gives $w_Y=\vone^{\mathsf t} b_Y$ for all other $Y$.

\begin{lemma}\label{loc:pr:principal}
For each nontrivial $p$-th root $\zeta$, precisely $k$ labels of
twist $\zeta$ belong to $\mathcal P$. Index them by $A_{i,\zeta}$.
There are a sign $\epsilon$ and a divisor $a$ of $m$ such that
\[
 b_{A_{i,\zeta}}=\epsilon e_i,\qquad
 i(A_{i,\zeta})=i,\qquad a_{A_{i,\zeta}}=a,\qquad
 a\equiv\epsilon\pmod p.
\]
Moreover $a\mid a_Y$ for every active $Y$. On the principal block,
the compression $Q$ of $S_{p'}$ satisfies
\begin{equation}\label{loc:pr:comp}
 Q=\frac{\epsilon a}{m}\Id+K,\qquad
 S_p K=K S_p=K .
\end{equation}
In particular if $m<p-1$ then $a=1$ and $\epsilon=1$.
\end{lemma}
\begin{proof}
The two matrices consisting of the $X_x$ columns of $p S_p$ and
$pS$, restricted to rows $\tau_Y=\zeta$, have the same Gram matrix.
This follows by unitarity of $S_{p'}$ on this eigenspace.
Theorem~\ref{loc:pr:main} and \eqref{loc:pr:R} therefore give
\[
 \sum_{\tau_Y=\zeta} b_Y b_Y^{\mathsf t}=\Id .
\]
Integrality implies that the nonzero rows are the signed standard
basis vectors, once each. They are precisely those in $\mathcal P$
by \eqref{loc:pr:wc}. Temporarily write $b_{A_{i,\zeta}}=\epsilon_i e_i$,
allowing dependence on the twist. Comparing the same columns in
$S=S_{p'}S_p$ now gives
\begin{equation}\label{loc:pr:ap}
 (S_{p'})_{Y,A_{i,\zeta}}
 =\begin{cases}
 \epsilon_i a_Y/m & \tau_Y=\zeta,\ i(Y)=i,\\
 0 & \text{otherwise}.
 \end{cases}
\end{equation}
These columns have disjoint supports. The relation
$S_{p'}T_{p'}S_{p'}=T_{p'}^{-1}S_{p'}T_{p'}^{-1}$
and symmetry show that the off-diagonal entries between the
$A_{i,\zeta}$ are zero. Since each of these labels occurs in one
of the supports, $i(A_{i,\zeta})=i$.

The projection onto $\mathcal P$ commutes with the local group.
Thus $Q$ commutes with $S_p$. On the active part of the block
$Q$ is diagonal by \eqref{loc:pr:ap}, with no entries to the inactive part.
Every entry of $S_p$ between two active principal labels is nonzero
by \eqref{loc:pr:wc}. All the indicated diagonal entries are therefore
the same, say $\epsilon a/m$. This proves the common sign and
degree assertion, and \eqref{loc:pr:wc} gives $\epsilon\equiv-kPa\equiv a$
since $P\equiv r\pmod p$ by Sylow counting.
The difference $K$ in \eqref{loc:pr:comp} vanishes on the active part and
commutes with the local group. Its image is fixed by $T_p$,
hence by the local group, since the conjugates of upper translations
generate that group. This proves \eqref{loc:pr:comp}.

Finally $(pm/a)(S_{p'})_{Y,A_{i,\zeta}}$ is integral at every
prime different from $p$ by $S_{p'}=S_p^{-1}S$ and Verlinde
divisibility on the $A_{i,\zeta}$ column. Indeed $S_p^{-1}$ is
integral away from $p$ by unitarity.
By \eqref{loc:pr:ap} this gives $a\mid a_Y$.
\end{proof}

Let $\U$ be the inactive part of $\mathcal P$ with the $X_x$
removed. It includes the unit. Let $W\subset\CC^{\U}$ be the
column span of the matrix $B_0$ with rows $b_Y^{\mathsf t}$
for $Y\in\U$.

\begin{lemma}\label{loc:pr:proj}
The compression of $S_p$ to $\U$ is the orthogonal projection
onto $W^\perp$. More explicitly,
\[
 B_0^{\mathsf t}B_0=\Id+rJ,\qquad
 (S_p)_{\U,\U}=\Id-B_0(\Id-(r/p)J)B_0^{\mathsf t}.
\]
\end{lemma}
\begin{proof}
By orthogonality of the $X_x$ rows and \eqref{loc:pr:R},
$\sum_Y b_Y b_Y^{\mathsf t}=p(\Id+rJ)$. Subtract the
$kr^2J$ from the $X_x$ and the $(p-1)\Id$ from the active labels.
This gives the first formula.

Write $E$ for the coordinate projection onto the $X_x$ and
$F$ for the projection onto $\U$. For each nontrivial local twist,
the projection of $S_p E$ to its eigenspace in the principal block
has full rank $k$ by Lemma~\ref{loc:pr:principal}. The local subrepresentation
generated by the $X_x$ therefore contains the entire active part
of $\mathcal P$. It contains $W$ as well, by projecting onto the
trivial twist and subtracting the $E$ component.
By the two upper triangular double cosets in $\mathrm{SL}_2(\mathbb F_p)$,
this subrepresentation is spanned by the $X_x$ and the
$T_p^j S_p e_{X_x}$. Thus its orthogonal complement in $\mathcal P$
is precisely $W^\perp\subset\CC^{\U}$. The latter is fixed
pointwise since $T_p$ acts trivially there.

It remains to show that $F S_p W=0$. In the principal block
$E+F=p^{-1}\sum_{t=0}^{p-1} T_p^t$. Thus
\[
 F S_p(E+F)S_p e_{X_x}=\frac rp\sum_y F S_p e_{X_y}.
\]
Indeed the term at zero vanishes because $S_p^2$ permutes the
$X_x$. The other terms follow by upper triangular factorization,
each position occurring $r$ times. This equals $F S_p E S_p e_{X_x}$
since the $X_x$ submatrix is $rJ/p$. The vectors $F S_p e_{X_x}$
span $W$, proving the projection assertion. The inverse of
$\Id+rJ$ is $\Id-(r/p)J$.
\end{proof}

\begin{theorem}\label{loc:pr:abel}
For arbitrary $r$, if $L$ is abelian then the only labels of the induction
of the unit in the principal block are $0$ and the $X_x$ of order-$p$
classes. The same conclusion holds when $r\ge3$ and
the divisor $a$ of Lemma~\ref{loc:pr:principal} equals one.
\end{theorem}
\begin{proof}
By Proposition~\ref{loc:pr:matrixsec} and the norm bound for an off-diagonal
entry of a self-adjoint matrix with spectrum in $[0,p+1]$, for
$s\ne1$ we have
\[
 0<c\le\frac{p+1}{k+1},\qquad
 |c_s|\le \frac{p+1}{2}\sqrt{\frac{k}{(k+1)k_s(k_s+1)}}
 \le \frac{p+1}{2(k+1)} .
\]
The off-diagonal bound follows by subtracting $(p+1)\Id/2$.
In fact $c<(p+1)/(k+1)$ if equality would make $c>1$,
since equality forces every off-diagonal entry in that row to
vanish and the sum then gives $c=1$.

By Theorem~\ref{loc:pr:main} and its proof $c=1$. If $L$ is abelian,
$l_s=1$. For a principal section $c_s\equiv1$ modulo $p$.
The displayed bounds force $c_s=1$. The sum then permits only
the identity section to be principal.

For the second assertion let $X_{sx}$ be in a nonidentity principal
section, so $X_{sx}\in\U$. By \eqref{loc:pr:comp},
\[
 \chi_{X_{sx}}(y)=
 \epsilon\,p(S_p)_{X_y,X_{sx}}+pm(S_{p'})_{X_y,X_{sx}}
 \qquad(y\in H^\#).
\]
Both the left side and the last term are divisible by $l_s$ in
algebraic integers. This follows from the degree $P l_s$ of
$X_{sx}$, Verlinde divisibility, and $S_{p'}=S_p^{-1}S$
with $S_p^{-1}$ integral away from $p$. Sum over the $k$ positions
and use \eqref{loc:pr:fixed} to obtain $l_s\mid c_s$. Now
$c_s/l_s\equiv1\pmod p$ and the same bounds force $c_s/l_s=1$,
again impossible by the sum formula. In either case a $p$-regular
class with $p\nmid f_g$ cannot contribute, since its label
has degree divisible by $p$.
\end{proof}

\subsection{Simultaneous divisibility}\label{loc:pr:sec:gcd}
We first prove a divisibility test that only requires one of the
two labels to be in a principal block. It applies at primes of
arbitrary multiplicity in $D$.

\begin{lemma}\label{loc:so:gcd}
Assume that $\Z$ is simple and non-pointed. Let $Y,Z$ be nonunit labels, $d=\gcd(d_Y,d_Z)$ and
$\alpha=DS_{Y,Z}/\operatorname{lcm}(d_Y,d_Z)$.
Use a set of primes $\ell$ such that $\alpha$ is unramified at
$\ell$ and a label with the larger $\ell$-part of the degree
belongs to the principal block at every place over $\ell$.
In case of equality either label suffices. If $L$ is the product
of the indicated primes, then
\[
 L<2d,\qquad (\alpha-d)/L\text{ is an algebraic integer}.
\]
When $\alpha$ is rational we have in addition
\begin{equation}\label{loc:so:bound}
 \min_{j\in\ZZ}|d-jL|<
     \min\{d,D/\operatorname{lcm}(d_Y,d_Z)\}.
\end{equation}
\end{lemma}
\begin{proof}
If $Z$ is the indicated label then
$(d_Y/d)\alpha\equiv d_Y$ at the place above $\ell$.
The factor $d_Y/d$ is a unit there. Unramifiedness thus gives
the divisibility by $\ell$ in algebraic integers. The same proof
works with the labels reversed. The strict bound
$|\sigma\alpha|<d$ for every cyclotomic conjugate follows from
balancing. Indeed equality would force scalar monodromy for
two nonunit simples, since Galois permutations preserve degrees and
fix the unit. As observed after Proposition~\ref{pre:recognition},
this contradicts simplicity and nondegeneracy.
In particular $\alpha-d\ne0$. Dividing it by $L$ proves the first
assertion by the norm. The unit entry in each $S$ row gives
$|S_{Y,Z}|<1$, proving \eqref{loc:so:bound}.
\end{proof}

\begin{theorem}\label{loc:pr:gcd}
For $Y,Z\in\U$, the entry $S_{Y,Z}$ belongs to a cyclotomic
field of conductor prime to $p$. Suppose that $\Z$ is simple
and non-pointed. For two nonunit labels $Y,Z$, take any set
$\mathcal L$ of primes $p$ for which the Sylow subgroup has
order $p$, the normalizer index $r_p$ is at least three, and
$Y,Z\in\U_p$, where $\U_p$ denotes $\U$ at $p$. Then
\[
 \prod_{p\in\mathcal L}p<2\gcd(d_Y,d_Z).
\]
\end{theorem}
\begin{proof}
On $\mathcal P$ the compression of $S$ is
$(\epsilon a/m) S_p+K$ by \eqref{loc:pr:comp}. The submatrix of $S_p$
on $\U$ is rational by Lemma~\ref{loc:pr:proj}, and $K$ belongs to a
cyclotomic field of conductor prime to $p$ by its definition.
This proves the first claim. Both labels are principal at every
place over $p$ by \eqref{loc:pr:wc}, so the second claim follows
from Lemma~\ref{loc:so:gcd}.
\end{proof}

\subsection{Projection onto blocks}
One can often detect membership in the principal block by applying
a divisibility test to sums over the labels in a block.

\begin{lemma}\label{loc:so:transfer}
Let $V$ be an integer column on the simple labels and let $m_0$
be a positive integer such that $m_0 S V$ is integral. For each
block $B$ at $\ell$, writing $D_\ell$ for the $\ell$-part of $D$,
\begin{equation}\label{loc:so:block}
 D_\ell\mid m_0\sum_{Y\in B}d_Y V_Y.
\end{equation}
\end{lemma}
\begin{proof}
The vector $m_0S_\ell V=S_{\ell'}^{-1}m_0SV$ is integral at $\ell$.
Apply the block projection $E_B$ and multiply by $S_{\ell'}$.
The result $m_0S E_B V$ is integral at $\ell$. Its unit entry
gives \eqref{loc:so:block}.
\end{proof}

\subsection{Signed columns}\label{loc:fi:cols}
Return to the hypotheses of Lemma~\ref{loc:pr:principal}. When several
primes occur we write $\U_p$ for $\U$. In the signed formulas
we absorb $\epsilon$ into $a$, so that $a$ is now a signed divisor
of $m$, $a\equiv1\bmod p$, and the common principal active
degree is $P|a|$. Thus $Q=(a/m)\Id+K$ in \eqref{loc:pr:comp}.

In particular $a=-m$ is impossible. Otherwise $S_{p'}\e_A=-\e_A$
at any principal active label by unitarity. Since $T_{p'}\e_A=\e_A$
this contradicts the modular relation
$S_{p'}T_{p'}S_{p'}=T_{p'}^{-1} S_{p'}T_{p'}^{-1}$.

For the matrix $B=B_0$ of Lemma~\ref{loc:pr:proj} we have
\begin{equation}\label{loc:fi:gram}
 B^{\mathsf t} B=\Id+rJ,\qquad
 d_Y\equiv r\vone^{\mathsf t} b_Y\pmod p,
\end{equation}
where $J$ is the matrix of ones. The congruence follows from
$w_Y\equiv -kd_Y$ and $rk=p-1$. In particular each row is
nonzero. The compression of $S_p$ to $\U_p$ is the orthogonal
projection onto the complement of the column space of $B$.

Let $V_i$ be the negative of column $i$ of $B$, extended by zero
outside $\U_p$.

\begin{proposition}\label{loc:fi:signed}
For every $i$ we have
\begin{equation}\label{loc:fi:dims}
 \sum_Y d_Y (V_i)_Y=(1-a)P,\qquad d_Y\mid aP(V_i)_Y .
\end{equation}
If $\ell\ne p$ and $\mathcal B$ is a block at a place above $\ell$,
then, writing $P_\ell$ for the $\ell$-part of $P$,
\begin{equation}\label{loc:fi:sub}
 P_\ell\mid\sum_{Y\in\mathcal B}d_Y(V_i)_Y .
\end{equation}
If $\ell\nmid pm$ then $V_i$ is fixed by the $\ell$-local group.
When $a=1$ we also have
\begin{equation}\label{loc:fi:avg}
 H_Y(x):=\frac1m\sum_{s\in L}\chi_Y(xs)=(R b_Y)_x
 \qquad (Y\in\U_p).
\end{equation}
\end{proposition}
\begin{proof}
By \eqref{loc:pr:comp}, for $Y\in\U_p$,
\[
 \chi_Y(x)=a(R b_Y)_x+pm(S_{p'})_{X_x,Y}.
\]
At every prime away from $p$ both $P\chi_Y(x)$ and
$D(S_{p'})_{X_x,Y}$ are divisible by $d_Y$ in algebraic integers.
For the second use $S_{p'}=S_p^{-1}S$ with $S_p^{-1}$ integral
away from $p$ by Lemma~\ref{pre:modlem}.
The inverse of $R$ is integral away from $p$, since
$R^*R=p\Id-rJ$ has determinant $p^{k-1}$. As $p\nmid d_Y$,
the divisibility in \eqref{loc:fi:dims} follows.

Put $W=\sum_iV_i$. The $\U_p$ part of $w$ equals $p\e_0-W$,
and $W/p$ is the projection of $\e_0$ to the column space of $B$
by \eqref{loc:fi:gram}. The orthogonal complement in $\CC^{\U_p}$ is
fixed by $S_p$, by unitarity and the projection formula. Hence
\[
 S_p W=\sum_x\e_{X_x}+\epsilon\sum_{i,\zeta}\e_{A_{i,\zeta}} .
\]
In $SW=S_{p'}S_p W$ the active part on the right cannot contribute
at $0$, since $S_{p'}$ commutes with $T_p$.
The formula for $\chi_0(x)$ above gives
$(S_{p'})_{0,X_x}=(1-a)/(pm)$. Taking the unit coordinate now
gives $\sum_Y d_Y W_Y=k(1-a)P$. The local Galois permutations
cycle the columns and preserve degrees, proving the first identity.

Each $V_i$ is a linear combination, with coefficients integral
away from $p$, of the vectors
\[
 S_p\e_{X_x},\qquad \e_{X_x},\qquad \e_{A_{j,\zeta}} .
\]
Indeed restrict the first family to $\U_p$ by subtracting its
other entries, then use $p R^{-1}$.
After application of $mS$ the last two families are integral
away from $p$ by their degrees. For the first family use
$S S_p=S_{p'}S_p^2$, with $S_p^2$ permuting the $X_x$, and
$S_{p'}=S_p^{-1}S$. Thus $mSV_i$ is integral at $\ell\ne p$.
The proof of Lemma~\ref{loc:so:transfer} at this prime gives \eqref{loc:fi:sub}.
When $\ell\nmid pm$, all the indicated labels have full
$\ell$-part in their degrees. Their coordinate vectors are fixed
by the local group, which also commutes with $S_p$.

Finally sum $\e_{X_g}$ over the classes whose $p$-part is
conjugate to $x$. This vector is fixed by $S_{p'}$ by
Lemma~\ref{pre:sections}. Its image by $pS$ has entries $H_Y(x)$,
since the classes in question correspond to $L$-classes of $s$
with centralizer orders $p|C_L(s)|$. We may use $pS_p$ instead.
When $a=1$ only $X_x$ in this sum is principal by
Theorem~\ref{loc:pr:abel}, proving \eqref{loc:fi:avg}.
\end{proof}

\subsection{The shape of the rows}\label{loc:fi:rows}
When $k=1$ write $t_Y=(V_1)_Y$ for $Y\in\U_p$.
Then $t_0=1$, $d_Y\equiv t_Y\bmod p$ and $\sum t_Y^2=p$.

For $k\ge2$, apart from the unit, the rows are of the form
\begin{equation}\label{loc:fi:shape}
 b_{Z_i}=s(\e_i+b\vone)\quad (1\le i\le k),\qquad
 b_{Y_j}=-\eta_j\vone ,
\end{equation}
where $s=\pm1$, $b\in\ZZ$ and $0\ne\eta_j\in\ZZ$.
For $k=2$ one can choose $b\ge0$.
Indeed the differences between the columns of $B$ and the first
column have squared norm two and pairwise inner product one
for distinct nonzero differences. The columns are independent
modulo two since $\det(B^{\mathsf t}B)=p$.  Each nonzero
difference is supported on two coordinates, and any two supports
intersect in exactly one coordinate with the same sign there.
These edges have a common vertex, since otherwise three of them
would form a triangle and give a dependence modulo two.
After a signed permutation of the rows the differences thus
become $\e_i-\e_1$, with the same conclusion for a single edge.
The columns now have the form $u+\e_i$. Equality of norms
forces the entries of $u$ at the distinguished positions to equal a common $b$.
The $p$-local Galois group on $S_p$ acts by
a cyclic permutation of the $\rho_i$ on one side of the formula
$(p(S_p)_{X_x,Y})_x=R b_Y$ and by permuting the labels $Y$
on the other. Thus these permutations cycle the distinguished
rows, which are characterized by their nonconstant entries.
Their row sums before undoing the sign changes are $1+kb\ne0$,
so the original signs on these rows must agree.
When $k=2$ switching the two positions allows replacing $b$
by $-1-b$ and $s$ by $-s$.

The special labels $Z_i$ form a single orbit under $p$-local
Galois permutations. The complementary permutations fix each
of them. The constant labels $Y_j$ of any given degree are
permuted among themselves. In particular a unique constant label
of a given degree is fixed by all Galois permutations.
Put $z=s d_{Z_i}$, $v_j=|\eta_j|$, $x_j=\operatorname{sgn}(\eta_j)d_{Y_j}$.
Equations \eqref{loc:fi:gram} and \eqref{loc:fi:dims} give
\begin{equation}\label{loc:fi:num}
 \begin{gathered}
 z\equiv r(1+kb)\pmod p,\qquad x_j\equiv v_j\pmod p,\qquad
 |z|\mid aP,\quad |x_j|\mid aPv_j,\\
 \sum_jv_j^2=r-1-2b-kb^2,\qquad
 1+\sum_jv_jx_j-(1+kb)z=(1-a)P .
 \end{gathered}
\end{equation}
The assertion on $z$ uses $\gcd(b,b+1)=1$.

\begin{corollary}\label{loc:fi:eleven}
Suppose $\Z$ is simple and non-pointed. At $p=11$, if $k=2$
and the signed divisor $a$ is one, then $b=0$ and there are
four constant labels, all of weight $v_j=1$.
\end{corollary}
\begin{proof}
In \eqref{loc:fi:num} we have $r=5$ and can take $b\ge0$.
If $b\ge1$, the norm forces $b=1$ and leaves no constant terms,
so $3z=1$. For $b=0$ a single weight two would give
$z=1+2x_1$, contradicting Theorem~\ref{loc:pr:gcd} since
$\gcd(z,x_1)=1$.
\end{proof}

We will use \eqref{loc:fi:sub} for the principal block, in particular
with $b=0$. For each prime $\ell$ dividing $P$, take all subsums of
$1,-z,v_jx_j$ containing the initial $1$ and divisible by $P_\ell$.
When $k=1$ use $1,t_Yd_Y$ for $Y\ne0$.
Each term common to all such subsums represents a label in the
principal block at every place over $\ell$. For a special pair
use the two columns separately. If $-z$ occurs in every admissible subsum, both special
labels are principal.

\subsection{One class}
Suppose $k=1$, so $p\ge5$. Write $X=X_x$.
The principal active labels are $A_\zeta$, one at each nontrivial
$p$-th root $\zeta$. By Lemma~\ref{loc:pr:principal} they all have degree
$P|a|$, where $a$ is a signed divisor of $m$ with $a\equiv1\bmod p$.

\begin{proposition}\label{loc:so:one}
Put $t_Y=p(S_p)_{X,Y}$ for $Y\in\U_p$ and
$W=\sum_{\U_p}t_Y\e_Y$. These labels are fixed by $p$-local
Galois permutations and the entries are nonzero integers. One has
\begin{align}
 t_0&=1,\quad t_Y\equiv d_Y\pmod p,\quad
 \sum t_Y^2=p,\qquad d_Y\mid aP t_Y,\label{loc:so:oneeq}\\
 \sum t_Yd_Y&=(1-a)P,\qquad
 m S W\text{ is integral}.\label{loc:so:degree}
\end{align}
If the principal block meets the induction of the unit just in
$0,X$, then
\begin{equation}\label{loc:so:H}
 H_Y:=\sum_{[g]:\,p\mid\ord(g)}\frac{p\chi_Y(g)}{f_g}=t_Y
 \qquad(Y\in\U_p).
\end{equation}
\end{proposition}
\begin{proof}
The projection formula in Lemma~\ref{loc:pr:proj} gives
$(S_p)_{\U_p,\U_p}=\Id-WW^{\mathsf t}/p$. The $t_Y$ are the
negatives of the coefficients $b_Y$ there. The Gram matrix gives
the norm and the principal block congruence gives the residues.
The $\U_p$ parts of the rows of $S_p$ at $A_\zeta$ are proportional
to $W^{\mathsf t}$ since $W^\perp$ in $\CC^{\U_p}$ is fixed.
The unit column gives the factor $\operatorname{sgn}(a)/p$.
These formulas make the $S_p$ rows at $\U_p$ rational, proving
the assertion on Galois permutations. By the norm we have
\[
 S_p W=\e_X+\operatorname{sgn}(a)\sum_{\zeta\ne1}\e_{A_\zeta}.
\]
On the principal block the compression of $S_{p'}$ is
$(a/m)\Id+K$ with $K S_p=K$ and $K$ zero on the active part by
Lemma~\ref{loc:pr:principal}. Hence $DS_{A_\zeta,Y}=|a|P t_Y$ for
$Y\in\U_p$, giving the divisibility. Also
\begin{equation}\label{loc:so:chi}
 \chi_Y(x)=a t_Y+pm(S_{p'})_{X,Y}.
\end{equation}
The inactive part of $S W$ equals $S_{p'}\e_X$ and the active part
has entries $d_Y/(mP)$ by \eqref{loc:pr:ap}.
The vector $mS_{p'}\e_X$ is integral at $p$. It is integral
elsewhere by $S_{p'}=S_p^{-1} S$, using \eqref{pre:ost} and the
integrality of $S_p^{-1}$ away from $p$.
The unit entry together with \eqref{loc:so:chi} at $Y=0$ gives
\eqref{loc:so:degree}. Finally the vector summing the $X_g$ at the
$p$-singular classes is fixed by $S_{p'}$ by Lemma~\ref{pre:sections}.
Thus its image under $pS$ equals its image under $pS_p$.
The principal part gives \eqref{loc:so:H}.
\end{proof}

\section{Averaging on sections with squarefree Hall subgroup}\label{loc:ls:sec}
For the signed columns to give information about ordinary characters
it is useful to control the complementary operator. We first do this
for a general set of primes $\pi$, independently of the assumption
on Sylow subgroups. We use $S_\pi,T_\pi$ for the products of the
corresponding local factors.

Let $E$ be the orthogonal projection onto the span of the canonical
coordinate vectors $\e_{X_g}$.

\begin{theorem}\label{loc:ls:local}
Let $b\in G$ have order prime to $\pi$.
Suppose $C_G(b)$ has a central Hall $\pi$-subgroup $A$ of squarefree
order $m$. For all $t\in A$,
\begin{equation}\label{loc:ls:entry}
 E S_\pi\e_{X_{bt}}=\frac1m\sum_{s\in A}\e_{X_{bs}}.
\end{equation}
\end{theorem}

In particular this applies to the indicated part of any abelian
centralizer. There is no hypothesis on the Sylow subgroups of $G$.
The projection $E$ in \eqref{loc:ls:entry} is essential. A Weyl column
can also have coordinates outside the induction of the unit.

A diagonal element of the local group acts
by a permutation. We specify the convention by writing $G_a$
for the permutation taking $X_g$ to $X_{g^a}$, for a unit $a$
at the level and the exponent. Then
\[
 \sigma_a(S_\pi)=S_\pi G_a=G_a^{-1}S_\pi
\]
for $a$ acting trivially away from $\pi$, where $\sigma_a$
raises roots of unity to the $a$-th power. Automorphisms at the
other primes fix $S_\pi$. The Galois action is as in \cite{DLN}.

For any class function $c$ depending only on the prime-to-$\pi$
part of its argument, the vector
$X(c)=\sum_{[g]}c(g)\e_{X_g}$ is fixed by the local group.
This follows by using Lemma~\ref{pre:sections} at every prime in
$\pi$. In particular the sum of the coordinates of a section,
the classes with prescribed prime-to-$\pi$ part up to conjugacy,
is such a fixed vector.

\subsection{Fourier columns}
We can omit primes of $\pi$ outside $m$. Indeed at such a prime
every class $[bs]$ in question is a section by itself. The same
argument proves \eqref{loc:ls:entry} if $m=1$.
Write $f_b=mm'$ with $(m,m')=1$.
All elements $bs$, $s\in A$, have the same centralizer $C_G(b)$.
They are pairwise nonconjugate and give precisely the classes
of the section of $b$. Indeed the prime-to-$\pi$ part determines
$b$ and all $\pi$-elements of $C_G(b)$ lie in its central Hall
subgroup.

Write $e_s=\e_{X_{bs}}$. For $\nu\in\widehat A$ put
\[
 z_\nu=\sum_{s\in A}\nu(s)e_s,\qquad k_\nu=S_\pi z_\nu.
\]
Here $0$ denotes a trivial character and $1$ for a group identity.
The $z_\nu$ are orthogonal of squared norm $m$, as are the
$k_\nu$, and $k_0=z_0$.
\begin{lemma}\label{loc:ls:integer}
The columns $k_\nu$ have rational integer entries.
\end{lemma}
\begin{proof}
They are integral away from $\pi$. At the remaining primes use
$S_\pi=S_{\pi'}^{-1}S$. By \eqref{pre:ost},
\[
 (S z_\nu)_Y=\frac1{m'}\frac1m\sum_{s\in A}\nu(s)\chi_Y(bs).
\]
The inner average is the trace of $b$ on a character space
for $A$, so is integral. Finally the Galois action on $S_\pi$
cancels the powering of the coefficients of $z_\nu$. This
argument also applies to a central Hall subgroup of arbitrary
order.
\end{proof}

\subsection{Compressions}
For a prime $p$, let $P_p$ project onto the fixed space of
$T_p$, and $\Pi_p$ onto the fixed space of the local diagonal
torus. Set $L_p=P_p S_p P_p$. On $\im P_p$ we have
\begin{equation}\label{loc:ls:compression}
 L_p^*L_p\ \le\ \frac1p\Id+\frac{p-1}{p} L_p\Pi_p.
\end{equation}
In fact if $\tau$ is a $p$-power root of unity, its mean under
powering by units is $1$ at the identity, $-1/(p-1)$ at order
$p$ and zero otherwise. Thus $P_p$ is bounded above by
$\Id/p+(1-1/p)\operatorname{Av}_u T_p^u$, with $u$ a local unit. Conjugate
by $S_p$ and compress. On $\im P_p$ the compression of
$S_p^*T_p^uS_p$ is that of a Weyl element times a diagonal
torus element by the factorization in Lemma~\ref{loc:pr:mass}.
The torus elements run uniformly, proving \eqref{loc:ls:compression}.

\subsection{Proof of Theorem~\ref{loc:ls:local}}

\subsubsection{A prime}
Let $m=p$. The entries of $w=p S_p e_1=\sum_\nu k_\nu$
are integers. By local diagonal invariance its entry at
$e_s$ for $s\ne1$ is a common integer $c$.
The entry at $e_1$ is $p-(p-1)c$ by $S_p z_0=z_0$.
Consequently
\[
 (p-(p-1)c)^2+(p-1)c^2\le \|w\|^2=p^2,
 \qquad 0\le c\le2.
\]
At either endpoint there is equality. Then $S_p e_1$ is fixed
by $T_p$, so $e_1$ is fixed by the lower translations as well
as the upper ones. They generate the local group. This would
make $S e_1=S_{p'}e_1$ integral at $p$, whereas its unit entry
is $1/f_b$. Thus $c=1$. Here and below if a prime of $m$
were absent at the level, the same unit entry would already
give a contradiction.

For $\nu\ne0$, the vector $\Pi_p z_\nu$ is
$e_1-(p-1)^{-1}\sum_{s\ne1}e_s$. It is orthogonal to $S_p e_1$,
and hence to $S_p\Pi_p z_\nu$ since $S_p z_0=z_0$.
The vector $S_p\Pi_p z_\nu$ is diagonal invariant. Therefore
\eqref{loc:ls:compression} gives
\begin{equation}\label{loc:ls:one}
 \|P_p k_\nu\|^2\le1 .
\end{equation}
On the section of $b$ the coordinates of $k_\nu$ sum to zero,
since $z_0$ is fixed. Hence they all vanish by Lemma~\ref{loc:ls:integer}
and \eqref{loc:ls:one}. The same holds on every other $p$-section
since its coordinate sum is also fixed. Fourier inversion proves
\eqref{loc:ls:entry} for $p$.

\subsubsection{Combining the primes}
Induct on the size of $\pi$, now the prime set of $m$.
For $\varnothing\ne J\subsetneq\pi$ the calculation already
applies to $S_J$ on every fiber obtained by fixing the coordinates
of $A$ outside $J$. Its compression to the span of all $e_s$
is averaging in the coordinates of $J$. Indeed the element
formed from $b$ and the fixed coordinates still has centralizer
$C_G(b)$. The projection in the induction hypothesis is onto
\emph{all} class labels.

For a character $\nu$ nontrivial on the factors in $J$, we obtain
\[
 E S_J z_\nu=0,\qquad
 E S_J\Pi_J z_\nu=0,\qquad \Pi_J=\prod_{p\in J}\Pi_p.
\]
This holds more generally if $\nu$ is nontrivial on just one
of the factors in $J$, since powering preserves this property.

Call $\nu$ faithful if it is nontrivial at every prime of $m$.
For such $\nu$ and $\varnothing\ne J\subsetneq\pi$ put
$m_J=\prod_{p\in J}p$ and $L_J=\prod_{p\in J}L_p$.
We claim
\begin{equation}\label{loc:ls:norm}
 \|L_J z_\nu\|^2\le m/m_J,\qquad
 \|L_J^* z_\nu\|^2\le m/m_J .
\end{equation}
All operators from distinct primes commute, including their
adjoints. Multiply the positive bounds \eqref{loc:ls:compression} on
the subspace fixed by the upper translations at $J$.
In the quadratic form on $z_\nu$ every term with a nonempty
set of Weyl factors vanishes by the preceding paragraph, after
removing the outer projections against upper invariant vectors.
This gives the first bound. The second follows from
$S_p^*=S_p^{-1}=S_p S_p^{-2}$, with $S_p^{-2}$ a diagonal
torus permutation commuting with $L_p$.

Split $\pi=J\sqcup J'$ into two nonempty sets. For two faithful
characters $\mu,\nu$,
\[
 |\langle z_\mu,S_\pi z_\nu\rangle|
 =|\langle L_J^* z_\mu,L_{J'}z_\nu\rangle|
 \le\sqrt{m}.
\]
For the operator norm we use the same proof on the entire
span $V$ of the faithful columns $z_\nu$. Indeed the vanishing
of the mixed terms used in \eqref{loc:ls:norm} holds on this span.
Thus for the orthogonal projection $P_V$,
\begin{equation}\label{loc:ls:op}
 \|P_V S_\pi|_V\|\le 1/\sqrt m.
\end{equation}

If $\nu\ne0$ is not faithful, $S_\pi z_\nu$ equals $S_J z_\nu$
where $J$ is its support, by the section invariance outside $J$.
Consequently $E S_\pi z_\nu=0$. By symmetry of $S_\pi$ and
$k_0=z_0$, the projection of a faithful $k_\mu$ onto the
span of the $e_s$ belongs to $V$. Its squared norm is at most
one by \eqref{loc:ls:op}. The entries sum to zero and are integers.
Thus it vanishes.

Finally \eqref{loc:ls:norm} now holds even for $J=\pi$, since the last
mixed term also vanishes. For faithful $\nu$ this gives
$\|(\prod_{p\in\pi}P_p)k_\nu\|^2\le1$. Again the sum on each
section is zero. By integrality all entries at the $X_g$
vanish. This completes the induction by Fourier inversion.
\qed

\begin{corollary}\label{loc:ls:phase}
For $m>1$ and faithful $\nu$ the part of $k_\nu$ on labels whose twist
order is prime to $m$ is zero or a single signed coordinate
vector outside the $X_g$.
\end{corollary}

\subsection{Signed characters for a prime Sylow subgroup}
Suppose that $H$ is a Sylow subgroup of order an odd prime
$\ell$ and that
\[
 C_G(H)=H\times L,\qquad |L|=m,\qquad L\text{ abelian},
 \qquad r=[N_G(H):C_G(H)]\ge3 .
\]
Put $P=D/(\ell m)$ and assume $m$ squarefree, allowing $m=1$.
Choose representatives $x$ of the $k=(\ell-1)/r$ classes on
$\HH$ and representatives $\lambda_i$ of the nontrivial
normalizer orbits in $\widehat H$. Write $\rho_i$ for the
corresponding orbit sums and $R=(\rho_i(x))_{x,i}$.
Use the trivial extension to $H\times L$ for $\lambda_i$.
For a character $c$ define $b(c)$ by
\[
 H_c(x)=\frac1m\sum_{s\in L} c(xs)=\sum_i b_i(c)\rho_i(x).
\]
These are the differences of the multiplicities of $\lambda_i$
and the trivial character of $H$ on the space of $L$-invariants.
The matrix $R$ is invertible by \eqref{loc:pr:R}. Frobenius reciprocity gives
\[
 b_i(c)=\langle\Ind_{H\times L}^G(\lambda_i-1),c\rangle_G.
\]

Use $\U$ as in Lemma~\ref{loc:pr:proj} at the prime $\ell$.

We identify the Grothendieck group of $\Z$ with integer columns
in its simple basis, and the forgetful map on this group with
$F:K_0(\Z)\to \ch(G)$.

\begin{theorem}\label{loc:ls:transfer}
The virtual objects
$V_i=-\sum_{Y\in\U} b_i(\chi_Y)\e_Y$
satisfy
\begin{equation}\label{loc:ls:trans}
 F(V_i)=\Ind_{H\times L}^G(1-\lambda_i),\qquad
 \langle V_i,V_j\rangle=\delta_{ij}+r .
\end{equation}
Every label in the principal block with twist order divisible
by $\ell$ has dimension $P$.
\end{theorem}
\begin{proof}
By Lemma~\ref{loc:pr:principal} and Theorem~\ref{loc:pr:abel},
the principal block is preserved by $S_\ell$ and its only canonical
labels are the $X_x$ and the unit.
On the block the compression of $S_{\ell'}$ has the form
$(a/m)\Id+K$ where $S_\ell K=K S_\ell=K$ and $a$ is a signed
divisor of $m$. The dimensions in the last assertion of the
theorem are $P|a|$. For $x,y$ in our list,
$\ell (S_\ell)_{X_x,\one}=1$ and
$\ell (S_\ell)_{X_x,X_y}=r$.
Consequently
\[
 \frac1{\ell m}=S_{X_x,\one}
   =\frac a{\ell m}+(S_{\ell'})_{X_x,\one}.
\]
The last term vanishes by Theorem~\ref{loc:ls:local}, with $b=x$
and the primes of $m$. The other local factors outside $\ell$
fix $\e_{X_x}$ by the singleton section argument. Thus $a=1$.

It follows from \eqref{loc:fi:avg} that for $Y\in\U$ the
coefficients $b(\chi_Y)$ are precisely the local columns $b_Y$.
For the matrix $B$ of rows $b(\chi_Y)^{\mathsf t}$ we thus have
$B^{\mathsf t}B=\Id+rJ$ and $(S_\ell)_{\U,\U}$ is the projection
onto $(\im B)^\perp$ by Lemma~\ref{loc:pr:proj}.
In particular $S_\ell V_i$ is supported on the $X_x$ and the
labels whose twist order is divisible by $\ell$. The latter
cannot contribute to $E S_{\ell'} S_\ell V_i$ since $S_{\ell'}$
commutes with $T_\ell$. By Theorem~\ref{loc:ls:local} the result is
therefore supported on the $X_{xs}$ and constant in $s$ for each
$x$. All these classes have centralizer order $\ell m$.
By \eqref{pre:ost}, $F(V_i)$ is zero outside the corresponding
classes, and on them
\[
 F(V_i)(xs)=H_{F(V_i)}(x)
   =-(R B^{\mathsf t}B)_{x,i}=r-\rho_i(x).
\]
This is exactly the indicated induced character. Indeed an
element conjugating $xs$ into $H\times L$ must normalize
$H$, by taking $\ell$-parts. This proves \eqref{loc:ls:trans}.
\end{proof}

\section{The self-centralizing case}\label{loc:lt:sec}

Assume that $H$ is a self-centralizing Sylow subgroup of prime
order $p$, with $r=[N_G(H):H]\ge3$. Put $P=D/p$ and $k=(p-1)/r$.
There are $k$ classes represented by $H^\#=H\setminus\{1\}$.
These have centralizer order $p$, and other nonidentity centralizer
orders divide $P$. Indeed any element commuting with a nontrivial
$p$-element belongs to its Sylow subgroup.

The column $b(c)$ of the preceding subsection now describes
the restriction of $c$ to $H^\#$. Write $b_Y=b(\chi_Y)$ and put
\[
 t_Y=\sum_x\chi_Y(x)=-\vone^{\mathsf t}b_Y,\qquad
 rt_Y=p\dim(\chi_Y^H)-d_Y ,
\]
where $x$ runs over the $k$ class representatives.

\begin{proposition}\label{loc:lt:gram}
Consider the labels of dimension prime to $p$.
Among them the unit, the $k$ labels $X_x$, and all labels of
nontrivial twist have the following data.
\[
\begin{array}{c|c|c|c}
 \text{labels}&\text{number}&\chi_Y&b_Y\\\hline
 \one&1&1&-\vone\\
 X_x&k&\Ind_H^G1&-r\vone\\
 \theta_Y\ne1&p-1\ \text{per } j&\Ind_H^G\lambda_j&e_j
\end{array}
\]
Let $\OO$ consist of the remaining labels of dimension prime to
$p$. Thus $\OO$ is the set of noncanonical labels of twist one
and dimension prime to $p$. We have
\begin{equation}\label{loc:lt:matrix}
 \sum_{Y\in\OO} b_Y b_Y^{\mathsf t}=\mathrm{Id}+(r-1)J,\qquad
 \sum_{Y\in\OO} n_{Y,c}\,b_Y=b(c)\quad(1\ne c\in\Irr G).
\end{equation}
\end{proposition}

\begin{proof}
Every label of degree prime to $p$ is principal. Indeed
$\chi_Y(x)\equiv d_Y$ at a place above $p$, so $S_{X_x,Y}\ne0$,
and $S_{p'}e_{X_x}=e_{X_x}$ by Lemma~\ref{pre:modlem}.
Thus $(S_p)_{X_x,Y}=S_{X_x,Y}$, giving the assertion about
the block and identifying $b_Y$ with the local column of
Lemma~\ref{loc:pr:principal}. In particular the twists in this block
have $p$-power order. The multiplicities in the table and the indicated
restrictions follow from that lemma and the calculation preceding it.
The nonunit rows of the table have degree $P$ and vanish off the
conjugates of $H$ by \eqref{pre:van}, since
$\operatorname{lcm}(P,D/f_g)=D$ there. This gives the indicated
induced characters. Finally $\U=\{\one\}\cup\OO$, so removing the unit
from the Gram matrix of Theorem~\ref{loc:ls:transfer} gives the first
identity in \eqref{loc:lt:matrix}. Taking the multiplicity of $c\ne1$
in \eqref{loc:ls:trans} gives the second by Frobenius reciprocity.
\end{proof}

\subsection{Consequences at one or more primes}
Use a subscript $p$ on $\OO$, $b$ or $t$ when more than one prime
is present. No $Y\in\OO_p$ has a trivial constituent in $\chi_Y$.
Weighting \eqref{loc:lt:matrix} by the ordinary character degrees and
using the regular character gives $\sum_{\OO_p}d_Y b_{p,Y}=\vone$.
Consequently, writing $k_p=k$,
\begin{equation}\label{loc:lt:sumt}
 t_{p,Y}\equiv k_p d_Y\pmod p,\qquad
 \sum_{\OO_p}t_{p,Y}^2=k_p(p-k_p),\qquad
 \sum_{\OO_p}t_{p,Y}d_Y=-k_p .
\end{equation}
Orthogonality between the $S$-rows of classes at distinct such
primes $p,q$ gives
\begin{equation}\label{loc:lt:cross}
 \sum_{\OO_p\cap\OO_q}t_{p,Y} t_{q,Y}=-k_p k_q .
\end{equation}
Indeed the induced characters at one prime vanish at the other,
and we have moved the unit term to the right.

\begin{lemma}\label{loc:lt:block}
For a prime $\ell\ne p$ and any union $B$ of blocks at $\ell$,
\[
 \sum_{Y\in B\cap(\{\one\}\cup\OO_p)}t_{p,Y}d_Y
       \equiv0\pmod{D_\ell},
 \qquad t_{p,\one}=k_p ,
\]
where $D_\ell$ is the $\ell$-part of $D$.
In particular $B$ may be specified by prescribing the reduction
of $(D/f_g)\chi_Y(g)/d_Y$ at a single $g$.
\end{lemma}
\begin{proof}
On $\{\one\}\cup\OO_p$ the vector of the $t_{p,Y}$ is
$\sum_i V_i$. Apply Proposition~\ref{loc:fi:signed} with $m=1$
and add over $i$ and the blocks in $B$. The final assertion follows
from \eqref{pre:ost} and symmetry.
\end{proof}

Whenever $\Z$ is simple and non-pointed we will use
Theorem~\ref{loc:pr:gcd} in particular in the form
\begin{equation}\label{loc:lt:gcd}
 X,Y\in\OO_p \quad\Longrightarrow\quad 2\gcd(d_X,d_Y)>p.
\end{equation}
For convenience we give the form of the signed equations with
unsigned degrees. We call the first $k$ rows below special and
the remaining rows constant.

\begin{lemma}\label{loc:lt:simplex}
Suppose $k\ge2$. Then the rows $b_Y^{\mathsf t}$
on $\OO_p$ can be written as
\[
  s(e_i+a\vone)^{\mathsf t}\quad(1\le i\le k),\qquad
  -\eta_j\vone^{\mathsf t}\quad(1\le j\le h).
\]
Here $s=\pm1$, $a\in\ZZ$, and the $\eta_j$ are nonzero integers.
The first $k$ rows have a common degree $z$, at least the smallest
degree of an ordinary character with nonconstant restriction to
$H^\#$. Write $d_j$ for the remaining degrees. Then
\begin{equation}\label{loc:lt:cones}
 \begin{gathered}
 \sum_j\eta_j^2=r-1-2a-ka^2,\qquad
 s(1+ka)z=1+\sum_j\eta_jd_j,\\
 z\equiv rs(1+ka)\pmod p,\qquad d_j\equiv\eta_j\pmod p .
 \end{gathered}
\end{equation}
For $k=2$ we can assume $a\ge0$.
\end{lemma}

\begin{proof}
Apply \eqref{loc:fi:shape} and \eqref{loc:fi:num} with $m=1$,
writing $a$ in place of the shift $b$ and $z$ for the common
positive degree. Each special label must contain an ordinary
irreducible with nonconstant restriction, giving the stated lower bound.
\end{proof}

% 30tori
\section{Restrictions to cyclic Hall subgroups}\label{sec:tori}

For the three groups of rank two in Section~\ref{sec:applications},
the centralizers of nonidentity elements in a suitable cyclic
torus are as small as possible. This gives strong information
about the restrictions of the characters $\chi_Y$. Our goal
is to determine the part of the restriction matrix belonging
to simples of nontrivial twist. Once these rows and certain
rows of twist one have been identified, the remaining columns
will be integral and have pairwise squared distance two.

Two features of the argument are worth singling out.
First, the order of the torus need not be squarefree.
When it has a repeated prime factor, we need to compare the
restrictions at different orders. We do this by taking
Fourier coefficients of the rotation operators. Second, the
number of primes in the order can be arbitrarily large.
We treat a set of primes simultaneously by compressing
the corresponding local modular actions.

\subsection{Rotation and Adams operations}
For this first step $G$ is arbitrary. Write
$\zeta_n=\exp(2\pi\mathrm i/n)$. For $\gcd(n,u)=1$ we use
additivity to extend $\nu_{n,u}^Y$ to the Grothendieck group.
In particular $\nu_{1,0}^Y(c)$ is the multiplicity pairing with $F(Y)$.
The operations $\psi^g c(x)=c(x^g)$ are those of $\ch(G)$,
transported by our fixed isomorphism.

\begin{proposition}\label{tor:int}
Let $c\in \ch(G)$ be virtual and $n>0$.
For $u\in\ZZ$ put $g=\gcd(n,u)$ and
\[
 V_u(Y)=\nu_{n/g,u/g}^Y(\psi^g c).
\]
Choose any $\omega$ with $\omega^n=\theta_Y^{-1}$ and a
primitive $n$-th root $\xi$. Then
\begin{equation}\label{tor:fourier}
 \frac1n\sum_{u=0}^{n-1}(\omega\xi^h)^{-u} V_u(Y)\ \in\ \ZZ
 \qquad(h\in\ZZ).
\end{equation}
\end{proposition}
\begin{proof}
There are integers $a_{j,L}$, for $j\ge1$ and $L\in\Irr G$, such that
\begin{equation}\label{tor:witt}
 \psi^g c=\sum_{j\mid g}j\sum_L a_{j,L} L^{g/j}.
\end{equation}
Indeed the formal series
$\exp(\sum_{g\ge1}\psi^g c\,t^g/g)$ has coefficients in $\ch(G)$.
For an honest representation it is the series of symmetric powers
by evaluation on eigenvalues, and subtraction gives division of
series. Factor the series as
$\prod_{j,L}(1-Lt^j)^{-a_{j,L}}$ by matching one coefficient
at a time in the irreducible basis. The logarithmic derivative
gives \eqref{tor:witt}.

For $j\mid n$ let $R_{j,L}$ be the rotation on
$\operatorname{Hom}(F(Y),L^{\otimes n/j})$ in $\C$, with the
label $L$ understood via our isomorphism. By \eqref{tor:witt} and
\cite[Proposition 2.8 and Corollary 5.5]{NS},
\[
 V_u(Y)=\sum_{j\mid n,\ j\mid u} j\sum_L a_{j,L}
                    \Tr(R_{j,L}^{\,u/j}).
\]
For every eigenvalue $\gamma$ of $R_{j,L}$ the sum of $u$-th
powers of all its $j$-th roots is $j\gamma^{u/j}$ when $j\mid u$
and zero otherwise. Each of these roots has $n$-th power
$\theta_Y^{-1}$. Thus the Fourier coefficients in \eqref{tor:fourier}
are signed integer multiplicities.
\end{proof}

\subsection{The restriction matrix}\label{tor:sec:set}
Let $H$ be a cyclic Hall subgroup of $G$ of order $m>1$.
For the rest of this section assume that
\begin{equation}\label{tor:hyp}
 D=mP,\quad (m,P)=1,\qquad
 C_G(x)=H\quad(x\in H\setminus\{1\}),\qquad
 r=[N_G(H):H]\in\{3,4\}
\end{equation}
and that
\begin{equation}\label{tor:arith}
 \#\{p\ \text{prime}:p^2\mid m\}\le2
 \qquad\text{or}\qquad
 \varphi(m)/m\ge67/100.
\end{equation}
Here $\HH=H\setminus\{1\}$. The normalizer quotient $\Gamma$
acts freely on $\HH$ and on the nontrivial linear characters of
$H$. In particular every $p\mid m$ satisfies $r\mid p-1$, so
$p\ge5$. In increasing order the first three distinct prime
divisors, when present, are at least $5,13,17$ respectively.
Fix a generator $\lambda$ of the character group of $H$.
Use an index $i\in(\ZZ/m)\setminus\{0\}$ modulo $\Gamma$
for the orbits of $\lambda^i$, and let
\[
 k=(m-1)/r,\qquad \alpha_i=\gcd(i,m),\quad l_i=m/\alpha_i,\qquad
 \rho_i=\sum_{a\in\Gamma}\lambda^{ai}.
\]
Here $l_i$ is the order of $\lambda^i$. Take $x$ over representatives
of the $k$ orbits in $\HH$. These are the intersections with
conjugacy classes of $G$, since conjugating two nonidentity
elements of $H$ into each other normalizes their common centralizer. Use $g$ for a representative of any class of $G$.
Put $R=(\rho_i(x))_{x,i}$, and $J$ for an all-ones matrix. Then
$R^*R=m\Id-rJ$ and the row and column sums of $R$ are $-1$.

For an ordinary character $c$, let $n_0(c)$ be the multiplicity
of the trivial character in $c|_H$, and $b_i(c)$ the multiplicity
of $\lambda^i$ less $n_0(c)$. Thus
\[
 c|_{\HH}=\sum_i b_i(c)\rho_i,\qquad
 c(1)=m n_0(c)+r\sum_i b_i(c),\qquad
 \sum_x c(x)=-\sum_i b_i(c).
\]
Let $b(c)$ be the column with entries $b_i(c)$. Write
$b_{Y,i}=b_i(\chi_Y)$ and $b_i=(b_{Y,i})_Y$ in the
simple basis of $\Z$. In matrix indices we write $0$ for
the unit, and we identify $X_g$ with its coordinate vector.
For each orbit define a virtual character $c_i$ and a vector
$z_i$. By \eqref{pre:ost} they satisfy
\[
 c_i=\Ind_H^G(\lambda^i-1),\qquad
 z_i=\sum_x(\overline{\rho_i(x)}-r)X_x,\qquad
 S z_i=b_i,\qquad S b_i=z_{-i}.
\]
Indeed $c_i$ is supported on the classes from $\HH$ with values
$\rho_i(x)-r$ and $\nu_{1,0}^Y(c_i)=b_{Y,i}$ by reciprocity. The equality
$S b_i=z_{-i}$ uses $S^2 X_x=X_{x^{-1}}$.
Also $\psi^j c_i=c_{ji}$ with $c_0=0$, since any root of a
nonidentity element of $H$ belongs to $H$.

Let $\A$ be the set of labels of nontrivial twist
with a nonzero entry in the columns $b_i$, and let $\OO$ consist of the
trivial-twist labels outside the induction of the unit.
We have
\begin{align}
 b_{0,i}&=-1,\qquad b_{X_x,i}=-r+D_{x,i},\qquad
 \sum_i D_{x,i}=\sum_x D_{x,i}=0,\label{tor:dev}\\
 d_Y&=P a_Y,\qquad a_Y=\sum_i b_{Y,i}\mid m,\quad
 \ord(\theta_Y)\mid m^\infty\quad(Y\in\A).
 \label{tor:active}
\end{align}
The notation $d\mid m^\infty$ means that all primes of $d$
divide $m$. The other $X_g$ have zero entries.
To see this, observe that every element of prime order
dividing $m$ is conjugate into $H$, by Sylow's theorem.
Thus any element commuting with one of these is conjugate
into $H$. Away from the identity and the torus classes,
$(m,f_g)=1$, so $\chi_{X_x}$ vanishes there by \eqref{pre:van}.
By symmetry the corresponding $X_g$ have zero $b$-rows.
Now $\langle\chi_{X_x},1\rangle=1$ and $d_{X_x}=P$ give
$\sum_i b_{X_x,i}=1-m$. For the column sums write
$B_0=(b_{X_x,i})_{x,i}$. The matrix $B_0 R^{\mathsf t}$ is
symmetric by \eqref{pre:ost}. The row and column sums of $R$
are $-1$, so invertibility gives
$B_0^{\mathsf t}\vone=(1-m)\vone$ as well.
For a label of twist order divisible by $\ell$, the pairing of
$\chi_Y$ with every function of the $\ell'$-part vanishes
by Lemma~\ref{pre:sections}. Each class from $\HH$
is itself a section at every prime not dividing $m$.
Consequently all prime factors of the twist order for
$Y\in\A$ divide $m$. Conversely if $\ell\mid m$ and
$\ell\mid\ord(\theta_Y)$, the indicator function of the elements
of order dividing $m^\infty$ depends only on the $\ell'$-part.
Pairing with it gives $d_Y/D-\sum_i b_{Y,i}/m=0$.
Thus $Y\in\A$, and \eqref{tor:active} follows since $d_Y\mid D$. For $Y\in\A$ the character
$\chi_Y$ vanishes off the identity and the torus classes
by the same least common multiple test.

We call the labels in $\A$ active in this section.
For a root of unity $t$ write $b_i(t)$ for the restriction of
$b_i$ to the labels of twist $t$. All Gram matrices use the
ordinary Hermitian form, conjugate linear in the first variable.
From the $z_i$ we have
\begin{align}
 \langle b_i,b_j\rangle&=m\delta_{ij}+mr,\label{tor:full}\\
 \sum_{Y\in\A\cup\OO} b_{Y,i}b_{Y,j}
       +\sum_x D_{x,i}D_{x,j}&=m\delta_{ij}+r-1,\label{tor:gram}\\
 \sum_{Y\in\OO}d_Y b_{Y,i}
  &=1+P\left(m-1-\sum_{Y\in\A}a_Y b_{Y,i}\right),\label{tor:dim}
\end{align}
using also $\sum_Y d_Y b_{Y,i}=0$ from $S b_i=z_{-i}$.
In particular each column is nonzero somewhere on $\OO$, since
$P>1$. The relation $STS=T^{-1}ST^{-1}$ yields
\begin{equation}\label{tor:phase}
 \sum_Y (1-\theta_Y)b_{Y,i}b_{Y,j}
  =m\delta_{ij}-\sum_x\overline{\rho_i(x)}D_{x,j}.
\end{equation}
Indeed $b_i^{\mathsf t} T b_j=z_i^{\mathsf t} S z_j$
since $T$ fixes $z_i,z_j$. Now use $S z_j=b_j$ and \eqref{tor:dev}.

\begin{theorem}\label{tor:main}
All $D_{x,i}$ are zero. For $t\ne1$ we have
\begin{equation}\label{tor:target}
 \langle b_i(t),b_j(t)\rangle
   =\delta_{ij}\alpha_i\ind_{t^{l_i}=1}.
\end{equation}
Every row on $\A$ has a single entry one and all others zero.
If the one is at $i$, then $\chi_Y=\Ind_H^G\lambda^i$.
\end{theorem}
We call an orbit of exponents a \emph{position}. For faithful positions ($l_i=m$) we prove the assertion first, by showing
that $-\nu_{n,1}^{0}(c_i)$ equals one whenever $m\nmid n$.
We then descend in order. In the descent we will postpone the vanishing of
$D_{x,i}$ for the new columns until all twist inner products have
been obtained.

\subsection{Small cyclotomic integers}\label{tor:sec:ht}
For a cyclotomic number $\gamma$ put
$\htc(\gamma)=\mean|\gamma|^2$, the average over field embeddings.
This is at least one for nonzero algebraic integers by the arithmetic--geometric mean inequality applied to
the conjugates of $|\gamma|^2$.
We take $n\mid m^\infty$. Lift $\Gamma$ to all the prime powers
involved by taking the unique lifts of order prime to the corresponding
prime. Write $\Delta=\Gamma^2$, of order $s=r/\gcd(2,r)$.
It acts freely on the nonzero exponents modulo every divisor
of $n$.

\begin{lemma}\label{tor:short}
Let $\gamma\in\ZZ[\zeta_n]$ be nonzero, fixed by $\Delta$, and
satisfy $\htc(\gamma)<11/4$.
There is a polynomial $A\in\ZZ[X]$ with $\gamma=A(\zeta_n)$
which is a sum of at most three signed monomials, invariant
under $\Delta$ on exponents modulo $n$, and $A(1)\ne0$.
If $\htc(\gamma)<2$ at most two monomials suffice.
\end{lemma}
\begin{proof}
For $q^b\Vert n$, $b>0$, write the number as a sum of
$q^b$-th roots with coefficients in $\ZZ[\zeta_{n/q^b}]$.
Group their exponents by residue modulo $q^{b-1}$.
The ambiguity in each block is addition of the same coefficient
throughout, by the cyclotomic polynomial and coprimality. The
contribution of a block with coefficients $u_1,\ldots,u_q$ to
the mean square is
\begin{equation}\label{tor:block}
 \frac1{q-1}\sum_{a<b}\htc(u_a-u_b).
\end{equation}
Distinct blocks are orthogonal. This follows by averaging
first over the $q$-power roots. In particular, without any
invariance hypothesis, mean square less than $3/2$ for a nonzero
integer of this conductor forces a signed root of unity.
Indeed two nonconstant blocks contribute at least two, and a single
block with no value of multiplicity at least $q-1$ contributes at least
$2(q-2)/(q-1)\ge3/2$. Thus one removes a prime at a time with
just a single monomial.

Now take $q\ge13$. Each nonconstant block has a unique most
frequent coefficient with at most three exceptions, since four
or more exceptions contribute at least $4(q-4)/(q-1)>11/4$.
These pair counts follow by concentrating the multiplicities
as far as permitted. Subtract that most frequent coefficient.
There are at most three nonzero coefficients in total. Indeed
a block with $j$ exceptions contributes at least $j(q-j)/(q-1)$.
The normalization is equivariant under $\Delta$.
If there is only one nonzero coefficient, its exponent in the
$q$-part must be zero and we may remove this prime.

Two nonzero coefficients must be interchanged by $\Delta$, since the
only fixed exponent is zero. If either was not a signed root,
\eqref{tor:block} would give at least $3(q-2)/(q-1)\ge11/4$.
Thus both are signed roots, with the same sign. With three
nonzero coefficients the contribution is at least $3(q-3)/(q-1)>2$,
and if any coefficient had mean square at least $3/2$ the contribution
would be at least $(7/2)(q-3)/(q-1)>11/4$.
Hence they too are signed roots, and their sum of signs is
nonzero. The signed monomial representation is invariant
because all conductors here are odd and the sign is unique.

After removing the primes $\ge13$, the possibilities are
$n=1$, a power of $5$ with $r=4$, or a power of $7$ with $r=3$.
The integer case is immediate. For $5$ or $7$, nonconstant
blocks away from the block of exponents divisible by $q^{b-1}$
occur in orbits of size $s$. They are possible only for $s=2$
and then form a single pair, with no other nonconstant block.
Each contributes less than $3/2$ and gives one signed monomial.
For the central block alone the fixed numbers are $a+bt$,
$a,b\in\ZZ$, where $t$ is the sum of a nontrivial $\Delta$-orbit
of $q$-th roots. This follows by setting the constant coefficient
of the block to zero and using the sum of all the roots.
The mean squares are $a^2-ab+3b^2/2$ and $a^2-ab+2b^2$
respectively. Below $11/4$ the nonzero possibilities are
$\pm1,\pm t,\pm(1+t)$. Since $1+t$ is minus the other orbit
sum, the claim follows, including the stricter bound below two.
\end{proof}

We record a divisibility observation for the induction below. If $B\in\ZZ[X]$, $g\mid n$,
and $B(\zeta_n^d)=0$ at every proper divisor $d$ of $g$,
then
\begin{equation}\label{tor:div}
 B(\zeta_n^g)\in g\,\ZZ[\zeta_n].
\end{equation}
In fact $B$ vanishes for every primitive root of order $n/d$
at the indicated divisors. For each $p^a\Vert g$ the factors needed are
$\Phi_{(n/g)p^j}(X)$, $1\le j\le a$, each contributing a factor
$p$ at $\zeta_n^g$. To see the last assertion put $n/g=p^b h$,
$(h,p)=1$, and use
the factorization of $\Phi_{p^{b+j}}(X^h)$ with the factors
for proper divisors of $h$ removed.
At $X=\zeta_n^g$ the numerator is $p$ and those removed factors
are units at every place above $p$. Indeed reduce at a place above $p$, where the
root $X$ has exact order $h$. The factors indexed by proper
divisors of $h$ cannot vanish there. This proves the required
divisibility at every place over $p$.

\subsection{An indicator estimate}\label{tor:sec:estimate}
For $n>0$ set
\[
 h_i(n)=-\nu_{n,1}^{0}(c_i)
   =\frac1m\sum_{Y\in\A}(1-\theta_Y^n)a_Y b_{Y,i},
 \quad \delta_i(n)=h_i(n)-1,\quad z=\sum_i h_i(n).
\]
Here the formula is \cite[Corollary 5.6]{NS}, using
$\sum_Y d_Y b_{Y,i}=0$.
Galois symmetry sends the data at $(Y,i)$ to those at
$(\widehat\sigma_a Y,ai)$, preserving $b_{Y,i}$ and degree and
raising twists to their $a^2$-th powers (Lemma~\ref{pre:modlem}). In
particular $\delta_i(n)$ is fixed by $\Delta$.

We will use Theorem~\ref{loc:pr:main} at primes $q$ with
$q\Vert m$. Indeed $H$ is the centralizer of the Sylow subgroup
$H_q$ of order $q$, and $N_G(H_q)=N_G(H)$, so the inertial index
is $r\ge3$. In particular the $q$-part of the twist level divides
$q$. For a fixed $n$ put
\[
 \beta_n=\begin{cases}
  1.61&\text{if $q\Vert m$ and $q\nmid n$ for some prime $q\ge13$},\\
  1.84&\text{otherwise}.
 \end{cases}
\]

\begin{lemma}\label{tor:estimate}
For every $n>0$ we have
\[
 \sum_i\htc(\delta_i(n)) \le \beta_n k.
\]
\end{lemma}
\begin{proof}
Write $a=(a_Y)_{Y\in\A}$ and $B=(b_{Y,i})_{Y\in\A,i}$.
Summing \eqref{tor:phase} over $i,j$ gives
$\sum_{\A}(1-\theta_Y)a_Y^2=mk$.
The mean of any nontrivial twist of order $d$ is
$\mu(d)/\varphi(d)\le1/48$ by the bounds on the primes, where $\mu$ is the M\"obius function.
Thus $\|a\|^2\le(48/47)mk$. With $C=m\Id+(r-1)J$ we have
$B^*B\le C$ by \eqref{tor:gram}. Applying $C^{-1/2}B^*$ to
$((1-\theta_Y^n)a_Y)_Y$ gives
\[
 \sum_i|h_i(n)|^2-\frac{r-1}{m+(r-1)k}|z|^2
     \le 2\Re z,
 \qquad z=\frac1m\sum_{\A}(1-\theta_Y^n)a_Y^2.
\]

For a root $t$ whose order $d$ divides $m^\infty$ put
$L(t)=\mean_{u\in(\ZZ/d)^\times} t^{u^2}$.
We have $\htc(1-L(t))\le15/8$.
For $d=1$ this is immediate, and if $d$ is not squarefree
then $L(t)=0$ by summing over the lifts at a repeated odd prime.
For squarefree $d>1$ we have
\[
 \mean L(t)=\mu(d)/\varphi(d),\qquad
 \htc(L(t))=\prod_{p\mid d}\frac{p+1}{(p-1)^2}\le\frac38.
\]
Indeed the mean square factors over the primes. At $p$,
the two random squares agree with probability $2/(p-1)$ and
every nonzero difference gives mean $-1/(p-1)$ after Galois
averaging. Since $\mean L(t)\ge-1/4$ this proves the bound.

In $z$ one may replace $\theta_Y^n$ by $L(\theta_Y^n)$ by the
Galois permutations. Hence $\htc(z)\le(15/8)\|a\|^4/m^2$ by
the triangle inequality for the square root of the mean square.
Subtracting $2\Re z$ in the first estimate and adding $k$ gives
\[
 \frac1k\sum_i\htc(\delta_i(n))
 \le 1+\frac37\frac{\htc(z)}{k^2}
 \le 1+\frac37\frac{15}8\left(\frac{48}{47}\right)^2<1.84,
\]
since $(r-1)k/(m+(r-1)k)<3/7$.

For the sharper estimate let $q\ge13$ with $q\Vert m$ and
$q\nmid n$. For each $Y$ with $q\mid\ord(\theta_Y)$, the order
of $t=\theta_Y^n$ is divisible by $q$, whence
\[
 \htc(1-L(t))\le 1+\frac{2}{12}+\frac{14}{12^2}=\frac{91}{72}.
\]
All these labels belong to $\A$. Applying Theorem~\ref{loc:pr:main}
at $H_q$, the complementary factor in the centralizer has order
$m/q$, so the degree multiplier there is again $P$. Summing
over the $(q-1)/r$ positions and $q-1$ nontrivial local twists gives
\[
 \sum_{q\mid\ord(\theta_Y)}a_Y^2
   =\frac{(q-1)^2}{r}(m/q)^2\ge (12/13)^2mk.
\]
Using the two different bounds in the triangle inequality we get
\[
 \frac{\sqrt{\htc(z)}}{k}
 \le (12/13)^2\sqrt{91/72}
     +\left(48/47-(12/13)^2\right)\sqrt{15/8}.
\]
Substituting in the first inequality above gives a bound less
than $1.61$, as required.
\end{proof}

\subsection{Forgetting a set of primes}
Split the primes of $m$ into two sets $E,Q$ and write
$m=m_E m_Q$ for the corresponding factors. Suppose $E\ne\varnothing$.
Write $\rho_E=\varphi(m_E)/m_E$. We decompose an exponent $i$
as $(i_E,j)$ modulo $m_E,m_Q$ respectively. In the next lemma
$g$ is supported at $E$ with $m_E\nmid g$, and $i_E$ is a unit.
Say that $N$ is zero at $Q$ if it is divisible at each $q\in Q$
by the $q$-parts of both $m$ and the order of $T$.

\begin{lemma}\label{tor:inactive}
Let $N>0$ be zero at $Q$. For $j\in\ZZ/m_Q$ put
$A_j=\delta_{g(i_E,j)}(N)$. Then
\begin{equation}\label{tor:meanbound}
 \frac1{m_Q}\sum_j\htc(A_j)
   \ \le\ \frac{\beta_N\gcd(m_E,g)}{\rho_E}.
\end{equation}
The normalized Fourier coefficients
$m_Q^{-1}\sum_j\zeta_{m_Q}^{-uj}A_j$ are algebraic integers. The same is true after multiplying the values
by a common algebraic integer and subtracting a constant algebraic
integer, and also after division by any positive integer supported
at $E$ if all the resulting values are algebraic integers.
Every such function, if nonconstant, has mean square at least four.
\end{lemma}
\begin{proof}
The mean square on the left is independent of the chosen unit
$i_E$ by the Galois permutations, which can act trivially at $Q$.
The set of $E$-exponents involved has size
$\varphi(m_E/\gcd(m_E,g))\ge\varphi(m_E)/\gcd(m_E,g)$.
Count all exponents before taking $\Gamma$-orbits in
Lemma~\ref{tor:estimate}, and use that multiplication by $g$ is
bijective at $Q$.

The values are algebraic integers by rotation traces.
At primes not dividing $m_Q$ this suffices for the Fourier
assertion. At $q\in Q$ use
\[
 h_i(N)=-z_i^{\mathsf t}\Lop_N \ee_0,\qquad
 \Lop_N=S T^N S^{-1}.
\]
The operator $\Lop_N$ is integral at $q$ by Lemma~\ref{pre:modlem}. Indeed $T^N$ is trivial in the
$q$-local group and $\Lop_N$ is a product of complementary
operators. The coefficients of $z_{g(i_E,j)}$ are sums of
characters of $j$ with integral cyclotomic coefficients, including
the constant term. Their normalized Fourier coefficients are
therefore integral at $q$. This proves the assertion, also with
the indicated changes.

Finally $A_j$ depends only on the order of $j$. In fact a
diagonal torus permutation at $Q$ fixes the unit, commutes with
$\Lop_N$, and powers the $Q$-part of the torus classes.
The Fourier coefficients enjoy the same invariance.
If the function is nonconstant, some nonzero Fourier frequency
of order $d>1$ occurs along with its entire orbit of size
$\varphi(d)\ge4$. Each of these terms contributes at least one
to the mean square by Parseval and the algebraic integer bound.
\end{proof}

\subsection{The faithful indicator}\label{tor:sec:unit}

\begin{proposition}\label{tor:dense}
Let $E,Q$ be as above. Suppose $N$ is zero at $Q$,
$m_E\nmid N$ and $\beta_N/\rho_E<11/4$. If $i_E$ is a unit,
then $h_{(i_E,j)}(N)=1$ for every $j$.
\end{proposition}
\begin{proof}
By taking a Galois conjugate in the indicator formula we can take
$N=nL$, with $n$ supported at $E$ and $L$ supported at $Q$,
zero there. Indeed it suffices to remove prime factors away
from $m$. Put $i=(i_E,j)$ and use \eqref{tor:fourier} with length $N$
and input $c_i$ at the unit. Define a polynomial
$F_j\in\ZZ[X]$ modulo $X^n-1$ by
\[
 F_j(\zeta_n^v)=-1-V_u(0),
 \qquad u\equiv v\pmod n,\quad u\equiv1\pmod L.
\]
To justify its integral coefficients, the function of $u$ on the
right has integral Fourier coefficients on $\ZZ/N$. Restricting as
shown gives Fourier coefficients in $\ZZ[\zeta_L]$ on $\ZZ/n$.
The values belong to $\mathbb Q(\zeta_n)$ as well. Indeed with
$g=\gcd(v,n)$, the rotation power at the unit gives
\begin{equation}\label{tor:galois}
 F_j(\zeta_n^v)=\sigma_{u/g}\bigl(\delta_{gi}(N/g)\bigr)
\end{equation}
where the automorphism may be taken on the $(N/g)$-th roots.
In the formula for $\delta_{gi}(N/g)$ only roots supported at $E$
occur, since $L$ is zero at $Q$. This value belongs to
$\mathbb Q(\zeta_{n/g})$ by intersecting with the field of the
rotation at the unit. The normalized Fourier coefficients on
$\ZZ/n$ are therefore rational algebraic integers since $(n,L)=1$.
For $j=0$ we have
\begin{equation}\label{tor:zero}
 F_0(1)=0 .
\end{equation}
In fact $ni$ is then nonzero and has trivial $Q$-part.
The column $b_{ni}$ is fixed by the $Q$-local action by Lemma~\ref{pre:sections}, since $c_{ni}$ depends only on the $E$-part. Indeed,
if a nontrivial $E$-part lies in $H$, the entire element
lies there. Since $L$ is a unit at $E$, the formula for $h$
and the absence of $Q$-twists in $b_{ni}$ show that $\nu_{L,1}^{0}(c_{ni})$ is conjugate to
$\nu_{1,1}^{0}(c_{ni})=-1$.

For a family $f=(f_j)$ use the norm
$\|f\|_*=(m_Q^{-1}\sum_j\htc(f_j))^{1/2}$. By \eqref{tor:galois}
and Lemma~\ref{tor:inactive}, for all $g\mid n$ we have
\begin{equation}\label{tor:family}
 \|(F_j(\zeta_n^g))_j\|_*^2 < (11/4)g.
\end{equation}
Here $\beta_{N/g}\le\beta_N$ for every $g\mid n$. The hypothesis $m_E\nmid n$
ensures that $m_E\nmid g$ for each of these divisors. In particular the values at $g=1$
are independent of $j$ by Lemma~\ref{tor:inactive}.
If the common value vanishes, \eqref{tor:galois} with $g=1$
gives the result. Otherwise let
$A(X)$ be the polynomial of Lemma~\ref{tor:short} for this value,
which is fixed by $\Delta$. We show that after a possible
correction supported at one small prime, this polynomial
represents $F_j$ at all the required roots.

There is at most one prime $p<13$ dividing $n$. If present,
it is $5$ or $7$. Since $F_j(\zeta_n)=A(\zeta_n)$, the numbers
\[
 \gamma_j=\bigl(F_j(\zeta_n^p)-A(\zeta_n^p)\bigr)/p
\]
are algebraic integers by \eqref{tor:div}. Their mean square is at most
$(\sqrt{11p/4}+3)^2/p^2<2$ by \eqref{tor:family}.
By \eqref{tor:galois} and Lemma~\ref{tor:inactive} these values are
independent of $j$. In applying that lemma the automorphism in
\eqref{tor:galois} is common to $j$ and can first be undone on
the constant term as well. The value is fixed by $\Delta$,
using the invariance of the chosen polynomial $A$.
Write it as $A_1(\zeta_n^p)$ with at most two signed monomials,
allowing the zero polynomial. Put
\[
 A'(X)=A(X)+A_1(X)\sum_{a=0}^{p-1}X^{an/p}.
\]
The correction vanishes at $\zeta_n^g$ for $p\nmid g$ and equals
$p A_1(\zeta_n^g)$ otherwise. In the absence of such a prime
put $A'=A$.

We claim that $F_j(\zeta_n^g)=A'(\zeta_n^g)$ for every $g\mid n$.
We have treated $g=1$ and the possible small prime $p$.
Proceed by divisibility. By \eqref{tor:div} the difference divided by
$g$ is integral. Its normalized Fourier coefficients in $j$
are integral by Lemma~\ref{tor:inactive} and \eqref{tor:galois}.
For $p\nmid g$, or in the absence of a small prime, $g\ge13$
and the norm of the difference is at most
$\sqrt{11g/4}+3<g$.
For $p\mid g$ we have $g\ge p^2$ and
$\sqrt{11g/4}+3+2p<g$ for both $5$ and $7$.
A nonzero family with integral Fourier coefficients has norm at
least one by Parseval. This proves the claim. But $A'(1)$
is nonzero since $0<|A(1)|\le3$ and the correction at one
is a multiple of $p\ge5$. This contradicts \eqref{tor:zero}.
\end{proof}

\begin{proposition}\label{tor:all}
Under \eqref{tor:hyp} and \eqref{tor:arith},
$h_i(N)=1$ for every faithful $i$ and every $N$ with $m\nmid N$.
\end{proposition}
\begin{proof}
Take the primes of $m$ at which $N$ is zero, in the sense of
Lemma~\ref{tor:inactive}, as $Q$. Write the remaining set $E$
as $U\sqcup B$ according as $N$ is a unit or a nonunit.
If $\varphi(m)/m\ge67/100$, Proposition~\ref{tor:dense} applies directly
since $1.84/(67/100)<11/4$.
Otherwise at most two distinct primes occur with multiplicity
greater than one in $m$.
Each prime in $B$ must occur with multiplicity at least two,
by the twist level bound preceding Lemma~\ref{tor:estimate}.
Hence $|B|\le2$.

We prove the assertion when $i_E$ is a unit, with arbitrary
component at $Q$, by induction on $|U|$. If $|E|\le4$, then
$\rho_E\ge(4/5)(12/13)(16/17)(28/29)>67/100$, and again
Proposition~\ref{tor:dense} applies. If $|E|\ge5$ and $|U|\le3$
then $|B|=2$ and $|U|=3$. All three unit primes occur just
once in $m$, so $\beta_N=1.61$. Moreover
$\rho_E\ge(4/5)(12/13)(16/17)(28/29)(36/37)>0.65$.
This too suffices in Proposition~\ref{tor:dense}. Thus we may
assume $|U|\ge4$.

For each $q\in U$ let $B_q$ be the compression of the local
Weyl matrix to invariants of the local upper triangular subgroup,
extended by zero. These operators commute, are self-adjoint
and have spectrum in $[-1/q,1]$.
Indeed $S_q^{-1}$ differs from $S_q$ by a central element
acting trivially on the invariants. The lower bound follows
from the Gram matrix argument in the proof of
Proposition~\ref{loc:pr:matrixsec}. It applies at arbitrary
local level because the $q+1$ matrices $1,T_q^j S_q$,
$0\le j<q$, still have pairwise quotients in the upper
triangular double coset with unit lower left entry.

Let $X$ be the product of the local factors of $\Lop_N$ at $B$.
For $J\subseteq U$ let $h_i[J]=h_i(N_J)$, where $N_J$
agrees with $N$ at $B\cup J$ and is zero elsewhere at the
relevant prime powers of $m$ and the level. We have
$h_i[U]=h_i(N)$, since the active twists have orders supported
at primes of $m$. More generally
\[
 h_i[J]=-z_i^{\mathsf t}\left(\prod_{q\in J} B_q\right) X\ee_0.
\]
Indeed the unit and $z_i$ are fixed by the upper translations.
The lower translation with a unit parameter is in the Weyl
double coset. The diagonal may be moved to the unit, which it
fixes. More explicitly, write $P_q$ for the average over the upper
translations. The two vectors at the ends of the coefficient
allow insertion of $P_q$ on either side. On commuting the
diagonal past $P_q$ and the Weyl matrix, we are left with
$P_q S_q\ee_0$, already invariant under the diagonal since the
Weyl element normalizes it. This equals $B_q\ee_0$.
The other local factors commute with all these operations.

To estimate a product of the compressions, we first remove
a common invariant part of the $z_i$. Put
\[
 \xi=\ee_0+\sum_x X_x,\qquad
 w_i=z_i+r\xi=r\ee_0+\sum_x\overline{\rho_i(x)}X_x.
\]
The class function underlying $\xi$ is the indicator of
elements of order dividing $m^\infty$. Hence $\xi$ is fixed by
every local action at a prime of $m$ by Lemma~\ref{pre:sections}.
On any subset of the positions the $w_i$ have Gram matrix
$m\Id+(r^2-r)J$ by ordinary orthogonality on $H$.

Put $c_q=(1-1/q)/2$, $b_q'=(1+1/q)/2$, and
$c=\prod_U c_q$, $b'=\prod_U b_q'$. The operator
\[
 M=\left(\prod_{q\in U}(B_q-c_q\Id)\right)X
\]
has norm at most $b'$ and satisfies $\xi^{\mathsf t}M=b'\xi^{\mathsf t}$.
Take the root mean square over the
$K=m\rho_E/r$ positions with $i_E$ a unit, also averaging over
Galois conjugates of the coefficients $h_i[J]$.
For every proper nonempty $J$ the induction hypothesis gives
$h_i[J]=1$. Expanding the product therefore gives
\[
 b'+h_i[U]-1+(-1)^{|U|}c(h_i[\varnothing]-1)
 =-z_i^{\mathsf t}M\ee_0=rb'-w_i^{\mathsf t}M\ee_0.
\]
The largest eigenvalue of the Gram matrix of the $w_i$ is
$m+(r^2-r)K$. Consequently
\[
 \left(\frac1K\sum_i |w_i^{\mathsf t}M\ee_0|^2\right)^{1/2}
 \le b'\sqrt{r/\rho_E+r^2-r},
\]
where the sum is over the indicated positions. The same estimate
holds for conjugates of the indicator combination on the left
of the preceding identity after moving $rb'$ to that side.
Indeed by the formula for $h_i$ one need only multiply all
translation parameters by a common unit. The same argument
applies unchanged to those parameters.

For the empty subset use Lemma~\ref{tor:estimate} and $k/K<1/\rho_E$.
Combining the bounds gives
\begin{equation}\label{tor:compress}
 \|h[U]-1\|_{\rm rms}
 \le b'\left(r-1+\sqrt{r/\rho_E+r^2-r}\right)
           + c\sqrt{1.84/\rho_E}.
\end{equation}
For four unit primes and at most two others we have
$\rho_E>0.63$ by the lower bounds $5,13,17,29,37,41$
on the first six primes. Also $b'<0.09$ and $c\le1/16$.
The right side of \eqref{tor:compress} is then less than $0.77$.
Each further unit prime multiplies the bounds for $b'$ and $c$
by at most $3/5$, and the reciprocal square root bound by at
most $\sqrt{5/4}$. This proves the strict bound by one in general.
The mean square for fixed $i_E$ over all $j$ is the same
as this overall mean square by Galois symmetry at $E$. Lemma~\ref{tor:inactive} forces
constant values in $j$, and a nonzero algebraic integer would
have mean square at least one. This proves the induction.
\end{proof}

\subsection{Faithful columns}
\begin{proposition}\label{tor:faith}
Equation \eqref{tor:target} holds between faithful columns,
and $D_{x,i}=0$ for faithful $i$.
\end{proposition}
\begin{proof}
Fix a faithful $i$ and take a cyclic group of roots of
unity containing $\mu_m$ and all the twists on $\A$, using only primes of $m$. On it put
\[
 U_t=\sum_{Y\in\A,\ \theta_Y=t}a_Y b_{Y,i},
 \qquad V_t=\sum_{Y\in\A,\ \theta_Y=t}b_{Y,i}^2.
\]
We have $U_1=V_1=0$. Proposition~\ref{tor:all} says that the
Fourier transform of $U-(\sum_t U_t-m)\e_1$ vanishes at
all exponents not divisible by $m$. This function is therefore
constant on cosets of $\mu_m$.
If $U$ is nonzero on a coset outside $\mu_m$, all its positions
contribute at least one to $\sum V_t$. The squares of $\Gamma$
permute the cosets and preserve the weights by Galois symmetry.
They act freely on the nonidentity elements of the quotient,
so this would cost at least $2m$, whereas \eqref{tor:gram}
and \eqref{tor:dim} give $\sum V_t\le m+r-2$.
Thus $U$ vanishes outside $\mu_m$ and the Fourier equation
gives $U_t=1$ on $\mu_m\setminus\{1\}$.

Since $a_Y$ is odd, $V_t\equiv U_t\pmod2$.
Any excess of $V_t$ over $U_t$ would cost at least
$2r/\gcd(2,r)\ge r$ on an orbit, exceeding the available
$r-1$. Thus $V_t=U_t$ everywhere. In particular a nonzero
entry on $\A$ is one and the corresponding $a_Y$ is one.
For every faithful $i$ we now have
$\sum_Y (1-\theta_Y)b_{Y,i}^2=m$, so that the last sum in
\eqref{tor:phase} vanishes for $(i,i)$.

By \eqref{tor:gram} and \eqref{tor:dim} we have $\sum_x D_{x,i}^2\le r-1$.
A nonzero column with sum zero therefore has a single pair of
entries $1,-1$. This would give $\rho_i(x)=\rho_i(y)$ at two
different classes. We include the reason this cannot happen.
Take a prime at which the larger local order is $p^a$ with
$a\ge2$, if one exists. Over the cyclotomic field with that
exponent lowered by one, use the basis
$1,\zeta_{p^a},\ldots,\zeta_{p^a}^{p-1}$, retaining the other
prime factors of the orders. The orbit with this local order
has $r$ distinct nonzero exponents modulo $p$ by freeness
modulo $p$. To match its coefficients the other orbit must
have the same local order and its corresponding roots must
agree term by term.

For squarefree orders the primitive roots of a fixed order are
a rational basis of their cyclotomic field, by tensoring the prime
cases. They separate the orbits at equal orders.
For different orders, an automorphism acting at a prime in one
order alone moves its orbit sum, since the normalizer acts freely
at each of the remaining primes. The only exception is an order
consisting of the single prime $p=r+1$, whose orbit sum is $-1$.
There cannot be two such orders. This proves the assertion.
Thus $D_{x,i}=0$ for faithful $i$ and \eqref{tor:phase} has zero
right hand side between distinct faithful columns.
Taking the real part gives disjoint active supports.
\end{proof}

\subsection{Simultaneous translations}\label{tor:sec:desc}
We prove \eqref{tor:target} in order of increasing $\alpha_i$,
postponing all further assertions on the $D_{x,i}$.
For a position $v$ of order $l=m/\alpha$ choose a unit
$i$ modulo $m$ such that $\alpha i=v$ modulo $m$.
Such a lift exists by the Chinese remainder theorem.
Use $V_{v,u}$ from \eqref{tor:fourier} with $n=\alpha$ and $c=c_i$.
In particular
\[
 V_{v,0}=b_v,\qquad T^{-a}V_{v,u}=V_{v,u+a\alpha}.
\]
The second identity uses the rotation power relation
\cite[Proposition 2.8]{NS}. We write $V_{v,u}(t)$ for
restriction to the labels of twist $t$.

For $g=\gcd(u,\alpha)$ call a representative $u$ admissible
when $b=u/g$ is a unit at all primes of $m$.
For such a representative we have
\begin{equation}\label{tor:admiss}
 V_{v,u}=S T^{\alpha/u} b_{ui},
 \qquad \alpha/u=(\alpha/g)b^{-1}
\end{equation}
with the inverse taken locally at the primes of $m$. To see
this, note that the input $\psi^g c_i=c_{gi}$
depends only on the part at the primes of $m$. By
Lemma~\ref{pre:sections}, $z_{gi}$ and hence $b_{gi}$ are fixed
by the complementary modular action. We may therefore compute
the indicator column of a primitive pair locally at the primes
of $m$ by \cite[Theorems 5.4 and 6.7]{NS}. At these primes write
$(\alpha/g,b)=(b\alpha/g,1)\operatorname{diag}(b^{-1},b)$.
The column at the primitive pair before the diagonal is
$S T^{b\alpha/g} b_{gi}$ by \cite[Corollary 5.6]{NS}.
Equivariance acts on indicator columns by the transpose of the
modular action twisted by conjugation with
$\operatorname{diag}(1,-1)$, which fixes diagonal matrices.
Take a lift of $b$ agreeing with $b$ modulo $m$ and at the
corresponding prime powers of the level, and equal to one at
the other primes of the level and group exponent.
Write $G_b$ for the Galois permutation taking $X_x$ to $X_{x^b}$.
Conjugation of the Weyl matrix by $\operatorname{diag}(b,1)$
gives $\operatorname{diag}(b,b^{-1})$ times the Weyl matrix,
whereas Galois sends $S$ to $G_b^{-1}S=S G_b$ by
\cite[Theorem II]{DLN}. Thus $\operatorname{diag}(b^{-1},b)$
acts on indicator columns by $G_b^{-1}$. Now
$G_b^{-1}S=S G_b$, $G_b b_{gi}=b_{ui}$ and
$G_b T^a=T^{a/b^2}G_b$ on the local twists, giving
\eqref{tor:admiss}.

\begin{lemma}\label{tor:proj}
Assume \eqref{tor:target} has been proved among all positions with
$\alpha_i<A$. For a position $v$ with $\alpha=\alpha_v\le A$
take $0\le u<\alpha$, excluding $u=0$ if $\alpha=A$.
Make the same choices $v',\alpha',w$ on a second position.
Then
\begin{equation}\label{tor:VV}
 \langle V_{v,u}(t),V_{v',w}(t)\rangle
 =mr\ind_{t=1}+\alpha\delta_{vv'}\delta_{uw}\ind_{t^{m/\alpha}=1}.
\end{equation}
\end{lemma}
\begin{proof}
For arbitrary translates of the two indices, add a common further
translation $u\mapsto u+a\alpha$, $w\mapsto w+a\alpha'$.
This preserves the full inner product by unitarity.
We may make both indices admissible. Indeed at each prime
the first condition excludes at most one residue of $a$ after
division by $\gcd(u,\alpha)$, and the same holds for the second.
The greatest common divisors are unchanged.

At the resulting representatives the columns $b_{ui}$ and
$b_{wi'}$ of \eqref{tor:admiss} are earlier columns, since
$\gcd(ui,m)=\gcd(u,\alpha)<A$, and likewise for $w$.
By \eqref{tor:target} and \eqref{tor:full} their translated product
is $mr$ with an additional $m$ precisely when $ui,wi'$ are in
the same orbit and
\[
 \alpha/u\equiv\alpha'/w\pmod{m/g},
 \qquad g=\gcd(u,\alpha)=\gcd(w,\alpha').
\]
The common $g$ is necessary for orbit equality.
Taking greatest common divisors with $m/g$ forces
$\alpha/g=\alpha'/g$, and then $u/g\equiv w/g\pmod{m/\alpha}$.
Thus $i,i'$ are in the same orbit modulo $m/\alpha$, giving
$v=v'$ and identical chosen lifts. The orbit multiplier is one
since it acts trivially modulo $m/\alpha>1$. It follows that
$u\equiv w\pmod m$. The converse is immediate when $v=v'$.

Consequently for the original indices the product with only
the first index translated by $a\alpha$ has the additional
$m$ exactly when $v=v',u=w$ and $m/\alpha\mid a$.
This is equivalent to \eqref{tor:VV} by Fourier inversion in $a$.
\end{proof}

\begin{proposition}\label{tor:step}
For $1<A<m$ the hypothesis of Lemma~\ref{tor:proj} implies
\eqref{tor:target} among all positions with $\alpha_i\le A$.
\end{proposition}
\begin{proof}
Let $\alpha_v=\alpha=A$. Choose $\omega^\alpha=t^{-1}$
with $\omega=1$ at $t=1$ and put
\[
 W_{v,h}(t)=\frac1\alpha\sum_{u=0}^{\alpha-1}
        (\omega\zeta_\alpha^h)^{-u}V_{v,u}(t),
 \qquad 0\le h<\alpha .
\]
These are integral vectors by \eqref{tor:fourier}, of sum $b_v(t)$.
For $t\ne1$, \eqref{tor:VV} and Parseval give, writing
$N_v(t)=\|b_v(t)\|^2$,
\[
 \sum_h\|W_{v,h}(t)\|^2
 =\frac{N_v(t)}{\alpha}+(\alpha-1)\ind_{t^{m/\alpha}=1}.
\]
In particular $\alpha\mid N_v(t)$.
When $t^{m/\alpha}=1$, every pair of different $W_{v,h}(t)$
has squared distance two by \eqref{tor:VV}, since the unknown
column at $u=0$ cancels in the difference.
If $N_v(t)=0$ the total squared norm $\alpha-1$ forces one
vector to be zero, and then the other $\alpha-1$ have squared
norm two, a contradiction. Thus $N_v(t)\ge\alpha$.

These lower bounds sum to $m-\alpha$, while \eqref{tor:gram}
and \eqref{tor:dim} allow at most $m+r-2$ in total at nontrivial
twists. Any excess comes in multiples of $\alpha$ and is
constant on the free $\Delta$-orbits of size at least two.
But $\alpha+r-2<2\alpha$. This proves the desired diagonal.
In the case $N_v(t)=\alpha$, the $\alpha$ integral vectors
therefore have total squared norm $\alpha$ and pairwise squared
distance two. None is zero since $2(\alpha-1)>\alpha$.
Thus they are orthonormal signed coordinate vectors.
In the case $N_v(t)=0$ they all vanish.

At $t\ne1$, pairing with an earlier $b_j(t)=V_{j,0}(t)$
gives the same inner product for all $W_{v,h}(t)$ by
\eqref{tor:VV}. Thus $\langle b_v(t),b_j(t)\rangle$ is
divisible by $\alpha$ and is zero by the bound
$\sqrt{\alpha\alpha_j}<\alpha$. For two distinct new positions
the differences of one set of $W$'s are orthogonal to all
differences of the other by \eqref{tor:VV}. The matrix of their
inner products therefore has zero alternating sum on every
two-by-two submatrix. Each row and column has at most one
nonzero entry. As $\alpha\ge5$, every nonzero entry could be
placed in a two-by-two submatrix with three zero entries,
a contradiction. This proves all the off-diagonal assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tor:main}]
Propositions~\ref{tor:faith} and \ref{tor:step} give \eqref{tor:target}.
Now \eqref{tor:phase} and invertibility of $R$ give $D_{x,i}=0$
for all $x,i$. Apply Lemma~\ref{tor:proj} with $A=m$ so that all
columns including $u=0$ are allowed. The formula for the
$W$'s extends to faithful positions with the single column $b_v(t)$.
For $1\ne t$ with $t^{m/\alpha}=1$, every $W_{v,h}(t)$
pairs to one with $\sum_j b_j(t)$ by \eqref{tor:VV}. The nonzero
entries in that sum are $a_Y>0$ by \eqref{tor:active}. Thus all
the signs of the nonzero coordinate vectors are positive.
Equation \eqref{tor:target} gives disjoint supports, and the
assertion on $\chi_Y$ follows from degree, support and values.
\end{proof}

\subsection{The remaining columns}\label{tor:sec:res}
It remains to recover the equations at twist one.
For every position $v$ put $\alpha=\alpha_v$. At
$t=1$ take the columns $W_{v,h}(1)$ from the proof above,
using simply $b_v(1)$ for $\alpha=1$. Put $R_{v,h}$ for their
restrictions to $\OO$.

\begin{proposition}\label{tor:orth}
For $h\ne0$ the columns $R_{v,h}$ are distinct coordinate
vectors with positive sign. Their labels have character
$\Ind_H^G\lambda^v$. The columns $R_{v,0}$ are orthogonal
to all of them and have Gram matrix $\Id+(r-1)J$.
\end{proposition}
\begin{proof}
Take $A=m$ in Lemma~\ref{tor:proj}. At twist one the full
Gram matrix of the $V_{v,u}$ has constant term $mr$ and
diagonal terms $\alpha_v$ in addition. Hence
\begin{equation}\label{tor:wg}
 \langle W_{v,h}(1),W_{v',h'}(1)\rangle
 =\delta_{vv'}\delta_{hh'}+mr\ind_{h=h'=0}.
\end{equation}

For $u\ne0$ modulo $\alpha$ each $V_{v,u}$ is $-1$ at the unit
and $-r$ on the $X_x$, and vanishes at all other $X_g$.
Indeed we may first make an admissible translation, which fixes
these coordinates. In \eqref{tor:admiss} the exponent $\alpha/u$ is
then nonzero modulo the order of $\lambda^{ui}$. Without the twist factor
the resulting column is $z_{-ui}$.
The change is computed by summing the $S$-entries of the active
labels at $ui$, with weights $t^{\alpha/u}-1$.
The weights with multiplicity sum to $-m$ by Theorem~\ref{tor:main},
and the corresponding $S$-entries are $1/m$ at the unit and
$\rho_{ui}(x)/m$ at $X_x$. This proves the assertion, which
also holds for $u=0$ by \eqref{tor:dev}.
Thus the common canonical part has squared norm $1+r(m-1)$
and contributes only at $h=0$. Subtracting it from \eqref{tor:wg}
gives the claimed Gram matrices, up to the signs of the
single entries.

For $h\ne0$ the column is a signed coordinate vector, including
before restriction to $\OO$. Its dimension is $P$.
In fact $V_{v,0}=b_v$ has total dimension zero.
For $u\ne0$ we can compute the twist-one part by first
making the representative admissible. The resulting column
has total dimension $-D$ by \eqref{tor:admiss} and the unit
entry of $b_{ui}$.
At every $t\ne1$ its contribution to dimension is zero,
since $\sum_j b_j(t)$ pairs to zero by \eqref{tor:VV} and
the dimension vector is $P\sum_j b_j(t)$ on $\A$.
Indeed, the nonzero $W_{v,h}(t)$ at $t\ne1$ are positive
coordinate vectors whose sum over $h$ is $b_v(t)$.
By Fourier inversion $V_{v,u}(t)$ has no support outside
$\A$. The active contribution for $V_{v,0}$
is $P(m-\alpha)$. The dimensions at $t=1$ are therefore
$-P(m-\alpha)$ and $-D$, respectively, giving $P$ after
Fourier transformation at $h\ne0$.

Finally the positive coordinate label has $b$-row supported
with entry one at $v$ by \eqref{tor:wg}, using $b_j(1)=\sum_h W_{j,h}(1)$.
Its degree is $P$, so \eqref{pre:ost} and the least common multiple
test give the same induced character as before.
\end{proof}

Remove these coordinate labels from $\OO$, calling the remaining
set $\OOz$. We obtain
\begin{align}
 \sum_{Y\in\OOz} b_{Y,i}b_{Y,j}&=\delta_{ij}+r-1,\qquad
 \sum_{Y\in\OOz} d_Y b_{Y,i}=1,\label{tor:res}\\
 \sum_{Y\in\OOz} n_{Y,c} b_{Y,i}&=b_i(c)
                \quad(1\ne c\in\Irr G).\label{tor:resmult}
\end{align}
Indeed the restriction of $b_i$ there is $R_{i,0}$.
For a position $i$ we removed $m-\alpha_i$ active labels and
$\alpha_i-1$ others with character $\Ind_H^G\lambda^i$.
This gives the dimension formula from \eqref{tor:dim}.
For \eqref{tor:resmult}, use \eqref{pre:pair} with $b_i=S z_i$ to get
\[
 \sum_Y n_{Y,c}b_{Y,i}=\sum_x(\overline{\rho_i(x)}-r)c(x)=m b_i(c).
\]
Each $X_x$ has character $\Ind_H^G 1$ by \eqref{tor:dev},
the vanishing of $D_{x,i}$ and the support statement.
Thus the $X_x$ contribute $-(m-1)n_0(c)$, and the removed labels
contribute $(m-1)(n_0(c)+b_i(c))$, giving the result.

\begin{corollary}\label{tor:shape}
Suppose $k\ge2$. The nonzero rows on $\OOz$ have one of the
following forms, with $\delta=0$ in the first case and
$\delta=1$ in the second.
\begin{enumerate}
\item There are $r-1$ rows $-\eta_j\vone^{\mathsf t}$ and
      $k$ rows $s e_i^{\mathsf t}$.
\item There are $r+1-k$ rows $-\eta_j\vone^{\mathsf t}$ and
      $k$ rows $s(e_i-\vone)^{\mathsf t}$. In this case $m$
      is prime and $3\le k\le r$.
\end{enumerate}
Here $s,\eta_j$ are signs and $e_i$ are coordinate vectors.
Write $C_j$ and $Z_i$ for the characters of the constant and
nonconstant rows respectively, with degrees $d_j$ and $z$
independent of $i$. Then
\begin{align}
 s(1-k\delta)z&=1+\sum_j\eta_j d_j,\qquad
 d_j\equiv\eta_j,\quad z\equiv sr(1-k\delta)\pmod m,\qquad d_j,z\mid P,
 \label{tor:resdeg}\\
 s\left(Z_i-\delta\sum_a Z_a\right)
 &=\sum_{1\ne c\in\Irr G} b_i(c)c+\sum_j\eta_j C_j.
 \label{tor:reschar}
\end{align}
\end{corollary}
\begin{proof}
By \eqref{tor:res} the columns have squared norm $r$ and pairwise
inner product $r-1$. They have $r$ entries $\pm1$ each.
Indeed for $r=4$ a single entry $\pm2$ would give an even
product with each of the other columns. Any two columns
therefore meet in exactly $r-1$ positions, with signs agreeing
on the intersection. Their supports either contain a common
$(r-1)$-set or are contained in an $(r+1)$-set.
To see this, write two of them as $A\cup\{a\},A\cup\{b\}$.
A third omitting an element of $A$ must contain $a,b$ and the
rest of $A$, forcing all supports inside $A\cup\{a,b\}$.

In the second case we may suppose $k\ge3$, since two supports
already have a common $(r-1)$-set. Here $k\le r+1$, so $m$ is
prime, since $m\ge25$ if composite. Equality $k=r+1$ would
make every row sum a multiple of $r$, contrary to the second
identity of \eqref{tor:res} summed over $i$, as $r\nmid k$.
Each of the $k$ supports omits one of the $k$ varying positions.
Subtracting two equations of the second family in \eqref{tor:res}
shows in either case that all the nonconstant rows have the same
signed degree. The remaining dimension identity follows at once.
Restricting to $H$ gives the congruences, and their right hand
sides are units modulo $m$. Thus the degrees divide $P$.
Finally \eqref{tor:resmult} gives \eqref{tor:reschar}, since none of
these characters contains the trivial character.
\end{proof}

% 31applications
\section{Applications in rank two}\label{sec:applications}

We now apply Section~\ref{sec:tori} to the following groups, with
$q\ge3$ a prime power and $m$ subject to \eqref{tor:arith}.
\[
\begin{array}{c|cc}
G&m&r\\ \hline
\PSL_3(q)&(q^2+q+1)/\gcd(3,q-1)&3\\
\PSU_3(q)&(q^2-q+1)/\gcd(3,q+1)&3\\
\Sp_4(q)&(q^2+1)/\gcd(2,q-1)&4
\end{array}
\]
By Proposition~\ref{pre:recognition} it suffices to exclude simplicity
of $\Z$. For the two groups in degree three we will find a simple
in $\Z$ whose image has Steinberg character. In degree four we
instead use congruences on all the degrees in \eqref{tor:resdeg}.

\subsection{The linear and unitary groups}
Take $\eps=1$ for $\PSL_3(q)$ and $\eps=-1$ for $\PSU_3(q)$, and write
\[
 h=\gcd(3,q-\eps),\quad A=q(q+\eps)=hm-1,\quad Q=q^3,\quad
 B=(q-\eps)^2(q+\eps),\quad P=QB .
\]
Then $|G|=mP$. The projective Singer subgroup $H$ has order $m$,
satisfies the centralizer hypothesis, and has normalizer index $r=3$ over $H$.
Here $m\ge7$ and $(m,P)=1$. To recall the field model, in the
linear case take norm-one scalars in $\mathbb F_{q^3}^\times$,
and in the unitary case use scalars of order dividing $q^3+1$ in
$\mathbb F_{q^6}^\times$ with the trace Hermitian form for
$x\mapsto x^{q^3}$, imposing determinant one. Before quotienting
by the center the resulting tori have order $hm$. Their order-$m$
subgroups act irreducibly, since $q$ in the linear case and $q^2$
in the unitary case have order three modulo each prime
dividing $m$, so the same holds for every nontrivial subgroup.
The centralizer consists of field multiplications.
Any normalizer element acts on the field algebra generated
by the subgroup, so field conjugation gives exactly three
normalizer cosets. It preserves the form in the unitary
case and has determinant one in a normal basis. A lift centralizing
a nonidentity element projectively centralizes its unique lift
of the same order, since the center has order prime to $m$.

On $H^\#$ the trivial character and the two other unipotent
characters have the following data, from \cite[Table 3.1 and \S3.1]{Or}. Take the
trivial parameters in the first three rows and use column $8$
for the irreducible elements. These characters restrict irreducibly to the
special group and kill its center.
\[
\begin{array}{c|ccc}
 &1&U&\St\\ \hline
 \text{degree}&1&A&Q\\
 \text{value}&1&-1&\eps
\end{array}
\]
All remaining character data follow from ordinary column
orthogonality on $G$. For either value of $r$ it gives
\begin{equation}\label{tor:ordinary}
 R\left(\sum_{c\in\Irr G}b(c)b(c)^{\mathsf t}\right)R^*=m\Id,
 \qquad \sum_{c\in\Irr G}b(c)b(c)^{\mathsf t}=\Id+rJ,
\end{equation}
since $R^*R=m\Id-rJ$. Here $r=3$.
Removing these three characters leaves $\mathrm{Id}$. Thus for each $j$
there is just one further character $B_j$ with a nonzero $j$-th
coordinate, and its column is $\pm e_j$. The regular character
vanishes on $H^\#$, giving $b(B_j)=\eps e_j$ and $B_j(1)=B$.
All unlisted characters vanish on $H^\#$.

Since $k=(m-1)/3$ is even, Corollary~\ref{tor:shape} gives
$\delta=0$. In its notation, for every $j$,
\begin{align}
 s Z_j&=\eps B_j+U-\eps\St+\eta_1 C_1+\eta_2 C_2,\label{tor:fund}\\
 sz&=1+\eta_1d_1+\eta_2d_2,\qquad
 d_i\equiv\eta_i,\quad z\equiv3s\pmod m,\quad d_i,z\mid P.
 \label{tor:dim3}
\end{align}
Let $\ell$ be the characteristic of $\mathbb F_q$.
Since $b(Z_j)$ is nonconstant, $Z_j$ must contain at least
one $B_a$. In particular $z\ge B$. Also
\[
 Q\equiv\eps,\qquad B\equiv3\eps,\qquad P\equiv3 \pmod m .
\]

\subsubsection{The linear case}
Here $B=Q-A+1$. For $\eta_i=1$ the equality
$b(C_i)=-\vone$ forces a constituent $\St$, and for
$\eta_i=-1$ the character $C_i$ contains $U$ or all
the $B_j$. Thus $d_i\ge A$.
If $\ell\nmid d_i$, then $d_i\mid B$ and
\[
 B/d_i\equiv3\eta_i\pmod m,\qquad
 B/d_i\le(q-1)^2/q<m-3 .
\]
This forces $\eta_i=1$ and $d_i=B/3<Q$, a contradiction.
Hence $\ell$ divides both $d_i$ and by \eqref{tor:dim3} does not divide
$z$. Thus $z\mid B$, giving $z=B$, $s=1$ and $Z_j=B_j$.
Now \eqref{tor:fund} at $U$ and $\St$ forces opposite signs.

Writing $C_+$ and $C_-$ for the two characters indexed by
their signs, we obtain
\[
 C_+=\St+W,\qquad C_-=U+W
\]
for an actual character $W$, possibly zero.

Suppose $w=W(1)>0$. Put $a=P/(Q+w)<B$, so that $a\equiv3\pmod m$.
Write $a=3+cm$, where $0\le c<h(q-2)$ since $B=3+h(q-2)m$.
Let $l$ be the $\ell$-part of $Q+w$.

If $l\le q$, then $q^2\mid a$, so multiplying by $h$ and reducing
modulo $q^2$ gives $c\equiv3h(q-1)\pmod{q^2}$. This contradicts
the range for $c$ whenever $3h(q-1)<q^2$. The remaining cases are
$q=4,7$. For $q=4$ the residue is $11$, outside the range. For
$q=7$ one gets $c=5$, $a=98$ and $Q+w=1008$, but then
$A+w=721$ does not divide $P=98784$.

If $l>q$, then $\ell q\mid w$ and the $\ell$-part of $A+w$ is
exactly $q$. Consequently $(A+w)/q$ divides $B$. Since $m\mid w$,
the integer
\[
 b=\frac{qB}{A+w}
 \quad\text{satisfies}\quad
 0<b<\frac{B}{\ell m}<\frac{hq}{2},\qquad
 b\equiv -3q\pmod m .
\]
Here $b(q+1)\equiv3$ and $q(q+1)\equiv-1$. But
$m>(3+h/2)q$ for $h=1$, and for $h=3$ when $q\ge13$.
For $q=4$, the sharper bound $b<45/14$ forces $b=2$,
which does not divide $45$. For $q=7$ we have
$b<288/133$ and $b\equiv17\pmod{19}$, again impossible.
We conclude $W=0$.

\subsubsection{The unitary case}
Now $B=Q+A-1$. The sign $+1$ requires every $B_j$,
so $d_i\ge kB$ in that case. The sign $-1$ requires $U$ or
$\St$, so $d_i\ge A$. If $\ell\nmid d_i$, then $d_i\mid B$,
necessarily $\eta_i=-1$, and
\[
 B/d_i\equiv3\pmod m,\qquad
 B/d_i\le(q+1)^2/q<m+3 .
\]
Thus $d_i=B/3$.

Suppose $z>B$. Then $\ell\mid z$, so by \eqref{tor:dim3} some $d_i$ is
prime to $\ell$, say $d_1=B/3$ with $\eta_1=-1$. If $\ell=3$ this
is already impossible. For odd $\ell\ne3$, $1-B/3$ is nonzero
modulo $\ell$ since $B\equiv-1\pmod\ell$. Thus $d_2=B/3$ also,
contradicting $z>B$ in \eqref{tor:dim3}.

For even $q$, put $a=P/z<Q$. We have $a\equiv s\pmod m$, so
$m\mid Q+sa$. The $2$-part of $a$ equals that of $(Q+sa)/m$,
since $Q$ is a power of two and $a<Q$. But $m>8$ here, and hence
$(Q+sa)/m< Q/4$. Thus $8\mid z$. If $q\ge8$, the $2$-part of
$1-B/3$ is exactly four. By \eqref{tor:dim3} the same holds for $d_2$.
Now $d_2>2B/3$, so $4B/d_2$ is an integer strictly between zero
and six, congruent to $\pm12$ modulo $m\ge19$, which is impossible.
If $q=4$, then $B=75$ and $P=2^6\cdot3\cdot5^2$.
The divisors $z>75$ with $z\equiv3s\pmod{13}$ give
$sz\in\{120,4800,-192,-400\}$. None of the corresponding
$d_2=|sz+24|$ divides $P$.

Thus $z=B$, $s=-1$, and $Z_j=B_j$. By \eqref{tor:dim3} at least one
sign is negative. If the signs are opposite, the
larger degree exceeds the smaller degree $c\ge kB$ by $B+1$.
The positive integer
\[
 t=\frac{P}{c}-\frac{P}{c+B+1}
 \ \le\ \frac{Q(B+1)}{k(k+1)B}
\]
is divisible by $q^2+q-1$. Indeed $B+1=q(q^2+q-1)$ divides
$Pt$, and $q^2+q-1$ is coprime to $P$. The displayed upper bound
is smaller than $q^2+q-1$. For $q\ge7$ use
$k=(q^2-q+1-h)/(3h)\ge(q-1)^2/9$, giving the bound
$81q^3(1+1/B)/(q-1)^4<q^2$. For $q=3,4,5$, substitution of
$k=2,4,2$ gives the strict inequality directly.
So both signs are negative. By \eqref{tor:fund}, $C_1+C_2$ contains
$U+\St$, and equality holds by degrees. Since both $C_i$ are
nonzero, one is $\St$ and the other $U$.

In both cases we have obtained a simple label with character $\St$.
Its degree is a prime power. Thus by \cite[Corollary 7.2]{WGT}
the integral modular category $\Z$ contains a nontrivial symmetric
subcategory and cannot be simple.

\subsection{The symplectic groups}
For $G=\Sp_4(q)$, let $h=\gcd(2,q-1)$ and put
\[
 N=q^2,\quad Q=N^2,\quad B=(N-1)^2,\quad P=QB,\quad
 u=\frac{q(q+1)^2}{2},\quad v=\frac{q(q-1)^2}{2}.
\]
Thus $|G|=mP$, $u-v=2N$, and $B=1+Q-u+v$.
We shall suppose that $\Z$ is simple. There is then no nonunit
invertible object and no simple of prime power dimension by
\cite[Corollary 7.2]{WGT}.

Here $r=4$. Indeed take the group of norm-one scalars in
$\mathbb F_{q^4}$ over $\mathbb F_{q^2}$ and pass to its projective image.
It preserves the nondegenerate alternating form
$\operatorname{Tr}_{q^4/q}(cx y^{q^2})$, where $c\ne0$ satisfies
$c^{q^2}=-c$. Every nonidentity element of its order-$m$
subgroup acts irreducibly, since $q$ has order four modulo
each prime dividing $m$. Its centralizer in the symplectic group
consists of these norm-one scalars. Every normalizer element is
semilinear for this field structure, and each field automorphism over
$\mathbb F_q$ can be multiplied by a scalar to preserve the form, by
surjectivity of the norm. As before, the lift of the same odd order is unique.

Thus $H$ satisfies \eqref{tor:hyp}, since $(m,P)=1$.

If $q=3$, then $m=5$ and $P=2^6 3^4$.
By \eqref{pre:van} every nonzero row on $\OOz$ has degree
prime to $5$, hence dividing $P$. These degrees must be even
since prime powers and degree one are excluded.
This contradicts the second equation of \eqref{tor:res}.
We may take $q\ge4$, so $k\ge3$.

\subsubsection{Ordinary characters}
The four unipotent characters needed here have degrees
$1,Q,u,v$. Denote the last three by $\St,U,V$ respectively.
For $U,V$ take the symbols
$((0,2),(1))$ and $((0,1,2),\varnothing)$ in the degree formula of
\cite[\S13.8]{Ca}, also given in \cite[(3.7)]{Vi}.
Unipotent characters of the symplectic group are trivial on its
center, since they occur in Deligne--Lusztig characters induced
from trivial torus characters.

Their respective values on $H^\#$ are $1,1,-1,1$. To see this
without further table entries, sum \eqref{tor:ordinary} over the
matrix coordinates to obtain
$\sum_c(\vone^{\mathsf t} b(c))^2=km$. The four degrees are
$1,1,-1,1$ modulo $m$, and $4k\equiv-1\pmod m$.
Thus each coordinate sum is congruent to $\pm k$ and has absolute
value at least $k$. After these four lower bounds the remainder
is only $k$. All four sums therefore have absolute value $k$. After
removing the trivial row, the vectors of entries at any two
positions have squared norm four and dot product three. No such
vector can have a single entry $\pm2$, by oddness of the dot
product. Hence all entries have absolute value at most one.
A sum of absolute value $k$ then forces constant entries,
proving the stated values.

Subtracting the four contributions leaves the identity matrix. The remaining
nonzero columns are those of $k$ irreducibles $B_j$ with
$b(B_j)=e_j$ and $B_j(1)=B$, by the regular character relation.

\subsubsection{Residual characters}
By \eqref{tor:reschar} we have
\begin{equation}\label{tor:S4eq}
 s\left(Z_j-\delta\sum_a Z_a\right)
 = B_j+U-V-\St+\sum_i\eta_iC_i .
\end{equation}
In particular $z\ge B$, since $Z_j$ has a nonconstant restriction
and must contain at least one $B_a$. A constant sign $+1$
requires $V$ or $\St$, and a constant $-1$ requires $U$ or all
the $B_j$. Thus $d_i\ge v$ for $\eta_i=1$ and $d_i\ge u$ for
$\eta_i=-1$.

\subsubsection{A signed divisor calculation}
Put $L=N(N-1)/2$.

\begin{lemma}\label{tor:signed}
For $q\ge4$ as above, any signed divisor $x$ of $P$ congruent to
$1$ modulo $m$ occurs in the following list.
\[
\begin{array}{c}
1,\quad -(N-1)/2,\quad B/4,\quad v,\quad -u,\quad L,\quad -NB/4,\\
-N,\quad -Nv,\quad Nu,\quad -NL,\quad Q,\quad QB/4.
\end{array}
\]
For $q=5$ add $-64,-480,1600,12000,-40000$.
For $q=7$ add $5376,-263424$.
For $q=9$ add $-11520,933120$.
\end{lemma}
\begin{proof}
Let $\ell$ be the characteristic. It suffices to treat
$x=s t b$ with $s=\pm1$, $t$ an $\ell$-power dividing $N$ with
$t<N$, and $b>0$ dividing $B$. Indeed multiplication by $-N$
preserves the congruence and accounts for larger $\ell$-parts.
For $t=1$ allow a second multiplication by $-N$.

First take $q\ge11$. For $t=1$ we have $b\equiv s$ and
$a=B/b\equiv4s\pmod m$. Excluding $b=1$ and $a=4$, put
$a=A m+4s$, $b=Cm+s$ with $A,C\ge1$.
Since $m\ge61$, $ab=(hm-2)^2$ gives $A,C\le4$ by using
$b\ge m-1$, $a\ge m-4$. Thus
$(AC-h^2)m=-4h-s(A+4C)$ forces $AC=h^2$ and $A+4C=4h$,
$s=-1$. This gives $h=2$, $A=4$, $C=1$ and $x=-(N-1)/2$.

Suppose $1<t<N$. Write $w=N/t$ and $a=B/b$. Then
\begin{equation}\label{tor:AC}
 a=A m+4s t,\qquad b=Cm-s w,\qquad
 (AC-h^2)m=s(Aw-4Ct).
\end{equation}
These follow from $tw=N\equiv-1\pmod m$, $stb\equiv1$
and $ab=(hm-2)^2$. Here $w<m$, so $C\ge1$. Also $A\ne0$, since
$\ell\mid t$ whereas $\ell\nmid a$.
If $AC=h^2$, then $A=2ht/q$ and $C=hq/(2t)$.
For odd $q$, $C=q/t$ is an odd divisor of four and is one.
For even $q$ both coefficients are one.
Thus $t=q/h'$ where $h'=2$ for even $q$ and $1$ for odd $q$.
Substitution gives $x=v$ or $-u$.

Put $m_0=\min(t,w)$, so $m_0\mid AC-h^2$ by \eqref{tor:AC}.
If $m_0\ge11$ for odd $q$, or $m_0\ge8$ for even $q$, then $A\ge1$
and
\[
 AC<\frac{h^2}{1-4h/m_0}.
\]
Indeed for $s=1$ use $a>Am$, $b>Cm(1-h/m_0)$, and for $s=-1$
use $b>Cm$, $a>Am(1-4h/m_0)$. In both ranges this forces $AC=h^2$
by the divisibility just noted.

It remains to treat $m_0\in\{2,3,4,5,7,9\}$. First suppose $q\ge49$,
so $m\ge1201$. If $m_0=t$, then $b>m/3$ and $a<12m$,
so $1\le A\le12$. Hence $a\ge m-36$, giving
$C<4m/(m-36)+2/3<5$. Yet $m\mid A+4Ct^2$ by \eqref{tor:AC}.
For $t\le7$ this is a positive integer at most $796$, and for
$t=9$ it is at most $1308$ while $q\ge81$. Both are impossible.

If $m_0=w$, then $b\ge m-9$ and $a<4m^2/(m-9)$, whence
$|A|\le8$ using $4t/m<4h/w\le4$. Write
$wa=(Aw+4s h)m-4s$. If the coefficient of $m$ vanishes, then
$s=-1$ and $a=4/w$, giving $x=-NB/4$. Otherwise $wa\ge m-4$
and $C\le4wm/(m-4)+w/m<37$. Now $m$ divides $Aw^2+4C$,
of absolute value at most $796$. Thus $Aw^2+4C=0$.
Substitution in \eqref{tor:AC} gives $(Aw+2s h)^2=0$.
It follows that $s=1$, $wa=2(N-1)$ and $w=2$ since $w\mid N$.
Hence $x=L$.

For $11\le q<49$ prime, $1<t<N$ implies $t=w=q$, already treated.
For the remaining prime powers the following table gives all
nonempty rows of the test
$t<N$, $b\mid B$, $b\equiv-sN/t\pmod m$. An entry $t:S$ lists
the possible signed products $stb$ for that $t$.
\[
\begin{array}{c|l}
 q & t:S\\\hline
 4& 1:\{1\},\ 2:\{18,-50\},\ 4:\{-900\},\ 8:\{120\}\\
 5& 1:\{1,-12,-64,144\},\ 5:\{40,-90,-480\}\\
 7& 1:\{1,-24,576\},\ 7:\{126,-224,5376\}\\
 8& 1:\{1\},\ 4:\{196,-324\},\ 16:\{-63504\},\ 32:\{2016\}\\
 9& 1:\{1,-40,1600\},\ 9:\{288,-450,-11520\}\\
 16& 1:\{1\},\ 8:\{1800,-2312\},\ 64:\{-4161600\},\ 128:\{32640\}\\
 25& 1:\{1,-312,97344\},\ 25:\{7200,-8450\}\\
 27& 1:\{1,-364,132496\},\ 27:\{9126,-10584\}\\
 32& 1:\{1\},\ 16:\{15376,-17424\},\ 256:\{-267911424\},\ 512:\{523776\}
\end{array}
\]
Multiplying by $-N$ as above yields exactly the allowed additions.
\end{proof}

\subsubsection{Conclusion of the symplectic argument}
Apply Lemma~\ref{tor:signed} to $x=\eta_i d_i$. For odd $q$ all
$d_i$ are even, since $N\equiv1\pmod8$, the label of degree one
is absent and prime powers are excluded. For even $q$ all $d_i$
are also even by inspection of the list.

If $\delta=1$ then $k\le4$, hence $q=4$ or $5$.
For $q=5$ we have $k=3$ and \eqref{tor:resdeg} contradicts parity.
For $q=4$ we have $k=4$, so $z$ must be odd and hence divide
$B=225$. As $z\ge B$, this gives $z=225\equiv4\pmod{17}$,
contrary to $z\equiv\pm5\pmod{17}$. Thus $\delta=0$.

If $q$ is even, $z$ is odd and hence divides $B$. Thus $z=B$.
If $q$ is odd, let $\ell$ be its characteristic and suppose $z>B$. Apply Lemma~\ref{tor:signed} to
$sP/z\equiv1\pmod m$. Its absolute value is less than $Q$.
Every listed number of absolute value less than $Q$ has
$\ell$-part at most $N$, so $N\mid z$. In the list for the
$\eta_i d_i$ the only term prime to $\ell$ allowed by the lower
bounds and the exclusion of prime powers is $B/4$. All others
are multiples of $q$. If $e$ is the number of occurrences of $B/4$,
then \eqref{tor:resdeg} gives $q\mid 4+e$. For $q=7$ this gives
$e=3$ and $0<sz=1+3B/4<B$, which is impossible.
It follows that $q=5$ and $e=1$.
The remaining two signed terms have sum congruent to $-145\equiv5\pmod{25}$.
The only available terms nonzero modulo $25$ are $40,-90,-480$,
so the pairs are $40,40$ and $-90,-480$. Neither gives $z>B$.
Therefore $z=B$ also for odd $q$, contradicting parity in
\eqref{tor:resdeg} immediately.

Continue with even $q$. Then $s=1$, and $Z_j=B_j$ by degree
and the restrictions to $H$. We obtain
\begin{equation}\label{tor:S4final}
 \sum_{i=1}^3\eta_i C_i= V+\St-U,\qquad
 \sum_{i=1}^3\eta_i d_i=N(N-2).
\end{equation}
Suppose first $q\ge8$. The available signed terms are
\[
 v,\ -u,\ L,\ -NB/4,\ -Nv,\ Nu,\ -NL,\ QB/4 .
\]
The first two have $2$-part $q/2$ and the rest are multiples
of $N/4$. If either of the first two occurs, exactly two such
terms occur by parity after division by $q/2$. They cannot agree,
since twice either one has $2$-part $q<N/4$. But
$v-u=-2N$ would require the third term to be $Q$.

All terms other than $L$ and $-NB/4$ on the remaining list are
multiples of $4N$. The right side of \eqref{tor:S4final} has $2$-part
$2N$. As $L$ and $-NB/4$ have $2$-parts $N/2$ and $N/4$ respectively,
the latter must occur zero or twice. With zero copies, zero to
three copies of $L$ cannot produce the required $2$-part. With two
copies, a third term $L$ is necessary, but $L-NB/2$ is negative.

Finally let $q=4$. Here $m=17$ and the signed terms are
\[
 18,\ -50,\ 120,\ -288,\ 800,\ -900,\ -1920,\ 14400 .
\]
The only unordered triple summing to $224$ is $-288,-288,800$.
At the first involution class in the ordinary table of
$\operatorname{Sp}_4(4)$ in \cite{Atlas}, the class size is $255$
and the values of $V,\St,U$ are $-6,0,10$. Fix $g$ in this class.
All three $d_i$ are
multiples of $32$, so \eqref{pre:ost} and modular divisibility imply
that each $255C_i(g)$ is divisible by $32$ in the algebraic
integers. Yet \eqref{tor:S4final} gives a signed sum of these values
equal to $-16\cdot255$. This is impossible.

This excludes simplicity of $\Z$ for the last row as well.

% 41small
\section{Five groups of Lie type}\label{loc:small}
We now apply the local results to individual character tables.
Throughout the calculations from here through the Lyons group we
assume, for a contradiction, that $\Z$ is simple. Each contradiction
proves the corresponding assertion by Proposition~\ref{pre:recognition}.
The ordinary character tables, including the power maps and class
names, are those of \cite{Atlas,CTblLib}. Our starting point will be the signed equations \eqref{loc:lt:cones}
or, when there is just one class of elements of order $p$,
the sums \eqref{loc:lt:sumt}. The main difficulty is to show
that the surviving lists of degrees cannot be realized by
ordinary characters with the prescribed values. The program
\checkfile{verify_local_tests.py} checks the arithmetic for all
five groups.

We use three consequences of simplicity repeatedly. First, each
nonunit degree has at least two distinct prime divisors
\cite[Corollary 7.2]{WGT}. Second, no two nonunit simples have
scalar monodromy, as observed after Proposition~\ref{pre:recognition}.
Finally, Lemma~\ref{pre:boundtheta} bounds the degree of every
simple of nontrivial twist from below by $\min_\ell D/m_\ell$, where $m_\ell$ is the least common multiple
of the centralizer orders at elements of order $\ell$ and the
minimum runs over prime divisors of $D$. Consequently a simple
$Y\ne\one$ of trivial twist satisfies $d_Y^2>\min_\ell D/m_\ell$.
Indeed the opposite inequality implies by balancing that $Y$
centralizes its dual, since the unit occurs in their product.

The Sylow subgroups of order $p$ used in the following table are
self-centralizing. We use $r$ for the normalizer index and $k$ for
the number of classes of elements of order $p$.
\[
\begin{array}{c|r|rrr}
G & D=|G| &p&r& k\\\hline
\operatorname{Sp}_6(2)&1451520&7&6&1\\
\PSU_4(3)&3265920&7&3&2\\
G_2(3)&4245696&13&6&2\\
\PSL_4(3)&6065280&13&3&4\\
\PSL_5(2)&9999360&31&5&6
\end{array}
\]

In the last four cases, the lower bound for $z$ in
Lemma~\ref{loc:lt:simplex} is read off as follows.

In each of these four groups there are $k$
irreducibles of degree $B$ with restriction $\rho_i$ on $H^\#$,
one for each $i$. Every other ordinary irreducible is constant there.
\[
\begin{array}{c|r|c|r}
 G & P &\text{least nontrivial ordinary degree}& B\\\hline
 \PSU_4(3)&2^7 3^6 5&21&640\\
 G_2(3)&2^6 3^6 7&14&448\\
 \PSL_4(3)&2^7 3^6 5&26&640\\
 \PSL_5(2)&2^{10}3^2 5\cdot7&30&315
\end{array}
\]
All $z,d_j$ are divisors of $P$ and have at least two distinct prime
factors. In using the displayed lower bounds we rely on adjunction,
since the labels in $\OO_p$ have no trivial constituent on forgetting.

\subsection{The unitary group}
For $\PSU_4(3)$ we have $k=2$, $r=3$. Thus $a=0$, and
$sz=1+x+y$ where $x,y$ are signed divisors of $P$ congruent to
one modulo seven. An odd such term has absolute value $5\cdot3^b$
and the lower bound $21$ leaves only $-405$. A term prime to three
has absolute value $5\cdot2^b$, leaving only $-160$.

If $z$ is even, one term is $-405$. The other cannot be $-160$
since $z\ge640$. Hence $sz$ is prime to three, forcing $z=640$,
$s=1$. But the required other term $1044$ does not divide $P$.
If $z$ is odd, the bound $z\ge640$ and $z\equiv3s\pmod7$
leave only $sz=-1215$. To have $x+y=-1216$, exactly one term
must be $-160$ by reduction modulo three. The other would be
$-1056$, again impossible.

\subsection{The exceptional group}
For $G_2(3)$ we have $k=2$, $r=6$, so $|\eta_j|\le2$.
The odd divisors with two prime factors have the form $7\cdot3^b$,
hence residue $7,8$ or $11$ modulo $13$. Thus each $\eta_jd_j$
is even. By \eqref{loc:lt:cones}, $z$ is odd and is therefore divisible by
three. At least one $d_j$ must be prime to three. Among
$7\cdot2^b$, $1\le b\le6$, the only possibilities modulo $13$
are $14$ and $28$ for $|\eta_j|\le2$.

The centralizers of elements of prime order $2,3,7,13$ have orders
$576$ at two, $5832,729,162$ at three, and $7,13$ at the last two
primes. Thus any nontrivial twist requires dimension at least
$728$ by Lemma~\ref{pre:boundtheta}. For a degree-$14$ label
$X\in\OO_{13}$ this makes the monodromy on $X\otimes X^*$ trivial,
which is impossible. In degree $28$ the ordinary character must
be twice the unique degree-$14$ irreducible, the next degree being
$64$. Then $X\otimes X^*$ has four constituents from $I(\one)$
counted with multiplicities, by adjunction. Only one is the unit.
Each of the other three has degree at least $728$ by the ordinary
class sizes, contradicting $28^2=784$.

\subsection{The two linear groups}
For $\PSL_4(3)$ we have $k=4$, $r=3$. The choice $a=-1$
would leave no constant rows and give $-3sz=1$. Thus $a=0$,
and there are two constant rows with $|\eta_j|=1$.
All odd divisors with two prime factors are $5\cdot3^b$, of
residue $5,2$ or $6$ modulo $13$. None is $\pm1$ or $\pm3$.
Consequently $z$ and both $d_j$ are even, contrary to \eqref{loc:lt:cones}.

For $\PSL_5(2)$ we have $k=6$, $r=5$. Again $a=-1$ leaves no
constant rows and is impossible, so $a=0$ and $\sum_j\eta_j^2=4$.
Odd divisors of $P$ have to divide $315$. The only one above or
equal to $30$ congruent to $\pm1$ modulo $31$ is $63$, which
cannot be a sum of ordinary nontrivial degrees since the first two
are $30,124$. Thus all terms $\eta_jd_j$ are even, giving $z$
odd. Since $z\ge315$, we have $z=315$, $s=1$.
A single $|\eta_j|=2$ would give $d_j=157$, which does not divide
$P$. For the case of four unit signs the signed divisors of $P$
of absolute value at least $30$, with at least two distinct prime
factors and congruent to one modulo $31$, after deleting $63$, are
\[
 -30,\quad 280,\quad -960,\quad 2016,\quad 8960,\quad 64512 .
\]
Since the sum is $314$, the term $-30$ is necessary modulo eight.
But $2\gcd(30,315)=30<31$, contradicting
\eqref{loc:lt:gcd}.

\subsection{The symplectic group}
Take $G=\operatorname{Sp}_6(2)$. The ordinary table is rational.
Write $[n]$ for an irreducible of degree $n$, adding subscripts to
distinguish equal degrees in ATLAS order. We use the notation
\[
 (d,a,h,u,b,c,t)=(\chi(1),\chi(2A),\chi(2B),\chi(3A),
                \chi(3B),\chi(3C),\chi(7A)).
\]
For $\chi=\chi_Y$ the number $t$ is $t_{7,Y}$.
We have $P=207360=2^9 3^4 5$. By \eqref{loc:lt:sumt},
on $\OO_7$ we have $\sum t^2=6$, $\sum td=-1$ and
$t\equiv d\pmod7$. Thus either all six terms have unit signs
or two have unit signs and one has absolute coefficient two.

\subsubsection{The odd degrees}
There must be an odd $d$ with $|t|=1$. Here $d\mid405$, $d$ has at least two distinct prime factors,
and $d\equiv\pm1\pmod7$. Hence $d$ is either $15$ or $405$.

We first rule out $15$. The centralizer orders in the group at
the elements of prime order are as follows. We display also the
consequent divisors for any label with twist order divisible by
$\ell$, by Lemma~\ref{pre:boundtheta}.
\[
\begin{array}{c|l|r}
 \ell& f_g\text{ at order }\ell&D/m_\ell\\\hline
 2&23040,4608,1536,384&63\\
 3&2160,648,108&224\\
 5&30&48384\\
 7&7&207360
\end{array}
\]
For a degree-$15$ label $X\in\OO_7$ one has $\chi_X=[15]$
since the first nontrivial degrees are $7,15,21$. By the ordinary
character table
\[
 [15]^2=1+[35_b]+[84]+[105_c].
\]
Thus $X\otimes X$ is multiplicity-free, the degree of each constituent
being a subsum of the displayed degrees. Only $84+105$ and
$35+84+105$ are nonzero subsums divisible by $63$ or $224$.
Hence at most one constituent has nontrivial twist. The braiding
is a scalar on each constituent with square equal to its twist
since $\theta_X=1$. Its categorical trace is $d_X\theta_X=15$.
A single nontrivial twist would give a single nonreal contribution
to this trace. All twists must therefore be trivial, forcing $X$
to centralize itself. This proves the exclusion.

\subsubsection{The signed sums}
We have proved that $-405$ occurs. For the other signed terms
$x=td$ with $|t|=1$, start with signed divisors of $P$ congruent
to one modulo seven. Delete prime powers, the unit, $15$ and
the degrees $6,20$ which are not sums of ordinary nontrivial
degrees. By \eqref{loc:lt:gcd} we can delete $|x|\le512$ with
$\gcd(x,405)\le3$. The resulting set $C$ consists of the following signed degrees.
\[
\begin{array}{rrrrrr}
36&-90&120&-160&162&-216\\
288&-405&540&-720&960&-1280\\
1296&-1728&2304&-3240&4320&-5760\\
7680&10368&-13824&-25920&34560&-207360 .
\end{array}
\]
A term with $|t|=2$ would have degree $|404-x|/2$ for an even
$x\in C$. None of these numbers divides $P$. Thus the five remaining
terms are in $C$ and sum to $404$. Here is the addition table,
with repetitions allowed. It may be obtained by grouping pairs in $C$
by their sum. For each triple $a_1\le a_2\le a_3$ take the pairs of
sum $404-a_1-a_2-a_3$ whose first term is at least $a_3$.
For display we order each answer by absolute value.
\[
\begin{array}{rrrrr}
36&120&120&-160&288\\
36&-160&-216&-216&960\\
36&-160&288&-720&960\\
36&-160&960&1296&-1728\\
-90&-90&-160&-216&960\\
120&120&-160&162&162\\
120&120&-160&-216&540\\
120&540&-1280&-1280&2304\\
-160&162&162&-720&960\\
-160&-216&540&-720&960\\
-160&540&960&2304&-3240
\end{array}
\]
Only one row avoids degree $160$.

We can exclude all ten rows containing $-160$ at once.
In any such row let $X,Y$ be the labels of degrees $405,160$
respectively. The first is unique in its degree in $\OO_7$ and is
therefore fixed by the Galois permutations. Thus $S_{X,Y}$ is rational.
By Lemma~\ref{loc:lt:block} the sum in the principal block at two,
including the unit, must vanish modulo $512$. Parity puts $X$ in
this block. The table then forces $Y$ into it as well. Indeed,
deleting $-160$ from the row and taking the sixteen subsums of the
other four terms, none is $404\bmod512$.

The degree of $Y$ has larger two-part, and both labels are principal
at seven. Lemma~\ref{loc:so:gcd} would therefore give
$14<2\gcd(405,160)=10$, a contradiction.

\subsubsection{The degree 540}
The last possibility, including the unit term, has signed degrees
\[
 1,\ -405,\ 120,\ 540,\ -1280,\ -1280,\ 2304 .
\]
The degree-$540$ label $Y$ must belong to the unit block at both
two and three. Indeed modulo eight the unit block must include
$-405$ by parity, then $540$. At three, omitting $540$ would
require $1+39i+36j+16k\equiv0\pmod{81}$ with $i,j\in\{0,1\}$
and $0\le k\le2$, which is impossible. This uses
Lemma~\ref{loc:lt:block} at both primes.

Use the earlier notation for $\chi=\chi_Y$, and write $m$ for the
multiplicity of $[7]$. The unit block forces the following
Verlinde values to be integers congruent to the respective class
sizes both modulo two and modulo three.
\[
\begin{array}{c|rrrrr}
 g &2A&2B&3A&3B&3C\\\hline
 D/f_g &63&315&672&2240&13440\\
 (D/f_g)\chi(g)/540 &7a/60&7h/12&56u/45&112b/27&224c/9
\end{array}
\]
Since $|a|<540$, this gives
\begin{equation}\label{loc:lt:mod}
 a=\pm180,\qquad 36\mid h,\qquad 135\mid u,\qquad
 b\equiv54\pmod{81},\qquad 27\mid c .
\end{equation}
Also $m\le10$. In fact unitarity in \eqref{pre:ost} gives
$\sum_Z n_{Z,[7]}^2=\sum_{[g]}|[7](g)|^2=154$.
By \eqref{loc:lt:matrix} the signed sum of the multiplicities on
$\OO_7$ is zero, since $[7](7A)=0$. The three negative terms
have total multiplicity at least $m$. Hence $4m^2/3\le154$.

For convenience we list the elementary inequalities used in the
last step. They hold for every ordinary character without a trivial
constituent, with $m$ denoting its multiplicity of $[7]$.
\begin{equation}\label{loc:lt:linear}
\begin{aligned}
 3u&\le d+5m, & 7b&\le d,\\
 d+3a+3u&\ge0, & d-3a+3u&\ge0,\\
 5d-9a+40b&\ge0, &
 13d+9a-54u+50b+270m&\ge0,\\
 21c&\le d+27t-7b, &
 d-81t-3u-b+21c&\ge0 .
\end{aligned}
\end{equation}
These are linear, and may be checked on the $29$ nontrivial
irreducibles in \cite{Atlas}. The two inequalities in the second
line are strict there except for $[15]$ in the first one.
The zero set of $5d-9a+40b$ on those rows is
$[7],[15],[27],[35_b],[120]$.
The last inequality is an equality just on
$[15],[21_a],[21_b],[105_a],[120]$.

Now $d=540$ and $t=1$. The second line gives $u>0$ for either
sign of $a$, since $36[15]$ has the wrong value at $7A$.
The upper bound $3u\le590$ implies $u=135$ by \eqref{loc:lt:mod}.
For $a=-180$ the long inequality in the third line excludes
$b\le-27$. For $a=180$ its companion gives $b\ge-27$.
Equality is impossible since on each of the five equality rows
$u-b\equiv t\pmod2$, whereas $135+27$ is even. Thus
$-27<b\le540/7$, so $b=54$. The final line now gives
$0\le c\le9$, whence $c=0$ and equality in the last inequality.

Only the five equality rows can occur in $\chi$. Since $t=1$,
there is either one $[120]$ or one $[15]$. Using $d=540$
and $u=135$ gives in addition exactly twenty constituents of
degree $21$, and one $[105_a]$ in the case of $[15]$.
If $j$ of the twenty have type $21_b$, the table gives
\[
 (a,h)=(220-20j,-68+8j)
 \quad\text{or}\quad (140-20j,-52+8j).
\]
The condition $a=\pm180$ with $0\le j\le20$ leaves
$h=-52,92,76$. None is divisible by $36$. This contradicts
\eqref{loc:lt:mod}, completing the symplectic case.

\section{Three Mathieu groups and two Janko groups}\label{loc:sp:sec}
Here $(p,k)$ indicates a self-centralizing Sylow subgroup of
order $p$ with $k$ classes of nonidentity elements. The degree
lists and the calculation for the character of degree $36$ in
$J_2$ are checked in \checkfile{verify_sporadic.py}.
\[
\begin{array}{c|r|l}
G&D&(p,k)\\\hline
M_{11}&7920 &(5,1), (11,2)\\
M_{12}&95040 &(11,2)\\
J_1&175560 &(7,1), (11,1), (19,3)\\
M_{22}&443520 &(11,2)\\
J_2&604800 &(7,1)
\end{array}
\]

\subsection{The two classes at eleven}
In each of the three Mathieu groups in the table we
have $p=11$, $k=2$, $r=5$. In each ordinary character table there
are two conjugate irreducibles whose columns $b(c)$ are $e_1,e_2$.
The degrees of this pair are $16$ in $M_{11}$ and $M_{12}$
and $280$ in $M_{22}$. All other ordinary rows are constant.

By Corollary~\ref{loc:fi:eleven} the shift in
Lemma~\ref{loc:lt:simplex} is zero and there are four constant
labels. Each special character contains one of the ordinary
conjugate pair. In the notation with $z$ positive we have
\begin{equation}\label{loc:sp:eleven}
 sz=1+\sum_{i=1}^4\eta_i d_i,\quad
 \eta_i=\pm1,\quad z\equiv5s,\quad d_i\equiv\eta_i\pmod{11}.
\end{equation}

\subsection{The group \texorpdfstring{$M_{11}$}{M11}}
The group has order $7920$, with
centralizer orders $48,18,5,11$ at elements of orders $2,3,5,11$,
respectively. The distinct nontrivial character degrees are
$10,11,16,44,45,55$ \cite{Atlas}. Apply Proposition~\ref{loc:lt:gram}
at $5$ and $11$, using $r=4$ and $5$ respectively. Use subscripts
to distinguish the two sets $\OO_p$ and restriction vectors $b_p$.
At either prime $\sum_{\OO_p} d_Y b_p(Y)=\vone$ by the regular
character relation.

At $5$ the sole column has squared length four. A single entry
$\pm2$ cannot give weighted sum one, so there are four entries
$-\eta_5$ with $\eta_5=\pm1$. At $11$ use \eqref{loc:sp:eleven} and
write $\eta_{11}$ for the constant signs.
Orthogonality between rows of $S$ indexed by classes of the two
orders gives
\[
 \sum_{Y\in\OO_5\cap\OO_{11}} b_5(Y)b_{11}(Y)^{\mathsf t}=-(1,1).
\]
Indeed the unit contributes $(1,1)$, induced rows at either prime
vanish at the other, and the two orbit-value matrices are invertible.
In the intersection $d_Y\mid144$. As prime powers and nonunit
invertibles are excluded, $6\mid d_Y$. The congruence to $\pm1$
modulo five leaves $6,24,36,144$. The first two are impossible as
sums of nontrivial character degrees, and $36\equiv3\pmod{11}$
is excluded. Degree $144$ requires $\eta_5=-1$, $\eta_{11}=1$.
Thus there is exactly one such label.

All other residual degrees at $11$ are divisible by five, by
Proposition~\ref{loc:lt:gram}. Among divisors of $720$ divisible by five,
the congruences and the exclusion of prime powers give $s=1$,
$z=60$ or $720$ and the other three signed constant degrees in
$\{-10,45,-120\}$. Therefore $z\le145+3\cdot45$, forcing $z=60$.
Three signed terms summing to $-85$ require one of each.
The two residual degrees $10,144$ contradict \eqref{loc:lt:gcd}
since their gcd is two.

\subsection{The group \texorpdfstring{$M_{12}$}{M12}}
Here $P=8640=2^6 3^3 5$. The two smallest nontrivial ordinary
degrees are $11,16$. In particular no label in $\OO_{11}$ has
degree $12$. The possibilities for \eqref{loc:sp:eleven} can be read
off from the signed divisors of $P$. After dropping prime powers,
the unit and the small impossible degrees just noted, they are
contained in the following lists.
\[
\begin{array}{l|l}
 sz &60,-72,-160,192,-270,720,-864,8640\\
 x_i=\eta_i d_i&
 45,-54,-120,144,320,540,-1440,1728
\end{array}
\]
Since $z$ is even, at least one $x_i$ equals $45$. Three copies
would require $sz-136$ in the second line, which never occurs.
With one copy the other three terms sum to $sz-46$.
For each $sz$ subtract two entries from the second line, allowing
repetition but omitting $45$, and test whether the remainder
after subtracting $46$ is also on the list. The only solution
up to order is $sz=192$ with $-54,-120,320$. This contradicts
\eqref{loc:lt:gcd} since $\gcd(54,320)=2$.

\subsection{The group \texorpdfstring{$M_{22}$}{M22}}
For $M_{22}$, the smallest ordinary nontrivial degrees are $21,45$.
The centralizer orders for elements of prime orders $2,3,5,7,11$
are $384,36,5,7,11$, respectively. Thus a simple of nontrivial twist has
dimension at least $1155$ by Lemma~\ref{pre:boundtheta}. A simple
of degree $21$ would have trivial twist, as would every constituent
of its product with its dual. This contradicts simplicity by balancing.

Here $P=40320=2^7 3^2 5\cdot7$. All possible $z$ in \eqref{loc:sp:eleven}
are even. Indeed $z\ge280$, and the only odd divisor at least
$280$ is $315$, which is not $\pm5$ modulo $11$.
Hence $\sum_i\eta_i d_i$ is odd. Among odd divisors of $315$
congruent to $\pm1$ modulo $11$, only $1,21,45$ occur.
Thus there must be an odd number of labels of degree $45$.
Each forgets to one of the two ordinary characters of that degree,
since $45$ is not a multiple of $21$. Those two characters are
exchanged by Galois at seven. By Lemma~\ref{pre:modlem} the two fibers
have equal cardinality, a contradiction.

\subsection{The first Janko group}
Use \eqref{loc:lt:cross} for the pairs $7,19$ and $11,19$ in $J_1$.
For $p=7,11$ put $a=t_{p,Y}$ and $w=-t_{19,Y}$ in the
corresponding intersection. The nontrivial degrees start at
$56,76,77,120$. By \eqref{loc:lt:sumt} we have
\[
 d=d_Y\mid 9240/p,\quad
 a\equiv d\pmod p,\quad w\equiv-3d\pmod{19},
 \qquad a^2\le p-1,\quad w^2\le48 .
\]
The table gives all divisors at least $56$ passing these two
residue tests.
\[
\begin{array}{c|r|rr|r}
p&d&a&w&aw\\\hline
7&120&1&1&1\\
 &132&-1&3&-3\\
 &264&-2&6&-12\\
 &330&1&-2&-2\\
 &660&2&-4&-8\\\hline
11&56&1&3&3\\
  &120&-1&1&-1\\
  &140&-3&-2&6\\
  &210&1&-3&-3\\
  &420&2&-6&-12
\end{array}
\]
In each part the sum of $aw$ with multiplicities is three.
Degree $140$ is impossible as a sum of ordinary nontrivial degrees.
Hence $\OO_{19}$ contains labels of degrees $120$ and $56$.
But $2\gcd(120,56)=16<19$,
contradicting \eqref{loc:lt:gcd}.

\subsection{The second Janko group}
Here $D=604800=2^7 3^3 5^2 7$. In this subsection a number in
square brackets denotes an ordinary irreducible character of that
degree, with a subscript if necessary. For a prime $\ell$ dividing
the twist order of $Y$, Lemma~\ref{pre:boundtheta} gives the following
divisibility conditions.
\[
\begin{array}{c|rrrr}
 \ell &2&3&5&7\\\hline
 m_\ell &1920&1080&300&7\\
 D/m_\ell\mid d_Y&315&560&2016&86400
\end{array}
\]
Indeed the centralizer orders at the involutions are $1920,240$,
those at order three are $1080,36$, and at order five they are
$300,300,50,50$. There is one class at seven.
We write $t_Y=\chi_Y(7A)$ and $\OO=\OO_7$.

\subsubsection{A tensor square}
\begin{lemma}\label{loc:sp:square}
No label in $\OO$ has degree $36$.
\end{lemma}
\begin{proof}
Suppose $X$ has that degree. The ordinary nontrivial degrees begin
at $14,21,36$, so $\chi_X=[36]$. The ordinary tensor square is
multiplicity-free. Here are its constituents and their values
on the class $3A$ with centralizer order $1080$. A pair in a
column denotes two distinct constituents of that degree.
\[
\begin{array}{c|rrrrrrrrrr}
 &1&14_{a,b}&21_{a,b}&36&63&70_{a,b}&90&160&224_{a,b}&288\\\hline
 3A&1&5&3&9&0&7&9&16&8&0
\end{array}
\]
This follows by taking the ordinary column products in \cite{Atlas}.
In particular $X\otimes X$ is multiplicity-free as well.

Any nontrivial twist among its constituents has either $2$-power
or $3$-power order, since $\operatorname{lcm}(315,560)=5040>1296$.
A constituent $Y$ with even twist order satisfies
\[
 \chi_Y(3A)+45\chi_Y(6A)+90\chi_Y(12A)=0 .
\]
Indeed the $2$-section of $3A$ consists of those three classes
with centralizer orders $1080,24,12$. Use Lemma~\ref{pre:sections}
and the power maps. The displayed value at $3A$ must be positive.
If it were zero, only $[63],[288]$ would be available, whose
nonempty subsums of degrees are not divisible by $315$.
It is therefore at least $45$. Since the whole square has value
$81$ at $3A$, there is at most one such constituent.

On each simple summand $Y$ the braiding $c_{X,X}$ is a scalar
$u_Y$ with $u_Y^2=\theta_Y$ by balancing. Its categorical trace
is $d_X\theta_X=36$ by the ribbon identity. A single term of
even twist order would contribute a nonreal $2$-power root times
$d_Y$. The other terms lie in a cyclotomic field of $3$-power
conductor. Those two fields intersect in $\mathbb Q$, so there is
no even twist order.

If any nontrivial twists remain, reality of the same trace requires
at least two. They must be exactly two of degree $560$ each.
Two unit complex numbers with nonzero and opposite imaginary parts
are conjugate or negatives of one another. The twists are therefore
$\zeta,\zeta^{-1}$ or $\zeta,\zeta$, for some nontrivial $3$-power
root $\zeta$. Put $M=\tr(c_{X,X}^2)$. This trace is divisible
by $36$ in the ring of algebraic integers, since $M/D$ is a
normalized modular entry for $X$ and $X$ or its dual.
By balancing,
\[
 36^2-M=560(1-\zeta)(1-\zeta^{-1})
       \quad\text{or}\quad 1120(1-\zeta).
\]
The left side is divisible by $36$. The right side has $3$-adic valuation at most one, with $v_3(3)=1$,
since $v_3(1-\zeta)\le1/2$. This excludes all nontrivial twists.
But then $X$ centralizes itself, a contradiction.
\end{proof}

\subsubsection{Small restrictions}
We record the additional ordinary data used below. The last two
columns are sums of values over the classes $5C,5D$ and $10C,10D$,
respectively, with centralizers of orders $50$ and $10$.
The rows shown include every nontrivial degree at most $225$.
\[
\begin{array}{r|rrrr|rr}
 c(1)&7A&2A&2B&3B&5C+5D&10C+10D\\\hline
 14&0&-2&2&-1&3&1\\
 21&0&5&-3&0&2&0\\
 36&1&4&0&0&2&-2\\
 63&0&15&-1&3&-4&0\\
 70&0&-10&-2&1&0&0\\
 90&-1&10&6&0&0&0\\
 126&0&14&6&0&2&-2\\
 160&-1&0&4&1&0&0\\
 175&0&15&-5&1&0&0\\
 189&0&-3&-3&0&3&-1\\
 224&0&0&-4&-1&-2&0\\
 225&1&-15&5&3&0&0
\end{array}
\]
Equal degrees give identical data in this table.
Recall that by \eqref{pre:ost},
\begin{equation}\label{loc:sp:classdiv}
 d_Y\mid (D/f_g)\chi_Y(g)
\end{equation}
in algebraic integers. For $25\mid d_Y$, the two class sums in
the last columns are thus divisible by $25,5$, respectively.

\begin{lemma}\label{loc:sp:jrestr}
For $Y\in\OO$, the following hold.
\begin{enumerate}
\item Degree $50$ is impossible.
\item If $d_Y=225$ then $\chi_Y=[225]$.
\item If $d_Y=90$ then $\chi_Y=[90]$.
\item If $d_Y=160$ then $\chi_Y(3B)$ is odd.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $t_Y^2\le6$ and $t_Y\equiv d_Y\pmod7$, the respective
values of $t_Y$ are $1,1,-1,-1$. Degree $50$ would require
$[36]+[14]$, whose sum at $5C,5D$ is five.

In degree $225$, suppose $[225]$ is absent. Of the characters
nonzero at $7A$ we must then have either a single $[36]$ or
$2[36]+[90]$. Indeed including $[160]$ would require at least
two copies of $[36]$. In the latter case $2[36]+[90]$ leaves
degree $63$. If $h$ is the number of degree-$14$ constituents,
the sum at $10C,10D$ is $-4+h$ with $0\le h\le4$. Divisibility
by five forces $h=4$, leaving degree seven.

With a single $[36]$ we have degree $189$ left. If $h,u,v$ are
the multiplicities in degrees $14,126,189$, the sum at $10C,10D$
is $-2+h-2u-v$. It must be divisible by five. In the case $v=1$
this fails. If $u=1$, then $0\le h\le4$ and again $h=4$ leaves
degree seven. For $u=v=0$ we have $h\in\{2,7,12\}$.
At $h=2$ the remaining $161$ requires two degrees $70$ and one $21$.
At $h=7$ the remaining $91$ requires one $70$ and one $21$.
At $h=12$ the remainder is $21$. The respective sums at $5C,5D$
are $10,25,40$. Only $h=7$ remains.
The values at $5C$ in degrees $14,21$ are
$(3\pm\sqrt5)/2,1\pm\sqrt5$, respectively.
Thus $\chi_Y(5C)=(25+j\sqrt5)/2$ with $j$ odd, $|j|\le9$.
It cannot be divisible by $25$ in $\ZZ[(1+\sqrt5)/2]$,
contradicting \eqref{loc:sp:classdiv}.

In degree $90$ the value $-1$ forces $[90]$ itself.
In degree $160$ we either have $[160]$, or $[90]$ plus
degree $70$ made up of $14,21,70$. The only partition of this
remainder giving even total value at $3B$ is $14+14+21+21$.
This would give $\chi_Y(2A)=16$, contrary to \eqref{loc:sp:classdiv}
since $D/f_{2A}=315$ is odd.
\end{proof}

\subsubsection{The signed degrees}
By \eqref{loc:lt:sumt}, $\sum t_Y^2=6$ and $\sum t_Yd_Y=-1$ on
$\OO$. Thus there are six terms with $|t_Y|=1$, or two such
terms and one with $|t_Y|=2$. For $|t_Y|=1$ write $x=t_Yd_Y$.
It is a signed divisor of $86400$ congruent to one modulo seven.
There is at least one odd such degree. Only $225$ occurs, since
the other possible nonunit odd degree, $15$, is impossible.
By \eqref{loc:lt:gcd} this excludes degree $384$, since
$\gcd(225,384)=3$.

The degrees $20,48$ cannot be sums of the ordinary nontrivial
degrees. Removing prime powers and applying Lemmas~\ref{loc:sp:square}
and~\ref{loc:sp:jrestr}, we obtain the following set $C$ containing every
possible $x$.
\[
\begin{array}{rrrrrrr}
-90&120&-160&-216&225&288&-300\\
400&540&-720&960&-1350&-1728&1800\\
-2400&3200&4320&-5760&-10800&14400&-86400
\end{array}
\]
A term with $|t_Y|=2$ would give
$225+x+2y=-1$, where $y=\operatorname{sgn}(t_Y)d_Y$.
The only even $x\in C$ with $|113+x/2|\mid86400$
is $-216$, giving the impossible degree five. Thus all six terms are in $C$.

Select the blocks at three where the Verlinde character on
$X_{2B}$ reduces to two. Every label of degree $225$ belongs
to this selection, since $2520\cdot5/225=56$. The unit is absent.
Every selected degree is divisible by nine since $v_3(2520)=2$,
and degree $90$ is absent since $2520\cdot6/90=168$.
By Lemma~\ref{loc:lt:block} the selected signed degrees sum to zero
modulo $27$. Along with our first $225$, at least one more
term $c$ must therefore belong to
\[
 \{225,288,-720,1800,-5760,14400\}.
\]

Here is the remaining addition, allowing repetitions. For each $c$
the four terms must sum to $-226-c$. To reproduce the table form
the pairs $a\le b$ in $C$ grouped by $a+b$. Match each pair with
the pairs of sum $-226-c-a-b$ whose first member is at least $b$.
\[
\begin{array}{r|r|l}
 c&-226-c&\text{remaining four terms, unordered}\\\hline
 225&-451&-160,-216,225,-300\\
 288&-514&\varnothing\\
 -720&494&-90,-160,-216,960\\
     &&-90,-216,400,400\\
     &&-90,-216,-2400,3200\\
 1800&-2026&-160,-216,-300,-1350\\
 -5760&5534&\varnothing\\
 14400&-14626&\varnothing
\end{array}
\]
For $c=-720$ the only possible nonzero contributions modulo $27$
to the selected sum are $225$ and possibly $-720$, both nine
modulo $27$. This is impossible.

For $c=225,1800$ use instead the blocks at two where the
Verlinde character on $X_{3B}$ has nonzero reduction.
Their degrees are divisible by $32$ since $D/f_{3B}=16800$.
The unit is absent, and the single label of degree $160$ is
present by Lemma~\ref{loc:sp:jrestr} since $16800/160=105$.
No other remaining term is divisible by $32$. The sum in
Lemma~\ref{loc:lt:block} is then $-160$, which is not divisible by
$128$. This completes the contradiction in $J_2$.

\section{The Mathieu group \texorpdfstring{$M_{23}$}{M23} and the Tits group}\label{loc:tr:sec}
We use Lemma~\ref{loc:lt:simplex} with two classes and $a\ge0$.
As before, $B$ denotes the least ordinary degree with nonconstant
restriction to $H^\#$. The calculations for this section and
Section~\ref{loc:hs:sec} are collected in \checkfile{verify_supplements.py}.
\[
\begin{array}{c|rr|r|r}
G & p&r&P&B\\\hline
M_{23} &11&5&927360&896\\
M_{23} &23&11&443520&770\\
{}^2F_4(2)'&13&6&1382400&2048
\end{array}
\]
Here $B$ is the degree of two ordinary irreducibles whose
restrictions away from the identity on a Sylow $p$-subgroup
are the two orbit sums $\rho_1,\rho_2$, or their negatives for the Tits group. Every other row is constant on the two classes.

\subsection{A test for the full prime part of a degree}
To handle $M_{23}$ we will also use the local action at five.
The argument there is a special case of the following observation.
\begin{proposition}\label{loc:tr:fifteen}
In the notation of Theorem~\ref{loc:pr:main}, assume $r\ge3$
and $m\not\equiv1\pmod p$. If $d_Y$ contains the full $\ell$-part
of $D$ for every prime $\ell\mid m$, then $p\mid d_Y$.
\end{proposition}
\begin{proof}
For $x\in H^\#$ we have $D/d_{X_x}=pm$. Each local group away
from $p$ thus fixes at least one of $\e_Y,\e_{X_x}$ by
Lemma~\ref{pre:modlem}. Commuting these actions past one another gives
\[
 p(S_p)_{X_x,Y}=pS_{X_x,Y}=\chi_Y(x)/m.
\]
If $p\nmid d_Y$ the right hand side reduces to $d_Y/m\ne0$ at
a place above $p$. Hence $Y$ belongs to the principal block,
as $X_x$ does. But \eqref{loc:pr:wc} gives $d_Y$ for this reduction
since $w_{X_x}=1$, a contradiction.
\end{proof}

\subsection{The group \texorpdfstring{$M_{23}$}{M23}}
For $M_{23}$ the centralizer orders at the primes
$2,3,5,7,11,23$ are $2688,180,15,14,11,23$ respectively.
Thus $d_Y^2>3795$ on either $\OO_{11}$ or $\OO_{23}$.
At $p=5$ we have $r=4$, $m=3$, so Proposition~\ref{loc:tr:fifteen} gives $9\mid d_Y\Rightarrow 5\mid d_Y$.

At eleven we again have \eqref{loc:sp:eleven}. At twenty-three
we have $a=0$ or $1$, so the possibilities for $t_{23,Y}$ are
\[
 \pm1,\ \pm2,\ \pm3,\ \pm4,\ \pm6,
\]
with odd values confined to the two special labels.

\subsubsection{The intersection}
By the cross identity in \eqref{loc:lt:cross},
\begin{equation}\label{loc:tr:cross}
 \sum_{\OO_{11}\cap\OO_{23}} t_{11,Y}t_{23,Y}=-4 .
\end{equation}
The intersection consists exactly of those labels in $\OO_{11}$
whose degree is prime to $23$. For such labels the degree
divides $40320$. For a constant row write $x=\eta_i d_i$.
The list of signed divisors with at least two prime factors,
absolute value at least $62$ and residue one modulo eleven is
\[
 -120,\ 144,\ 210,\ -252,\ 320,\ -384,\ -560,\ 672,\
 -1440,\ 2520,\ -6720,\ 8064 .
\]
Applying the possible residues of $2|x|\equiv t_{23,Y}$ leaves
$210,-252,320,2520$. For a special row the analogous list for
$sz$ with absolute value at least $896$ and residue five modulo
eleven is $896,-1260,-1920,3360,-4032,40320$.
After applying the same test at $23$ the contributions are
\[
\begin{array}{r|rr|r}
 sz&t_{11,Y}&t_{23,Y}&
 \text{contribution of the pair to \eqref{loc:tr:cross}}\\\hline
 896&-1&-2&4\\
 -1920&1&-1&-2\\
 3360&-1&4&-8\\
 40320&-1&2&-4
\end{array}
\]

Of the four surviving constant terms, $-252$ contradicts
Proposition~\ref{loc:tr:fifteen}. The ordinary nontrivial degrees at most
$320$ are $22,45,230,231,253$. Degree $210$ is not a sum of these.
In degree $320$ the only partitions are $230+45+45$,
$231+45+22+22$ and $253+45+22$. The values at the involution in degrees
$22,45,230,231,253$ are $6,-3,22,7,13$, respectively, independently
of the choice of character. All three partitions give value $16$.
This is impossible since $320\nmid3795\cdot16$.

A term $2520$ has $t_{11,Y}=2$ and $t_{23,Y}=3$.
It must appear twice since the two special labels at $23$ have
the same degree. Their total contribution to \eqref{loc:tr:cross} would
be $12$, which cannot be offset by any row of the displayed table.
Thus the only contribution to \eqref{loc:tr:cross} must be the special
pair at eleven, with $sz=40320$.

\subsubsection{The four remaining terms}
Every constant term at eleven is now a multiple of $23$.
Dividing their sum $40319$ by $23$ gives $1753$. Each quotient is
a signed divisor of $40320$ congruent to one modulo eleven.
We discard the quotient one, and by Proposition~\ref{loc:tr:fifteen}
discard all multiples of nine prime to five. This leaves
\[
 -10,\ 12,\ -21,\ -32,\ 45,\ 56,\ -120,\ 210,\
 320,\ -384,\ -560,\ 672,\ -1440,\ 2520,\ -6720 .
\]
One term is $-21$ or $45$ by parity. The other three sum to
$1774$ or $1708$. Without $2520$ their sum is either $2016$
or at most $2\cdot672+320=1664$. Removing one $2520$ leaves
a required pair sum $-746$ or $-812$, neither of which occurs.
This proves the contradiction.

\subsection{The Tits group}
For $ {}^2F_4(2)'$ use $p=13$, $P=2^{11}3^3 5^2$.
Here $z\ge2048$, so $z$ is even since the odd part of $P$
is $675$. As $\sum\eta_i^2\le5$, the constant coefficients
have absolute value one or two. The following lists come from
the signed divisors of $P$ of absolute value at least $26$ with
at least two distinct prime factors.
\[
\begin{array}{c|l}
 x\equiv1\pmod{13},\quad 16\nmid x
       &40,\ -90,\ 300,\ -675,\ 1080\\
 x\equiv2\pmod{13},\quad 2\nmid x&\varnothing\\
 x\equiv6\pmod{13},\quad |x|\ge2048,\quad 32\nmid x&\varnothing
\end{array}
\]
The ordinary nontrivial degrees begin with $26,27,78,300$.
In particular $40$ and $90$ cannot occur as sums of degrees.
For $a=1$ there would be only one constant row with unit
coefficient. It would have to give the odd term $-675$, which
is too small for $3sz=1-675$. Thus $a=0$ and $32\mid z$ by
the last row of the table.

Modulo four every constant term vanishes except $-675$, which
is one modulo four. Hence $-675$ occurs three times. This leaves
two terms $x,y$ with unit coefficients, satisfying
\[
 sz=x+y-2024,\qquad x+y\equiv8\pmod{16}.
\]
By the first row either $x=y=300$, too small, or one is $1080$.
In the latter case $sz=y-944$, forcing $y\equiv16\pmod{32}$.
The signed divisors of the prescribed residue modulo $13$ with
this exact two-part are $144,-3600$. Neither gives an admissible
$sz$.

\section{The Higman--Sims and third Janko groups}\label{loc:hs:sec}
Here are the self-centralizing primes and ordinary restrictions
used in the next two cases and in \checkfile{verify_supplements.py}.
\[
\begin{array}{c|r|rrr|r}
G & D & p&r&k& B\\\hline
 HS  &44352000&7&6&1&--\\
     &&11&5&2&896\\
 J_3 &50232960&17&8&2&1215\\
     &&19&9&2&85
\end{array}
\]
For $k=2$ there are two ordinary irreducibles of degree $B$ whose
values on the nonidentity elements of a fixed Sylow subgroup are
the two orbit sums $\rho_1,\rho_2$ of nontrivial linear characters
under the normalizer. All other irreducibles are constant there.

\subsection{Block sums}
In the case $a=0$, write $Y_i$ for the special labels and $W_j$
for the constant labels. For $i=1,2$ form
\begin{equation}\label{loc:hs:ui}
 u_i=-\e_{\one}+s\e_{Y_i}-\sum_j\eta_j\e_{W_j}.
\end{equation}

This is the negative of the signed column $V_i$ of
Proposition~\ref{loc:fi:signed}. It is fixed by the local group at
every prime $\ell\ne p$. Moreover \eqref{loc:lt:matrix} gives, for every nontrivial ordinary irreducible $c$,
\begin{equation}\label{loc:hs:weighted}
 s n_{Y_i,c}-\sum_j\eta_j n_{W_j,c}=b_i(c),
\end{equation}
where $n_{Y,c}$ is the multiplicity in $\chi_Y$ and $b_i(c)$
is the coefficient of $\rho_i$ in the restriction of $c$.

By Lemma~\ref{pre:modlem}, any projection onto a union of blocks
at $\ell$ preserves the fixed-vector property. For example, we can
select a residue of the Verlinde character on any $X_g$ at a fixed
place above $\ell$. For the resulting vector $v$, all entries of
$Sv=S_{\ell'}v$ are integral at $\ell$. We can also remove any
coordinates with $\ell\nmid D/d_Y$ before applying this test.

\subsection{The Higman--Sims group}
\subsubsection{The signed divisors at eleven}
Here $P=4032000=2^9 3^2 5^3 7$. At eleven, \eqref{loc:sp:eleven} applies, so $a=0$ and
$\eta_j=\pm1$ for $1\le j\le4$. The possible $z$ are even, since no odd
divisor of $P$ at least $896$ is congruent to $\pm5$ modulo
eleven.

In the ordinary table the only constant positive nontrivial
rows at eleven have degrees $1750,2520$, with value one.
Those of value minus one have degrees $175,3200$. The two rows
of degree $896$ have sum of values $-1$ on each of the two
classes. Thus the signed terms $x=\eta_jd_j$ satisfy $x\ge1750$
or $x\le-175$. Likewise $s=-1$ requires $z\ge896+1750$,
since $-\rho_i=\rho_{3-i}+1$ there.

For each of $n=|x|,z$ prime to seven, the same label belongs
to $\OO_7$, so $t=t_{7,Y}$ is the representative of $n$ modulo
seven in $\{\pm1,\pm2\}$ by \eqref{loc:lt:sumt}. For $t<0$ we need
$n\ge825|t|$, since the only ordinary rows with negative
value at seven have value $-1$ and degrees $825,1056,2750$.

Take signed divisors satisfying these conditions and \eqref{loc:lt:cones},
excluding the unit and prime powers. The two lists of $x$ and $sz$
are given here.
\[
\begin{array}{c|rrrrrrr}
 x&-175&-252&-450&-560&-1000&1750&-1792\\
 &-2100&2520&-3200&4500&-4608&5600&-6720\\
 &-7875&8064&-12000&14400&17920&21000&-25200\\
 &-38400&-56000&67200&-80640&252000&-672000&806400\\\hline
 sz&896&1050&2304&-2800&3360&-4032&6000\\
 &-8960&-10500&10752&12600&-16000&19200&28000\\
 &-33600&40320&72000&89600&-126000&336000&-403200\\
 &4032000&&&&&&
\end{array}
\]
Here are all sums $sz=1+\sum x$ with repetitions allowed.
To reproduce the addition, take a term $-175$ or $-7875$ by
parity, then a second term. Subtract both and one from each
$sz$, and test membership in the pair-sum list of the $x$'s.
The final column displays a pair of degrees in that row whose
product is at most $P$ and whose greatest common divisor is at most
five, whenever one exists.
\[
\begin{array}{r|rrrr|l}
 sz&\multicolumn{4}{c|}{x}&\text{pair}\\\hline
 896&-175&-450&-1000&2520&450,896\\
 -4032&-175&-1000&1750&-4608&175,4608\\
 2304&-175&1750&-1792&2520&175,2304\\
 896&-175&1750&2520&-3200&--\\
 896&1750&2520&4500&-7875&4500,896
\end{array}
\]
Such a pair contradicts \eqref{loc:lt:gcd}. Thus the fourth
row is forced.

\subsubsection{Three entries of the modular matrix}
Name the four constant labels $X,U,V,Z$ in the order
$175,1750,2520,3200$, using unsigned degrees. Each of them and
each $Y_i$ forgets to an irreducible of the same degree.
This is immediate for $X,U,Y_i$ by the minimum degrees required
for the given restriction. In \eqref{loc:hs:weighted} take first the
ordinary degree-$3200$ character. Its coefficient $b_i$ is one,
so it must occur in $\chi_Z$. Taking next the degree-$2520$
character forces it into $\chi_V$.

Fix $Y=Y_i$, and apply the block test to
$u_i=-\e_{\one}+\e_Y+\e_X-\e_U-\e_V+\e_Z$.
The ordinary values give the following Verlinde values.
\[
\begin{array}{c|rrr}
 &X_{2A}&X_{2B}&X_{5A}\\\hline
 \one &5775&15400&88704\\
 X &495&968&0\\
 Y &0&275&-396\\
 U &-33&88&0\\
 V &55&0&-176\\
 Z &0&-77&0
\end{array}
\]
Selecting even entries in the first column gives
$\e_Y+\e_Z$ fixed by $S_2$. Selecting residue two modulo three in
the second gives $\e_X+\e_Y$ fixed by $S_3$. In the last column
select the entries divisible by five. As $125\mid d_U$, the label
$U$ can be removed, so $\e_X+\e_Z$ is fixed by $S_5$.

The pairwise least common multiples of the three dimensions
$d_X,d_Y,d_Z$ all equal $L=22400$.
Write
\[
 x=DS_{XY}/L,\qquad y=DS_{XZ}/L,\qquad w=DS_{YZ}/L .
\]
They are algebraic integers by modular divisibility for entries
of $S$, and rational since $X,Z$ are Galois fixed. In fact each
is unique in its degree among the labels of $\OO_{11}$.
By Lemma~\ref{loc:so:gcd}, for two
labels $A,B$ here the integer $DS_{AB}/L$ is congruent modulo
eleven to $\gcd(d_A,d_B)$. Its absolute value is strictly smaller
than that gcd since scalar monodromy is impossible. Hence
\[
 x\equiv7,\qquad y\equiv25,\qquad w\equiv128\pmod{11},
 \qquad |x|<7,\quad |y|<25,\quad |w|<128.
\]
Since $D/L=1980=4\cdot9\cdot5\cdot11$, the three fixed vectors
above give
\[
 4\mid x+y,\qquad 9\mid y+w,\qquad 5\mid x+w.
\]
Indeed, apply $S$ and read the entries at $X,Z,Y$, respectively.
We get $x=-4$ and then $y=-8$. The remaining conditions are
$w\equiv-1\pmod{45}$ and $w\equiv7\pmod{11}$, or
$w\equiv-136\pmod{495}$. This contradicts $|w|<128$.

\subsection{The third Janko group}
Here $D=2^7 3^5 5\cdot17\cdot19$.
At primes $2,3,5,17,19$ the least common multiples of centralizer
orders of elements of those orders are $1920,9720,30,17,19$.
The ordinary nontrivial degrees start at $85,323,324$.

\subsubsection{A small degree}
No label $A$ in $\OO_{19}$ has degree $85$. Indeed in
$A\otimes A$ the only possible nontrivial twists have three-power
order, and their corresponding degrees are divisible by
$D/9720=5168$ by Lemma~\ref{pre:boundtheta}. Since $85^2=7225$,
there could be only one such constituent, with multiplicity one.
On its multiplicity space the braiding $c_{A,A}$ is a scalar
whose square is the nontrivial twist. It would give a nonreal
contribution to the trace. On every other multiplicity space
the braiding squares to the identity and has real trace.
This contradicts the ribbon identity
$\operatorname{Tr}(c_{A,A})=85\theta_A=85$. Without any nontrivial
twist, $A$ would centralize itself, also impossible.

\subsubsection{The intersection}
At either prime we have $a=0$ or $1$ and $|\eta_j|\le2$.
Each $t_{p,Y}$ in the intersection is one of
$\pm1,\pm2,\pm3,\pm4$. Odd values characterize the special pair.
A label cannot be special at both primes. In fact Galois at one
prime exchanges its two special labels, but can be chosen to
fix the restriction at the other, where the two labels also
have distinct restrictions.

A degree in the intersection divides $155520=2^7 3^5 5$ and
is larger than $85$. For completeness, the divisors with at least
two distinct prime factors for which $2d$ has a representative
of absolute value at most four at both primes are
\[
\begin{array}{rrrrrr}
135&144&160&162&180&324\\
486&648&960&1215&1920&2430\\
2592&2880&3240&17280&51840&
\end{array}
\]
Deleting $135$, impossible as a sum of ordinary nontrivial degrees,
and the cases with both representatives odd leaves the following
table. The final column gives the contribution per label to
the sum in \eqref{loc:lt:cross}, divided by four.
\[
\begin{array}{r|rr|r}
 d&t_{17,Y}&t_{19,Y}& t_{17,Y}t_{19,Y}/4\\\hline
 324&2&2&1\\
 648&4&4&4\\
 1215&-1&-2&1/2\\
 1920&-2&2&-1\\
 2430&-2&-4&2
\end{array}
\]
The required sum of the last column is $-1$, so at least one
label of degree $1920$ occurs. Such a label has constant value
$-1$ at seventeen. The only ordinary irreducibles with that value
are the three of degree $1920$, and the only nonconstant pair
at seventeen has degree $1215$, too large for both to occur.
All other ordinary rows there are zero or one. Therefore such a
label forgets to one ordinary character of degree $1920$.
The three characters are permuted transitively by the cyclotomic
Galois action at nine, as seen in the order-nine columns.
Thus the number $m$ of degree-$1920$ labels is a multiple of three.

Each of the other entries of the last column is at most the cost
$\eta_j^2$ in \eqref{loc:lt:cones} at nineteen. Consequently
$2m-1\le8-2a(a+1)$ at nineteen. We get $m=3$ and $a=0$ there.
The remaining positive contributions must sum to two, excluding
$648$. A degree $1215$ must occur twice if at all since it is
special at seventeen. The remaining intersection is therefore
one of the three multisets displayed below.

\subsubsection{The signed sum at nineteen}
All labels in $\OO_{19}$ outside the intersection have dimension
divisible by seventeen. In particular the special pair at nineteen
has that property. Every unit-sign constant term outside the
intersection is even. Indeed the signed odd divisors of $D/19$
of absolute value over $85$ having two or more distinct prime
factors, congruent to one modulo nineteen, are $153$ and $-1215$.
The first is impossible by the ordinary degree list and the second
is prime to seventeen. The intersection itself contributes an even
sum, so $z$ is odd. Among odd divisors of $D/19$ that are divisible
by seventeen, exceed $85$ and are congruent to $\pm9$ modulo
nineteen, only $1377$ occurs. Hence $sz=1377$.

Remove the intersection, including the three terms $1920$, from
the constant terms of \eqref{loc:lt:cones} at nineteen. The remaining
sum of the remaining squared coefficients is at most three, so all remaining
terms have unit signs. Divide their signed degrees by seventeen.
Here are their required counts and sums.
\[
\begin{array}{l|r|r}
 \text{intersection besides the three }1920\text{'s}
      &\text{count}&\text{sum}\\\hline
 324,1215,1215&2&-134\\
 324,324&3&-296\\
 2430&1&28
\end{array}
\]
For example the last sum is $(1377-1-3\cdot1920+2\cdot2430)/17$.
Each quotient is in
\[
 \{-10,-48,-162,180,864,-960,-3240,-15552,17280\},
\]
by the divisor and residue conditions. Each required sum is
four modulo six, so exactly two terms $-10$ would be required.
This excludes the first and third rows. In the second the last
quotient would be $-276$, a contradiction.

\section{The McLaughlin group}\label{loc:mcl:sec}
Here the signed columns work particularly well at a prime where
the Sylow subgroup is not self-centralizing. We take $p=7$ and
$D=898128000$. There are two classes of elements of order seven,
each with centralizer order fourteen. Thus $m=2$, $k=2$, $r=3$,
and the signed divisor of $m$ in \S\ref{loc:fi:cols} is $a=1$.
Write
\[
 P=D/14=2^6 3^6 5^3\cdot11 .
\]
The norm in \eqref{loc:fi:num} gives $b=0$ and two constant labels
of coefficient magnitude one. Write $u,v$ for their signed degrees
and $z$ for that of the special pair. Then
\[
 z=1+u+v,\qquad u,v\equiv1\bmod 7,\qquad z\equiv3\bmod 7,
 \qquad |u|,|v|,|z|\mid P .
\]
All four labels are noncanonical by Theorem~\ref{loc:pr:abel}.
Their degrees are at least $231$. Indeed the first two nontrivial
ordinary degrees are $22$ and $231$, and the unique character of
degree $22$ takes values $1,-1$ on elements of orders seven and
fourteen respectively. Its average in \eqref{loc:fi:avg} is zero,
whereas each row of \eqref{loc:fi:shape} is nonzero and $R$ is invertible.

Take the signed divisors of $P$ of absolute value at least $231$
with at least two distinct prime factors. There are $108$ choices
of residue one and $110$ of residue three. For each unordered pair
$u,v$ from the first set, allowing repetition, test whether $1+u+v$
belongs to the second set. The eight solutions, reproduced by
\checkfile{verify_m24_mcl.py}, are displayed below with the two
constant labels ordered for the next calculation.
\[
\begin{array}{rrr|rr}
u&v&z&g=\gcd(u,z)&L\\\hline
-405&-300&-704&1&7\\
-1000&1296&297&1&7\\
-1000&1485&486&2&7\\
-1000&3375&2376&8&42\\
-1056&2430&1375&11&42\\
-1728&-2673&-4400&16&35\\
-7776&3375&-4400&16&42\\
-3520&-4500&-8019&11&35
\end{array}
\]

Let $U$ be the constant label of degree $|u|$ and $Z$ either
special label. Since $|u|\ne |v|$, $U$ is fixed by every Galois
permutation. Thus $S_{U,Z}$ is rational. We claim that both
$U$ and $Z$ are principal at every prime dividing the last column,
independently of the place. This holds at seven by construction.
For $\ell=2,3,5$ dividing $L$, the signed column corresponding to
$Z$ gives by \eqref{loc:fi:sub}
\[
 1+i u+j v-h z\equiv0\pmod{P_\ell},\qquad i,j,h\in\{0,1\},
\]
with the indicators of principal membership for the two constant
labels and $Z$, respectively. Testing the eight subsums in the
indicated rows, with $P_\ell=64,729,125$ respectively, always gives
$i=h=1$. Now Lemma~\ref{loc:so:gcd} requires $L<2g$, which fails
in every row.

\section{The Held group}\label{loc:he:sec}
\subsection{The signed equation}

Write $D=|G|=4030387200$ and
$P=D/17=2^{10}3^35^27^3$. A Sylow subgroup $H$ of order seventeen is self-centralizing, with normalizer
index eight over $H$. Let $\rho_1,\rho_2$ be the two orbit sums
of nontrivial linear characters. On $H^\#=H\setminus\{1\}$ they
sum to $-1$.

Besides the trivial character the only nonzero restrictions to
$H^\#$ are as follows. Each entry in the left column gives a degree.
\[
\begin{array}{r|c}
1029,\ 1029&-\rho_1,\ -\rho_2\\
1920,\ 6272,\ 21504,\ 21504&-1\\
13720,\ 14400,\ 22050&1
\end{array}
\]
Use the residual labels $\OO_{17}$ of Proposition~\ref{loc:lt:gram},
namely the labels of degree prime to seventeen and twist one outside
the induction of the unit. Their degrees divide $P$ and their
characters contain no trivial constituent. Apply Lemma~\ref{loc:lt:simplex}.

There are two special labels with common degree $z$, whose values on
$H^\#$ are $s(\rho_i-a)$ for $i=1,2$, where $s=\pm1$, $a\ge0$ an
integer. All other residual labels have constant values
$\eta_j\in\ZZ\setminus\{0\}$ and degrees $d_j$. For $w=sz$,
\begin{align}
 \sum_j\eta_j^2&=7-2a-2a^2,&
 (1+2a)w&=1+\sum_j\eta_jd_j,\label{loc:he:eq}\\
 d_j&\equiv\eta_j\pmod{17},&
 w&\equiv8(1+2a)\pmod{17}.\nonumber
\end{align}
Thus $a=0$ or $1$. For a unit sign $\eta_j$ put $x=\eta_jd_j$.
If $x>0$ then $x\ge2058$ since a pair of degree-$1029$ rows
has the least degree among characters of constant value one without a trivial constituent.
If $x<0$ then $x\le-1920$.
For $s=-1$ one must use a degree-$1029$ row and supply the constant
$a$. For $s=1$ use the opposite row and supply $-1-a$.
Consequently
\[
 w\le-1029-2058a\qquad\text{or}\qquad
 w\ge1029+1920(1+a).
\]

Let $U$ be the signed divisors of $P$ satisfying the bounds for $x$
and congruent to one modulo seventeen. Let $W_a$ be the signed
divisors satisfying the bounds and congruence for $w$. Direct
divisor arithmetic gives
\[
 |U|=46,\quad |W_1|=42,\quad |U+U|=987,\qquad
 (U+U)\cap\{3w-1-x:w\in W_1,\ x\in U\}=\varnothing .
\]
This excludes $a=1$, for which there must be three unit signs.

For $a=0$ at least one term $w$ or $\eta_j d_j$ in \eqref{loc:he:eq} is odd.
Now $|\eta_j|\le2$, so an odd term among the latter requires a unit
sign. The odd elements of $U$ and $W_0$ respectively are
\[
 \{-4725,-15435\},\qquad \{-1029,-11025\}.
\]
\subsection{Ordinary character tests}

For each class $g$ put $f_g=|C_G(g)|$. The normalized modular
matrix has entry $S_{X_g,Y}=\chi_Y(g)/f_g$ in the row corresponding
to $g$ in the induction of the unit. Hence for a rational value
on a class and a label of degree $n$,
\begin{equation}\label{loc:he:div}
 \frac{n}{\gcd(n,D/f_g)}\mid \chi_Y(g)
\end{equation}
by the Verlinde formula. At the two special labels the characters
are conjugate. In fact their restrictions determine their permutation
under the Galois action by Lemma~\ref{pre:modlem}. Automorphisms trivial
on seventeenth roots fix each special label, so its character
is rational off $H^\#$ and its conjugates in $G$.
On such classes the two values coincide and
\begin{equation}\label{loc:he:bound}
 2\chi_Y(g)^2<f_g^2
\end{equation}
by the squared norm of the row and its nonzero unit entry.

We give the coefficient calculation for the three degrees
$4725,15435,11025$. Its inputs are the columns with GAP indices
$2,3,4,5,20,25$. All six are rational and their respective centralizer
orders are $161280$, $21504$, $7560$, $504$, $12$ and $15$.
For the two constant labels under consideration, take all possible
nontrivial ordinary constituents. Combine the two rows of degree
$1029$ into a single pair, since their multiplicities are equal.
For other Galois orbits record only total multiplicity, as their
entries agree in the specified columns and on $H^\#$.
For the special label of degree $11025$ first subtract the mandatory
degree-$1029$ character with value $-\rho_i$. The remainder is
rational and has value zero on $H^\#$, so here use the sum of
each orbit, including the $1029$ pair.

For a permitted constituent or orbit sum $c$ let $v(c)$ denote the
vector of the six entries and $h(c)$ the constant value on $H^\#$.
The required counts are obtained by retaining the indicated
coefficient in
\[
 \prod_c (1-u^{c(1)}t^{h(c)} X^{v(c)})^{-1}.
\]
The entries in the last column count terms with multiplicity,
first before any tests and then after each successive test
\eqref{loc:he:div} at the indicated column. In the special case restore the
mandatory row before testing and apply \eqref{loc:he:bound} as well.
\[
\begin{array}{r|c|c|r}
 n&[u^b t^e]&\text{columns}&\text{successive counts}\\\hline
 4725&[u^{4725}t^{-1}]&25&53,\ 0\\
 15435&[u^{15435}t^{-1}]&2,3,4,5&13820,\ 730,\ 118,\ 19,\ 0\\
 11025&[u^{9996}t^0]&2,25,20&621,\ 54,\ 5,\ 0
\end{array}
\]
For example, in the last row the five surviving values at column
$20$ are in $\{12,14,64\}$, whereas the centralizer order is only
twelve. The accompanying file \checkfile{verify_held.py} gives the
complete integer data and expands the geometric factors by
successively lowering the required exponent of $u$.

This leaves $w=-1029$. Since $7\mid1029$, equation
\eqref{loc:he:eq} forces some $d_j$ prime to seven. But
$\gcd(1029,d_j)\le3$, contradicting \eqref{loc:lt:gcd}.

\paragraph{Character data for the coefficient test.}
The rows are nontrivial ordinary Galois orbits through degree
$15435$, with individual degree $c(1)$ and orbit size $h$.
Multiply the last six entries by $h$ for the orbit sum.
The two degree-$1029$ rows sum to $1$ on $H^\#$.
{\small
\[
\begin{array}{rrc|rrrrrr}
 c(1)&h& H^\# &2&3&4&5&20&25\\\hline
51&2&0&11&3&6&0&0&1\\
153&2&0&9&-7&0&3&1&0\\
680&1&0&56&8&14&-1&-1&-1\\
1029&2&-\rho_i&-35&21&21&0&0&1\\
1275&1&0&75&27&15&0&0&0\\
1275&2&0&35&-21&15&0&0&0\\
1920&1&-1&64&0&21&0&0&1\\
4080&1&0&16&48&-6&0&0&-1\\
4352&1&0&128&0&14&8&0&-1\\
6272&1&-1&-64&0&35&8&0&0\\
6528&1&0&64&0&-15&0&0&0\\
7497&2&0&81&-7&0&3&1&0\\
7650&1&0&90&50&0&6&0&0\\
7650&2&0&90&-14&0&-3&-1&0\\
10880&1&0&-64&0&-1&8&0&-1\\
11475&2&0&-45&-45&0&0&0&0\\
11900&1&0&140&28&20&-7&1&0\\
13720&1&1&-56&56&-14&7&-1&1\\
14400&1&1&0&-64&0&6&0&1\\
\end{array}
\]}

% 42sporadic
\section{The Rudvalis group}\label{loc:ru}
We now pass to character tables for which a useful auxiliary
prime can have a nontrivial complement $L$ in its centralizer.
For $\mathrm{Ru}$ the complements at both $7$ and $13$ are
four-groups. The normalizer action on these groups gives an
additional restriction. The numerical checks in this section
are included in \checkfile{verify_rudvalis.py}.

\subsection{A transitive normalizer}
Suppose $H$ is a Sylow subgroup of prime order $p\ge5$ and
\[
 C_G(H)=H\times L,\qquad L\ \text{abelian},\qquad
 m=|L|\ge3,\qquad P=D/(pm).
\]
Suppose also that $N_G(H)$ acts transitively both on $\HH$ and
on $L\setminus\{1\}$. Then $m-1$ divides $p-1$, since the action on
$L$ factors through $N_G(H)/C_G(H)$ of order $p-1$.
In particular $m<p-1$. Indeed $p\nmid m$ and a proper divisor
of $p-1$ is at most $(p-1)/2$.

Fix $x\in\HH$. There are $m$ classes of $p$-singular elements,
represented by $xs$ for $s\in L$, each of centralizer order $pm$.
This follows by fixing the $p$-part and using the abelian centralizer.
The $p$-local powering action permutes the $m-1$ mixed classes
$s\ne1$ transitively. Write $X=X_x$, $X(s)=X_{xs}$. In the
principal block at $p$ write $\U_p$ for the inactive labels
other than $X$. These include the unit, and by Theorem~\ref{loc:pr:abel}
no other summand of the induction of the unit.

\begin{lemma}\label{loc:ru:u}
Put $u=m S_{p'}\e_X$. All entries are integers, with
\[
 u_{X(s)}=1\quad(s\in L).
\]
Every other nonzero entry occurs on an inactive label moved by
the $p$-local Galois action. All nonzero entries satisfy
$d_Y=P u_Y$.
\end{lemma}
\begin{proof}
The entries are rational since the complementary Weyl matrix
is unramified at $p$ and $X$ is fixed by complementary powering.
They are integral at $p$ by Lemma~\ref{pre:modlem}. At other primes
use $S_{p'}=S_p^{-1}S$, with $S_p^{-1}$ integral there and
$pm S\e_X$ integral by \eqref{pre:ost}. All entries are supported on
inactive labels by commutation with $T_p$.

Put $a=\sum_{s\in L}\e_{X(s)}$. It is fixed by $S_{p'}$ since
the class function depends only on the $p$-part, by
Lemma~\ref{pre:sections}. Write $\alpha=u_X$, and $\beta=u_{X(s)}$
for $s\ne1$, independent of $s$ by the $p$-local action. Thus
\[
 \alpha+(m-1)\beta=m,\qquad
 \alpha^2+(m-1)\beta^2\le m^2.
\]
Hence $\beta\in\{0,1,2\}$. The endpoints exhaust the norm,
so $S_{p'}\e_X$ would be supported on labels of trivial twist.
Then $\e_X$ is fixed by complementary upper and lower translations,
hence by $S_{p'}$. This contradicts
$S_{0,X}=1/(pm)$ and $(S_p)_{0,X}=1/p$ by the proof of Theorem~\ref{loc:pr:main}. Therefore $\alpha=\beta=1$.

For $Y$ outside these $m$ positions and fixed by $p$-local
powering, the values $m(S_{p'})_{Y,X(s)}$ for $s\ne1$ coincide.
They are algebraic integers by the same divisibility argument
and sum to $-u_Y$, since $S_{p'}a=a$. Thus $(m-1)\mid u_Y$.
But $S_{p'}T_{p'}S_{p'}=T_{p'}^{-1}S_{p'}T_{p'}^{-1}$ gives
\[
 \sum_Y (T_{p'})_{YY} u_Y^2=m.
\]
The $m$ specified positions already contribute $m$, so the
remaining terms sum to zero. Each of their absolute values
is at most $m(m-1)/2<(m-1)^2$. This proves the vanishing.

Whenever $u_Y\ne0$ we now have $p\nmid d_Y$, since a label of
degree divisible by $p$ is fixed by the whole local group.
By \eqref{pre:ost} applied on the $Y$ column of $S_{p'}=S_p^{-1}S$
and symmetry, $d_Y\mid P u_Y$ away from $p$, hence everywhere.
Finally $S_{p'}^2$ fixes $\e_X$, and so
\[
 \sum_Y d_Y u_Y=m D (S_p)_{0,X}=m^2P=P\sum_Y u_Y^2 .
\]
As $d_Yu_Y\le P u_Y^2$ term by term, equality proves the lemma.
\end{proof}

\begin{proposition}\label{loc:ru:trans}
For $Y\in\U_p$ there is a nonzero integer $t_Y$ such that
\begin{equation}\label{loc:ru:t}
 \chi_Y(xs)=t_Y\equiv d_Y\pmod p \quad(s\in L),\qquad
 t_0=1,\qquad\sum_{\U_p}t_Y^2=p .
\end{equation}
Every label in $\U_p$ has trivial twist and is fixed by $p$-local
powering. Put $W_p=\sum_{\U_p}t_Y[Y]$ in $K_0(\Z)$. Then
\[
 W_p^2=p W_p,\qquad \chi_{W_p}=p\,\mathbf 1_{\{g:\ p\mid\ord(g)\}},
 \qquad \sum_{\U_p}t_Yd_Y=0 .
\]
If two such primes $p,q$ satisfy $q\mid P$, then
$\langle W_p,W_q\rangle=0$ in the orthonormal simple basis.

For any label $Z$ with $p\mid d_Z$ we have $\chi_Z(xs)=0$ for all
$s$. For any inactive label $Z$ outside the principal block,
fixed by $p$-local powering, one has
\begin{equation}\label{loc:ru:outer}
 (m-1)\mid\chi_Z(x),\qquad |\chi_Z(x)|^2\le m^2(p+1).
\end{equation}
\end{proposition}
\begin{proof}
Since $m<p-1$, the signed divisor in Proposition~\ref{loc:so:one}
is one. That proposition gives the asserted Galois invariance,
the norm and the congruences for the $t_Y$. As in the proof of
Lemma~\ref{loc:ru:u} put $a=\sum_{s\in L}\e_{X(s)}$.

By the compression formula \eqref{loc:pr:comp}, for $Y\in\U_p$,
\[
 pm S_{X,Y}=p(S_p)_{X,Y}+p u_Y=t_Y .
\]
The last equality uses Lemma~\ref{loc:ru:u}. The mixed values are constant
since $Y$ is fixed by local powering. To determine the constant use
\begin{equation}\label{loc:ru:mean}
 H_Z:=\frac1m\sum_{s\in L}\chi_Z(xs)=p(Sa)_Z=p(S_p a)_Z .
\end{equation}
Since the other $X(s)$ are outside the principal block, $H_Y=t_Y$.
This proves \eqref{loc:ru:t}.

Regard $W_p$ also as a vector. The row calculation gives
$S_pW_p=\e_X+\sum_{\zeta\ne1}\e_{A_\zeta}$ by the norm.
By \eqref{loc:pr:ap} and Lemma~\ref{loc:ru:u},
\[
 (S W_p)_Z=
 \begin{cases}
 u_Z/m & Z\text{ inactive},\\
 d_Z/(m P)&Z\text{ active}.
 \end{cases}
\]
In particular the nonzero entries are $d_Z/(mP)$, with
$P\mid d_Z$ and $p\nmid d_Z$. All Verlinde eigenvalues of
$W_p$ are zero or $p$. This proves the ring identity and
orthogonality for two primes, since the indicated supports
are disjoint. Among the $X_g$ labels the only nonzero entries
are at $X(s)$ since all $p$-regular classes are fixed by local
powering. This proves the character identity and the degree sum.

If $p\mid d_Z$ then $\e_Z$ is fixed locally and
$\chi_Z(x)=p u_Z=0$. Equation~\eqref{loc:ru:mean} gives zero as well,
so the common mixed value is zero. For a locally fixed label outside the principal block, the last
expression in \eqref{loc:ru:mean} is divisible by $m-1$ in algebraic
integers. Indeed the $X$ term vanishes and the remaining summands
coincide. In the first expression $mH_Z$ is the sum of $\chi_Z(x)$
and $m-1$ equal mixed terms. Since $\chi_Z(x)$ is a rational integer,
the asserted divisibility follows.
For the estimate use the vector $v=(\chi_Z(x))_Z=p S_p u$.
As $(S_p)_{X,X}=(p-1)/p$ and $S_{p'}$ commutes with $S_p$,
\[
 \|v-pu\|^2=2p m^2 .
\]
The active labels contribute $(p-1)m^2$ by Theorem~\ref{loc:pr:main}.
At an inactive label as in \eqref{loc:ru:outer} the entry $u_Z$ is zero.
This proves the estimate.
\end{proof}

We record also the following consequence of \eqref{loc:ru:mean}.
If $Z$ lies outside the principal block and its $p$-local
Galois orbit has length $h$, then $(m-1)\mid hH_Z$ in algebraic
integers. Indeed $H_Z$ is constant on this orbit since its ordinary
character formula averages over a set preserved by local powering.
Summing the last expression over the orbit makes the $m-1$
mixed contributions equal.

\subsection{The ordinary data}
Take $G=\mathrm{Ru}$, of order $D=2^{14}3^3 5^3\cdot7\cdot13\cdot29$.
For $p=7,13$ there is one class of order $p$ and there are
three classes of order $2p$ interchanged transitively by powering.
All four centralizers have order $4p$ and there are no further
$p$-singular classes. Thus $L$ is a four-group with the required
normalizer action. For example the three mixed classes with fixed
$p$-part give the three nonidentity elements of $L$, all involutions.
At $29$ the Sylow subgroup is self-centralizing with two nontrivial
class orbits and normalizer index $14$.

All nonunit labels used from $\U_p$ have no trivial ordinary constituent by adjunction, so their
degrees are at least $378$.

\subsection{A restriction at twenty-nine}
We recall the data of Proposition~\ref{loc:lt:gram} and Lemma~\ref{loc:lt:simplex}.
At $29$ write $\U_{29}$ for the corresponding inactive part
with the two class labels removed. Besides the unit, it consists
of a pair of special labels of degree $z\ge110592$ and constant
labels of degrees $d_j$. Their ordinary values on elements of
order $29$ are $s(\rho_i-b)$, $i=1,2$, and $\eta_j$ respectively,
where $s=\pm1$, $b\ge0$ is an integer, $\eta_j$ are nonzero
integers and $\rho_i$ are the two orbit sums. The two ordinary
irreducibles with nonconstant values have degree $110592$ and
values $-\rho_i$. In particular,
\begin{align}
 \sum_j\eta_j^2 &=13-2b(b+1), &
 s(1+2b)z&=1+\sum_j\eta_j d_j ,\label{loc:ru:29a}\\
 d_j&\equiv\eta_j\pmod {29}, &
 z&\equiv14s(1+2b)\pmod {29}.\label{loc:ru:29b}
\end{align}
Thus $b=0,1,2$, the constant residues have absolute least
residue at most three, and the special ones have absolute least
residue $14,13,12$ respectively.

In fact $z=110592$ is impossible. It gives $b=0,s=-1$.
By Theorem~\ref{loc:pr:gcd} we have $\gcd(z,d_j)>14$ for all $j$.
Some $\eta_jd_j$ is odd. The only signed odd divisor $x$ of
$D/29$ with $|x|\ge378$, at least two prime divisors,
$\gcd(x,z)>14$ and $x\equiv1$ or $3$ modulo $29$ is $61425$.
Here $x=\operatorname{sgn}(\eta_j)d_j$, so $\eta_j=3$.
This leaves squared norm four and signed sum
$-110592-1-3\cdot61425=-294868$. A single weight of absolute
value two is impossible since $147434\nmid D$. Nor can four
weights of absolute value one occur. The set of signed divisors
of $D/29$ of absolute value at least $378$ with at least two prime
divisors and residue one has $60$ elements. Its pair-sum set has
$1705$ elements and is disjoint from its reflection about $-147434$.
All divisor arithmetic here and below is included in the supplement.

\subsection{A signed sum at seven}
For nonunit $Y\in\U_7$, write $a=|t_Y|$ and
$x=\operatorname{sgn}(t_Y)d_Y$. These letters are local to
the signed sum. By Proposition~\ref{loc:ru:trans},
\begin{equation}\label{loc:ru:eq7}
 \sum a^2=6,\qquad \sum ax=-1,\qquad x\equiv a\pmod7 .
\end{equation}
In particular we have six terms of weight one or two of weight
one and one of weight two. By \eqref{pre:ost}, $|x|\mid aD/28$.
The average $H_Y$ in \eqref{loc:ru:mean} at seven is $t_Y$.
For the nontrivial ordinary irreducibles $c$ the nonzero values
of this average are as follows, with repetitions of degrees
shown.
\[
\begin{array}{c|l}
 H_c& c(1)\\\hline
  1&21750,\ 81432,\ 118784\\
 -1&783,\ 110592,\ 110592
\end{array}
\]
Consequently $x\ge21750a$ or $x\le-783a$.
For $29\nmid x$, $Y\in\U_{29}$ since all other labels of degree
prime to $29$ have degree $D/29$, divisible by seven.
Apply \eqref{loc:ru:29a}--\eqref{loc:ru:29b}, including the exclusion just proved.
For every pair $x,y$, Theorem~\ref{loc:pr:gcd} gives
\[
 2\gcd(x,y)>
 \begin{cases}
 203&29\nmid x,\ 29\nmid y,\\
 7&\text{otherwise}.
 \end{cases}
\]

The final condition comes from the exact overlap
$\langle W_7,W_{13}\rangle=0$. Denote by $r_{13}(x)$ the least
absolute residue of $x$ modulo $13$. A term in \eqref{loc:ru:eq7}
contributes either zero or $a r_{13}(x)$ to the nonunit overlap,
the latter only when $1\le |r_{13}(x)|\le3$. Indeed the entry
of $W_{13}$ is congruent to $d_Y$ and has absolute value at most
$\sqrt{12}$. The sum of these contributions must be $-1$.
We need two refinements.
\begin{itemize}
\item A term $-783$ contributes zero. The character must be the
degree-$783$ irreducible, whose values at the pure and mixed
classes for $13$ are $3$ and $-1$. These are unequal.
\item If $21750$ occurs at most twice, each occurrence contributes
one. Its character must be the degree-$21750$ irreducible,
whose four values for $13$ are all one. The $13$-local Galois
orbit has size at most two, since Galois permutations preserve
$\U_7$, degrees and the sign at seven. The observation following
Proposition~\ref{loc:ru:trans} with $H_Y=1$ forces membership in the
principal block at $13$. The label is in $\U_{13}$, by its
twist and its degree.
\end{itemize}

\subsection{The character inequalities}
The following signed terms cannot occur exactly once.
\begin{equation}\label{loc:ru:list}
\begin{gathered}
 -232000,\ -108576,\ -84825,\ -43875,\ -29000,\ -20880,\\
 -18850,\ -8700,\ -5655,\ -4640,\ -3625,\ -3016,\ -2610,\\
 27000,\ 47125,\ 60320,\ 97875,\ 179712.
\end{gathered}
\end{equation}
Here all weights are one. A unique occurrence would be Galois
fixed since the whole set of labels of a given signed degree
in $\U_7$ is Galois invariant. Its ordinary character must
therefore be a nonnegative integer sum of orbit sums of
nontrivial ordinary irreducibles.

We describe the exact integer proof of the exclusion, with
the numerical certificates given in the supplement. For a term
$x$ set $n=|x|$ and use just the orbit sums of degree at most
$n$. Write $A_g$ for the row of values of these sums at $g$.
For the multiplicity column $v$ require
\[
 A_1v=n,\qquad 0\le v_i\le\lfloor n/(A_1)_i\rfloor,
\]\[
 |A_gv|<f_g,\qquad
 A_gv\equiv0\pmod{n/\gcd(n,D/f_g)} \quad(g\ne1).
\]
The strict bound follows from the unit entry in the row norm of
$S$. Prescribe the values at $7$ and $14$ by \eqref{loc:ru:t}.
At $29$ prescribe the least absolute residue of $n$ by
\eqref{loc:ru:29b} and the vanishing for degrees divisible by $29$ in
Proposition~\ref{loc:lt:gram}. A Galois fixed label cannot be one of
the special pair. At $13$ and $26$ prescribe zero when $13\mid n$.

For $n=232000$ prescribe two at $13$ and $26$. Indeed
$n\equiv2\pmod{13}$. Outside the principal block at $13$,
\eqref{loc:ru:outer} would require a multiple of three of absolute
value at most $\sqrt{224}$ congruent to two modulo thirteen.
There is no such integer. Inside the principal block \eqref{loc:ru:t}
gives the asserted values.

For clarity, each row of the resulting system has a lower
and upper integer bound and a congruence step. The supplement
parametrizes the equalities and congruences by integer row
operations, adding one slack variable per congruence.
Projecting this affine lattice onto each row gives an arithmetic
progression or a singleton. Intersect it with the bounds and
repeat whenever a new equality or step is obtained. Eleven
of the systems are already inconsistent in this calculation.
For the others the following numbers of additional bounds suffice.
\[
\begin{array}{c|rrrrrrr}
 x&-232000&-108576&-84825&-20880&60320&97875&179712\\\hline
 \text{bounds}&1&1&1&0&0&2&7
\end{array}
\]
To prove a new lower bound $v_0$ on a row of step $h$, append
the opposite upper bound $v_0-h$. The certificate gives
nonnegative integer multipliers of the inequalities, written
as lower bounds, whose weighted sum has zero left side and
strictly positive right side. Each list ends with the same
certificate of inconsistency without an appended inequality.
This proves \eqref{loc:ru:list}.

The single-term lists for \eqref{loc:ru:eq7} have sizes $151,155$
at weights one and two. At weight one eight terms are odd.
To check the coefficient of degree $-1$, take an odd single
term $x$. For the shape with a double weight use $z=-1-x-2y$.
For the other shape, split the remaining five terms into a
nondecreasing triple and a nondecreasing pair, in that order,
and look up the pair sums equal to $-1-x$ minus the triple sum.
Impose the pairwise gcd bounds. Counting once for each distinct
choice of the odd term, the results are
\[
\begin{array}{l|rr}
 &1,1,2 &1,1,1,1,1,1\\\hline
 \text{degree and gcd conditions}&0&2557\\
 \text{after \eqref{loc:ru:list}}&0&67\\
 \text{after the norm and pairing at }29&0&60\\
 \text{after the overlap at }13&0&0 .
\end{array}
\]
The third line uses only that the constant residues at $29$
have sum of squares at most $13$, and that any special degree
occurs on two labels with equal signed term. Indeed the two
special labels are interchanged by Galois permutations preserving
the set $\U_7$ and the signed degree at seven. This proves the contradiction.

\section{The sporadic Suzuki and O'Nan groups}\label{loc:so:sec}
\subsection{Combining two primes}
Fix a self-centralizing Sylow subgroup of order $p$ with $r\ge3$.
We use the signed notation of \eqref{loc:fi:shape}--\eqref{loc:fi:num}
with $a=1$. In particular $z=s d_{Z_i}$ for the special labels. A special label cannot be special at any other prime, by the
local Galois action. For $k\ge2$ the signed columns are
\[
 V_i=\e_0+\sum_j\eta_j\e_{Y_j}
             -s\biggl(\e_{Z_i}+b\sum_h\e_{Z_h}\biggr).
\]

When $k=1$ use $V_1=W$ as in Proposition~\ref{loc:so:one}.
By Proposition~\ref{loc:fi:signed}, $V_i$ is fixed by the local
group at every prime $\ell\ne p$, and for any block $B'$ there
\begin{equation}\label{loc:so:full}
 D_\ell\mid \sum_{Y\in B'}d_Y(V_i)_Y .
\end{equation}

If $D_\ell\nmid z$, apply this to $V_i-V_j$ to see that
all special labels belong to the same block at $\ell$.

Let $q\ne p$ be another prime with a Sylow subgroup of order $q$
and with normalizer index at least three. In our applications
$p$ divides $D/|C_G(H_q)|$, where $H_q$ is the Sylow subgroup
at $q$. With $w_q=q S_q\e_0$ we obtain
\begin{equation}\label{loc:so:cross}
 \sum_{Y\in\U_p\cap\U_q}(V_i)_Y\, t_{q,Y}=0,
 \qquad t_{q,Y}=-w_q(Y)+q\,\delta_{0,Y}.
\end{equation}
Indeed $\langle V_i,w_q\rangle=q$. The other labels in the support
of $w_q$ have degree divisible by $p$, by Lemma~\ref{loc:pr:principal}.
When $q$ has one class, $t_{q,Y}$ is the integer
of Proposition~\ref{loc:so:one}. When $q$ is self-centralizing with
$k_q>1$, the entries $t_{q,Y}/k_q$ are one at the unit,
$\eta_j$ at constant labels and $-s_q(1+k_q b_q)/k_q$ at
special labels. This follows from the restriction formula for $w_q$.

\subsection{The ordinary data}
The accompanying program is \checkfile{verify_suz_on.py}.

The orders and chosen primary and auxiliary primes $p,q$ are
\[
\begin{array}{c|l|r|r}
 G & D & p&q\\\hline
 Suz &2^{13}3^75^2\cdot7\cdot11\cdot13&13&7\\
 O'N &2^93^4\cdot5\cdot7^3\cdot11\cdot19\cdot31&19&5
\end{array}
\]
Both primary primes are self-centralizing with $r=6$.
At the auxiliary prime there is one class and $m=12,36$ respectively.

Whenever $k\ge2$ in the table below, there are $k$ ordinary irreducibles of degree
$B$ with values $\sigma\rho_i$ on $H^\#$, $\sigma=\pm1$,
and all other irreducibles are constant on $H^\#$. Here are the ordinary table data needed at all self-centralizing
primes used in the proof. The columns $d_+,d_-$ are lower bounds
on the degrees of nontrivial characters without a trivial constituent
whose constant value on $H^\#$ is $+1,-1$ respectively. We take
the smallest irreducible of that sign, allowing also a complete
exceptional orbit of sign $-\sigma$. All nonexceptional values
are $0,1,-1$, so the bounds scale by the absolute value of any
constant restriction.
\[
\begin{array}{c|r|r|r|r|r|r|r}
 G &\text{prime}& k&r& d_+&d_-&B&\sigma\\\hline
 Suz&11&1&10&364&780&-&-\\
    &13&2&6&133056&5940&93555&-1\\
 O'N&11&1&10&58653&10944&-&-\\
    &19&3&6&85064&116963&207360&-1\\
    &31&2&15&10944&26752&13376&1
\end{array}
\]
For a special label, first set aside one exceptional constituent
when $s=\sigma$, or the other $k-1$ when $s\ne\sigma$.
This is necessary by comparing the orbit-sum coefficients.
The remaining constant value is $-s(b+\delta_{s\ne\sigma})$,
to which we apply the same bounds.

\subsection{Calculating with the signed identities}
For precision we describe the coefficient calculation implemented
in the supplement. All degrees are divisors of $D$ prime to the
indicated prime, with at least two distinct prime factors.
\begin{enumerate}
\item Make the lists of individual signed terms with the residues
and degree bounds above. At another self-centralizing prime $h$,
a label in $\U_p$ with $h\nmid d_Y$ belongs to $\U_h$, since the
other $h$-unit degrees equal $D/h$. Require an allowed term there
as well. A special degree at either prime consumes $k$ or $k_h$
copies of the corresponding constant weight at the other if it
is prime to both.
\item Extract the coefficient given by \eqref{loc:fi:num}. For
$b=0$ the norm five is a sum of five ones or of four and one.
For $k=3,b=-1$ use norm four. The other admissible norms are
zero and one. For the sums of four or five single terms use
two pair sums, designating one additional term in the latter case.
For each pair of nonunit labels impose $2\gcd(d_Y,d_Z)$ strictly
larger than the product of the primes at which both belong to
the indicated $\U$, using Theorem~\ref{loc:pr:gcd}.
\item At $11$ and, for $O'N$, also at $31$, impose
\eqref{loc:so:cross} and the norm bounds of \eqref{loc:fi:num} or
\eqref{loc:so:oneeq}. At $31$ the absolute least residues for a special
label are $15,14,13$ for $b=0,1,2$. Constant labels have absolute
least residue at most three. Thus the terms in the intersection
are determined including their multiplicities.
\item For each $\ell\ne p$ take all subsums containing the initial
one in
\[
             1,\quad -(1+kb)z,\quad v_j x_j
\]
that are divisible by $D_\ell$. Terms common to all such subsums
belong to the principal block at every place over $\ell$ by
\eqref{loc:so:full}. Combining the special labels into one term is
valid by the observation after that equation if $D_\ell\nmid z$.
If $D_\ell\mid z$, all the special terms vanish modulo $D_\ell$
and the test never forces them.
For pairs in $\U_p$ for which one is special or of unique
constant degree, $S_{Y,Z}$ is rational. Indeed it is unramified
at $p$ by Theorem~\ref{loc:pr:gcd} and fixed by the complementary
Galois group. Apply \eqref{loc:so:bound} with $p$ and all additional
primes thus forced, respecting the valuation condition.
\item At the auxiliary prime $q$ impose \eqref{loc:so:cross} and
$\sum t_{q,Y}^2\le q-1$ on the nonunit intersection.
An occurrence contributes zero if absent and otherwise its
least absolute residue at $q$. The special orbit participates
as a whole or is absent.
\end{enumerate}
The successive counts are
\[
 \begin{array}{c|rrrr}
 G&\text{signed identity}&\text{overlaps}&\text{blocks}&
     \text{including choices at }q\\\hline
 Suz&296&159&24&15\\
 O'N&35&28&20&23
 \end{array}
\]
The last column counts a list once for each allowed choice of
intersection at $q$.

\subsection{Ordinary character exclusions}
The following terms are impossible when the signed constant term
occurs just once, or, on the last line, for the special degree with
$b=0$. A prime in the third column means we require the label to
have been placed in its principal block. The last column counts
the cases removed, using the table in the indicated order.
\[
\begin{array}{c|r|c|r}
 G&\text{term}&\text{prime}&\text{count}\\\hline
 O'N&-175616&5&17\\
    &-1069376&7&4\\
    &174592&-&1\\
    &-291060&7&1\\\hline
 Suz&-22528&-&4\\
    &-102400&-&8\\
    &-9450&-&1\\
    &z=601425&7&1
\end{array}
\]
We prove these exclusions using the integer certificates
in the supplement. For a constant term the character is a sum of
Galois orbit sums of nontrivial irreducibles with nonnegative
integer multiplicities. For the special term first set aside the
single complementary exceptional constituent, of degree $93555$.
The remaining character is Galois fixed. Indeed the original
label is fixed outside $13$, and subtraction makes its values
constant on the $13$-classes. The other classes are $13$-regular.
The remainder has value $-1$ on the $13$-classes.

Let $n$ be the degree before subtraction and put $u=D/f_g$,
$m_g=n/\gcd(n,u)$. Require the full character to have its specified
degree and, at self-centralizing primes, the restrictions above.
A Galois fixed label cannot be special. For other nonidentity
classes the necessary conditions are
\[
 m_g\mid\chi_Y(g),\qquad h|\chi_Y(g)|^2<f_g^2,\qquad
 h=\begin{cases}2&\text{for the special pair},\\1&\text{otherwise}.\end{cases}
\]
These follow from \eqref{pre:ost} and the row norm of $S$, since the
special pair has equal values outside the $13$-classes. In the
presence of a required principal prime $\ell$, if
$\ell\nmid u/\gcd(n,u)$, require also
\[
       \chi_Y(g)\equiv n\pmod{\ell m_g}.
\]
Indeed $u\chi_Y(g)/n\equiv u\bmod\ell$. The orbit sums give
an integer matrix on one class per Galois orbit. We bound each
multiplicity by the remaining degree divided by the degree
of its orbit sum.

The supplement solves the equalities and congruences by
integer elimination, introducing a slack variable for each
congruence. It projects this affine lattice onto each row,
intersects the resulting progression with the interval bounds
and repeats after any improvement. Six systems have an empty
projection. For $-1069376$ an integer combination of the resulting
inequalities gives a positive constant bounded above by zero.
For $601425$ the same test first proves a lower bound of $65610$
on the character \emph{after} subtraction at class number four
in GAP order, by appending the opposite inequality at the previous
lattice value. A final integer combination yields the contradiction.
The program includes and checks the multipliers.

This completes the contradiction for $O'N$. For $Suz$ the
remaining signed list at $13$ is
\begin{equation}\label{loc:so:ordinary}
 b=0,\quad z=-93555,\qquad
 (-248832,-168960,-5940,133056,197120).
\end{equation}

\subsection{The last Suzuki case}
\subsubsection{Forgetting the labels at thirteen}
In \eqref{loc:so:ordinary} each of the seven nonunit labels forgets
to the ordinary irreducible of the corresponding degree, allowing
permutation of the exceptional pair. To see this, write $[n]$
for the ordinary irreducible of the indicated degree when it is
unique. The two special labels have the least possible degree,
so their forgetful characters are the two exceptional irreducibles.
By the second identity of \eqref{loc:lt:matrix}, applied to the
orbit-sum coefficients, the five constant labels have
\[
 \sum_j\eta_j\chi_{Y_j}
 =[133056]+[197120]-[248832]-[168960]-[5940].
\]
The two positive terms must contain the two positive irreducibles,
exhausting their degrees. The same argument now gives the negative
terms, proving the claim.

It follows that the degree-$168960$ label cannot belong to the
principal block at $2$. Indeed the value of $[168960]$ is zero
on the involution class of centralizer order $3317760$, whose
class size is odd, contrary to the required block congruence.
Also $X=X_x$ at order seven is outside the principal block at
$2$. The value of $[248832]$ at $x$ is three, of opposite parity
to the degree, and $DS_{X,Y}/d_X=\chi_Y(x)$.

\subsubsection{The identity at seven}
Use $p=7$, $m=12$, $P=D/84$ in Proposition~\ref{loc:so:one}.
The four $7$-singular classes have orders $7,14,21,21$ and
centralizer orders $84,28,21,21$ respectively.
No other $X_g$ except $0,X$ belongs to the principal block at
seven. Indeed in the notation of Proposition~\ref{loc:pr:matrixsec},
the possible nonidentity section sizes $l_s$ are three and four.
The off-diagonal estimate in the proof of Theorem~\ref{loc:pr:abel}
gives $|c_s|\le2$, precluding $c_s\equiv l_s\bmod 7$.
Classes of size divisible by seven are already excluded.
Consequently \eqref{loc:so:H} applies.
Among nontrivial ordinary irreducibles the nonzero values of $H$
are as follows.
\[
 \begin{array}{c|l}
 1&10725,\ 168960,\ 189540\\
 -1&14300,\ 146432,\ 208494
 \end{array}
\]
Every nonunit term in $W$ has no trivial ordinary constituent.

A degree in $\U_7$ prime to $13$ must occur in $\U_{13}$.
Of the nonunit degrees in \eqref{loc:so:ordinary} only $168960$ has
a nonzero least absolute residue of size at most two at seven.
By \eqref{loc:so:cross} it occurs, with $t_Y=1$.
Put $x_j=\operatorname{sgn}(t_{Y_j})d_{Y_j}$ and $v_j=|t_{Y_j}|$
for the remaining nonunit terms at seven. Thus
\begin{equation}\label{loc:so:seven}
 \begin{gathered}
 a\in\{1,-6\},\qquad
 \sum v_j^2=5,\qquad \sum v_j x_j=(1-a)P-1-168960,\\
 x_j\equiv v_j\bmod 7,\qquad 13\mid x_j,\quad |x_j|\mid aP v_j,\\
 x_j\ge10725v_j\quad\text{or}\quad x_j\le -14300v_j .
 \end{gathered}
\end{equation}
At $11$ write $R(x)$ for the least absolute residue.
We have $|R(x_j)|\le3$ and
\[
   \sum v_j R(x_j)=-1,\qquad \sum R(x_j)^2\le9.
\]
This uses \eqref{loc:so:cross}, the norm at $11$, and the separate
contribution of the degree-$248832$ label to that norm.

For any of the new terms and any other nonunit term at seven,
or any nonunit term in \eqref{loc:so:ordinary} of degree prime to seven,
apply Lemma~\ref{loc:so:gcd} at seven. This is allowed since each label
of $\U_7$ is Galois fixed at seven. Include the factor eleven
when both degrees are prime to eleven, by Theorem~\ref{loc:pr:gcd}.
Finally the terms containing the unit in the principal $2$-block
must have signed sum divisible by $2^{11}$, by \eqref{loc:so:degree}
and Lemma~\ref{loc:so:transfer}, and cannot include $168960$.
For $a=-6$ there are no terms satisfying the signed identity and
the degree and gcd tests. For $a=1$ the successive counts are
\[
 \begin{array}{c|rrr}
  &\text{degree and gcd}&\text{overlap at }11&\text{block at }2\\\hline
  &73&39&4
 \end{array}
\]
The verification uses a distinguished least odd term, since the
right side is odd, and either two pair sums or one term of weight
two. Each of the four remaining lists has five terms of weight one
and a unique term $-19305$. Its label $Y$ belongs to both principal
blocks at $2$ and $3$, by the subsum test with $2^{11}$ and
$3^6$ respectively.

\subsubsection{The parity contradiction}
Write $B$ for the class label of order fourteen and $C,C'$ for
the two of order twenty-one. By Lemmas~\ref{pre:modlem} and \ref{pre:sections},
\[
 S_{7'}\e_X=S_2\e_X+S_3\e_X-\e_X .
\]
Indeed $S_{7'}$ fixes $\e_X+\e_B+\e_C+\e_{C'}$, and acts on
$\e_B$ by $S_2$ and on $\e_C,\e_{C'}$ by $S_3$ since the other
complementary primes occur fully in their degrees. The two
section sums $\e_X+\e_B$ and $\e_X+\e_C+\e_{C'}$ are fixed by
$S_2$ and $S_3$ respectively. This proves the equality.
The labels $X,Y$ belong to different blocks at $2$. Thus
$(S_2)_{X,Y}=0$ and $(S_{7'})_{X,Y}=(S_3)_{X,Y}$ is integral
at $2$. Equation \eqref{loc:so:chi} gives
\[
                \chi_Y(x)\equiv -1\pmod 4 .
\]

We compute the same value in the ordinary character table.
Since $H_Y=-1$ the character contains $[14300]$, leaving degree
$5005$. It is Galois fixed, so no member of the conjugate pair
of degree $5005$ can occur. The remaining possibilities are
\[
  \chi_Y=[14300]+u[143]+v([364]+[780])+w[1001]+e[3432],
  \qquad u+8v+7w+24e=35 .
\]
The equality of the two multiplicities follows from vanishing
at $11$. In particular $e=0$ or $1$. At an element of order
twenty-one the value is $-1-e$ and must be congruent to
$19305\equiv-1\bmod 7$ by the principal block condition at
seven. Thus $e=0$.

Put $j=v+w$, so $0\le j\le5$. The values at the involution
of centralizer order $3317760$, at order fourteen and at order
seven are respectively
\[
           745-64j,\qquad -36+7j,\qquad 104-21j .
\]
The first is divisible by three. Indeed the class size and
$19305$ both have $3$-part $27$, so the principal block
congruence at three gives this divisibility.
Thus $j=1$ or $4$. The second value has absolute value less
than $28$ by \eqref{pre:ost} and the row norm. This forces $j=4$.
We obtain $\chi_Y(x)=20$, the desired contradiction.

\section{The Fischer group \texorpdfstring{$\mathrm{Fi}_{22}$}{Fi22}}\label{loc:fi:sec}

Let $G=\mathrm{Fi}_{22}$ and
$D=2^{17}3^95^2\cdot7\cdot11\cdot13$.

The accompanying program is \checkfile{verify_fi22.py}.

The data from the ordinary table \cite{Atlas} are
\[
\begin{array}{c|ccc|l}
p&m&k&r&\text{orders of the $p$-singular classes}\\\hline
 7&6&1&6&7,14,21\\
 11&2&2&5&11,11,22,22\\
 13&1&2&6&13,13
\end{array}
\]
In all three cases $a=1$. At seven the other numerical possibility
$-6$ was excluded in \S\ref{loc:fi:cols}. Thus \eqref{loc:fi:avg} applies.
No nonunit label in $\U_p$ has a trivial ordinary constituent,
by Theorem~\ref{loc:pr:abel}.

For $p=11,13$ let $V_i$ be as in Proposition~\ref{loc:fi:signed}.
The overlap with seven satisfies
\begin{equation}\label{loc:fi:over}
 \sum_{Y\in\U_p\cap\U_7} (V_i)_Y\,t_Y=0,\qquad t_Y=t_{7,Y}.
\end{equation}
Indeed $S_7 V_i=V_i$ and $\langle V_i,7S_7\e_0\rangle=7$.
All principal labels at seven outside $\U_7$ have degree $D/42$,
divisible by $p$, proving the equation.
Also every label in $\U_{11}$ or $\U_7$ of degree prime to $13$
belongs to $\U_{13}$. This follows from the self-centralizing
case in Proposition~\ref{loc:lt:gram}, since $D/13$ is divisible by both $7$ and $11$.

We apply two common divisor tests to nonunit labels $Y,Z$.
First, $2\gcd(d_Y,d_Z)$ exceeds the product of primes for which
both labels are in the respective $\U_p$, by Theorem~\ref{loc:pr:gcd}.
Second, if one label is Galois fixed then
\begin{equation}\label{loc:fi:gcd}
 2\gcd(d_Y,d_Z)>
 \prod_{\ell}\ell ,
\end{equation}
where we include any primes at which a label of larger $\ell$-part
in its degree is forced into the principal block, at every place.
At equal valuation either label suffices. Indeed $S_{Y,Z}$ is then
rational and Lemma~\ref{loc:so:gcd} applies.

\subsection{Character bounds}
For a nontrivial ordinary irreducible $c$ the nonzero functions
$H_c$ in \eqref{loc:fi:avg} are listed by degree.
\[
\begin{array}{c|l|l|l}
p&H_c=1&H_c=-1&\text{exceptional pair}\\\hline
7&78,\ 577368,\ 2555904&114400,\ 289575,\ 2729376&-\\
11&1360800,\ 1791153&13650,\ 2555904&582400\quad(\rho_i)\\
13&360855,\ 1441792&3080,\ 577368,\ 1360800&138600\quad(-\rho_i)
\end{array}
\]
At each occurrence of $2555904$ the single indicated character
is counted. At seven, for example, the functional is the sum of
the values on the three listed classes with coefficients
$1/6,1/2,1/3$ respectively.
For a constant value $1$ or $-1$ include the option of a complete
exceptional pair. The degree bounds at thirteen are consequently
$277200$ and $3080$ respectively. For any constant multiply the
bound of its sign by its absolute value.
For a special label with $b=0$ and the sign of the ordinary
exceptional pair, one member is required. For the opposite sign,
one complementary member is required and the remaining constant
value is $-s$. These facts follow by comparing the two orbit-sum
coefficients.

\subsection{Eleven}
Apply Corollary~\ref{loc:fi:eleven}. This gives
\[
 z=1+x_1+x_2+x_3+x_4,\qquad
 z\equiv5\bmod11,\qquad x_i\equiv1\bmod11 .
\]
All absolute values divide $D/22$. The bounds for $z$ are
$z\ge582400$ or $z\le-1943200$.
There are $219$ individual choices of $z$ and $272$ of an $x_i$.
Group the sums of two terms by their values and match two pairs
in nondecreasing order. Apply the first common divisor test at
eleven, including thirteen for pairs prime to thirteen.
The results are
\[
\begin{array}{r|rrrr}
z&x_1&x_2&x_3&x_4\\\hline
582400&-2555904&-13650&1360800&1791153\\
582400&-460800&-398034&-349920&1791153\\
1548288&-189540&-179200&-42525&1959552
\end{array}
\]
At thirteen the constant degrees have residues $\pm1,\pm2$ and
the special ones have residues $\pm6,\pm5$. Hence $1959552$,
of residue $-3$, is impossible. The residue of $460800$ is two,
but $460800<2\cdot277200$. This leaves the first row.

Only $2555904$ on that row is prime to seven and only $1360800$
is prime to thirteen. By \eqref{loc:fi:over} the former belongs to
$\U_7$ with $t=1$. The latter belongs to $\U_{13}$ with constant
value $-1$.

\subsection{Thirteen and seven}
We give the remaining coefficient calculations in detail so the
arithmetic in the supplement can be checked independently.
At thirteen, $b=1$ would force $3z=1-1360800$, an impossibility.
Thus $b=0$. Remove the term $-1360800$ from the constant terms,
leaving
\[
  \sum v_j^2=4,\qquad \sum v_j x_j=z-1+1360800.
\]
The special bounds are $z\ge141680$ or $z\le-138600$.
Use the residues and divisibilities in \eqref{loc:fi:num}, the character
bounds and the first common divisor test at thirteen.
For four terms use two pairs as above, and also allow the single
term of weight two. This gives $169$ lists.

Apply the principal subsum test following \eqref{loc:fi:num} to the full
lists at eleven and thirteen, using $P=D/22,D/13$ respectively.
Combine the information for the shared label of degree $1360800$,
which is fixed by all Galois permutations by the list at eleven.
Include the known membership of $2555904$ at seven.
Applying \eqref{loc:fi:gcd} to pairs in the union with a Galois fixed
member leaves eleven lists.

On each of these lists at thirteen choose which labels also occur
at seven. The special pair occurs together if at all by Galois
invariance. For a chosen degree $d$, use its nonzero least absolute
residue $t$ at seven and require $d\mid tD/42$. This is the only
possible residue by the norm. The sum of the squares of these $t$,
apart from the unit, is at most five since $2555904$ accounts for
one. Equation \eqref{loc:fi:over} leaves the three possibilities in the
first column below, displayed as signed terms $td$.
\[
\begin{array}{c|r|r}
 \text{overlap from thirteen}&
 \text{completions at seven}&\text{after \eqref{loc:fi:gcd}}\\\hline
 (-19464192,-19464192)&0&0\\
 (-1013760,-1013760)&2&0\\
 (-15206400)&11&2
\end{array}
\]
In each case the remaining norm at seven is three or four.
The remaining sum is odd, since it is minus one minus $2555904$
minus the sum in the first column. Thus only terms of weight
one remain. They are signed divisors $x$ of $D/42$, divisible
by thirteen, with $x\equiv1\bmod 7$ and either $x\ge78$ or
$x\le-114400$. Match a pair and a single term or two pairs,
imposing the first common divisor test at seven. This gives
the middle column. For the last column apply the principal
subsum test with $P=D/42$ and \eqref{loc:fi:gcd} within this list,
retaining the forced memberships of $2555904$ from eleven.
The two remaining quadruples are
\[
 (715,133120,386100,12130560),\qquad
 (5720,1737450,3088800,7818525).
\]

In either case let $Y$ be the label of the first entry.
Its value $H_Y$ at seven is one. The only nontrivial ordinary
irreducibles up to degree $5720$ have degrees
\[
                  78,\quad429,\quad1001,\quad1430,\quad3003,\quad3080 .
\]
Only the first has nonzero $H$ at seven, so it occurs once.
On an element of order eleven the values on this list are
$1,0,0,0,0,0$ \cite{Atlas}. It follows that $\chi_Y(x)=1$
there. But $\chi_Y(x)\equiv d_Y$ at any place over eleven,
and both $715$ and $5720$ are divisible by eleven.
This contradiction finishes the calculation.

\section{The third Conway group}\label{loc:co:sec}
For $\mathrm{Co}_3$ the final contradiction will use a projection
of a local Weyl column onto a single twist eigenspace. The program \checkfile{verify_co3.py} verifies the arithmetic and the
ordinary character inequalities with integers.

Let $D=|G|=2^{10}3^75^3\cdot 7\cdot11\cdot23=495766656000$.
Write $\lambda_Y(L)=DS_{L,Y}/d_Y$ for the Verlinde character.
We use the following ordinary class data \cite{Atlas}. The entries in the third column are centralizer
orders in the order of the classes in the second.
\[
\begin{array}{c|l|l|cc}
 p& \text{orders of the $p$-singular classes} & f_g & k & r\\\hline
 7&7,14,21&42,14,21&1&6\\
 11&11,11,22,22&22,22,22,22&2&5\\
 23&23,23&23,23&2&11
\end{array}
\]
For these primes a Sylow subgroup $H$ has order $p$,
$C_G(H)=H\times L$ with $m=|L|$, and $r$ is the index of
the centralizer in the normalizer. The number of classes on
$H^\#$ is $k=(p-1)/r$. Put $P_p=D/(pm)$. The signed divisor
$a\mid m$ of \S\ref{loc:fi:cols} equals one, since $a\equiv1\bmod p$
and $a=-m$ is impossible.

Write $\U_p$ for the principal labels left after removing the
$X_x$ with $x\in H^\#$ and the labels active at $p$, meaning
those with twist order divisible by $p$. Each label of $\U_p$ has
twist one, has degree prime to $p$, and except for $0$ has no trivial
ordinary constituent by Theorem~\ref{loc:pr:abel}. For later use put
\[
 H_{p,Y}(x)=m^{-1}\sum_{s\in L}\chi_Y(xs),\quad x\in H^\#.
\]
On $\U_7$ these values are integers $t_Y\equiv d_Y\bmod7$
with $t_0=1$, $d_Y\mid t_Y P_7$ and $\sum t_Y^2=7$ by
Proposition~\ref{loc:fi:signed}. At $23$ every label of degree prime to
$23$ belongs to $\U_{23}$ or has degree $D/23$ by
Proposition~\ref{loc:lt:gram}.

\subsection{The active eigenspace at seven}
Write $X,B,C$ for the class labels of orders $7,14,21$.
Fix a nontrivial seventh root $\zeta$, let $E$ be the projection
onto $T_7=\zeta$, and index its coordinates by $i$. Write
$P=P_7=D/42$. There is a unique principal index $A$ in this space.
For these coordinates put $a_i=d_i/P$. By Theorem~\ref{loc:pr:main} and Lemma~\ref{loc:pr:principal},
\begin{equation}\label{loc:co:ai}
 a_A=1,\quad a_i\mid 6,\quad \sum_i a_i^2=36,\quad
 \boldsymbol a=(a_i)_i=6S_{7'}\e_A .
\end{equation}
Here and below we identify a vector in the eigenspace with its
extension by zero. Define
\[
 v_Y=7E S_7\e_Y,\qquad
 u_2=2 S_2\e_A,\qquad u_3=3 S_3\e_A .
\]
For $Y\in\U_7$ one has $v_Y=t_Y\e_A$ by the one-class formula in
Proposition~\ref{loc:so:one}. If $7\mid d_Y$ then
$v_Y=0$ since $\e_Y$ is locally fixed at seven.

\begin{lemma}\label{loc:co:active}
The vectors $u_2,u_3$ are integral and supported on $E$. We have
\[
 \boldsymbol a=3u_2+2u_3-6\e_A,\qquad
 u_2(A)=1,\qquad u_3(A)=2 .
\]
For any label $Y$,
\begin{equation}\label{loc:co:cong}
 \boldsymbol a^{\mathsf t}v_Y=\lambda_A(Y)\equiv d_Y\pmod7,
 \qquad \lambda_Y(A)=\frac{P}{d_Y}\boldsymbol a^{\mathsf t}v_Y.
\end{equation}
The congruence holds at every place over seven.
\end{lemma}
\begin{proof}
The complementary Galois permutations fix $A$ by uniqueness in
its principal block with the specified local twist. Thus the columns
at $A$ of $S_2,S_3$ are rational by local Galois symmetry.
At $\ell=2,3$ the column $S_\ell\e_A=S_{\ell'}^{-1}S\e_A$ has
denominator at most $\ell$ at $\ell$, since $42S\e_A$ is integral.
It is integral elsewhere by Lemma~\ref{pre:modlem}. Support follows from
commutation with $T_7$.

We have
\[
 S_{7'}\e_X=S_2\e_X+S_3\e_X-\e_X .
\]
Indeed $S_{7'}$ fixes $\e_X+\e_B+\e_C$ and acts on $\e_B,\e_C$
as $S_2,S_3$ respectively. Also $S_2$ fixes $\e_X+\e_B$ and
$S_3$ fixes $\e_X+\e_C$. These assertions follow from the
section and full prime-part properties in Lemmas~\ref{pre:modlem} and \ref{pre:sections}.
Apply $E S_7$, which commutes with all three operators.
Since $7 E S_7\e_X=-\e_A$ by Lemma~\ref{loc:pr:principal}, this gives the
vector identity by \eqref{loc:co:ai}. At $A$ we get
$3u_2(A)+2u_3(A)=7$, with the two entries bounded in absolute
value by two and three. This gives the stated entries.
Finally $\boldsymbol a^{\mathsf t}v_Y=42S_{A,Y}$ by symmetry.
The principal block condition at $A$ gives \eqref{loc:co:cong}.
\end{proof}

A useful consequence is that a label in $\U_7$ with $729\mid d_Y$
cannot be principal at three. Indeed $t_Y$ has absolute value one
or two, the $3$-part of $P$ is $729$ and
$\lambda_Y(A)=Pt_Y/d_Y$ is a unit at three. The principal value
would reduce to $d_A=P\equiv0$.

\begin{lemma}\label{loc:co:short}
Suppose that $Z,W,W'$ are distinct labels of twist one fixed by
the local Galois permutations at seven. Suppose
$v_Z=v_W=v_{W'}$, $Z\notin\U_7$, $Z\ne X$ and $d_Z\equiv3\bmod7$.
Then $u_3^{\mathsf t}v_Z\ne1$.
\end{lemma}
\begin{proof}
Let $v=v_Z$ and $\nu=\|v\|^2$. Its entries are integers by
local Galois symmetry. For a fixed nonidentity local twist the
Gram matrix of the corresponding vectors for $Z,W,W'$ is the
restriction of $7(\Id-S_7)$ to these three positions.
Indeed, for $t\ne0\bmod 7$ the compression of $S_7^*T_7^t S_7$
to these positions equals the compression of $S_7$, by the
upper triangular double coset calculation in Lemma~\ref{loc:pr:mass}.
Fourier inversion gives the assertion for every such twist.
The squared norm of the $Z$ column of $7 S_7$ therefore gives
\[
 49\ge (7-\nu)^2+2\nu^2+6\nu,\quad\text{so }\nu\le2 .
\]
We have $v_A=0$ since $Z$ is outside the principal block at seven.
If $u_3^{\mathsf t}v=1$, then
$\boldsymbol a^{\mathsf t}v\equiv2\bmod3$. This integer is
$3\bmod7$ by \eqref{loc:co:cong} and has absolute value at most $\sqrt{72}$.
It must be $-4$.

No $a_i$ is six by \eqref{loc:co:ai}, so $v$ has two entries $-1$.
Their indices $i,j$ belong to the same block at seven as $Z$.
Thus $v_i/a_i\equiv v_j/a_j\bmod7$. To see this, apply
$S_{7'}^{-1}$ to the congruent columns of $\lambda_i,\lambda_j$,
then take the $Z$ entry and use $d_i=P a_i,d_j=P a_j$.
It follows that $a_i=a_j=2$. Outside $A$ the entries of $u_2$
have absolute value at most one by the norm and $u_2(A)=1$.
At each of $i,j$ the identity $3u_2+2u_3=2$ thus gives
$u_3=1$. This yields $u_3^{\mathsf t}v=-2$, a contradiction.
\end{proof}

\subsection{A projection at a third prime}
For any vector $V$ fixed by the local group at three, let $V_{\mathcal B}$
be its projection to any block at a place over three.
This projection is still locally fixed. Since $E S_7$ commutes with
$S_3$, the vector $7 E S_7 V_{\mathcal B}$ is fixed by $S_3$.
Taking its $A$ entry gives
\begin{equation}\label{loc:co:three}
 \sum_{Y\in\mathcal B} V_Y
       (u_3^{\mathsf t}v_Y-3v_Y(A))=0.
\end{equation}
In particular the parenthesis is $-t_Y$ on $\U_7$ and zero
if $7\mid d_Y$. The identity is useful because it applies on
each block separately.

\subsection{The signed lists at eleven}

\subsubsection{Data and equations}
At $p=11$ and $23$ use the two signed columns of \S\ref{loc:fi:cols}.
In either column the entry at $0$ is one. The constant labels
have entries $\eta_j\ne0$. The two special labels contribute
$-s(1+b)$ and $-sb$, where $s=\pm1$ and $b\ge0$, exchanged
in the two columns. The special pair forms one orbit of the local
Galois permutations and is fixed by the complementary ones.
A unique constant label of its degree is Galois fixed.
Write $z$ for the special degree times $s$, $v_j=|\eta_j|$ and
$x_j=\operatorname{sgn}(\eta_j)d_j$. We have
\begin{equation}\label{loc:co:signed}
 \begin{gathered}
 z\equiv r(1+2b),\quad x_j\equiv v_j\pmod p,
 \qquad |z|\mid P_p,\quad |x_j|\mid P_p v_j,\\
 \sum v_j^2=r-1-2b-2b^2,\qquad
 (1+2b)z=1+\sum v_j x_j .
 \end{gathered}
\end{equation}
Write $\rho_i$ for the two normalizer orbit sums on $H^\#$.
The values of $H_{p,Y}$ are $\eta_j$ on the constant labels and
$s(\rho_i-b)$ on the special pair. For nontrivial ordinary
irreducibles the data are as follows \cite{Atlas}.
\[
\begin{array}{c|c|c|c}
p&\text{least degree for }+1&\text{least degree for }-1&
 \text{exceptional pair}\\\hline
11&26082&1792&896\ (\rho_i)\\
23&3520&275&9625\ (\rho_i)
\end{array}
\]
The minima allow the complete pair, giving $1792$ at eleven.
All other values are $0,1,-1$. Here $H_{11}$ is the average
of the values at $x$ and $xs$ with $s$ the commuting involution.
For a constant value multiply the minimum of the appropriate
sign by its absolute value. For the special value take one
exceptional constituent, using the complementary member when
$s=-1$, then add the bound for the remaining constant
$-s(b+\mathbf1_{s=-1})$. This follows by equating the coefficients
of the two orbit sums.

At eleven Corollary~\ref{loc:fi:eleven} gives
\begin{equation}\label{loc:co:eleven}
 z=1+x_1+x_2+x_3+x_4,\qquad z\equiv5,\quad x_j\equiv1\pmod{11}.
\end{equation}
Let $V$ be either signed column at eleven. Write its nonzero entries
away from $0$ and the corresponding degrees as
\[
 c=(-s,\operatorname{sgn}(x_1),\ldots,\operatorname{sgn}(x_4)),
 \qquad d=(|z|,|x_1|,\ldots,|x_4|).
\]
Both columns are fixed by the local groups at $3,7,23$ by
Proposition~\ref{loc:fi:signed}.

\subsubsection{The calculation}
Here is the complete procedure for reducing \eqref{loc:co:eleven}.
The numbers in parentheses refer to the successive counts in
the verification program.
\begin{enumerate}
\item Take signed divisors of $P_{11}$ satisfying the residues and
the ordinary bounds, omitting one and prime powers in absolute
value. A degree prime to $23$ must occur in $\U_{23}$.
Test it against the individual bounds in \eqref{loc:co:signed} at $23$,
allowing $b=0,1$. The constant and special residues are disjoint.
For $z$ both labels must be constant at $23$, by the Galois action,
so require $2v^2\le10$ there.
There are $149$ choices for a constant term and $125$ for $z$.
Group pairs of constant terms by their sums, and match two pairs
to obtain the four entries in sorted order. For each pair of
degrees in the list, require twice the gcd to exceed $11$, or
$11\cdot23$ if both are prime to $23$, by Theorem~\ref{loc:pr:gcd}
($466$ lists).

\item For the members at $23$ require that their total contribution
to the constant norm, plus $2b+2b^2$ if the special pair occurs,
be at most $10$. Require each special degree to occur as a pair.
Let $W_{23}$ be the sum of the two signed columns at $23$.
Require $\langle V,W_{23}\rangle=0$ ($406$ lists).
Indeed on $\U_{23}$ we have
$23 S_{23}\e_0=23\e_0-W_{23}$ after restriction. The other
entries are at degrees divisible by eleven. Thus the assertion
follows by taking the inner product with $V$.
For a constant term at $23$ use $\eta$ in $W_{23}/2$.
For a pair special there the sum of the two entries of $W_{23}/2$
is $-s(1+2b)$ with the parameters at $23$. The two corresponding
entries of $V$ agree by Galois symmetry.

\item At each $q\mid P_{11}$ intersect the subsums of
$1,-z,x_1,x_2,x_3,x_4$ containing $1$ and divisible by the
$q$-part of $P_{11}$. Every resulting position is principal at
$q$ at every place by Proposition~\ref{loc:fi:signed}. For each pair $d_i,d_j$
put $g=\gcd(d_i,d_j)$ and $l=\operatorname{lcm}(d_i,d_j)$.
Take $M$ equal to eleven times the product of those $q$ where
a member with larger $q$-part is forced principal. At equal valuation
either member suffices. Require
\[
 \operatorname{dist}(g,M\ZZ)<\min(g,D/l)
\]
when one member is the special term or a constant term of unique
degree ($57$ lists). Indeed $S$ at the pair is then rational.
For a special term use that it is fixed away from eleven and
that the entry is unramified at eleven by Theorem~\ref{loc:pr:gcd}.
Now apply Lemma~\ref{loc:so:gcd}.

\item Choose the positions also in $\U_7$. Use $t_i=0$ for the
others and the nonzero least absolute residue of $d_i$ modulo
seven for those chosen. If the special label occurs, so does
its mate. Require
\[
  2t_1^2+\sum_{i=2}^5 t_i^2\le6,\qquad
  \sum_{i=1}^5 c_i t_i=-1 .
\]
The first position denotes the special term. The second equation
follows as for $W_{23}$ by using the one signed column at seven.
There are $47$ choices in all. Require $d_i\mid t_iP$ ($45$).

\item For each chosen $i$ with $729\mid d_i$, apply \eqref{loc:co:three}
to its block at three. Since $\lambda_i(A)$ is a unit there,
all labels of the block have $3$-part $729$ in their degrees.
Indeed $DS_{A,Y}$ is divisible by $P$ and a label of full $3$-part
is a singleton by Lemma~\ref{pre:modlem}. The block excludes $0$.
Ignore the terms divisible by seven, which contribute zero.
Thus among the five positions retain as possible members only $j$
with $3$-part $729$, $7\nmid d_j$ and, if $t_j\ne0$,
\[
                  t_jd_i\equiv t_i d_j\pmod{2187}
\]
by \eqref{loc:co:cong}. If all retained terms have $t_j\ne0$,
some nonempty subsum of their $c_j t_j$ must be zero by
\eqref{loc:co:three}. This leaves $29$ choices.
\end{enumerate}
\subsubsection{Seven ordinary character obstructions}
The following signed terms are impossible with the indicated
additional principal memberships. For $27945$ take the special
term at eleven. Otherwise take a constant term of unique degree
in the list. Membership at seven means $t_i\ne0$.
\[
\begin{array}{c|c|c}
\text{term}&\text{additional primes}&\text{lists assigned}\\\hline
 -7776&\varnothing&1\\
 -10350&5&4\\
 -11340&\varnothing&4\\
 -14904&7&5\\
 27945&7&5\\
 40250&\varnothing&7\\
 558900&3,5,7&2
\end{array}
\]
The program assigns a list to the first applicable
position in the list, starting with the special term.

Here are the precise ordinary tests, with integer certificates
in the supplement. For a degree $n$ express the forgotten character
as a nonnegative integral sum of Galois orbit sums of nontrivial
irreducibles. For $27945$ first remove one $896$ contributing
$\rho_i$ at eleven. The remaining $896$ constituents come in pairs.
Allow the two $20608$ constituents individually. These are the only
other ordinary characters with nontrivial Galois action at eleven,
and agree off orders eleven and twenty-two. The remaining
characters are taken as orbit sums because the special label
is fixed away from eleven.

Impose the degree and the prescribed $H_{11}$, and use $H_7=t_i$
when membership is required. Also $H_7=0$ when $7\mid n$.
Indeed $H_7$ is the coordinate of the image of
$\e_X+\e_B+\e_C$ by $7S_7$, and the coordinate label is locally
fixed at seven and distinct from $X,B,C$. At order $23$ take
the least absolute residue of $n$, by \eqref{loc:co:signed} and
Proposition~\ref{loc:lt:gram}. For the remaining classes, omitting
orders eleven and twenty-two, put $u=D/f_g$ and $h=\gcd(n,u)$.
The integer value $b_g$ of the whole character satisfies
\begin{equation}\label{loc:co:ineq}
 b_g\equiv n \pmod{\displaystyle\frac{n}{h}
             \prod_{\substack{q\text{ additional}\\q\nmid u/h}} q},
 \qquad e\, b_g^2 < f_g^2 ,
\end{equation}
where $e=2$ for the special case and $1$ otherwise. Indeed
$ub_g/n$ is integral and congruent to $u$ at the additional
primes. The bound is the strict row norm bound, using the
unit column and, in the special case, both conjugate labels.

For each row of the resulting integer system, project the affine
lattice of equations and congruences onto the row by the Euclidean
algorithm. Intersect the resulting progression with the row
bounds and repeat to stability. For $10350$ this already gives an
empty intersection. In the other six cases the supplement supplies
positive integer combinations of inequalities giving $0\ge b>0$.
For an intermediate bound the combination includes the inequality
asserting that the previous step in its progression is attained or
improved upon. Its contradiction justifies the new bound. There
are eight such intermediate bounds in total.

\subsection{The last list}
The sole remaining list is
\[
 z=-368000,\quad (x_j)=(-670680,26082,91125,185472),
 \quad (t_i)=(0,0,0,-1,0).
\]
Write $Y$ for the label of degree $91125$, $Z$ for that of
degree $670680$, and $W,W'$ for the two special labels.
The latter three are outside the principal block at seven,
since they have twist one and are distinct from $X$.
They are fixed by the local Galois permutations at seven.

The two other constant degrees $26082,185472$ are divisible
by seven. Remove their coordinate vectors from either $V$.
The result $\e_0+\e_W-\e_Z+\e_Y$, or its version with $W'$,
is fixed by $S_7$. Here $\e_0,\e_Y$ are in the principal block.
Projecting off that block gives
$v_W=v_{W'}=v_Z$.

The $3$-part of $91125$ is $729$.
As in the projection test, the block of $Y$ at three contains
neither $0$ nor $W,W'$. In \eqref{loc:co:three}, $Y$ contributes one
and the two terms divisible by seven contribute zero. Hence $Z$
must occur, with $u_3^{\mathsf t}v_Z=1$ since $v_Z(A)=0$ and
its signed entry is $-1$. But $670680\equiv3\bmod7$, contradicting
Lemma~\ref{loc:co:short}.

\section{The Lyons group}\label{loc:ly:sec}

Put $D=|G|=2^8 3^7 5^6\cdot7\cdot11\cdot31\cdot37\cdot67$. The file
\checkfile{verify_ly.py} verifies all the finite list and congruence
calculations below.

For the primes $q$ below, write $qm=|C_G(H)|$ with $H$ a
Sylow $q$-subgroup, $P=D/(qm)$, $r=[N_G(H):C_G(H)]$ and
$k=(q-1)/r$.
\[
\begin{array}{c|rrrrr}
 q&31&37&67&11&7\\\hline
 m&1&1&1&6&24\\
 k&5&2&3&2&1\\
 r&6&18&22&5&6
\end{array}
\]

We use the signed notation of \eqref{loc:fi:num}. Recall that
$a$ is a signed divisor of $m$ with $a\equiv1\bmod q$ and $a\ne-m$.
For $k=1$ omit the special term in the degree sum and use
$\sum_jv_j^2=r$. For $m=1$ a label of degree prime to $q$
outside $\U_q$ has degree $D/q$ by Proposition~\ref{loc:lt:gram}.

\subsection{Intersecting the lists}
Start at $31$. Use $b,z,x_j,v_j$ for the corresponding
parameters until further notice. The only possible shapes are
\[
 (b;(v_j))=(-1;1,1),\quad(0;2,1),\quad(0;1,1,1,1,1).
\]
Since $m=1$ and $31\nmid d_Y$, all absolute degrees here
divide $D/31$. No nonunit in $\U_{31}$ has a trivial constituent
after forgetting. In fact a class size prime to $31$ comes
only from the identity and the order-$31$ classes.

Besides the ordinary trivial character, the characters nonzero
on the order-$31$ classes are the following.
\[
 \begin{array}{c|rrrrr}
  \text{degree}&120064&381766&4997664&38734375&43110144\\\hline
  \text{number}&2&1&1&1&5\\
  \text{restriction}&1&1&-1&-1&-\rho_i
 \end{array}
\]
Thus $x_j\ge120064v_j$ or $x_j\le-4997664v_j$. For a constant
restriction the five exceptional multiplicities must coincide,
using $\sum\rho_i=-1$ and linear independence of the $\rho_i$.
Similarly $z\le-43110144$ or $z\ge4\cdot43110144$, since positive
sign requires four exceptional constituents and negative sign
requires one.

\subsubsection{The first filters}
At $q=37,67$, every position of degree $d$ prime to $q$ must
belong to $\U_q$, since $D/q$ is divisible by $31$. A constant
there has coefficient the least absolute residue $t$ of $d\bmod q$.
It contributes $t^2$ to a sum of squares bounded by $r-1$ at $q$. For $d=|z|$
the contribution is $5t^2$, since the $31$-special labels are fixed by
the $q$-local Galois permutations and cannot be $q$-special.
A $31$-constant of coefficient magnitude $v$ can be $q$-special
only if $kv^2\le5$ and
\[
 d\equiv\pm r(1+kh)\pmod q
 \quad\text{for some }h\text{ with }2h+kh^2\le r-1 .
\]
Here $h$ is the special parameter at $q$, with $h\ge0$ if $k=2$.
Indeed the entire $q$-orbit must then occur among the $31$-constants.

With these individual tests there are $215,159$ signed choices for
$v=1,2$ and $109,109$ choices of $z$ for $b=0,-1$ respectively.
For each pair of nonunit positions of absolute degrees $d,e$ impose
\begin{equation}\label{loc:ly:gcd}
 2\gcd(d,e)>31\prod_{\substack{q\in\{37,67\}\\ q\nmid de}} q ,
\end{equation}
by Theorem~\ref{loc:pr:gcd}. The dimension equation in \eqref{loc:fi:num}
now gives $129$ lists, all with $b=0$ and five unit magnitudes.
For reproducibility, in the two short shapes one can fix $z$ and
the first $x$ and solve for the second. For the long shape sort
the $x$'s, putting odd entries first. Match
$z-1-x_1-x_2$ against $x_3+x_4+x_5$ and check \eqref{loc:ly:gcd}.
If $z$ is even, $x_1$ is necessarily odd.

\subsubsection{A simultaneous equation}
On one of these lists form
\[
 V=\e_0-\operatorname{sgn}(z)\e_Z+
       \sum_{j=1}^5\operatorname{sgn}(x_j)\e_{Y_j}
\]
using any one $31$-special label $Z$. By Proposition~\ref{loc:fi:signed}
this vector is fixed by $S_q$ for $q=37,67,11,7$. For each such
$q$ put $t=(q\e_0-qS_q\e_0)/k$. Taking the inner product
with $V$ and using $t_0=1$ gives
\begin{equation}\label{loc:ly:cross}
 -\operatorname{sgn}(z)t_Z+\sum_j\operatorname{sgn}(x_j)t_{Y_j}=-1.
\end{equation}
Here the entries of $t$ on $\U_q$ are the constant coefficients
and $-s(1+kh)/k$ on the special orbit of sign $s$ and parameter $h$,
as follows from \eqref{loc:fi:shape}. All other entries
relevant to \eqref{loc:ly:cross} vanish, since the remaining principal
degrees at $q$ are divisible by $31$.

For precision the following describes the complete filter at each
$q$. Try all signed divisors $a\equiv1\bmod q$ of $m$, $a\ne-m$.
If $k\ge2$, allow any $h$ in the preceding range and either
no special positions or $k$ positions among the $Y_j$ of the
same degree $d$, with $d\mid aP$ and $sd\equiv r(1+kh)\bmod q$.
Each other entry of degree $d$ is either zero or its nonzero least
absolute residue $t_Y$ modulo $q$, subject to $d\mid aP t_Y$ in
the latter case. Zero is disallowed when $m=1$ and $q\nmid d$.
The sum of squares of the chosen constant coefficients, counting
the coefficient of $Z$ five times, is at most $r-1-2h-kh^2$
for $k\ge2$ and at most $r$ for $k=1$. Require \eqref{loc:ly:cross}.
These are necessary conditions even if other labels occur in
$\U_q$. The successive counts are
\[
\begin{array}{c|rrrrr}
 &\text{initial}&37&67&11&7\\\hline
 \text{lists}&129&90&66&8&2 .
\end{array}
\]
The final lists both have $z=-43110144$. Their signed constants are
\begin{align*}
 &(-115660224,-4997664,120064,120064,77307615),\\
 &(-117920000,-4997664,120064,2379840,77307615).
\end{align*}

\subsection{Eliminating the final two lists}
In the second list the unique position of degree $120064$ is
Galois fixed. Therefore its forgetful character is rational by
the formula for $S_{X_g,Y}$ and Galois symmetry on the $Y$ index.
Its value one on the order-$31$ classes forces it to be one of
the two ordinary irreducibles of that degree, by the restriction
table. But on an order-$11$ class their values are
$2\sum_{j\in R}\zeta_{11}^j$ and its conjugate, with
$R=\{1,3,4,5,9\}$. These are distinct, a contradiction.

In the first list let $U$ have degree $115660224$. At $7$
equation \eqref{loc:ly:cross} gives $U\in\U_7$ with coefficient one,
since every other nonunit degree in this list is divisible by
seven. As $d_U\mid aD/168$ and $a\equiv1\bmod7$ divides $24$,
only $a=-6,8$ remain.
For a principal label $A$ of nontrivial $7$-part of twist,
\begin{equation}\label{loc:ly:value}
 \lambda_U(A)=d_A/d_U,\qquad d_A=|a|D/168 .
\end{equation}
Indeed $(S_7)_{A,U}=\operatorname{sgn}(a)/7$ by the one-class
formula of Proposition~\ref{loc:so:one}. The compression of $S_{7'}$
to the principal block has $A$ row $(a/24)\e_A^{\mathsf t}$
by Lemma~\ref{loc:pr:principal}. Multiplication gives \eqref{loc:ly:value}.

The label $U$ belongs to the principal block at both two and three. In fact
for each $\ell=2,3$ the sum $\sum_Y d_Y V_Y$ restricted to that
block is divisible by the full $\ell$-part of $D$ by
Proposition~\ref{loc:fi:signed}. Of the $32$ subsums including the unit
but omitting $U$, none is divisible by $256$ or by $2187$.
For $a=-6$ the quotient $d_A/d_U$ is odd while $d_A$ is even.
For $a=8$ the same contradiction occurs at three. Thus
\eqref{loc:ly:value} is impossible by principal block congruence.

% 50linear
\section{Small support in the linear groups}\label{sec:linear}

We now turn to the linear groups of unbounded rank. We will prove
that for every $n\ge1280$ the character ring $\ch(\PSL_n(q))$ has a
unique categorification over $\CC$ up to tensor equivalence.
The proof uses a transvection $u$ in two
different ways. The class of $u$ gives a simple summand $X_u$ of
$I(\one)$ with small degree, and evaluation at $u$ gives a
Verlinde eigenvalue on every simple of the center. Comparing
these two uses of $u$ in the balancing identity will force a
central lift of the nontrivial constituent on projective points.

This section determines the form of the character of $X_u$.
We include a more general result for matrices of bounded rank
after subtraction of a scalar. Section~\ref{sec:unitary}
will treat the specialization argument simultaneously in the
linear and unitary groups. Section~\ref{sec:firsthook} will
deduce recognition from the lift.

Fix a prime power $q$ of characteristic $p$. Throughout this section
$G=\PSL_n(q)$, $S_n=\SL_n(q)$ and $L_j=\GL_j(q)$,
where $L_0=1$. We inflate the characters $\chi_Y$ to $S_n$.
Recall from \eqref{pre:ost} that, for any simple $Y$ of $\Z$,
\begin{equation}\label{lin:two}
 \sum_{[g]}\frac{|\chi_Y(g)|^2}{f_g^2}\le1,\qquad
 \frac{d_{X_g}\chi_Y(g)}{d_Y}\ \text{is an algebraic integer}.
\end{equation}

For a character $\rho$ of $L_j$ let $J_j^n(\rho)$ denote the
restriction to $S_n$ of the parabolic induction from
$L_j\times L_{n-j}$ of $\rho\boxtimes\one$, using the
stabilizer of a $j$-space. It has the value formula
\begin{equation}\label{lin:J}
 J_j^n(\rho)(x)=\sum_{\substack{xW=W\\\dim W=j}}\rho(x|_W).
\end{equation}
We omit the superscript at $n$ and write $\gb{n}{j}$ for the number of $j$-spaces.

\begin{theorem}\label{lin:smallrank}
Let $u\in G$ be represented by $1+N$, where $N^2=0$ and
$\rank N=k\ge1$. Suppose that
\[
 n\ge32(2k+1)^4,\qquad\text{or that}\qquad k=1,\quad n\ge18.
\]
There is a unique ordinary character $H$ of $L_{2k}$ such that
\[
 \chi_{X_u}=J_{2k}^n(H),\qquad
 H(1)=\gb{2k}{k}|L_k|,\qquad \langle H,\one\rangle=1.
\]
Every scalar $a\in\FF_q^\times$ with $a^n=1$ acts trivially
in $H$.
\end{theorem}

In particular, $\chi_{X_u}(x)=0$ whenever a lift of $x$ has
no invariant $2k$-space. For $k=1$, the permutation character
on lines occurs as a subcharacter of $\chi_{X_u}$. In fact the
trivial summand of $H$ alone contributes the permutation
character on planes, which contains the permutation character
on lines by Lemma~\ref{lin:mackey} below.

The statement reduces the unknown ordinary character to a
group of dimension independent of $n$. It does not identify
the tensor structure of $\C$ or assert that $H$ is determined
by $n,q,k$ across different categorifications.

\subsection{Characters of bounded level}
Let $\tau$ be the permutation character of $S_n$ on the vector
space $\FF_q^n$, including zero. The level of a simple character
is the least $j$ for which it occurs in $\tau^j$. We use the
following explicit description of the part of the character
ring of level at most $l$ when $n>2l$.

For $h\le j$ define $D_{hj}\rho$ on $L_h$ by taking invariants
in $\rho$ under the subgroup of $L_j$ fixing a given $h$-space
pointwise. The setwise stabilizer acts on these invariants
through $L_h$. In particular $D_{jj}=\Id$.

\begin{lemma}\label{lin:mackey}
For $0\le j\le l$ there are linear maps $B_j^n$ on character
groups taking the irreducibles of all the $L_j$ to distinct
irreducibles of $S_n$, with
\begin{equation}\label{lin:tri}
 J_j^n(\rho)=\sum_{h=0}^j B_h^n(D_{hj}\rho).
\end{equation}
The images of irreducibles at $j$ are exactly the characters
of level $j$.
\end{lemma}
\begin{proof}
For $i,j\le l$ the orbits on pairs of subspaces are indexed by
the dimension $h$ of their intersection. The joint stabilizer
maps onto the pairs of invertible maps on the two spaces preserving
and agreeing on the intersection. Indeed one first extends the
two maps to the sum and then adjusts the determinant on a
nonzero complement. Mackey's formula gives
\[
 \langle J_i^n(\rho),J_j^n(\sigma)\rangle
  =\sum_{h=0}^{\min(i,j)}
               \langle D_{hi}\rho,D_{hj}\sigma\rangle .
\]
Here one takes invariants under the two pointwise stabilizers
before pairing over $L_h$. Define $B_j^n$ by \eqref{lin:tri}
in increasing order. The formula shows inductively that the
part subtracted at step $j$ is the full projection to the
earlier irreducibles. The remainders for $\rho\in\Irr L_j$
are ordinary characters with identity Gram matrix.
Finally, $\tau^j$ acts on linear maps $\FF_q^j\to\FF_q^n$.
Sorting them by kernel gives
\[
 \tau^j=\sum_{i=0}^j\gb{j}{i}J_i^n(\mathrm{Reg}_{L_i}).
\]
This proves the level assertion.
\end{proof}

All three operations $J_j^n,B_j^n,D_{hj}$ preserve the action
of the scalars $a$ with $a^n=1$. For $D_{hj}$ one may lift a
scalar to the same scalar on the whole space. Thus descent
to $G$ can be imposed throughout.

If $\chi_Y$ has level at most $l$, meaning this for every
constituent, we have a unique expansion
\begin{equation}\label{lin:exp}
 \chi_Y=\sum_{j=0}^l J_j^n(\gamma_j),\qquad
 d_Y=\sum_{j=0}^l h_j\gb{n}{j},\qquad h_j=\gamma_j(1).
\end{equation}
Here $\gamma_j$ is a virtual character of $L_j$ and $\gamma_l$
is an ordinary character, possibly zero. Write $\|\gamma\|_d$
for the degree obtained by replacing all its irreducible
multiplicities by their absolute values. From \eqref{lin:tri},
\begin{equation}\label{lin:absolute}
 \|\gamma_j\|_d\le |h_j|+2\sum_{i>j}\|\gamma_i\|_d .
\end{equation}
Indeed $\gamma_j+\sum_{i>j}D_{ji}\gamma_i$ is an ordinary
character, and taking invariants cannot increase this norm.

\subsection{An estimate smaller than the gap between degrees}
For $0\le j\le l$, take $x_j=\Id_j\oplus\beta$ with $\beta$
irreducible of degree $r=n-j$ and determinant one. We assume
$r\ge 12$. There are at least $q^{r-1}/(2r)$ choices up to
conjugacy in $L_r$. More generally, a prescribed nonzero norm
in $\FF_{q^r}^\times$ has $(q^r-1)/(q-1)$ preimages. At
most $\sum_{d=1}^{\lfloor r/2\rfloor}q^d\le2q^{r/2}$ lie
in proper subfields. Use multiplication by each remaining
element and divide by $r$ for Frobenius conjugacy.

Passing to $G$ leaves at least $q^{n-j-2}/(2n)$ classes.
Their centralizer orders are at most $|L_j|(q^{n-j}-1)$.
Indeed, in taking the projective quotient the increase from
lifts centralizing up to a scalar is at most the size of
the scalar kernel, canceled by the quotient itself.
For our $x_j$ the values in \eqref{lin:exp} are independent of
$\beta$, as every invariant space of dimension at most $l$
lies in the first summand. Thus \eqref{lin:two} gives
\begin{equation}\label{lin:test}
 t_j:=\chi_Y(x_j)=\sum_{i=0}^j\gb{j}{i}h_i,\qquad
 |t_j|\le\sqrt{2n}\,q^{n/2+j^2-j/2+1}.
\end{equation}
Gaussian binomial inversion now gives
\begin{equation}\label{lin:bound}
 h_j=\sum_{i=0}^j(-1)^{j-i} q^{\binom{j-i}2}\gb{j}{i}t_i,
 \qquad |h_j|\le4(j+1)\sqrt{2n}\,q^{n/2+j^2+1}.
\end{equation}
For inversion, substitute \eqref{lin:test} and use
$\prod_{s=0}^{a-1}(1-q^s)=0$ for $a>0$ in the finite
$q$-binomial theorem. The estimate follows from
$\gb{j}{i}\le4q^{i(j-i)}$ and
$i^2+i(j-i)+\binom{j-i}{2}\le j^2$.
Here $\prod_{s\ge1}(1-2^{-s})>1/4$, as seen by retaining
the first two factors and bounding the remaining product
below by $1-\sum_{s\ge3}2^{-s}$.

\begin{proposition}\label{lin:uniqueness}
Suppose $l\ge2$ and $n\ge4l^2+12$, or $l=2$ and $n\ge18$.
Among simple central labels with forgetful images of level
at most $l$, the dimension $d_Y$ determines the entire list
of integers $h_j$. This holds even across different
categorifications.
\end{proposition}
\begin{proof}
The successive ratios of the Gaussian binomials in \eqref{lin:exp} are
\[
 \frac{q^{n-j+1}-1}{q^j-1}>R:=q^{n-2l+1}.
\]
For $j<l$ we have $2|h_j|<R-1$. Indeed for $n\ge4l^2+12$
this follows from \eqref{lin:bound}, since
$q^{n/2-l^2-1}> 9l\sqrt{2n}$ in this range. The last inequality
holds at $l=2$, $n=4l^2+12$, and the exponential side grows
faster first along this boundary and then with $n$.
For $l=2$, \eqref{lin:test} bounds both $|h_0|$ and $|h_1|$
by $\sqrt{2n}\,q^{n/2+1}(1+\sqrt q)$. Twice this is less
than $q^{n-3}-1$ already at $n=18,q=2$, and the ratio
improves as either increases.
Subtract two expressions \eqref{lin:exp} of equal degree.
At the largest differing index the absolute difference of
the integer coefficients is at least one. All earlier terms
combined are smaller by geometric summation, a contradiction.
\end{proof}

\subsection{The range of the parabolics}
Let $g\in G$ have a lift $a x\in S_n$ with
$a\in\FF_q^\times$ and $\rank(x-1)=k\ge1$. Delete the Jordan
blocks of size one at eigenvalue one from $x$, leaving $x_0\in L_t$.
Then
\[
 x\simeq x_0\oplus\Id_{n-t},\qquad k\le t\le 2k .
\]
Indeed the number of remaining blocks at eigenvalue one is
$e=t-k\le k$. Put $l=2k$.

\begin{theorem}\label{lin:support}
Suppose $n\ge32(l+1)^4$, or $k=1$ and $n\ge18$. Then
\[
 \chi_{X_g}=\sum_{j=t}^{l}J_j^n(\gamma_j),\qquad
 \gamma_t(1)=|x_0^{L_t}|.
\]
All $\gamma_j$ are virtual characters trivial on the scalar
kernel in the sense that every constituent is trivial there.
The top coefficient $\gamma_l$ is an ordinary character. The
degrees $\gamma_j(1)$ are exactly those in the expansion of the
permutation character on the conjugacy class of $g$.
\end{theorem}

\subsection{The class size and level}
For later use we record
\begin{equation}\label{lin:class}
 d_{X_g}=|x_0^{L_t}|\gb{n}{t} q^{(n-t)(2k-t)} .
\end{equation}
The $L_n$-class remains one $S_n$-orbit since the centralizer
maps onto the determinant group. No additional scalar
identifications occur, since the eigenvalue with eigenspace
dimension $n-k>n/2$ is unique.
The centralizer of $x$ in $L_n$ has order
$|C_{L_t}(x_0)|\,|L_{n-t}|\,q^{2e(n-t)}$.
Indeed the upper right block takes values in $\ker(x_0-1)$
and the lower left block vanishes on $\im(x_0-1)$, which contains
this kernel. The upper left block preserves the kernel and the
image. Thus the block matrix is invertible exactly when both
diagonal blocks are invertible, as is seen using the filtration
by the kernel, then the kernel plus the trivial summand, then the
whole space. This proves \eqref{lin:class}.

The simpler bound $d_{X_g}\le q^{2kn}$ follows by factoring
a rank-$k$ matrix through $\FF_q^k$. We claim that all the
constituents of $\chi_{X_g}$ have level at most $l$.
Indeed by \cite[Theorem 1.2 and Lemma 8.2 of the preprint]{GLT}
an irreducible of level $i<n/2$ has degree at least
$q^{i(n-i)}/(q-1)$, while one of level at least $n/2$
has degree greater than $q^{n^2/4-3}$. The latter bound
and $q^{(l+1)(n-l-1)}/(q-1)$ both exceed $q^{ln}$ for the
parameters here.

\subsection{The degrees of the coefficients}
Compare with $\Rep(G)$. For that category the summand indexed
by $g$ forgets to the permutation character on the class,
since the center consists of equivariant vector bundles on
$G$ for conjugation and $I(\one)$ has trivial fibers of rank
one. Inversion of a class gives the same permutation character.
By Proposition~\ref{lin:uniqueness}, \eqref{lin:exp} has the same
degrees in the two categories.
For the permutation character we compute the numbers in
\eqref{lin:test} by counting the conjugates commuting with $x_j$.
Commutation in $G$ implies ordinary commutation of lifts here,
by the unique large eigenspace of $a x$. After removing $a$,
a commuting conjugate acts identically on the irreducible block
of $x_j$, since a nonidentity scalar over the extension field
would give rank at least $n-j>k$ for the difference from the
identity. Consequently
\begin{equation}\label{lin:samples}
 t_j=\begin{cases}
 0 & j<t,\\
 |(x_0\oplus\Id_{j-t})^{L_j}| & j\ge t .
 \end{cases}
\end{equation}
In particular $h_j=0$ for $j<t$, and $h_t=|x_0^{L_t}|$.
Since $t_j\le q^{j^2}$, inversion and \eqref{lin:absolute} give
\begin{equation}\label{lin:height}
 |h_j|\le4(j+1)q^{j^2},\qquad
 \|\gamma_j\|_d\le 3^{l-j}\,4(l+1)q^{l^2}.
\end{equation}

\subsection{Removing the virtual terms of degree zero}
For $r\ge 3$ let $P_r$ be the product of the full prime-power
factors of $q^r-1$ for which the underlying prime $\ell$ has
$\ord_\ell(q)=r$. We will use
\begin{equation}\label{lin:cyclo}
 P_r\ \ge\ \Phi_r(q)/r\ >\ q^{\varphi(r)}/(4r),
 \qquad \varphi(r)\ge\sqrt{r/2}.
\end{equation}
For the first inequality, a nonprimitive prime dividing the
cyclotomic value can occur only if $r=\ord_\ell(q)\ell^b$
with $b>0$, and then to exponent one. For odd $\ell$ this
follows by taking valuations in the cyclotomic factorization
of $q^r-1$ and using
$v_\ell(q^{d m}-1)=v_\ell(q^d-1)+v_\ell(m)$ for
$d=\ord_\ell(q)$. For $\ell=2$ and $q$ odd the only
possibility for $r>2$ is a power of two, with value
$q^{r/2}+1\equiv2\bmod 4$. Each such prime is the largest prime
factor of $r$. The second bound follows from
$\Phi_r(q)=q^{\varphi(r)}\prod_{d\mid r}(1-q^{-d})^{\mu(r/d)}$
and the product estimate after \eqref{lin:bound}. The totient bound
follows by multiplying the prime-power bounds for
$\varphi(r)^2/r$, whose only factor below one can be $1/2$.

Suppose inductively that the $\gamma_i$ for $i<j$ are zero,
where $j<t$. Fix $y\in L_j$. Complete $y$ to $y\oplus\beta$
in $S_n$ by an irreducible block of degree $r=n-j$ with the
required determinant, and call the image $v\in G$.
By \eqref{lin:J} and the induction hypothesis
$\chi_{X_g}(v)=\gamma_j(y)$.

For every prime in $P_r$, the class size $d_{X_v}$ is prime to
that prime, since the determinant-one multipliers on the
irreducible block already supply the full part of $|G|$.
Here $r>n/2$ and the scalar quotient has order prime to
$P_r$. In contrast, $P_r$ divides $d_{X_g}$ by the centralizer
order above, since both $t$ and $n-t$ are smaller than $r$.
By \eqref{lin:two}, $\gamma_j(y)/P_r$ is an algebraic integer.

In the stated large range, $P_r>3^l\,4(l+1)q^{l^2}$.
Indeed $r\ge n/2$, and
\[
 \sqrt{n}/2>l^2+\log_2(16n(l+1)3^l)
 \quad(n\ge32(l+1)^4,\ l\ge2).
\]
To see this, at the lower endpoint the logarithm is
$9+5\log_2(l+1)+l\log_2 3$, at most $9+7l$.
Use $\sqrt8(l+1)^2>l^2+9+7l$ for $l\ge3$ and check $l=2$
directly. The difference between $\sqrt n/2$ and $\log_2 n$
is increasing in this range. By \eqref{lin:height}, all conjugates
of $\gamma_j(y)/P_r$ have modulus less than one. It vanishes.

For $k=1$ the only issue is $j=1<t=2$, since a virtual
character of $L_0$ of degree zero is zero. Here $\gamma_2$
has degree $q^2-1$ by \eqref{lin:samples} and
$\|\gamma_1\|_d\le 2(q^2-1)$ by \eqref{lin:absolute}. For $q=2$
we have $\gamma_1=0$ since $L_1=1$. For $q\ge3$ and $r=n-1\ge17$
one has $P_r>2(q^2-1)$. For clarity, \eqref{lin:cyclo} suffices
if $3^{\varphi(r)-2}>8r$. For $17\le r\le90$ other than $18$,
$\varphi(r)\ge8$, and for $91\le r<210$, $\varphi(r)\ge r/4$ since
there are at most three distinct prime factors. For $r\ge210$
use $\sqrt{r/2}$ in \eqref{lin:cyclo}. At $r=18$ the estimate works
for $q\ge4$ with $q$ in place of $3$, and
$P_{18}=703$ for $q=3$ by $\Phi_{18}(3)=703$.
This again proves vanishing and finishes Theorem~\ref{lin:support}.
\qed

\begin{proof}[Proof of Theorem~\ref{lin:smallrank}]
For square-zero $N$ the nontrivial Jordan blocks have size
two, so $t=2k=l$. Thus only the ordinary coefficient $\gamma_l$
survives. In dimension $2k$ such a matrix $N$ has image equal
to kernel. Choose that $k$-space and an isomorphism from the
quotient onto it, giving $\gb{2k}{k}|L_k|$ possibilities.
The trivial multiplicity follows from adjunction for $I$ and
ordinary Frobenius reciprocity in $J_l^n$. Uniqueness follows
from Lemma~\ref{lin:mackey}.
\end{proof}

\subsection{Degree polynomials}
Let $T$ be an indeterminate, $T_0=q^n$ and
\[
 C_j(T)=\frac{\prod_{i=0}^{j-1}(T-q^i)}{|L_j|},\qquad
 P_Y(T)=\sum_{j=0}^m h_j C_j(T),\qquad h_j=\gamma_j(1).
\]
Thus $C_j(T_0)=\gb{n}{j}$ is the Gaussian binomial and
$P_Y(T_0)=d_Y$. For an object of level $m$ the polynomial
$P_Y$ has degree $m$ with positive leading coefficient. Put
$b_Y=P_Y(1)=h_0$. It equals $\chi_Y(g)$ for $g$ represented by
any irreducible determinant-one block of size $n$ when $m<n$.

Write
\[
 \chi_Y=\sum_{j=0}^l J_j(\gamma_j)
       =\sum_{j=0}^l B_j^n(\eta_j),\qquad
 \eta_j=\sum_{i=j}^l D_{ji}\gamma_i .
\]
By Lemma~\ref{lin:mackey}, the $\eta_j$ are ordinary and
$\eta_m=\gamma_m\ne0$ at the top level $m$. We use
$\|\cdot\|_1$ for the sum of absolute coefficients of a polynomial.
The next observation turns divisibility at $q^n$ into polynomial
divisibility. It will be used only for $l=2$ and $4$.

\begin{proposition}\label{lin:root}
Let $Y$ be simple central, of forgetful level $1\le m\le l$, with
$l\ge2$ and $\|\gamma_j\|_d\le q^b$ for all $j$, where $b\ge0$.
Assume
\[
 B=b+2l^2,\qquad n\ge (4l+2)(B+1)+6l^2 .
\]
Then
\begin{equation}\label{lin:roots}
 P_Y(T)=c T^a\prod_{i\in E}(T-q^i),\quad
 c>0,\quad E\subseteq\{0,\dots,2m-1\},\quad a+|E|=m.
\end{equation}
If $b_Y\ne0$, then $1\in E\subseteq\{1,\dots,m\}$.
Moreover $P_Y$ divides $(T-1)(T-q)V(T)$ for the transvection
polynomial in \eqref{lin:unip} below.
\end{proposition}
\begin{proof}
Set $A=|L_l|$ and $P=A P_Y\in\ZZ[T]$. We have
$\|P\|_1\le q^B$. Indeed $A\le q^{l^2}$, $\|C_j\|_1\le 4$
by $\prod_{i=0}^{j-1}(1+q^i)\le q^{j(j+1)/2}$ and
$|L_j|\ge q^{j^2}/4$, and $4(l+1)\le q^{l^2}$.

We first note that, for $N\in\ZZ[T]$ with
$\deg N\le m+4l$ and $\|N\|_1\le q^{B+5l^2}$,
\begin{equation}\label{lin:lift}
 P(T_0)\mid N(T_0)\quad\Longrightarrow\quad
 P\mid N\ \text{in }\mathbb Q[T].
\end{equation}
Indeed, in each step of division multiply the current polynomial
by the leading coefficient of $P$ before subtracting an integer
monomial multiple of $P$. The norm grows by a factor at most
$2q^B$ per step. After at most $4l+1$ steps the remainder $R$
has degree less than $m$ and
\[
 \|R\|_1\le q^{(4l+1)(B+1)+B+5l^2}<T_0/2 .
\]
Since $|P(T_0)|>T_0^m/2$, we must have $R(T_0)=0$, and the
coefficient bound then implies $R=0$.

For $m<r\le2m$ take $g_r$ represented by the identity on an
$(n-r)$-space and an irreducible block of size $r$ and determinant
one on the complement. A generator of the norm-one subgroup
has degree $r$, since its order exceeds the size of the
multiplicative group of any proper subfield. Every invariant space
of dimension at most $m$ lies in the first summand. Hence
\[
 \chi_Y(g_r)=P_Y(T_0/q^r),\qquad
 d_{X_{g_r}}=\frac{T_0^r\prod_{i=0}^{r-1}(T_0-q^i)}
                         {q^{r^2}(q^r-1)} .
\]
The latter formula uses the centralizer $L_{n-r}\times
\FF_{q^r}^\times$. The determinant is unrestricted there,
and the unique large eigenspace prevents scalar identifications.
The Verlinde quotient is rational, hence integral. Apply
\eqref{lin:lift} with
\[
 N(T)=q^{rm}P(T/q^r)\,T^r\prod_{i=0}^{r-1}(T-q^i).
\]
The additional exponent in the norm bound is at most
$rm+r(r+1)/2\le5l^2$.
Thus a nonzero root $\alpha$ of $P$ either belongs to
$\{1,q,\dots,q^{r-1}\}$ or forces $\alpha/q^r$ to be a root.
Iteration with $r=m+1$ proves that every nonzero root is $q^i$
for an integer $i\ge0$. If $i\ge2m$, the $m$ choices of $r$
force $m$ distinct smaller roots, which is impossible.
Taking $r=2m$ now shows that all nonzero roots are simple.
When $b_Y\ne0$, $i=0$ is excluded and any $i>m$ is excluded
by taking $r=i$.

It remains to force the root $q$ when $b_Y\ne0$.
Let $u$ be a transvection. Then
$d_{X_u}=(T_0-1)(T_0-q)/(q(q-1))$ and
$\chi_Y(u)=V(T_0)$ where
\begin{equation}\label{lin:unip}
 V(T)=P_Y(T/q)+
 \sum_{j=2}^m \gamma_j(u_j)\, T q^{-j} C_{j-2}(T/q^2).
\end{equation}
Here $u_j$ is a transvection in $L_j$. Invariant $j$-spaces
either lie in the fixed hyperplane or contain the image line of
$u-1$ and are not contained in that hyperplane. In the latter
case their intersection with the hyperplane modulo this line
has dimension $j-2$, with $q^{n-j}$ choices of the lift of the
remaining direction. Also $\gamma_j(u_j)\in\ZZ$, since all
nonidentity powers of $u_j$ are conjugate.
Thus \eqref{lin:lift} applies with
$N=(T-1)(T-q)q^{3l} A V(T)$, an integer polynomial.
Indeed $\|A V\|_1\le 2q^B$ by the same bound as for $P$,
so $\|N\|_1\le q^{B+3l+4}$.
If neither $1$ nor $q$ is a root of $P$, then $P_Y\mid V$.
Comparison of leading terms gives $V=q^{-m}P_Y$. This contradicts
integrality of $q^{-m}d_{X_u}$, since the transvection class size
is prime to $p$.
\end{proof}

\subsection{The transvection square}
Assume $n\ge1280$, let $u$ be a transvection and set $X=X_u$.
By Theorem~\ref{lin:smallrank}, $\chi_X=J_2(K)$ with $K$ an ordinary
character of degree $q^2-1$. Thus
\[
 P_X(T)=\frac{(T-1)(T-q)}{q(q-1)},\qquad b_X=0.
\]
Here and below $\chi\le\psi$ in character order means that
$\psi-\chi$ is ordinary. Since every irreducible of $L_2$
occurs in its regular character, we have
$\chi_X\le q^2\tau^2$.
If $Y$ is simple in $X^2$, then $\chi_Y\le q^4\tau^4$.
Using the kernel decomposition of $\tau^4$ in the proof of
Lemma~\ref{lin:mackey} and $\gb{4}{j}|L_j|\le q^{4j}$, we obtain
\begin{equation}\label{lin:lowbounds}
 \eta_j(1)\le5q^{20},\quad
 \|\gamma_j\|_d\le 2^{4-j}\,5 q^{20}\le q^{30}
 \qquad(0\le j\le4).
\end{equation}
Indeed taking invariants decreases dimension, and the second
bound follows from the first by descending induction.
Proposition~\ref{lin:root} applies with $l=4$, $b=30$ if $Y$
has positive level.

% 51unitary
\section{Specialization and unipotent hooks}\label{sec:unitary}

The argument in this section depends on the first terms of
the Hall product. Its uniform form explains why the two series
lead to different conclusions. The sign of a hook character
on a long cycle distinguishes them.

Let $\eps=+1$ or $-1$, put $Q=\eps q$ for a prime power $q$,
and use
\[
 (L_i,S_i)=(\GL_i(q),\SL_i(q))\quad\text{or}\quad
 (\GU_i(q),\SU_i(q)),
\]
respectively. Here $\GU$ denotes the full isometry group.
Put $L_0=1$, $G=S_n/Z(S_n)$ and assume
\[
 n\ge1280\quad\text{if }\eps=1,\qquad
 n\ge10^6\quad\text{if }\eps=-1.
\]
Write $H_i$ for the unipotent character with partition
$(n-i,1^i)$, restricted to $S_n$ and viewed on $G$. Thus
$H_0=\one$. For the class of a transvection $u$ put $X=X_u$.
We continue to inflate characters of $G$ to $S_n$.

\begin{theorem}\label{lin:unitlift}
The square of $X$ contains a simple $Y$ with $\theta_Y=1$
and $\chi_Y=H_m$ for $m=1$ or $2$. In particular $Y$ stays simple
under the forgetful functor.
In the linear case one can take $m=1$.
In the unitary case one can take $m=2$ if $n$ is even.
Whenever the construction gives $m=1$, $\C$ is tensor equivalent
to $\Rep_{\CC}(G)$.
\end{theorem}

For the unitary series this leaves open the possibility that the
construction gives only the hook $(n-2,1,1)$. We make no deduction
of tensor equivalence from that hook.

\subsection{The Hall product and evaluation at smaller ranks}
Let $\omega$ denote the permutation character on vectors in the
linear case and the reducible Weil character in the unitary case.
Thus
\[
 \omega(g)=\eps^n Q^{\dim\ker(g-1)} .
\]
Level at most $l$ on $S_n$ means occurrence in some $\omega^a$
with $0\le a\le l$, or a sum of such constituents. We use the following results of \cite{GLT}, with the numbering of the cited preprint. On $L_n$ these
occurrences define \emph{true} level. If $2l<n$, restriction
to $S_n$ is a bijection on irreducibles of true level at most
$l$ onto those of level at most $l$, preserving the index
\cite[Corollary 9.3]{GLT}.

For a virtual character $\rho$ of $L_i$, write
\[
 J_i^n(\rho)=\rho\star\one_{n-i}
\]
using the Hall product, that is, parabolic induction in the
linear case and Lusztig induction for $L_i\times L_{n-i}$ in
the unitary case. We omit the superscript at rank $n$ and
restrict to $S_n$ as needed. The class formula uses the cycles
on eigenvalues under $z\mapsto z^Q$. Each cycle has a partition
of Jordan block sizes. Sum over pairs of types of total sizes
$i,n-i$, multiplying the two input values by the product,
over cycles of length $d$, of the Hall polynomials for the
two input partitions and the output partition, at $Q^d$.
See \cite[\S4, especially Proposition 4.4]{GLT}. For a single
primary component this counts invariant subspaces in the
linear case. The same Hall polynomials are evaluated at negative $Q$ in the
unitary case, with the indicated cycle powers.

For $i\le l$ and $\rho\in\Irr L_i$, $J_i(\rho)$ contains exactly
one irreducible of level $i$, with coefficient $\pm1$.
These top constituents run bijectively through that level.
All other terms have lower level, with coefficients $\pm1$
when nonzero. Indeed the arguments of \cite[Propositions 3.5
and 4.6, Theorems 3.6 and 4.7]{GLT} separate the partition for
the eigenvalue one on the dual side. By Pieri's rule one adds
a horizontal strip of size $n-i$ to this partition. The
unique result with first row of length $n-i$ is obtained by
prepending that row. The top sign is independent of $\rho$.
This follows by applying $J_i$ to the regular character. By \cite[Propositions 3.3 and 4.5]{GLT} the highest power of
$\omega$ in the resulting expression is $\eps^{i(n-i)}\omega^i$.

Thus for any character $\chi_W$ of level at most $l$ we have
a unique expression
\begin{equation}\label{lin:pol}
 \chi_W=\sum_{i=0}^l J_i(\gamma_i),\qquad
 P_W(T)=\sum_{i=0}^l \gamma_i(1) C_i(T),\qquad
 C_i(T)=\frac{\prod_{a=0}^{i-1}(T-Q^a)}
                   {\prod_{a=0}^{i-1}(Q^i-Q^a)} .
\end{equation}
Here $\gamma_i$ are virtual characters. If the exact level is $m$,
then $\eps^{m(n-m)}\gamma_m$ is ordinary nonzero.
In particular $\deg P_W=m$. The formula at the identity gives
$d_W=P_W(Q^n)$ and all $P_W(Q^j)$, $j\ge0$, are integers by
the Gaussian binomial identity. For later use define a virtual
character on $L_j$ by
\begin{equation}\label{lin:spec}
 \chi_W^{[j]}=\sum_{i\le\min(j,l)} J_i^j(\gamma_i).
\end{equation}
On any matrix $z\oplus\beta$ of determinant one with $z\in L_j$
and $\beta$ a single regular cycle of length $n-j>\max(l,j)$, the
value of $\chi_W$ equals $\chi_W^{[j]}(z)$. The long cycle cannot
contribute to the first input of the Hall product.
In particular put $b_W=P_W(1)$, the value on a single long
cycle of size $n$. These values are multiplicative whenever
the levels in question are smaller than $n/2$.

In the linear case these formulas agree with \eqref{lin:J}.
The degree $P_W(Q^j)$ can be
zero without the virtual character $\chi_W^{[j]}$ vanishing
identically. For simple central objects we will obtain the
stronger vanishing by using primitive prime divisors.
\subsection{Two estimates}
For $r=n-j$ with $j<n/4$, at least $q^{r-1}/4$ elements
of the cyclic group of order $q^r-\eps^r$ have both a prescribed
determinant and cycle length $r$. Indeed the determinant
power $1+Q+\cdots+Q^{r-1}$ maps onto the group of order
$q-\eps$. At most $\sum_{d\le r/2}(q^d+1)$ elements have
shorter cycles. The remaining cycles give distinct semisimple
classes of $L_r$, with centralizer the cyclic torus itself.
These are the regular single-cycle types of the ordinary
class parametrization. Equivalently, a single cycle gives a
rational maximal torus with eigenvalues $z,z^Q,\ldots,z^{Q^{r-1}}$,
of which the distinct eigenvalues give regular elements.
These facts also apply to even $r$ in the unitary case, when
one cycle corresponds to a pair of dual primary components.

For fixed $z\in L_j$ one obtains at least $q^{r-1}/(4r)$ classes
in $S_n$ by completing the determinant. Their centralizers
there have size at most $|L_j|(q^r+1)\le 4q^{j^2+r}$.
The last bound uses $|L_j|=|\prod_{a<j}(Q^j-Q^a)|\le2q^{j^2}$
by the order formula. Thus for any complex linear combination
$\chi$ of characters of level at most $l<\min(r,n/2)$,
\begin{equation}\label{lin:density}
 |\chi^{[j]}(z)|\le4\sqrt n\,q^{(j^2+1)/2}\|\chi\|,
\end{equation}
where the norm is the character norm on $S_n$.
This follows by using only those classes in the squared norm.

Let $u_i$ be a transvection in $L_i$, and $u=u_n$.
The class is closed under inversion and has size
\begin{equation}\label{lin:d}
 d_X=D_u(Q^n),\qquad D_u(T)=\frac{(T-1)(T-Q)}{Q(Q-1)}.
\end{equation}
In the linear case count rank-one nilpotents. In the unitary
case each isotropic line gives $q-1$ transvections, and there
are $(q^n-(-1)^n)(q^{n-1}-(-1)^{n-1})/(q^2-1)$ such lines.
Conjugation by the full isometry group is transitive, since
rescaling a generator of the line scales the parameter by a
norm. The centralizer has full determinant on a complement to
the transvection plane. Projectivization makes no identification
of different scalar multiples with the unipotent lift.

\begin{lemma}\label{lin:trans}
The character $\chi_X$ has level two, $P_X=D_u$ and $b_X=0$.
In the unitary case, for $1\le t<n/8$ we have
\[
 \|\chi_X^t\|\le q^{2t^2+9t+3}.
\]
\end{lemma}
\begin{proof}
We have already proved the linear assertion. In the unitary case,
as $d_X<q^{2n}$, the lower bounds in \cite[Theorem 1.2]{GLT}
exclude every level $i\ge3$. Indeed they give at least
$q^{i(n-i)}/(2(q+1))$ below $n/2$, and more than
$(2/3)q^{n^2/4-3}$ from $n/2$ onward.

For $j=0,1$ take $z=1$ in the cycle construction. At least
$q^{n-j-1}/(4n(q+1))$ classes remain in $G$ after dividing
by the scalar kernel. Their centralizer sizes are bounded
by $4q^{j^2+n-j}$ even projectively, since the increase in
centralizers up to scalars is at most the scalar kernel size,
canceled by the quotient.
Unitarity of the $S$-column at $X$ and \eqref{pre:ost} give
\[
 |P_X(Q^j)|\le 4q^{j^2+n-j}
     \sqrt{4n(q+1)/q^{n-j-1}}<q^{2n/3}.
\]
Consequently $|h_0|,|h_1|<2q^{2n/3}$ for
$h_i=\gamma_i(X)(1)$. In \eqref{lin:pol} we have
$D_u=(q^2-1)C_2$. The ratio
$|C_i(Q^n)/C_{i-1}(Q^n)|$ exceeds $q^{n-5}$ for $i=1,2$,
so equality of the degrees at $Q^n$ first forces $h_2=q^2-1$
and then $h_1=h_0=0$ by integrality.

In particular $\gamma_2$ is ordinary of degree $q^2-1$.
For irreducible input at level two, Pieri's rule above gives
at most three terms in $J_2$ and at most two in $J_1$.
Since $\chi_X$ is ordinary, the sum of the negative multiplicities
in $\gamma_1$ in absolute value is at most $3(q^2-1)$.
All characters of $L_1$ are linear and $h_1=0$, so the positive
sum is the same. Thus the total multiplicity of $\chi_X$
is at most $15(q^2-1)\le q^6$. Each of its constituents
occurs in $\one+\omega+\omega^2$, giving a character bound.

For $0\le i\le2t$, $|\omega|^2$ is the permutation character on
vectors. To bound $\|\omega^i\|^2$ we therefore
count orbits on $i$-tuples. In rank $a$ of the tuple, the
kernel has at most $4q^{2a(i-a)}$ choices. There are at most
$q^{a^2}$ Hermitian forms on the quotient. The two data classify
the orbits by Witt extension. Determinants can be adjusted on a
nondegenerate subspace of the orthogonal complement because
$2i<n$. Thus $\|\omega^i\|^2\le4(i+1)q^{i^2}$. We used
$\prod_{j\ge1}(1-2^{-j})>1/4$ for Gaussian binomials.
The triangle inequality gives
\[
 \|\chi_X^t\|\le q^{6t}3^t\sqrt{4(2t+1)}\,q^{2t^2}
             \le q^{2t^2+9t+3}.
\]
\end{proof}

\subsection{Balancing before specialization}
Take a simple $Y\subset X^t$, where $t=2$ in the linear case and
$1\le t\le6$ in the unitary case. Put $P=P_Y$, $m=\deg P\le2t$.
The character at a transvection is given by the following version
of \eqref{lin:unip}.
\begin{equation}\label{lin:V}
 V(T)=P(T/Q)+\sum_{i=2}^m
             \gamma_i(u_i)\, T Q^{-i} C_{i-2}(T/Q^2).
\end{equation}
We have $V(Q^j)=\chi_Y^{[j]}(u_j)$ for $j\ge2$, with the
same notation at $j=n$. The two counts used in \eqref{lin:unip} for the
linear groups are polynomial identities in the field size.
The Hall formula therefore gives the unitary case by
specialization at $Q=-q$. All $\gamma_i(u_i)$
are rational integers by conjugacy of the nonidentity powers.

Put $B=D_uV/P$. By \eqref{pre:ost}, $B(Q^n)=\lambda_Y(X)$,
so this rational number is an integer. For $k\ge1$ such that
$2(k+t)<n/2$, introduce the polynomial
\[
 R_k(T)=\sum_{Z\subset X^k}\sum_{W\subset ZY}
                \xi_{Z,Y,W}P_W(T).
\]
The sums count multiplicities and
$\xi_{Z,Y,W}=\theta_W/(\theta_Z\theta_Y)$. All $W$ in this
sum have level at most $2(k+t)$. The balancing axiom identifies
$R_k(Q^n)$ with the trace of double braiding on $X^kY$.
Since $X=X^*$, dualizing the first variable in the modular
matrix just reindexes the outer sum. Thus
$R_k(Q^n)=d_Y\lambda_Y(X^k)=P(Q^n)B(Q^n)^k$ and
\begin{equation}\label{lin:power}
 E_k(Q^n)=0,\qquad
 E_k(T)=P(T)^{k-1}R_k(T)-(D_u(T)V(T))^k .
\end{equation}
The point of taking a power is that $R_k(Q^j)$ is an algebraic
integer for every $j\ge0$. If \eqref{lin:power} remains true at
$Q^j$ with $P(Q^j)\ne0$, the negative valuation of $B(Q^j)$
must be absorbed by a single factor $P(Q^j)$, independently of $k$.

\begin{lemma}\label{lin:balance}
In both series, $B$ is a polynomial of degree two.
In the unitary series put $k=\lfloor\sqrt n/4\rfloor\ge250$.
Then $E_k=0$ as a polynomial, and for $0\le j\le14$ one has
\begin{equation}\label{lin:small}
 |\chi_Y^{[j]}(z)|<q^k\qquad(z\in L_j).
\end{equation}
\end{lemma}
\begin{proof}
In the linear case, apply Proposition~\ref{lin:root} and
\eqref{lin:lowbounds} if $m>0$. For $m=0$ the assertion is immediate.
In either series the leading coefficient in \eqref{lin:V} is that
of $P$ times $Q^{-m}$, since all summands in the sum have degree
at most $m-1$. Thus it suffices in the unitary case to prove
$E_k=0$. Indeed the orders at the roots of $P$ force $P\mid D_uV$
since $k>m$.

Write $R=R_k$, $E=E_k$, $l=2(k+6)$, so $16k^2\le n<16(k+1)^2$.
For a polynomial let $\|\cdot\|_1$ denote the sum of absolute
coefficients. For interpolation at any $a+1$ consecutive powers
$Q^j$, $j\ge0$, each Lagrange basis polynomial has norm at most
$80$. Indeed for the polynomial at node $Q^i$ take the product
of $(1+q^j)/|Q^i-Q^j|$ over the other nodes. After taking out
$q^{\max(i,j)}$ from each denominator an upper bound is
\[
 \prod_{j\ge0}(1+q^{-j})\prod_{s\ge1}(1-q^{-s})^{-2}.
\]
The first product is less than $5$, as one sees by retaining
the factors through $j=3$ and bounding the tail by
$\exp(1/8)$.
By \eqref{lin:density}, \eqref{lin:V} and Lemma~\ref{lin:trans}, for
$0\le j\le14$,
\[
 |\chi_Y^{[j]}(z)|\le 4\sqrt n\,q^{129+197/2}<q^k.
\]
The last inequality uses $4\sqrt n<16(k+1)$, first at $k=250$
and then by monotonicity. This gives the required bound for $P$.
Interpolate $P,V$ at indices $0,\dots,m$ and $2,\dots,m+2$
respectively, obtaining
$\|P\|_1,\|V\|_1\le q^{k+11}$.

In any embedding of the cyclotomic field of twists,
the corresponding sum of $\xi_{Z,Y,W}\chi_W$ has norm at most
$\|\chi_X^{k+t}\|$. This follows by bounding each irreducible
multiplicity in absolute value. The specialized dimensions are
integers, so we may apply \eqref{lin:density} to these sums at
indices $0,\ldots,l$. Thus
\[
 \|R\|_1\le 80(l+1)\cdot 4\sqrt n\,
 q^{(l^2+1)/2+2(k+6)^2+9(k+6)+3}<q^{5k^2}.
\]
Here $l=2k+12$ and $k\ge250$. As $\|D_u\|_1\le 4$, it follows
that $\|E\|_1<q^{7k^2}$ in all embeddings.

Every coefficient of
\[
 \big(q^{40}|L_{12}|\big)^k\, |L_l|\, E
\]
is an algebraic integer. Indeed $|L_i|$ is the absolute denominator
in the formula for $C_i$ and divides $|L_{12}|$ for $i\le12$.
The substitutions in \eqref{lin:V} require at most $36$ extra powers
of $q$ and $q-\eps$ divides $|L_{12}|$.
For the factor $D_u$, use $(q-\eps)^k\mid |L_l|$ since $l\ge k$.
The multiplier is smaller than $q^{6k^2}$ because
$|L_i|\le2q^{i^2}$. Every conjugate of the cleared polynomial
therefore has norm less than $q^n$. Since it vanishes at
$Q^n$, its constant coefficient is divisible by $q^n$ and hence
zero by the algebraic norm. Repeating after division by $T$
proves $E=0$.
\end{proof}

\subsection{Vanishing at the small ranks}

\begin{proposition}\label{lin:hooks}
Let $Y$ be as in Lemma~\ref{lin:balance}.
Suppose $b_Y<0$ in the linear case, or $b_Y\ne0$ in the unitary
case. Then
\[
 \theta_Y=1,\qquad \chi_Y=|b_Y|H_m.
\]
\end{proposition}
\begin{proof}
In level zero, adjunction gives a canonical label of degree
one, which must be the unit since $G$ has trivial center.
Suppose now $m>0$. With the notation of Lemma~\ref{lin:balance}, $P(1)\ne0$
implies $B(1)=0$. Its leading coefficient gives
\[
 B(T)=\frac{(T-1)(T-\alpha)}{Q^{m+1}(Q-1)}
 \qquad(\alpha\in\mathbb Q).
\]
For $p=\operatorname{char}\FF_q$ write $v$ for its valuation
normalized by $v(q)=1$. As $B(Q^n)$ is a rational integer,
$v(\alpha)\ge m+1$. Thus $v(B(Q^j))=j-m-1\le-1$ for
$1\le j\le m$. We will prove in both cases that
\begin{equation}\label{lin:hookzeros}
 P(Q^j)=0\qquad(1\le j\le m).
\end{equation}
In the unitary case, if $P(Q^j)\ne0$, Lemma~\ref{lin:balance} gives
$P(Q^j)B(Q^j)^k=R_k(Q^j)$, an algebraic integer. Yet the left
side has negative valuation by \eqref{lin:small}. This proves
\eqref{lin:hookzeros} in that case.

We first record how a zero implies vanishing of the whole
character in both series. Let $1\le j\le m$ and suppose $P(Q^j)=0$.
Write $r=n-j$ and let $M_r$ be the product of the full prime
powers of $Q^r-1$ over primes $\ell$ with $\ord_\ell(Q)=r$.
For $r>2$,
\begin{equation}\label{lin:prim}
 M_r\ge |\Phi_r(Q)|/r>q^{\varphi(r)}/(16r).
\end{equation}
The proof of \eqref{lin:cyclo} applies also at $Q=-q$,
using in addition $\prod_{i\ge1}(1+2^{-i})<4$.
In the unitary range $M_r>q^k$ since $r\ge16k^2-12$ and
$16r\le256(k+1)^2$. In the linear range $M_r>q^{40}$ for
$r\ge1276$. Indeed $\varphi(r)^3/r^2\ge2/9$ by multiplying over
prime powers, with only the primes two and three contributing
factors less than one, and $(2r^2/9)^{1/3}-\log_2(16r)>40$
throughout this interval.

At each of these primes, $P(Q^j)=0$ implies that $d_Y=P(Q^n)$
is divisible by the full power in $M_r$ because the denominators
in \eqref{lin:pol} are prime to $\ell$. Complete any $z\in L_j$
to $z\oplus\beta\in S_n$ as in \eqref{lin:spec}, and call its image
$g\in G$. The cyclic torus on the long cycle contains the
full Sylow $\ell$-subgroup of $G$ by the order formula, since
$r>n/2$ and $\ell\nmid q-\eps$. Thus $d_{X_g}$ is prime to
$\ell$. Equation~\eqref{pre:ost} shows that
$\chi_Y^{[j]}(z)/M_r$ is an algebraic integer. All conjugates
are values on powers of the completed element with exponents
prime to its order. The long cycle still has length $r$. Thus
\eqref{lin:small} bounds the conjugates by $q^k$ in the unitary case.
In the linear case, \eqref{lin:J} and \eqref{lin:lowbounds} give the
bound $4(j+1)q^{j^2/4}q^{30}<q^{39}$ by counting subspaces.
Taking norms proves
\begin{equation}\label{lin:fullzero}
 P(Q^j)=0\quad\Longrightarrow\quad\chi_Y^{[j]}=0
 \qquad(1\le j\le m).
\end{equation}

\smallskip
\noindent\emph{The sharper estimate for the linear series.}
Suppose \eqref{lin:hookzeros} fails in this series and put
$M=-P(1)\in\ZZ_{>0}$. By Proposition~\ref{lin:root},
\[
 P(T)=M T^{m-|E|}\prod_{i\in E}\frac{T-q^i}{q^i-1},
 \qquad 1\in E\subseteq\{1,\ldots,m\}.
\]
Since the leading coefficient is positive and $P(1)<0$, $|E|$
is odd. As $m\le4$ and $E$ is proper, $m=2,3$ or $4$.
Choose the least $j\in\{1,\ldots,m\}\setminus E$, so $j\ge2$.

For $m=2$, $P(1)=-M$ and $P(q)=0$ give
$\gamma_0=-M$ and $\gamma_1=M\one$ by \eqref{lin:fullzero}.
The top coefficient $\gamma_2$ is ordinary by Lemma~\ref{lin:mackey}.
Thus $\chi_Y$ contains $M$ copies of the nontrivial irreducible
constituent on projective points. Consequently
\[
 M\le \langle\chi_X^2,J_1(\one)\rangle
   \le 11(q^2-1)^2<q^8.
\]
For the middle bound use Mackey's formula on ordered pairs
of planes and a line. Each orbit contributes at most the fiber
dimension $(q^2-1)^2$. There are four
possibilities for disjoint planes, namely a line outside their
sum, in either plane, or in the sum with both components nonzero.
For planes meeting in a line there are five possibilities,
including the common line. For equal planes there are two.
Basis changes give transitivity, adjusting determinant on a
complement. Now $P(q^2)=M q^3$.

For $m=3$, $E=\{1\}$. Thus $P(q^2)=Mq^5$ and
$\eta_3(1)=M|L_3|/(q-1)$ by the leading coefficient.
By \eqref{lin:lowbounds},
\[
 M\le\frac{5q^{20}}{q^3(q^2-1)(q^3-1)}<q^{15}.
\]

For $m=4$ the leading coefficient of $P$ is at most $1/(q^2(q-1)^2)$, that of $D_u(T)^2$.
Indeed grouping pairs of planes in $J_2(K)^2$ by their span
gives a sum of $J_i$ of ordinary characters. The contribution
in dimension four has fiber induced from the two copies of
$K$ at the block diagonal subgroup. Its degree is
$|L_4|/(q^2(q-1)^2)$ and it contains $\gamma_4$ by the triangular
description in Lemma~\ref{lin:mackey}. Thus $E=\{1\}$ is
impossible, as this would give leading coefficient $M/(q-1)$. Write $E=\{1,s,t\}$ with $s<t$.
Then
\[
 M\le\frac{(q^s-1)(q^t-1)}{q^2(q-1)}<q^{s+t-2}.
\]
For $(s,t)=(2,3),(2,4),(3,4)$, respectively, the absolute values
of $P(q^j)/M$ from the above formula are
\[
 q^{10},\qquad
 \frac{q^9}{(q+1)(q^2+1)},\qquad
 \frac{q^7}{(q^2+q+1)(q^2+1)} .
\]

Choose $k=13$ for $m=2,4$ and $k=10$ for $m=3$.
We have shown
\[
 0<|P(q^j)|<
 \begin{cases}
 q^{13} & m=2,4,\\
 q^{20} & m=3.
 \end{cases}
\]
Furthermore $|D_u(q^j)V(q^j)|<q^{46}$ by the same subspace
bound used in \eqref{lin:fullzero} and $D_u(q^j)<q^7$.
For $R_k$ in \eqref{lin:power} we have, in every embedding,
\[
 |R_k(q^j)|\le q^{493+n/64}.
\]
Indeed the norm of the sum of the $\xi_{Z,Y,W}\chi_W$, also
after conjugating the weights, is bounded by $\|\chi_X^{k+2}\|$
by taking absolute values of multiplicities. Since
$\chi_X^{k+2}\le q^{30}\tau^{30}$ and $60<n$, the orbit count
on $60$-tuples of vectors gives
\[
 \|\chi_X^{k+2}\|^2\le q^{60}\langle\tau^{60},\one\rangle
 =q^{60}\sum_{h=0}^{60}\gb{60}{h}
 \le q^{60}\cdot244 q^{900}<q^{968}.
\]
Apply \eqref{lin:density} with $j\le4$ and use
$4\sqrt n<2^{n/64}$. This proves the bound since the
individual $P_W(q^j)$ are rational integers.

Let $\mathcal O$ be the integers of a cyclotomic field containing
the twists. Set
\[
 A_l=\prod_{i=1}^l(q^i-1),\qquad
 H=A_4^{k-1} A_{30}<q^{10(k-1)+465}.
\]
Then $H E_k(T)\in\mathcal O[1/p][T]$. Indeed the prime-to-$p$
denominator of $C_i$ divides $A_i$, and $V$ uses only further
powers of $q$ beyond $A_4$. For the second term in $E_k$,
$(A_4(q-1))^k$ divides $H$, since
$A_{30}/A_4$ is divisible by $(q-1)^{26}$.
Thus $E_k(q^n)=0$ gives
\[
 H E_k(q^j)\in(q^{n-j}-1)\mathcal O[1/p].
\]
The left side is an algebraic integer by the subspace formulas,
so divisibility holds in $\mathcal O$, as $q^{n-j}-1$ is prime
to $p$. In every embedding the preceding bounds give
\[
 |H E_k(q^j)|<
 \begin{cases}
 q^{585}(q^{156+493+n/64}+q^{598}) & k=13,\\
 q^{555}(q^{180+493+n/64}+q^{460}) & k=10 .
 \end{cases}
\]
Both are less than $q^{n-j}-1$ for $n\ge1280$. The algebraic
norm gives $E_k(q^j)=0$, hence $R_k(q^j)=P(q^j)B(q^j)^k$.
But $v(B(q^j))\le-1$ for $k=13$ and $v(B(q^2))=-2$ in the
cubic case $k=10$. Thus the right side has negative valuation
in both cases. This contradiction proves \eqref{lin:hookzeros}.

\smallskip
\noindent\emph{Inverting the specialized characters.}
By \eqref{lin:fullzero}, $\chi_Y^{[j]}=0$ for $1\le j\le m$.
Define $A_i$ on
$L_i$ to be zero off the semisimple elements and, on a semisimple
element with cycle multiplicities $a_f$ and cycle lengths $d_f$,
put
\[
 A_i=\prod_f(-1)^{a_f}Q^{d_f\binom{a_f}2},\qquad A_0=1 .
\]
This is the Steinberg character up to sign. Indeed the
semisimple centralizer factors have defining parts
$q^{d_f\binom{a_f}2}$. Their split ranks are $a_f$ in the
linear case and, in the unitary case, $a_f$ for even $d_f$
and $\lfloor a_f/2\rfloor$ for odd $d_f$. The usual Steinberg
value formula \cite{Ca} thus gives precisely this assertion,
with the global sign determined by the degree.

For every $s>0$,
\begin{equation}\label{lin:inverse}
 \sum_{i=0}^s J_i^s(A_i)=0.
\end{equation}
In fact on a cycle of length $d$ with $b$ Jordan blocks the
Hall count for a semisimple submodule of multiplicity $h$ is
the Gaussian binomial $\genfrac{[}{]}{0pt}{}{b}{h}_{Q^d}$.
This is the subspace count in the kernel on the primary
component, evaluated as a polynomial. The corresponding sum
with coefficients $(-1)^h Q^{d\binom h2}$ vanishes by the
binomial formula. Multiplication over the cycles proves
\eqref{lin:inverse}.

Now $\chi_Y^{[j]}=0$ at $1\le j\le m$ implies recursively
$\gamma_i=b_Y A_i$ for $0\le i\le m$. By Pieri's rule
$J_i^n(A_i)$ for $1\le i<n$ has just the constituents
$H_{i-1},H_i$, each with coefficient $\pm1$ before restriction.
The adjacent coefficients cancel by \eqref{lin:inverse} at $s=n$.
Therefore the partial sum through $m$ equals $\pm H_m$, and
positivity gives $\chi_Y=|b_Y|H_m$.

Finally suppose $\ell\mid\ord(\theta_Y)$. Choose two distinct
degrees $r_1,r_2>n/4$ summing to $n$, avoiding the one possible
value $\ord_\ell(Q)$ when $\ell\ne p$. Use in each degree a
cycle of primitive prime order as supplied by \eqref{lin:prim}
(the same estimate gives existence for $r_i>n/4$).
The resulting determinant-one element $s$ has order prime to
$\ell$. For any $\ell$-element $x$ commuting with its projective
image, $s$ projectively is a power of $sx$. Raising eigenvalues
to a power and multiplying by a scalar of order dividing $q-\eps$
cannot increase their cycle lengths under $z\mapsto z^Q$.
Consequently no lift of $sx$ has a cycle of length $\le m$.
The Hall formula gives $\chi_Y(sx)=b_Y$ throughout the sum
\eqref{pre:section}, a contradiction.
\end{proof}

\subsection{The hook forced by the unit}
The unit occurs once in $X^2$, since transvections are inverse
closed and \eqref{pre:ost} gives self-duality. By Lemma~\ref{lin:trans}
the sum of the $b_Y$ over this square is zero, so some $Y$ has
$b_Y<0$. Fix one such $Y$. Proposition~\ref{lin:hooks} implies
$\chi_Y=a H_m$ with $a=|b_Y|$. Moreover
\[
 0<\dim\Hom_{\Z}(YX,X)
   \le\dim\Hom_{\Z}(YX,I(\one))=\langle\chi_Y,\chi_X\rangle ,
\]
where $I$ denotes induction and $X=X^*$. Thus $m\le2$ and $m>0$.
By \eqref{lin:hookzeros}, $P_Y$ is a constant times
$\prod_{j=1}^m(T-Q^j)$. Since $P_Y(Q^n)>0$, $b_Y$ has sign
$(-1)^m$ in the linear case and $(-1)^{nm+\lfloor m/2\rfloor}$
in the unitary case. This proves the assertions about the choice
of index in Theorem~\ref{lin:unitlift}.

In the linear case $m=1$ and $a\le q^{30}$ by \eqref{lin:lowbounds}.
The proof that $a=1$ in that case is given in
Section~\ref{sec:firsthook}.

For the rest of this subsection we are in the unitary case.
Suppose a nonunit canonical $X_g$ occurs in $YY^*$. Then
$X_g\subset X^4$, and $b_{X_g}=0$ by Proposition~\ref{lin:hooks},
since its image contains the trivial character once and it
is not the unit. Every simple $V$ of $X_gY$ belongs to $X^6$.
If $b_V\ne0$, then $\chi_V$ is a multiple of a hook by
Proposition~\ref{lin:hooks}. But
\[
 0<\dim\Hom_{\Z}(VY^*,X_g)
   \le\dim\Hom_{\Z}(VY^*,I(\one))=\langle\chi_V,\chi_Y\rangle ,
\]
forcing the same hook as for $Y$. Thus every nonzero $b_V$
is negative. At least one occurs since $Y\subset X_gY$,
contradicting $b_{X_gY}=0$. It follows that
\[
 a^2=\langle\chi_Y,\chi_Y\rangle
     =\dim\Hom_{\Z}(YY^*,I(\one))=1 .
\]
The same argument excludes nonunit canonical labels in $YY$
by using $X_g Y^*$ instead. Here $\chi_{Y^*}=\chi_Y$, since
the hook is real, also seen from \eqref{lin:inverse}. Hence $Y^*=Y$.

% 52additional
\section{The first hook and tensor equivalence}\label{sec:firsthook}

Write $U=H_1$ in both series. Suppose that the simple $Y$
selected above has $\chi_Y=aU$. We already know $\theta_Y=1$.
In the linear case we first have to show that $a=1$. Then, for
both series, we will show that $Y$ centralizes itself. In this
argument the coefficient of $C_2$ in a degree polynomial keeps
track of how many constituents of nontrivial twist can occur.

\subsection{Multiplicity in the linear case}
We are in the linear series until the end of this subsection.
Here $U=J_1(\one)-\one$ is the permutation character on lines
minus the trivial character. Put $T_0=q^n$.
More generally, let $Y,Z$ be simple central objects
forgetting to $aU,a'U$ respectively, where $1\le a,a'\le q^{30}$.
Let $R$ be the permutation character of $L_2$ on ordered pairs
of distinct lines. Splitting pairs of lines according to their
span gives
\begin{equation}\label{lin:square}
 \chi_{Y Z^*}=aa'U^2=aa'\bigl(J_2(R)-U\bigr),
 \qquad R(1)=q(q+1).
\end{equation}
For any simple constituent $W$ of $YZ^*$ write
$H=\gamma_2(W)$, $h=H(1)$, $t=\langle H,\one\rangle$,
and $e=\langle\chi_W,\one\rangle$. Then $0\le H\le aa'R$ in
character order, by \eqref{lin:tri}. All scalars act trivially in
$H$, so $D_{12}H$ is a multiple of $\one$. Equation~\eqref{lin:square}
shows the same for the level-one coefficient $\eta_1$ of
each $W$. Consequently
\begin{equation}\label{lin:shape}
 \chi_W=J_2(H)+vJ_1(\one)+b_W\one,\qquad
 P_W(q)=v+b_W=e-t
\end{equation}
for some integer $v$. Here $\dim\eta_1\le aa'R(1)$ by
\eqref{lin:square}, $|v|\le aa'R(1)$ and $e\le1$. Hence all
$\|\gamma_j(W)\|_d\le q^{68}$. Proposition~\ref{lin:root} applies
with $l=2$ and $b=68$ when the level is positive.

Suppose $W\ne\one$ and $b_W>0$. It cannot have level zero,
since a simple forgetting to copies of the unit has trivial
multiplicity at most one and $X_1$ is the only canonical label
of degree one. In level one the required root $q$ would give
$b_W<0$. In level two, \eqref{lin:roots} and the sign of $b_W$
force the two roots $q,q^2$. Thus
\begin{equation}\label{lin:cost}
 h=q(q+1)b_W .
\end{equation}

Every nonunit canonical constituent in \eqref{lin:square} has
$b_W=0$ and $h=q^2-1$. To check this, a matrix over $\FF_q$
whose largest eigenspace over the algebraic closure has
dimension at most $n-2$ has centralizer algebra of dimension
at most $(n-2)^2+4$. Indeed the dimension is the sum of
squares of all column lengths in the Jordan partitions, which
sum to $n$ and are individually at most $n-2$. This formula
follows by counting maps between pairs of Jordan blocks.
The projective centralizer has size at most the linear
centralizer size, since an increase by a factor bounded by
the scalar kernel is canceled by the quotient. Thus the
class size is at least $q^{4n-12}$, using $|G|\ge q^{n^2-4}$.
This exceeds $aa'U(1)^2$. The large eigenspace of a lift of
a remaining nonidentity class is rational, by uniqueness.
Up to a scalar the lift is either a transvection or
$\Id_{n-1}\oplus c$ with $c\ne1$. The class sizes are respectively
\[
 (q^2-1) C_2(T_0),\qquad
 (q^2-1) C_2(T_0)+C_1(T_0).
\]
These follow by counting rank-one nilpotents or complementary
line and hyperplane pairs. By Theorem~\ref{lin:support} the
coefficients $h_0,h_1,h_2$ are the indicated ones.

There are $aa'$ canonical constituents, counted with
multiplicity, by taking the trivial multiplicity in
\eqref{lin:square}. Exactly $\delta=\delta_{Y,Z}$ of these are
units. The total of the $b_W$ is $aa'$ by evaluation on
an irreducible block of size $n$. The positive $b_W$ off the
unit thus sum to at least $aa'-\delta$. Summing \eqref{lin:cost}
and adding the canonical contributions gives
\[
 aa'q(q+1)\ \ge\
 (aa'-\delta)q(q+1)+(aa'-\delta)(q^2-1).
\]
This rules out $\delta=0$, proving uniqueness. Taking $Y=Z$
gives $a^2-1\le q/(q-1)\le2$, so $a=1$.
In particular $Y=Y^*$ up to isomorphism.

\subsection{Candidates for a nontrivial twist in either series}
The character $U$ is $\pm(J_1(\one)-\one)$ by \eqref{lin:inverse},
so its square has level at most two. The corresponding degree
polynomial is $(C_1-1)^2$. Indeed evaluation on the identity
of rank $j$ completed by one long cycle gives equality at
$T=Q^j$ for $j=0,1,2$, and both sides have degree at most two.
Comparing leading coefficients gives $Q(Q+1)$ as the
coefficient of $C_2$.
For each simple $W\subset Y^2$ write
\[
 \chi_W=\gamma_0+J_1(\gamma_1)+J_2(H),\qquad
 H\ \text{ordinary},\quad h:=H(1)\le Q(Q+1).
\]
The coefficients are supported on constituents trivial on all
scalars. Indeed the true-level extension of $H_1$ to $L_n$ is
trivial on scalars by the formula for $J_1(\one)$. Its square
has true level at most two, and the low irreducibles restrict
bijectively. The Hall product with the trivial character preserves
scalar action, as is seen by multiplying the eigenvalues of
a class by a scalar in the class formula. The assertion follows
by triangularity. In particular $\gamma_1$ is a multiple of
the trivial character and $H$ descends to $\overline L_2=L_2/Z(L_2)$.

Suppose $\ell$ divides $\ord(\theta_W)$. Take two large cycles
as at the end of Proposition~\ref{lin:hooks}. Since the completed
element has no short cycles throughout the $\ell$-section,
\eqref{pre:section} forces $\gamma_0=0$. Repeat with
two large cycles of total length $n-1$ and an extra fixed
line. The extra line remains the unique short cycle throughout
the section. Any short cycle must power into that single
eigenvalue, and the corresponding eigenspace of the power has
dimension one. As $\gamma_1$ is a multiple of the trivial character,
the character value now equals $\gamma_1(1)$ throughout the section.
Thus $\gamma_1=0$ as well. We have proved
\begin{equation}\label{lin:nontrivial}
 \chi_W=J_2(H),\qquad 0<h\le Q(Q+1),\qquad \langle H,\one\rangle=0 .
\end{equation}
For the last assertion, $W$ has nontrivial twist and hence
is not canonical, so $\chi_W$ has trivial multiplicity zero.
By Pieri's rule on the dual side, only the trivial input of
$J_2$ gives the trivial constituent, with coefficient $\pm1$.
In the linear case $H\le R$ in the notation of \eqref{lin:square}.
As $R$ contains $\one$ we can improve the bound there to
$h\le q(q+1)-1$.

\subsection{Primes other than the defining prime}
Suppose $\ell\ne p$. The projective centralizer of a
regular unipotent element is a $p$-group. In fact the commuting
matrices are polynomials in its Jordan nilpotent, and the constant
term in $S_n$ is a scalar killed by the quotient. A unipotent
matrix is never conjugate to a distinct scalar multiple.
The Hall formula on the single block and \eqref{pre:section}
therefore give $H(u_2)=0$.

Use \eqref{pre:section} on a unipotent $s$ of shape $(n-1,1)$.
Each commuting projective $\ell$-element lifts to a commuting
semisimple $\ell$-element by Sylow theory. The eigenvalues
$a,b$ on the long and short blocks satisfy $a^{q-\eps}=b^{q-\eps}=1$ and $a^{n-1}b=1$.
Indeed the eigenspaces of a commuting semisimple element must
be sums of whole Jordan blocks, and the distinct lengths force
the corresponding eigenvalues to be fixed under $z\mapsto z^Q$.
The ratio $c=b/a$ determines the pair up to the scalar kernel.
We claim that each occurring ratio $c\ne1$ gives exactly $q^2$
elements in the projective centralizer.

In the linear case the long block
can be chosen as the graph of a module map to the short one
and the short block as a graph in the opposite direction.
Each map has $q$ choices and their composite on the short
block is zero, so all pairs give complementary blocks. These
are all choices, since the projection of a long block onto
the original long block is invertible and a complementary
short block projects nontrivially to the original short one.

In the unitary case the short eigenline is any nonsingular line
in the fixed plane of $s$, whose radical is the last image of
the long Jordan block. Indeed $(\ker(s-1))^\perp=\im(s-1)$.
There are $q^2$ choices and the other eigenspace is the orthogonal
complement. Conversely these choices preserve projective order
and determinant.
At $x=1$ the contribution from the semisimple type in
$J_2(H)(s)$ is $h$, using the full fixed plane. For $c\ne1$
the contribution is $H(\diag(1,c))$ by the two eigenlines.
All terms of Jordan type $(2)$ vanish by $H(u_2)=0$.
These counts are exactly the Hall coefficients, equal to one
for the indicated types. Thus
\begin{equation}\label{lin:q2}
 h+q^2\sum_{c\ne1} H(\diag(1,c))=0
\end{equation}
over the occurring ratios. This forces $q^2\mid h$, impossible
in the unitary case since $h\le q(q-1)$.
In the linear case we must have $h=q^2$ since
$0<h\le q(q+1)-1$. The ordinary character $R-H$ has degree
$q$, contains the trivial character and vanishes at $u_2$.
Its invariants under the upper unitriangular subgroup of
$L_2$ therefore have dimension one. For $c\ne1$ the diagonal
element permutes all nontrivial character spaces of this subgroup
without fixed points. Hence $(R-H)(\operatorname{diag}(1,c))=1$.
As $R$ has value two there, \eqref{lin:q2} is impossible.

\subsection{The defining prime and the ribbon trace}
If $\ell=p$, complete any nonscalar semisimple $z\in L_2$ by
a single cycle of length $n-2$ and prescribed determinant. The
resulting element is regular semisimple with projective
centralizer prime to $p$. Thus \eqref{pre:section} gives
$H(z)=0$. In $\overline L_2$ the nonidentity unipotents form
one class of size $q^2-1$ and every other nonidentity element is
semisimple. Indeed the unipotents are the transvections on the
$q+1$ lines (isotropic lines in the unitary case), and a
nonsemisimple lift is a scalar times a transvection. Taking
the trivial multiplicity gives
\[
 h+(q^2-1)H(u_2)=0.
\]
This is impossible in the unitary case since $H(u_2)\in\ZZ$
and $0<h\le q(q-1)$. In the linear case the total of all the
$h$ over the constituents of $Y^2$ is $q(q+1)$, and at least
one unit of this total is used by a constituent with
$\langle H,\one\rangle=1$, since $\langle R,\one\rangle=1$.
Thus $q^2-1$ divides $h$, and since $2(q^2-1)>q(q+1)-1$
even for $q=2$, there is at most one such $W$, counted with
multiplicity.

The categorical trace of the self-braiding of $Y$ is
$\theta_Y d_Y=d_Y$ by the ribbon trace identity. The square
of the braiding on $Y^2$ acts on each $W$ by $\theta_W$.
All twist-one constituents contribute real traces. A single
constituent of multiplicity one with $\theta_W\ne1$ would
contribute a nonreal square root of $\theta_W$ times $d_W$,
which is impossible. Hence $Y$ centralizes itself.

The subcategory generated by $Y$ is therefore nontrivial and
symmetric. It is proper because the center is nondegenerate.
Proposition~\ref{pre:recognition} proves the asserted equivalence.
This finishes the proof of Theorem~\ref{lin:unitlift} and the
recognition of $\Rep_{\CC}(\PSL_n(q))$ for $n\ge1280$.
\qed

% 60crossing
\section{Recognition from one involutive crossing}\label{sec:crossing}
We turn from the center to endomorphisms of tensor powers in the
category itself. The usual flip on a representation space is natural
in both variables. The following criterion requires just one operator,
with no naturality hypothesis. We first recover a tensor functor from
representations of a general linear group. The main point is then to
pass from this algebraic group to a finite group.

In this section $\C$ may be any integral fusion category over $\CC$.
Unless indicated otherwise, traces are unnormalized categorical traces.
\begin{theorem}\label{cross:main}
Suppose $\C$ is generated as a fusion category by a simple $X$ of
dimension $d$. If some $c\in\End(X^{\otimes2})$ satisfies
\begin{equation}\label{cross:eq}
 c^2=\id,\qquad c_1c_2c_1=c_2c_1c_2,\qquad \tr(c)=d,
\end{equation}
then $\C$ is group-theoretical. Here $c_1=c\otimes\id_X$
and $c_2=\id_X\otimes c$.
\end{theorem}

In particular the last equation prescribes the dimension of the
negative eigenspace to be $\binom d2$. Equivalently one seeks
an idempotent $P$ of that trace satisfying
\begin{equation}\label{cross:idem}
 P_1P_2P_1-P_2P_1P_2=(P_1-P_2)/4 .
\end{equation}
This follows by substituting $c=\id-2P$. A trace of $-d$
is equally sufficient, by changing the sign of $c$.

\begin{corollary}\label{cross:recognition}
Let $G$ be a non-abelian finite simple group. A complex fusion
category with based Grothendieck ring $\ch(G)$ is tensor-equivalent
to $\Rep_{\CC}(G)$ if and only if \eqref{cross:eq} holds for some
nonunit simple object.
\end{corollary}
\begin{proof}
Every nonunit simple is a tensor generator. Apply Theorem~\ref{cross:main}
and Proposition~\ref{pre:recognition}. The converse follows by transporting
the ordinary flip, whose negative eigenspace has dimension $\binom d2$.
\end{proof}

This is a criterion for recognition. Existence of $P$ with
\eqref{cross:idem} involves the associativity isomorphism on $X^{\otimes3}$
and is a separate question.

\subsection{A version for a general generator}
An involution satisfying the braid relation gives
representations $\pi_n$ of the symmetric groups on $X^{\otimes n}$.
Let $\Lambda_c^n X$ be the image of the alternating idempotent
of $\CC S_n$ under $\pi_n$.

\begin{theorem}\label{cross:general}
Let $X$ be any tensor generator of $\C$, of dimension $d$.
Suppose $c$ satisfies the first two equations in \eqref{cross:eq} and
\begin{equation}\label{cross:rank}
 \dim\Lambda_c^i X=\binom di\quad(1\le i\le d+1).
\end{equation}
Then $\C$ is group-theoretical.
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{cross:main}]
By simplicity the right partial trace of $c$ is scalar on $X$.
The third equation of \eqref{cross:eq} makes it $\id_X$.
Closing a product of adjacent transpositions representing a cycle
on consecutive positions gives trace $d$, by tracing out one
position at a time. Conjugate each permutation to a product of
cycles on disjoint intervals. The trace of $\pi_n(\sigma)$ is
$d$ to the number of cycles, including singletons.
This is the ordinary permutation trace on $(\CC^d)^{\otimes n}$,
which gives \eqref{cross:rank}.
\end{proof}

\begin{corollary}\label{cross:inf}
A dominant tensor functor from the representations of a complex
reductive algebraic group to an integral fusion category makes the
latter group-theoretical if it preserves ordinary dimensions as
Frobenius--Perron dimensions.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{cross:general} to the image of a faithful
representation, with $c$ the image of the ordinary flip.
\end{proof}

We first work over $k=\overline{\FF}_p$. Here a tensor functor
between abelian tensor categories is exact and strong monoidal.
Dominance means that every target object is a subquotient of an
image. In a semisimple target this amounts to being a direct summand.

\subsection{A functor from the general linear group}

Let $\B$ be an integral fusion category over $k$.
Suppose $p>d+1$, $U$ is a tensor generator of $\B$ of
Frobenius--Perron dimension $d$, and $c$ is an involutive
Yang--Baxter operator on $U$ satisfying \eqref{cross:rank}, interpreted
using Frobenius--Perron dimensions. Only alternating idempotents
of degrees at most $d+1$ are used.
Write $V$ for the natural representation of $\GL_d$ over $k$.

\begin{proposition}\label{cross:GL}
There is a dominant tensor functor
\[
 F:\Rep_k(\GL_d)\longrightarrow\B
\]
taking $V$ to $U$ and its flip to $c$. For each $W$ one has
$\FP(F(W))=\dim_k W$.
\end{proposition}
\begin{proof}
First define the functor on the tensor powers of $V$ by the given
permutation actions. Different powers have no morphisms between
them by central weights. In degree $n$ the endomorphism algebra is
the image of $k S_n$, and the kernel is the two-sided ideal generated
by the skew-symmetrizer on $d+1$ positions, zero for $n\le d$
\cite[Theorems 4.1 and 4.2]{DP}. See also the proof of \cite[Lemma 4.8]{CEO}.
By \eqref{cross:rank} this relation holds on the target. The inclusions
of products of symmetric groups ensure compatibility with tensor
products. Extend to direct sums and summands.

This gives the polynomial part of the tilting category.
Recall the description used here. Exterior powers of $V$ are
tilting and are summands of its powers since $p>d+1$.
Tensor products of tiltings are tilting. For a partition with
at most $d$ rows, tensoring the exterior powers of column heights
gives the indecomposable tilting of that highest weight as a
summand, by the unique top weight. Inverting
$L=\bigwedge^d V$ thus gives all of $\Tilt(\GL_d)$
\cite[Appendix E]{Jan}.

We explain this last extension for a target without a braiding.
The image $D$ of $L$ has Frobenius--Perron dimension one and
is invertible. Write an object as $P L^{-a}$ with $P$ in the
polynomial part and $a\ge0$. Send it to $F(P)D^{-a}$.
A map to $Q L^{-b}$ is represented, after tensoring on the right
by $L^t$, by a polynomial map
$P L^{t-a}\to Q L^{t-b}$ for $t\ge a,b$.
Apply the functor and cancel $D^t$ on the right. This is
independent of $t$ and preserves composition. For tensor products,
move $D^{-1}$ past $F(Q)$ by the unique map obtained from the
crossing of $D$ with $F(Q)$ by inversion and cancellation.
Explicitly, for $h:D F(Q)\to F(Q)D$ the positive crossing,
use
\[
 D^{-1}F(Q)\ \simeq\ D^{-1}F(Q)D D^{-1}
 \xrightarrow{\,D^{-1}h^{-1} D^{-1}\,}
 D^{-1}D F(Q)D^{-1}\ \simeq\ F(Q)D^{-1}.
\]
These maps are natural and satisfy the two block crossing identities
by those for the polynomial crossings, with the crossing of $D$
with itself equal to the identity. Moving all negative powers to
the right consequently gives coherent tensor constraints. Naturality
for the displayed stabilized morphisms follows by cancelling the
added powers of $D$.

On the split Grothendieck ring of tiltings the composite with
$\FP$ agrees with vector dimension. Indeed the exterior powers
and $L^{-1}$ generate this ring by the same highest weight
argument, subtracting lower weights in each polynomial degree.
By \eqref{cross:rank} the dimensions agree on these generators.
In particular no Steinberg module is killed. The abelian envelope
theorem \cite[Corollary 7.3.3]{CEOP} now extends the functor to
$\Rep_k(\GL_d)$. Since the tilting characters span the ordinary
Grothendieck group by highest weight triangularity, the dimension
assertion holds on every object. Dominance follows from the
generator property.
\end{proof}

\subsection{Obtaining a finite group}

\subsubsection{Retaining the crossings}
For the functor of Proposition~\ref{cross:GL}, consider the relative
center $Z(F)$ \cite[Section 2]{DNO}. An object is $Y\in\B$ with
isomorphisms
\[
 u_W:Y F(W)\longrightarrow F(W)Y
\]
natural in $W\in\Rep_k(\GL_d)$ and satisfying the half-braiding
equation. Morphisms intertwine these maps. This is an abelian
rigid tensor category. Kernels and cokernels acquire the maps
by exactness of tensor product. The half-braiding on a dual is
obtained by dualizing the half-braiding against the opposite
dual argument, since duality reverses the tensor factors and
$F$ preserves duals.
Naturality with respect to evaluation and coevaluation in the
source gives evaluation and coevaluation in $Z(F)$.
The forgetful functor to $\B$ is faithful and exact. In particular
objects have finite length.

There is a lift $\widetilde F$ to $Z(F)$ using the ordinary
symmetry of $\Rep_k(\GL_d)$. Let $\D$ be the full subcategory of
subquotients of its images. It is closed under sums, subquotients,
tensor products and duals. It has a symmetry extending the
crossings of the images. In fact on images a morphism in $Z(F)$
commutes with the crossing in the first variable by definition
and in the second by inversion. For subquotients, the crossing
with an image first descends in the first variable by the
half-braiding definition, and in the second by the inverse
crossing. These descents are compatible. For subobjects this
follows by intersecting the two tensor subobjects in the ambient
product, and for quotients by adding the two kernels, using
exactness. Equivalently the resulting crossing is the unique one
compatible with both subquotient presentations. Naturality in
either variable follows first against images and then against
subquotients. The symmetry and hexagons descend in the same way.

The symmetric tensor category $\D$ is Tannakian. Here are details
which matter in positive characteristic. It is generated under
subquotients, finite sums, duals and tensor products by
$\widetilde U=\widetilde F(V)$. The functor $\widetilde F$ is
exact and symmetric. Hence it preserves the images
\[
 {\rm Fr}^{(j)}_+(Y)=
 \operatorname{im}\bigl((Y^{\otimes p^j})^{S_{p^j}}
 \longrightarrow(Y^{\otimes p^j})_{S_{p^j}}\bigr).
\]
On ordinary representations these are the usual Frobenius twists
\cite[Section 4.1]{Cou}. For $\widetilde U$ and all these twists
the skew-symmetrizer in degree $d+1$ vanishes, and the degree $d$
exterior power is nonzero. Thus the generator satisfies the
Tannakian criterion \cite[Theorem 6.1.1 and Remark 6.1.3(i)]{Cou}.
Since $k$ is algebraically closed, $\D$ is neutral
\cite[Corollaire 6.20]{Del}, \cite[Theorem 6.4.1]{Cou}.
Its tensor generator therefore realizes $\D$ as $\Rep_k(H)$
for a closed subgroup scheme $H$ of $\GL_d$.

\subsubsection{Repetition}
We distinguish reduction of the integral fusion ring from descent
of the structural morphisms to a finite field. Let $R=K_0(\B)$
and $x=[U]$. Assume that $x$ satisfies a monic integral polynomial
whose reduction modulo $p$ is squarefree. We will arrange this
when choosing the prime.

\begin{proposition}\label{cross:finite}
Under these assumptions a finite abstract group $\Gamma$ admits
a dominant tensor functor $\Rep_k(\Gamma)\to\B$.
\end{proposition}
\begin{proof}
Let $V_j$ be the $j$-th Frobenius twist of $V$ and let
$U_j=\widetilde F(V_j)$. The character of $V_j$ on the
diagonal torus is the sum of the $p^j$-th powers of the
coordinate characters. Consequently
\[
 [F(V_j)]\equiv x^{p^j}\pmod {pR}.
\]
Indeed the congruence holds in the representation ring of
$\GL_d$, the symmetric Laurent polynomial ring, before applying
$F$. The algebra $\FF_p[x]\subset R/pR$ is finite and reduced
by the squarefree assumption. Frobenius has finite order on it.
Thus for infinitely many $j$ the right hand side equals $x$.
All multiplicities in both objects are bounded by $d<p$ by
Proposition~\ref{cross:GL}. Hence for these $j$ the object underlying
$U_j$ is isomorphic to $U$ in $\B$.

All the objects $U_j$ in the relative center can be computed
over one finite subfield of $k$. Indeed $\B$, $U$ and $c$ have
a split model over such a field, since the skeletal data are
finite. The object $U_j$ is the image between invariants and
coinvariants displayed above, computed with the permutation
operators on $\widetilde U^{\otimes p^j}$. Its crossing against
$F(V)=U$ is obtained on the same subquotient from the block
crossing made with $c$. Kernels, quotients and images here are
ordinary linear algebra on multiplicity spaces. For the indicated
indices we can therefore identify its underlying object with $U$
over that same field. There are only finitely many possibilities
for the resulting endomorphism of $U^{\otimes2}$.

An isomorphism intertwining the crossing against $V$ intertwines
it against every argument. The half-braiding equation gives
tensor powers, naturality gives sums and summands, evaluation
and coevaluation determine duals, and exactness gives
subquotients. These operations generate $\Rep_k(\GL_d)$ from $V$.
We have proved that $U_i\simeq U_j$ in $\D$ for some $i<j$,
with underlying object $U$.

In $\Rep_k(H)$ the representation $U_i$ is consequently
isomorphic to its $(j-i)$-th Frobenius twist. Its scheme-theoretic
image in $\GL_d$ satisfies
\[
 g^{[p^{j-i}]}=B g B^{-1}
\]
for a fixed invertible matrix $B$, with powers taken entrywise.
The solution scheme is finite and reduced. Before inverting the
determinant, each indicated power of a coordinate is expressed
linearly in the coordinates, bounding the dimension of the
coordinate ring. The differential of the equations is invertible
at every point, since the power map has zero differential.
Localization preserves finiteness here. The image is therefore
a finite constant group $\Gamma$. The tensor subcategory generated
by $U_i$ is $\Rep_k(\Gamma)$, by the faithful representation
description of tensor generators. Its forgetful image in $\B$
contains $U$, which proves dominance.
\end{proof}

\subsection{Lifting the image}

One cannot assume that $p$ is prime to $|\Gamma|$. We record
the argument dealing with this point.

\begin{lemma}\label{cross:lift}
Suppose $\B$ is a fusion category over $k=\overline{\FF}_p$
and $J:\E=\Rep_k(\Gamma)\to\B$ is a dominant tensor functor
from a finite group. Then $\B$ has a lift over the Witt ring
$W(k)$ whose geometric generic fiber is group-theoretical.
\end{lemma}

\begin{proof}
Let $I$ be right adjoint to $J$ and set $A=I(\one)$.
As a left $\E$-module category, $\B$ is equivalent to
$\E_A$, the right modules over the finite-dimensional
$\Gamma$-algebra $A$. Indeed $I$ is exact by semisimplicity of
$\B$ and faithful by dominance. The projection formula
$I(J(Y)Z)\simeq Y I(Z)$ from rigidity identifies the adjunction
monad with $Y\mapsto Y A$, including the algebra structure
from the monad. The assertion follows by monadicity.
Moreover $A^\Gamma=k$ by adjunction.

As an ordinary algebra $A$ is semisimple. Its radical is
$\Gamma$-stable, and so splits off the regular right module
in the semisimple category $\E_A$. But the endomorphisms of
that module are $A^\Gamma=k$, so the radical is zero.
The group acts transitively on the matrix blocks. Write
$S$ for their set, $s\in S$, and $B=\Gamma_s$.
Realize the chosen block as $\End_k(W)$.
The $B$-action is implemented by a projective representation
on $W$ with cocycle $\alpha$. Evaluation at $s$ identifies
$\E_A$ with $B$-equivariant modules over this matrix block,
equivalently projective representations of $B$ with cocycle
$\alpha$, by writing a right module as $M\otimes W^*$.

In particular the twisted group algebra $k_\alpha B$ is
semisimple. We claim $p\nmid |B|$. If $P$ is a Sylow
$p$-subgroup, the cocycle restricts to a coboundary on $P$.
Indeed $H^2(P,k^\times)$ is killed by $|P|$ and the $|P|$-th
power map on $k^\times$ is an automorphism. Every simple
$k_\alpha B$-module is projective and stays projective on $P$,
since the twisted group algebra is free over the twisted subgroup
algebra. Thus its dimension is divisible by $|P|$, by locality
of $kP$. The sum of the squares of these dimensions is $|B|$,
forcing $P=1$.

The category of $\E$-linear endofunctors of $\B$ contains
$\B^{\rm rev}$ fully faithfully by right tensor multiplication.
A module natural transformation is determined at $\one$, since
on each $J(Y)$ it is the corresponding tensor product with the
identity and every object is a summand of such a $J(Y)$.
Under the module description above these endofunctors are
equivariant $A$-bimodules, with composition given by tensor product
over $A$ in the corresponding order. For this last identification,
evaluate a functor on $A$ and use the left action coming from
multiplication. The identification on free modules extends by
coequalizers, since the module category is semisimple.

We spell out why this bimodule category lifts with its fusion
rules. As a linear category it consists of equivariant families of
bimodules indexed by $S\times S$. A matrix block at $(s,t)$
has a unique simple ordinary bimodule $W_s\otimes W_t^*$.
On each orbit the equivariant category is therefore the category
of projective representations of the stabilizer of one pair,
with multiplier inverse to that on this bimodule. Every such
stabilizer has order prime to $p$, being contained in the
stabilizer of one point. In particular the endofunctor category
is semisimple.

Lift $\alpha$ multiplicatively by Teichm\"uller representatives
to $R_0=W(k)$, lift the module $W$ for the twisted group algebra,
and induce its matrix algebra from $B$ to $\Gamma$ to obtain
the lift of $A$. For any of the stabilizers the twisted group
algebra over $R_0$ with lifted multiplier is a product of split
matrix algebras. To see this, lift one primitive idempotent in
each of the simple blocks of the reduction to the complete
algebra. The corresponding left ideals are finite free and
reduce to the simple modules. The action on their direct sum
gives a map to the product of their endomorphism rings which
is an isomorphism modulo $p$, hence over $R_0$ by freeness and
equality of ranks. This also justifies the lift of $W$.

Thus the simple equivariant bimodules have lifts giving a split
category over $R_0$ with the same labels. Their products over the
lifted matrix blocks commute with base change. Explicitly the
$(s,t)$-component is a direct sum over $u\in S$ of products
over $\End(W_u)$ of the $(s,u)$ and $(u,t)$ components.
They are finite free by matrix Morita equivalence. The
multiplicities are ranks over $R_0$ in the split description
above. This proves that the fusion rules are unchanged.
Duality is the usual bimodule duality over the separable algebra,
and the tensor unit is simple in both fibers by transitivity.

A full fusion subcategory therefore lifts by retaining its
simple labels. In characteristic zero the entire bimodule category
is a Morita dual of $\Rep(\Gamma)$ and hence group-theoretical.
The property passes to fusion subcategories
\cite[Proposition 8.44]{ENO} and is preserved by reversing
tensor product. Apply this to the embedded copy of $\B^{\rm rev}$
with the appropriate tensor order.
\end{proof}

\subsection{Comparison of the two lifts}
\begin{proof}[Proof of Theorem~\ref{cross:general}]
By rigidity $\C$ has a split model over a number field
\cite[Theorem 2.30 and the following observation]{ENO}.
We can choose $c$ over a finite extension. Indeed the equations
and the finitely many prescribed ranks of the alternating
idempotents on each simple multiplicity space define a nonempty
constructible set over the algebraic numbers. Fix the ranks of
the given solution. A point over the algebraic numbers suffices.

We explain the squarefree requirement in Proposition~\ref{cross:finite}.
Left multiplication by $[X]$ on the Grothendieck ring has
transpose given by multiplication by $[X^*]$ on the left.
These operators commute. Apply the polynomial construction
and determinant inversion of Proposition~\ref{cross:GL} in
characteristic zero.
This gives a tensor functor from $\Rep_{\CC}(\GL_d)$ taking
the natural representation to $X$, since all representations
are tilting in characteristic zero. Hence $[X]$ commutes with
$[X^*]$.
Left multiplication is thus normal, with squarefree monic
minimal polynomial in $\ZZ[t]$. This polynomial annihilates
$[X]$ and stays squarefree modulo all but finitely many primes.

Choose an unramified prime $p>d+1$ large enough for this condition
and for good reduction of the chosen data, avoiding divisors
of $\FP(\C)$. Concretely, the finitely many associativity,
rigidity and pivotal maps and their inverses where required can
be taken over the local ring, as can $c$.
The fusion multiplicities are unchanged in the split model.
Idempotent images have the same multiplicity ranks after reduction.
The reduced spherical dimension of the category is the reduction
of $\FP(\C)$ and is nonzero. Extending the unramified local model
to $W(\overline{\FF}_p)$ gives a lift of the resulting fusion
category $\B$.

Propositions~\ref{cross:GL} and \ref{cross:finite} and Lemma~\ref{cross:lift} give
a second lift with group-theoretical geometric generic fiber.
By the uniqueness of lifting for fusion categories of nonzero
global dimension \cite[Theorem 9.3]{ENO}, the two geometric
generic fibers are equivalent. Identifying the algebraic closure
of the fraction field of $W(\overline{\FF}_p)$ with $\CC$,
extending the chosen number field embedding, proves the result.
Such an identification exists since both algebraically closed
fields have characteristic zero and transcendence degree the
cardinality of the continuum.
\end{proof}

% 70alternating
\section{The alternating groups and the Mathieu group on 24 letters}\label{sec:alternating}
For $A_n$ with $n\ge7$ and for $M_{24}$ with $n=24$, we use the
augmentation summand of the permutation representation on $n$ letters.
The spaces of invariant tensors through degree six have nearly the
same dimensions in these cases. We recover a multiplication from
four-point tensors, then use a five-point identity to move a crossing
past the product. The braid relation will follow from the
multiplicities in the tensor cube.

\subsection{Rotation of four points}
We first isolate an observation that will also apply when the tensor
square has more than four summands. We use the spherical diagram
calculus, suppressing associativity maps. A pairing of diagrams below
is bilinear over $\CC$ and uses no adjoint operation.

\begin{lemma}\label{alt:rotation}
Let $X$ be a nonunit self-dual simple of dimension $d$ such that
$X^2$ is multiplicity free, all its summands are self-dual, and $X$
occurs in $X^2$. Then $X$ has a symmetric self-duality. Use it
to identify $\End(X^2)$ with $\Hom(\one,X^4)$. Write $E,P$
for the projections onto $\one,X$ in $X^2$, $\rho$ for quarter-turn
rotation, $Q=\rho(P)$, and $t$ for the eigenvalue of $Q$ on $X$.
Then
\[
 \rho^2=1,\quad \rho(\id)=dE,\quad
 \tr(\rho(f)\rho(g))=\tr(fg),\qquad \rho(Q^2)=Q^2 .
\]
If rotation acts nontrivially on $\Hom(\one,X^3)$, then $t=0$.
\end{lemma}
\begin{proof}
Choose any self-duality $a:X\to X^*$ and a nonzero $i:X\to X^2$.
The pairing $i^*(a\otimes a^*)i$ is symmetric by pivotal duality,
which reverses the factors. It is nonzero by multiplicity one
\cite[Lemma 2.2]{MPS}. Use the resulting symmetric self-duality.
A half-turn is pivotal transpose, so fixes the projections onto
self-dual summands. They span $\End(X^2)$. Rotating the identity
gives the cap followed by the cup, namely $dE$. In the closure defining the trace pairing the two discs
rotate in opposite directions. As $\rho^{-1}=\rho$, this proves
the isometry assertion.

Write $^{\mathsf t}$ for pivotal transpose. Normalize
$m:X^2\to X$ by $mm\opp=\id_X$, so $P=m\opp m$.
Rotating the three-point tensor of $m$ multiplies it by a cube
root of unity. We can therefore change the position of a marked
leg on a trivalent vertex at the cost of a scalar.
The product $Q^2$ is a square of four trivalent vertices,
one external leg at each corner. Choose all marks in the interior
of the square. This gives a rotation-invariant diagram and the
original differs only by an overall scalar. Similarly the
triangle $mQ$, bent to a three-point tensor, is invariant under
rotation \cite[\S7]{MPS}. Since $mQ=tm$, the last assertion follows.
\end{proof}

\subsection{The fusion coefficients}
Let $X$ correspond to the augmentation summand. Put
\[
 d=n-1,\qquad u=(d+1)(d-2)/2,\quad v=d(d-1)/2,\quad
 h=u+v=d^2-d-1.
\]
We use the following identities, with powers denoting tensor powers.
\begin{equation}\label{alt:fusion}
 \begin{aligned}
 X^2&=\one+X+U+V,\\
 XU&=X+U+V+L+M,\\
 XV&=X+U+V+M+N .
 \end{aligned}
\end{equation}
Here $U,V$ have dimensions $u,v$, respectively. For $A_n$ the labels
$U,V,L,M,N$ come from partitions whose tails below the first row
are $(2),(1,1),(3),(2,1),(1,1,1)$. They are distinct simples except
that $N$ splits into two distinct simples at $n=7$. These formulas
follow by restricting from $S_n$. Tensoring with the permutation
representation is restriction to $S_{n-1}$ followed by induction.
The branching rule removes a box and adds a box, and restriction to
$A_n$ identifies transposed diagrams and splits self-transpose ones.

For $M_{24}$ take the self-dual character of degree $23$ for $X$.
The program \checkfile{verify_m24_mcl.py} checks the three
products on all $26$ conjugacy classes.
The character table \cite{Atlas} gives \eqref{alt:fusion} with
\[
 U=252,\quad V=253,\quad L=483+1265,\quad M=3520,\quad N=1771 ,
\]
where the numbers are the degrees of ordinary irreducibles. In
particular $U,V$ are self-dual, and it is now $L$ that splits. The
total dimensions of $L,M,N$ are the same as for $A_{24}$.

Thus in both cases
\[
 \big(\dim\Hom(\one,X^j)\big)_{j=0}^6
        =(1,0,1,1,4,11,41+\delta),
\]
where $\delta=1$ for $A_7$ and $M_{24}$ and is zero otherwise.
In fact $X^3=\one+4X+3U+3V+L+2M+N$, which gives the last entry
by summing squares of multiplicities.

\subsection{Recovering multiplication}
Use Lemma~\ref{alt:rotation}, retaining its notation for $m,E,P,Q,t$
and $\rho$. Write $P_U,P_V$ for the projections on $U,V$.
The eigenvalues of $Q$ in the order of \eqref{alt:fusion} are
$1,t,x,y$, since $\tr(Q E)=\tr(P)/d=1$.
We have
\begin{equation}\label{alt:traces}
  1+dt+ux+vy=0,\qquad 1+dt^2+ux^2+vy^2=d.
\end{equation}
The first identity pairs $Q$ with the identity and the second with
itself.

\begin{lemma}\label{alt:mult}
The trivalent tensor is rotation invariant, and
\begin{equation}\label{alt:square}
  Q=P+\frac{dE-\id}{d-1}.
\end{equation}
\end{lemma}
\begin{proof}
Suppose $x\ne y$. Then $\id,dE,P,Q$ form a basis permuted in pairs
by rotation. The square $Q^2$ is rotation invariant by Lemma~\ref{alt:rotation}. Hence
\[
 Q^2=a(\id+dE)+b(P+Q),\quad
 1=(d+1)a+b,\quad t^2=a+(1+t)b .
\]
Thus for $D=d+(d+1)t$ we have
$Da=1+t-t^2$ and $Db=(d+1)t^2-1=:B$.
Here $D\ne0$, as $t=-d/(d+1)$ does not give $B=0$ for $d\ge6$.
Since $x,y$ are distinct roots of $z^2-bz-a=0$ and $v-u=1$,
\eqref{alt:traces} yields the polynomial condition
\begin{equation}\label{alt:poly}
 H(d,t):=\bigl(2D(1+dt)+hB\bigr)^2-B^2-4D(1+t-t^2)=0.
\end{equation}
But $H(d,0)=d(d-2)(d^2-4d-1)\ne0$, so $t\ne0$.
By Lemma~\ref{alt:rotation} the vertex is unmarked, meaning that
rotation fixes it.

The pivotal subcategory generated by this vertex, modulo its negligible ideal, is cubic in the sense of \cite{MPS}. Indeed its
four-point space is already the full algebra $\End(X^2)$ and has
nondegenerate trace. Its six-point space has dimension at most $42$.
Thus the determinant on the $44$ diagrams of $D^\square(6,2)$
in \cite[Fact 6.7]{MPS} vanishes. We use only this six-point identity.
Its denominator is a power of $Q_{1,1}=dt+d+t=D\ne0$.
In the notation of that paper some factor in the first row below
must therefore vanish. The second row lists the rational roots in $d$ of its
resultant with $H$ in $t$.
\[
\begin{array}{c|cccccc}
 f & P_{\mathrm{SO}(3)}&P_{\mathrm{ABA}}&P_{G_2}&Q_{2,3}&Q_{4,5}&Q_{8,12}\\ \hline
 d &-1,0,1,2&0&-1,0,2,3&-1,0,2,3&-1,0,3&-1,0,1,3
\end{array}
\]
The script \checkfile{verify_alternating.py} forms each resultant
and extracts its linear factors over $\QQ$. We use the polynomials
in Appendix B of \cite{MPS} and the authors' supplementary files
\texttt{code/GroebnerBasisCalculations.nb} for the identification
$Q_{0,2}=P_{\mathrm{ABA}}$ and \texttt{polynomials/Q\_8,12.m}
for $Q_{8,12}$.
None of the resultants is zero, and no root is an integer at least
six. This is a contradiction.

Hence $x=y$. By \eqref{alt:traces} the pair $(t,x)$ is either
$((d-2)/(d-1),-1/(d-1))$ or $(-d/(d+1),1/(d+1))$.
In particular the vertex is unmarked. Invariance of
$Q^2=x^2\id+(1-x^2)E+(t^2-x^2)P$ under rotation forces
$(t^2-x^2)(1-t+x)=0$ by comparing coefficients of $P$.
This excludes the second pair.
Consequently $x=y=-1/(d-1)$, proving \eqref{alt:square}.
\end{proof}

Put $A=\one\oplus X$. Define a unital multiplication $\mu$ using the
unit inclusion $\eta$ and the components on $X^2$
\[
 \mu|_{X^2}=(\operatorname{ev}_X,\sqrt{d-1}\,m).
\]
Associativity on $X^3$ with output $\one$ is cyclic symmetry.
For output $X$, bending one strand gives precisely
$dE+(d-1)P=\id+(d-1)Q$. The pairing $\eta\opp\mu$ is the chosen
self-duality. Thus transposing multiplication gives a Frobenius
coproduct, and $\mu\mu\opp=n\id_A$ by evaluation on both summands.
These are the same normalizations as for functions on $n$ points
with the average as trace.

\subsection{The five-point calculation}
To apply the spherical Morita construction of M\"uger, rescale the
unit and counit by $n^{1/4}$ and the product and coproduct by
$n^{-1/4}$. This balances the two loop values at $\delta=\sqrt n$.
Since $\dim\Hom(\one,A)=1$, the resulting normalized Frobenius
algebra is irreducible. By \cite[Theorems 3.11 and 5.12,
Proposition 5.1]{Mu} we obtain a spherical bicategory with simple
units and dual simple arrows $J,\bar J$ of dimension $\delta$ such
that $J\bar J=A$. Use the shaded planar algebra $\kk$ of their
alternating powers. The shading records which of the two objects
of the bicategory labels the external region. Thus
\[
  \kk_{k,+}=\Hom(\one,A^k),\qquad
  \dim\kk_{k,+}=\dim\kk_{k,-},
\]
where one-click rotation $\mathcal F$ interchanges the shadings.
The trace on a box space closes the diagram without normalization.
For any simple $Y$ at the opposite corner, $\dim Y=\dim(JY\bar J)/n$
is a positive rational algebraic integer, hence an integer. Indeed
positivity follows in the original corner, and categorical dimensions
in the dual fusion category are algebraic integers.

Let $q>1$ satisfy $q+q^{-1}=\delta$, and let $[j]=(q^j-q^{-j})/(q-q^{-1})$.
Put
\[
 p=[4][6]=4uv=h^2-1,\quad [5]=h,\quad
 K=q^5+q^{-5},\qquad K^2=4+(n-4)h^2.
\]
The first five box dimensions, starting at $k=1$, are $1,2,5,15,52$.
Temperley--Lieb accounts for $1,2,5,14,42$ respectively, with
nondegenerate trace because $\delta>2$. Write $f_k$ for the Jones--Wenzl idempotent,
the unique idempotent in $\TL_k$ killed by adjacent caps with
identity coefficient one. Its trace is $[k+1]$. We have
$f_4=P_U+P_V$ in $\kk_{4,+}=\End(A^2)$. Indeed $U,V$ first
occur here, are killed by every cap, and have total dimension $[5]$.
The complement of $\TL_4$ is therefore spanned by
\[
 R=\frac{vP_U-uP_V}{\sqrt{uvh}},\qquad
 \tr(R^2)=1,\quad \alpha=\tr(R^3)=\frac{2}{\sqrt{hp}}.
\]
All caps kill $R$, since a capped element pairs to zero with the
whole three-box space. Its two-click rotation is
$\mathcal F^2R=\omega R$ with $\omega=\pm1$, since a half-turn
fixes both idempotents. Take $\sigma=1$ for $\omega=1$, and $\sigma=i$
for $\omega=-1$. Write $\check R=\sigma^{-1}\mathcal F R$ and
$\beta=\tr(\check R^3)$. Closing the rotated pair gives
$\tr((\mathcal F R)^2)=\omega$, so $\tr(\check R^2)=1$.

\begin{lemma}\label{alt:jones}
We have $\omega=1$ and $\sqrt{hp}\,\beta=K$. In the bases given by
Temperley--Lieb and the annular consequences of $R$, every five-box
diagram with two copies of $R$ joined by three adjacent strings has
the same coefficients as in the permutation model for $S_n$.
\end{lemma}
\begin{proof}
We spell out the one norm calculation in the proof of Jones
\cite[Theorem 5.1.11]{Jones} that we need. Put
$W=q^{10}+q^{-10}-\omega-\omega^{-1}=K^2-2-2\omega$.
In the notation of \cite[Definitions 4.2.2 and 4.3.1]{Jones},
let $U_j=\cup_j R$ be the ten single-cup insertions and
$Z=R\circ R$ the tangle joining the two boxes by three strings.
For clarity, the insertions are obtained by adding the outer cup
in position zero to $R$ and to $\check R$, rotating by $j$ clicks
and keeping the positive shading. We use a reflected test diagram
for each insertion. In reflecting its \emph{expression}, reflect
the strings, keep the label $R$, and replace a scalar phase $\sigma$
by $\sigma^{-1}$. This also fixes the label $\check R$, since
$\sigma\mathcal F^{-1}R=\check R$. This prescribes explicit test
vectors. It requires no reflection operation on the ambient category.

Closing against these tests gives the cyclic Gram matrix and the two
nonzero positions of the contraction vector
\[
 G_{jk}=\delta\,\delta_{jk}+\sigma\delta_{k,j+1}+
             \sigma^{-1}\delta_{k,j-1},\qquad
 z=\beta e_0+\alpha e_5 .
\]
Reversing the indexing interchanges $\sigma$ and $\sigma^{-1}$.
These formulas are the cap contractions of
\cite[Propositions 4.2.3 and 4.4.1]{Jones}. Equal cup positions give
a loop, adjacent ones give a rotation, and all others cap a label.
For $Z$, only the two junctions survive, giving the two cubic traces.
The reverse contractions give the same vector since $\sigma^4=1$
and each cubic trace uses three identical labels.
The annular diagrams are orthogonal to Temperley--Lieb.
The matrix $G$ is invertible by strict diagonal dominance. Thus the
$42+10=52$ diagrams span. Inverting the cyclic matrix gives
\[
 (G^{-1})_{00}=(G^{-1})_{55}=[10]/W,\qquad
 (G^{-1})_{05}=(G^{-1})_{50}=-(\sigma+\sigma^{-1})[5]/W .
\]
For example these entries follow by solving the second-order
recurrence with roots $-q^{\pm1}/\sigma$ away from position zero.

The Temperley--Lieb component of $Z$ is $f_5/[6]$
\cite[Proposition 4.5.2]{Jones}. Closing $Z$ against its reflection
gives $1/[4]$, since the one-string partial trace of $R^2$ is
$f_3/[4]$. Consequently
\begin{equation}\label{alt:j}
 \frac1{[4]}-\frac1{[6]}=z^{\mathsf t}G^{-1}z
 =\frac{(\alpha^2+\beta^2)[10]
          -2\alpha\beta(\sigma+\sigma^{-1})[5]}{W}.
\end{equation}
All uses of reflection above are on the displayed diagrams before
evaluation. Both sides of the pairing are spanned independently,
so this is a bilinear change of basis.

Set $b=\sqrt{hp}\,\beta$. Using $[10]=K[5]$, equation \eqref{alt:j}
reduces to
\[
 \omega=-1:\quad b^2=K^2-4,\qquad
 \omega=1:\quad (b-K)(b+K-8/K)=0 .
\]
In the opposite shading $f_4$ splits into two simples of integer
dimensions $u',v'$ summing to $h$. Indeed the corner on $f_4$ has
basis $f_4,\check R$ and is semisimple. From $\tr(\check R)=0$ and $\tr(\check R^2)=1$ on this corner we get
\[
 \beta^2=\frac{(u'-v')^2}{u'v'h},\qquad
 u'v'=\frac{h^2p}{4p+b^2}.
\]
If $b^2\ne K^2$ then $0<\Delta=K^2-b^2<16$. As
$4p+K^2=nh^2$, this gives
\[
 0<u'v'-\frac pn=\frac{p\Delta}{n(nh^2-\Delta)}<1 .
\]
This is impossible because $p/n=(n-1)(n-2)(n-3)$ is integral.
We obtain $\omega=1$ and $b=K$.

The pairings used to expand $Z$ are now determined. The other
orientation follows by interchanging the shadings and rotating
one click. All rotations and single-cup pairings agree with the
permutation model, which satisfies the same hypotheses with the
same orientation of $R$. This proves the last assertion.
\end{proof}

\subsection{The crossing and the braid relation}
Define $c=\id_{X^2}-2P_V$ and extend it to $C:A^2\to A^2$ by the
canonical interchanges involving the unit. This is the usual flip
in the permutation model, since $V$ there is the alternating square
of $X$. The element $C$ has the same coordinates in $\TL_4+\CC R$
as in that model. Indeed the projections onto $\one,X$ in $A$ and
the maps $\mu,\eta$ are Temperley--Lieb diagrams up to normalization,
and $P_V$ is determined by $f_4,R$. In particular $C^2=\id$,
$\mu C=\mu$, and rotation and bending of the crossing work as in
the permutation model by Lemma~\ref{alt:jones}.

\begin{lemma}\label{alt:slide}
The crossing slides past the product and coproduct. In particular,
putting $i=m\opp$, $a=c\otimes\id_X$ and $b=\id_X\otimes c$, we have
\[
 ab(i\otimes\id_X)=(\id_X\otimes i)c,\qquad
 (\id_X\otimes m)ab=c(m\otimes\id_X).
\]
\end{lemma}
\begin{proof}
Consider the five-box identity
\[
 C(\id_A\otimes\mu)=(\mu\otimes\id_A)(\id_A\otimes C)(C\otimes\id_A).
\]
It is true in the permutation model. Expand each crossing in
$\TL_4+\CC R$. Terms with at most one $R$ are determined by
Temperley--Lieb, rotation and capping. In the remaining term the
two boxes share the two strings of the middle $A$ and one further
string from the multiplication cap. This is exactly the quadratic
tangle of Lemma~\ref{alt:jones}, up to the choice of orientation.
Hence the same identity holds here. Reflection of the configuration
and bending give the other slides by the same comparison.
Restriction to the $X$ summands gives the formulas above.
\end{proof}

\begin{proposition}\label{alt:braid}
The operators $a,b$ satisfy $aba=bab$.
\end{proposition}
\begin{proof}
It suffices to prove $(ab)^3=1$ on the multiplicity spaces of $X^3$.
On the unit both act trivially. On $\Hom(X,X^3)$ the two coupling
bases are related by the rotation on $\End(X^2)$, exactly as in the
permutation model by \eqref{alt:square} and $\omega=1$. In detail,
bending the input identifies the first-pair projections with left
multiplication by the four idempotents. The last-pair projections
are their conjugates by $\rho$. All matrices here coincide with the
ordinary ones, so the relation holds. Moreover $ab$ on this space has
trace one. In the permutation model the projected four-point
tensors of the three pairings and the one-block partition span,
since a singleton vanishes on projection to $X$. They form a basis
by dimension. A three-cycle permutes the pairings and fixes the
one-block tensor.

For $Y=U,V$ put $\epsilon=1,-1$, respectively, and choose
$j:Y\to X^2$, $k:X^2\to Y$ with $jk=P_Y$, $kj=\id_Y$. Set
$w=(i\otimes\id)j$, $w'=k(m\otimes\id)$.
We have $aw=w$, $w'a=w'$ and $abw=\epsilon(\id\otimes i)j$,
which is fixed by $b$. Thus $abaw=babw$.
In fact the three columns $w,bw,abw$ are permuted by $a,b$ as
the two adjacent transpositions. Pair them with
$w',w'b,w'ba$. The resulting matrix has diagonal $1$ and common
off-diagonal entry
\[
 w'bw=w'abw=\epsilon kQj=-\epsilon/(d-1).
\]
Indeed $b$ interchanges the first two columns and fixes the last,
and $a$ interchanges the last two and fixes the first. The same
permutations act on the rows by right multiplication, since the
second slide gives $w'ba=\epsilon k(\id\otimes m)$, fixed on the
right by $b$. The matrix is invertible as the common entry differs from $1$ and $-1/2$.
The columns therefore span the three-dimensional
multiplicity space, on which $ab$ has ordinary trace zero.

On each constituent of $L$ both signs are positive, and on each constituent of $N$
both are negative. It remains to treat the two-dimensional
multiplicity space of $M$, where both involutions have one eigenvalue
of each sign by \eqref{alt:fusion}. The categorical trace of $ab$ is $d$,
since closing the outside strand of $c$ gives $\id_X$ by
$\tr(c)=d^2-2v=d$. Let $\tau$ be the ordinary trace
of $ab$ on the multiplicity space of $M$. Subtracting contributions
now gives
\[
 d=1+d+\dim L+\dim N+\tau\dim M .
\]
We take total dimensions if $L$ or $N$ splits. The hook-length
formula for $A_n$ and the degrees above for $M_{24}$ give
\[
 \dim L=\frac{n(n-1)(n-5)}6,\quad
 \dim N=\frac{(n-1)(n-2)(n-3)}6,\quad
 \dim M=\frac{n(n-2)(n-4)}3 .
\]
Thus $1+\dim L+\dim N=\dim M$ and $\tau=-1$.
The determinant is $1$, as each involution has determinant $-1$
there. The characteristic polynomial
is $z^2+z+1$, proving the claim.
\end{proof}

Since $\tr(c)=d$, Proposition~\ref{alt:braid} and
Corollary~\ref{cross:recognition} prove the assertion for both
$A_n$ and $M_{24}$.

% 71weil
\section{Two tests on the tensor cube and the Weil representations}\label{sec:weil}
For a non-abelian finite simple group $G$, let $V$ be an
irreducible complex representation of dimension $D$. Put
\[
 h_j=\dim\End_G(V^{\otimes j})
     =\frac{1}{|G|}\sum_{g\in G}|\chi_V(g)|^{2j}.
\]
We will use the small values of $h_2$ and $h_3$ to determine
the action of the two adjacent crossings on the multiplicity spaces
of the tensor cube. This yields both the symplectic series over
$\FF_3$ and the unitary series over $\FF_4$, as well as an
application to $\ct$. In this section $\tr$ denotes categorical
trace and $\ot$ ordinary trace. For $c\in\End(X^2)$ we write
$c_1=c\otimes\id_X$ and $c_2=\id_X\otimes c$.
The program \checkfile{verify_weil.py} checks the two rotation
identities and the first three unitary moment polynomials.
\begin{proposition}\label{weil:test}
Let $X$ correspond to $V$ under the based isomorphism. Either
of the following conditions implies the existence of an involution
$c\in\End(X^2)$ with $c_1c_2c_1=c_2c_1c_2$ and $\tr(c)=\pm D$. In
particular, either implies $\C\simeq\Rep_{\CC}(G)$ by
Corollary~\ref{cross:recognition}, replacing $c$ by $-c$ if necessary.
\begin{enumerate}
\item $D\ge3$, $h_2=2$ and $h_3\le8$.
\item $D\ge7$, $V\simeq V^*$, $h_2=3$ and $h_3\le17$.
\end{enumerate}
\end{proposition}
\begin{proof}[Proof of the first test]
In ordinary representations $V^2$ splits into the two
irreducibles $\Lambda^2 V$ and $S^2 V$. Decompose the cube as
\[
 S^3 V+2\,\mathbb S_{(2,1)} V+\Lambda^3 V.
\]
The minimum contribution to $h_3$ is $1+4+1$. If the middle
module is reducible or meets either extreme, this increases by
at least four. A repeated constituent within either extreme adds
at least three. If the extremes meet, both must be irreducible
to stay within the bound, but their dimensions differ.
Consequently the two products of $V$ with the summands of $V^2$
are multiplicity free and meet in just one simple $M$,
of dimension $m=D(D^2-1)/3$.

In the category, take $c=\id-2P$ for the projection $P$ onto
the summand corresponding to $\Lambda^2 V$. Its trace is $D$,
so either partial trace is the identity by simplicity.
Hence $\tr(c_1c_2)=D$. Off $M$ the two involutions agree.
On its two-dimensional multiplicity space their product has
determinant one and trace $(D-D^3+2m)/m=-1$. It has cube
the identity, proving the braid relation.
\end{proof}

\subsection{The self-dual test}
Let $\epsilon$ be the sign of the ordinary invariant form on $V$
and put $d=\epsilon D$. Let $A$ be the square summand of
dimension $a=d(d-1)/2$, namely the exterior square for
$\epsilon=1$ and the symmetric square for $\epsilon=-1$.
The other square contains $\one$ and a simple $B$ of dimension
$(d+2)(d-1)/2$. This follows from $h_2=3$.
Both $A$ and $B$ are self-dual.

The multiplicity of $V$ in $V^3$ is exactly three. The three
insertions of the invariant tensor span the multiplicity space.
Indeed the three maps are linearly independent, as seen by
taking an orthogonal or symplectic basis and evaluating on a
basis vector outside a chosen pair of paired vectors.
As an $S_3$-module this is induction of the trivial or the sign
representation of $S_2$ according to $\epsilon$. Thus in the
Schur decomposition above remove one $V$ from the middle
module and one from $S^3 V$ for $\epsilon=1$, or from
$\Lambda^3 V$ for $\epsilon=-1$. All three remainders
are nonzero and the extreme remainders have unequal dimensions.
The minimum for $h_3$ is now $9+1+4+1$. As in the first test,
the bound of $17$ gives
\begin{equation}\label{weil:dec}
 X^2=\one+A+B,\quad XA=X+L+M,\quad XB=X+N+M .
\end{equation}
Here $L,N$ are nonempty multiplicity-free sums, disjoint
from each other and from the distinct simples $M,X$.
These equations hold also in reversed order.

For the planar calculation we arrange that the generating object
is symmetrically self-dual with loop value $d$. Write $\nu$ for
the second indicator of $X$ in the positive structure.
In the pointed category of $\ZZ/2$-graded spaces take the
normalized associator with value $\nu\epsilon$ on the nontrivial
triple. The nontrivial simple $s$ has positive-structure indicator
$\nu\epsilon$, directly by the snake identities. Change the pivotal
structure by the character taking $s$ to $\epsilon$. This gives
dimension $\epsilon$ and indicator $\nu$ for $s$.
In the Deligne product $U=X\boxtimes s$ then has the required
form. On $U^3$ both adjacent endomorphism actions identify with
the original ones, since the additional associativity scalar
cancels in conjugation. Continue to use the labels of
\eqref{weil:dec}, attaching $s$ in odd degree. The signed dimensions
of $L,N,M$ are respectively
\[
 \ell=d(d-1)(d-2)/6,\qquad
 k=d(d-1)(d+4)/6,\qquad m=d(d^2-4)/3 .
\]
The trace on $U^2$ is unchanged.

\begin{proof}[Completion of the second test]
Use a symmetric cup and cap with the snake identities.
Write $E,P,Q$ for the three projections onto $\one,A,B$ in $U^2$,
and set
\[
 x=\sqrt{(d+2)/d},\quad y=-1/x,\quad t=x+y,\quad R=xP+yQ .
\]
Thus $\tr(R)=0$, $RE=0$ and $R^2=\id-E+tR$. In particular
$t^2=4/(d(d+2))$.
All four adjacent caps kill the four-point tensor $R$. This
follows from $RE=0$ and the partial trace being zero.
The uncappable subspace is one-dimensional by \eqref{weil:dec}.
A half-turn fixes the three projections by self-duality. Thus a
quarter-turn acts on $R$ by a sign $\sigma$. For related calculations
with uncappable tensors in the study of Yang--Baxter relations,
see \cite[\S4]{Liu}.

Write $u,v:U\longrightarrow U^3$ for the cup on the left and
on the right, and $\bar u,\bar v$ for the corresponding caps.
Put $w=R_1v$ and $\bar w=\bar v R_1$. Bending the four legs gives
\[
 R_2u=\sigma w,\qquad \bar uR_2=\sigma\bar w .
\]
The matrix of compositions between the three rows and columns is
\[
 \begin{pmatrix}d&1&0\\1&d&0\\0&0&d-1/d\end{pmatrix}.
\]
Indeed $\bar v R_1 v=0$ by the partial trace, and
$\bar v R_1^2v=d-1/d$. Thus $u,v,w$ form a basis of the
multiplicity space of $U$ in $U^3$. The actions are
\begin{equation}\label{weil:table}
\begin{array}{c|ccc}
 &u&v&w\\\hline
 R_1&0&w&v-u/d+tw\\
 R_2&\sigma w&0&\sigma(u-v/d)+tw .
\end{array}
\end{equation}
The rows $\bar u,\bar v,\bar w$ have the same formulas for right
multiplication. These are bilinear identities.

Let $\tau$ be the ordinary trace of $R_1R_2$ on the multiplicity
space of $M$. It has dimension two. On all the multiplicity spaces in $L,N$
the product acts by $x^2,y^2$ respectively. Closing the first
factor gives $\tr(R_1R_2)=0$. Consequently
\[
 0=d(t^2-2\sigma/d)+\ell x^2+ky^2+m\tau .
\]
Set $\kappa=1+\tau$. On the space of multiplicity two both $R_i$
have determinant $-1$ and trace $t$. Cayley--Hamilton gives
$R_1R_2R_1=\tau R_1+R_2-t\id$ there. Subtracting its counterpart
gives $\kappa(R_1-R_2)$, also valid for the difference on the
one-dimensional spaces.

On all of $U^3$ we obtain
\begin{align}
 R_1R_2R_1-R_2R_1R_2
   & =\kappa(R_1-R_2)-\frac{t}{d}(u\bar u-v\bar v)\notag\\
   &\quad+\beta\bigl(u\bar w+w\bar u
                       -\sigma(v\bar w+w\bar v)\bigr),\label{weil:tri}\\
 (d-\sigma)\beta&=1/d-\sigma t^2+\sigma\kappa .\notag
\end{align}
It suffices to check the three columns in \eqref{weil:table}.
For instance the left hand side on $u$ is
$(1/d-\sigma t^2)w-t(u-v/d)$. On $v$ it is
$(t v-t u/d)+(t^2-\sigma/d)w$, and on $w$ it is
$(t^2-\sigma/d)(1+\sigma/d)(v-\sigma u)$.

We give the rotation argument in detail. Bend the endomorphisms
of $U^3$ into discs with six boundary points. Each triple product
on the left of \eqref{weil:tri} is a triangle of three copies of $R$,
one internal string per edge and two external strings per vertex.
Rotation by two boundary points fixes it. Indeed it cycles the
vertices, and changes of the marks on the four-point tensors have
total sign $+1$, since a third power is a full turn. It fixes both
$u\bar u$ and $v\bar v$, the two diagrams of three successive pairs.
The six diagrams
\[
 R_1,\ R_2,\ u\bar w,\ w\bar u,\ v\bar w,\ w\bar v
\]
each consist of one $R$ and one adjacent boundary pair. They
correspond to the six choices of the position of that pair, up to
the rotation sign on $R$. They are linearly independent.
In fact a relation on the $L$ and $M$ spaces first kills both
coefficients of $R_1,R_2$. They would have to be opposite by $L$,
and $R_1\ne R_2$ on the $M$ space since $\tau\ne x^2+y^2$ by the
trace calculation. The remaining four are independent by the
invertible matrix of compositions above. Rotation by two positions
takes $R_1$ to one of the four diagrams involving $w$ or $\bar w$,
up to sign. Thus $\beta=\pm\kappa$.

Direct substitution gives
\[
\begin{array}{c|cc}
 \sigma &\kappa&\beta\\\hline
 +1&1/(d(d+2))&1/(d(d+2))\\
 -1&(d-14)/(d(d-2)(d+2))&1/(d(d-2)).
\end{array}
\]
The second row would imply $d+2=\pm(d-14)$, impossible for $|d|\ge7$. This proves
$\sigma=1$.

Set $c=\id-2P$. It is a linear combination of
$\id+dE$ and $R$. Indeed $\tr(c)=d$ and $cE=E$ force the
coefficients of $\id$ and $dE$ in the basis $\id,dE,R$ to be
equal. Quarter-turn interchanges them and fixes $R$.
Thus $c_1v=c_2u$. The three columns $u,v,c_1v$ form a basis
by the nonzero coefficient of $R$. The involutions $c_1,c_2$
permute them as adjacent transpositions. This proves the braid
relation on the $U$ space, with ordinary trace zero for $c_1c_2$.

On the $L,N$ spaces the respective involutions agree. On the
$M$ space their product has determinant one. Its ordinary trace
$\tau'$ satisfies
\[
 d=\tr(c_1c_2)=\ell+k+\tau' m
\]
since either partial trace of $c$ is the identity.
Thus $\tau'=-1$ and the product has cube the identity.
This gives the braid relation on $U^3$, hence on $X^3$, with
$\tr(c)=d$. This proves the second test.
\end{proof}

\subsection{The symplectic groups over three elements}
Let $W$ be a full complex Weil representation of $\Symp_{2n}(3)$,
$n\ge2$. In the Schr\"odinger model it consists of functions on
$\FF_3^n$. We recall the facts we use
\cite{Ger,How,FLT}. Up to scalar, generators of the symplectic
group act by linear changes of variables, multiplication by
$\psi(x^{\mathsf t}Bx)$ for symmetric $B$, and normalized Fourier
transform, where $\psi$ is a fixed nontrivial additive character.
Indeed these operators implement the corresponding automorphisms
of the finite Heisenberg group in its representation with central
character $\psi$. The center acts by a scalar times reflection
$x\mapsto -x$. Also
\begin{equation}\label{weil:weil}
 |\chi_W(g)|^2=3^{\dim\ker(g-1)}.
\end{equation}
One sees \eqref{weil:weil} by using in $\End(W)$ the basis of
Heisenberg operators indexed by the symplectic space, using
the section $v\mapsto(v,0)$ in the group law with cocycle
half the symplectic form. Conjugation permutes this basis.

Let $V$ be the subspace fixed by the center. This is one of
the two parity spaces of dimension $(3^n\pm1)/2$ and is a module
for $\PS_{2n}(3)$.
\begin{lemma}\label{weil:sp}
The module $V$ is irreducible, $h_2=2$ and $h_3\le7$.
\end{lemma}
\begin{proof}
For $1\le r\le3$, realize endomorphisms of $W^{\otimes r}$
as kernels on pairs of $n$ by $r$ matrices $(A,B)$. Give
$\FF_3^{2r}$ the symmetric bilinear form with matrix
$\operatorname{diag}(I_r,-I_r)$. For each maximal totally
isotropic subspace $L$ take the kernel
\[
 K_L(A,B)=\mathbf1_{\{\text{all rows of }(A,B)\text{ belong to }L\}} .
\]
It commutes with linear changes of variables and with the
quadratic multipliers, the latter because $AA^{\mathsf t}
=BB^{\mathsf t}$ on the support. Fourier conjugation acts by
normalized Fourier transform for the displayed split form on
each row. It fixes the kernel since $L=L^\perp$.

These kernels span the commuting algebra. To see this, its
dimension by \eqref{weil:weil} is the number of symplectic orbits on
ordered $r$-tuples of vectors. Regard a tuple as a map from
$\FF_3^r$. The kernel and induced alternating form on the
quotient classify it up to isometry by Witt's lemma. A space of
dimension $i$ and radical dimension $s$ embeds exactly when
$i+s\le2n$, by adjoining a partner for each radical vector.
Thus for $n\ge r$ the number is
\[
 \sum_{i=0}^r\gauss{r}{i}{3}3^{\binom i2}
  =\prod_{i=0}^{r-1}(1+3^i)=2,8,80
\]
respectively, by the Gaussian binomial theorem. This is the
number of $L$ in each case, as counted below. Evaluating on
matrices of row space $L$ proves independence.

For $n=2$, $r=3$ only the zero form in dimension three is lost,
so the dimension is $79$. On matrices of rank two a relation
among the $K_L$ forces the coefficients of two maximals meeting
in a plane to be opposite. Indeed there are exactly two maximals
through such a plane, by the split two-dimensional quotient.
The graph of these adjacencies is connected. Given distinct
maximals $L,L'$, choose $z\in L'\setminus L$ and replace $L$
by $(L\cap z^\perp)+\langle z\rangle$. This increases the
intersection dimension with $L'$ in one step along an edge.
Thus the space of relations has dimension at most one, proving
spanning also here.

It remains to count and project. The graph subspaces $L$ are
graphs of isometries of $\FF_3^r$ for the dot product. All
such isometries are signed permutation matrices in these
dimensions, since a unit vector has support of size one.
The other subspaces meet both coordinate halves in totally
isotropic spaces of equal positive dimension. In fact each
projection is the perpendicular space of the intersection with
the corresponding half, by $L=L^\perp$. Modulo the two
intersections, $L$ is determined by an isometry between the
two resulting nondegenerate quotients, and conversely.
Only $r=3$ admits this case. There are four isotropic lines,
all with full support, in each half. Their perpendicular
quotients are isometric lines and there are two isometries.
The count is therefore $2^r r!$ for graphs and an additional
$4^2\cdot 2=32$ in the last case.

Projecting on both sides to $V^{\otimes r}$ gives its full
commuting algebra. Sign changes in any individual column of
either half affect the projected kernel only by a scalar.
The graph subspaces have $r!$ orbits under these independent
sign changes. The remaining $32$ form one orbit, since signs
are transitive on the four lines and simultaneous reversal
of the three signs in one half interchanges the quotient
isometries. This gives the upper bounds $1,2,7$. The first
two are equalities by nonvanishing and the ordinary flip.
\end{proof}
Since $(3^n-1)/2\ge4$ for $n\ge2$, the first part of
Proposition~\ref{weil:test} proves the assertion for all $\PS_{2n}(3)$.

\subsection{A unitary moment formula}
Let $\GU_n(q)$ denote the isometry group of a nondegenerate
Hermitian space over $\FF_{q^2}$. Write $T$ for the norm-one
scalars, $b=-q$, $Q=q^2$, and $d_a(g)=\dim\ker(g-aI)$ for
$a\in T$. For a nonnegative integer $m$ define
\[
 F_m(t)=\sum_{j=0}^m(-t)^j\gauss mjb,\qquad
 \gauss mjb=\prod_{i=0}^{j-1}\frac{1-b^{m-i}}{1-b^{i+1}} .
\]
\begin{lemma}\label{weil:unit}
Fix integers $m_a\ge0$ for $a\in T$ and a complex linear
character $\lambda$ of $T$. For uniform averages one has
\begin{equation}\label{weil:gf}
 \sum_{n\ge0} t^n \underset{g\in\GU_n(q)}{\EE}
 \lambda(\det g)\prod_{a\in T} b^{m_a d_a(g)}
 =
 \frac{\prod_{a\in T} F_{m_a}(\lambda(a)t)}
      {1-\mathbf1_{\lambda=1}t}.
\end{equation}
\end{lemma}
\begin{proof}
First replace each $b^{m_a}$ by an indeterminate $x_a$.
For a fixed $a$, expand using
\[
 x^d=\sum_{i=0}^d\gauss diQ\prod_{h=0}^{i-1}(x-Q^h).
\]
Indeed for $x=Q^l$ this counts maps from an $l$-space into
a $d$-space by their image. The Gaussian coefficients count
subspaces in the eigenspaces in question. Subspaces chosen
at different $a$ are independent and orthogonal.

For each $a$ let the chosen subspace have dimension $i=j+k$,
Hermitian rank $j$ and radical dimension $k$. Their orthogonal
direct sum embeds if and only if
\[
 n\ \ge\ c=\sum_a (j_a+2k_a).
\]
Indeed each radical needs a dual partner. By Witt's lemma
there is one orbit for these choices. The proportion, relative
to the setwise stabilizer, of elements acting on each subspace
by the prescribed scalar is
\[
 \prod_a\frac{1}{|\GU_{j_a}(q)|\,|\GL_{k_a}(Q)|\,Q^{j_a k_a}} .
\]
Here the isometry group of the degenerate subspace has a
general linear action on the radical, a unitary action on
the quotient, and arbitrary shears from the quotient to the
radical. The restriction map is onto their product over $a$
by Witt's lemma. Multiplying by orbit size and dividing by the
group order thus gives the same displayed factor in the
average.

If $n>c$, the complementary unitary group has surjective
determinant, giving zero for nontrivial $\lambda$. If $n=c$,
the determinant is $\prod_a a^{j_a+2k_a}$, using the dual
partners to the radical and $a^{-q}=a$. Thus the generating
series has the denominator in \eqref{weil:gf}, with numerator the
product of $F(x_a,\lambda(a)t)$, where
\[
 F(x,t)=\sum_{j,k\ge0}
 \frac{\prod_{h=0}^{j+k-1}(x-Q^h)}
 {|\GU_j(q)|\,|\GL_k(Q)|\,Q^{jk}}t^{j+2k}.
\]

For completeness write $(z;p)_i=\prod_{h=0}^{i-1}(1-zp^h)$.
Using the group orders, the coefficient of the $(j,k)$ term
is
\[
 \frac{(-1)^j b^{\binom j2}(x;Q^{-1})_{j+k}}
 {(b;b)_j(Q;Q)_k}.
\]
Splitting $1-b^{j+2k}=(1-b^j)Q^k+(1-Q^k)$ and shifting the
two indices separately gives
\[
 F(x,t)-F(x,bt)
 =(1-x)\bigl(-tF(x/Q,bt)+t^2F(x/Q,t)\bigr).
\]
With constant term one the recurrence determines all
coefficients. Substitution gives
\[
 [t^l]F(x,t)=(-1)^l\frac{(x;b^{-1})_l}{(b;b)_l}.
\]
In fact after factoring $1-x$ the two terms combine by
$b^{l-1}(1-x b^{-l})+(1-b^{l-1})=1-x/b$ for $l\ge2$.
At $x=b^m$ this is exactly $F_m$, proving the lemma.
\end{proof}

\subsection{The unitary groups over two elements}
Take $q=2$. Let $W$ be the full Weil representation of
$\GU_n(2)$ with character
$\zeta(g)=(-1)^n(-2)^{d_1(g)}$
\cite{Ger,GLT}. Take the constituent space $V=W^T$ fixed
by all scalars. Thus $V$ restricts to a module for
$\PU_n(2)$, with real character given on the full group by
\[
 \chi(g)=\frac{(-1)^n}{3}\sum_{a\in T}(-2)^{d_a(g)},
 \qquad D=\chi(1)=\frac{2^n+2(-1)^n}{3}.
\]
\begin{lemma}
For $n\ge5$, $V$ is irreducible and self-dual for $\PU_n(2)$,
with $h_2=3$ and $h_3\le17$.
\end{lemma}
\begin{proof}
For $r=1,2,3$ we need the average of $\chi^{2r}$ over
$\SU_n(2)$. This equals the sum of the averages over $\GU_n(2)$
weighted by $\lambda\circ\det$ as $\lambda$ runs through
the three characters of $T$. By Lemma~\ref{weil:unit}, for the
trivial weight take the coefficient of $t^n$ in $H_r(t)/(1-t)$,
where
\[
 H_r(t)=3^{-2r}\sum_{i+j+k=2r}\binom{2r}{i,j,k}
       F_i(t)F_j(t)F_k(t).
\]
Substitution of the Gaussian coefficients at $b=-2$ gives
\[
\begin{array}{c|rrrrrrr}
 r\backslash l &0&1&2&3&4&5&6\\\hline
 1&1&-1&1\\
 2&1&-1&3&-1&1\\
 3&1&-1&11&-5&11&-1&1
\end{array}
\]
For either nontrivial weight the polynomial has degree at
most $2r$ and its leading coefficient in that degree is
$3^{-2r}(\sum_{a\in T}\lambda(a))^{2r}=0$. Its coefficient
at degree $2r-1$ also vanishes if $2r>1$ and $3\nmid (2r-1)$.
Indeed multiplication of all scalar indices by a fixed element
of $T$ leaves the sum invariant, so every nonzero coefficient
has degree divisible by three. In particular there is no
contribution for $n\ge5$, including $n=6$, $r=3$.
The displayed table now gives $h_1=1$, $h_2=3$, and $h_3=16$
for $n=5$ or $17$ for $n\ge6$. The character is real, so this
proves the assertion.
\end{proof}

For $n\ge5$ we have $D\ge10$ and the second part of
Proposition~\ref{weil:test} gives the assertion for $\PU_n(2)$. The standard isomorphism $\PU_4(2)\simeq\PS_4(3)$
gives the remaining case.

% 72co2
\subsection{The second Conway group}\label{sec:co2}
The irreducible of degree $23$ in the ordinary character table
of $\ct$ is real-valued. For the corresponding $X$ we have
\[
 X^2=\one+A+B,\qquad XA=X+L+M,\qquad XB=X+N+M,
\]
with degrees $(253,275,1771,2277,4025)$ for $A,B,L,N,M$.
For example, multiply rows $1,2,3,4,5,7,8$ of the ordinary GAP
table \texttt{Co2} for $\one,X,A,B,L,N,M$, respectively
\cite{Atlas}. Thus $h_2=3$ and $h_3=3^2+1+1+2^2=15$.
The program \checkfile{verify_co2.py} checks these products and
moments. Proposition~\ref{weil:test} applies.

% 73three
\section{The fourth Janko, Harada--Norton and Thompson groups}\label{sec:three}
We use Corollary~\ref{cross:recognition} in the form
\eqref{cross:idem}. In each case $P$ will be the projection
onto a simple $A\subset X^2$ of dimension $d(d-1)/2$, where
$d=\dim X$. As above, $\tr$ is categorical trace and $\ot$ is
ordinary trace.

The fusion coefficients quoted below are ordinary character
identities \cite{Atlas}. A degree followed by $[i]$ specifies
row $i$ in the GAP table. The file
\checkfile{verify_crossings.py} checks the numerical inputs and
the polynomial computations.

\subsection{A single multiplicity space for \texorpdfstring{$J_4$}{J4}}
For $J_4$ take $X=1333[2]$, $A=887778[7]$, $B=889111$.
Then $X^2=A+B$ and, with $M=789530568$,
\[
 XA=393877506+M,\qquad
 XB=X^*+95288172+300364890+M.
\]
Thus $h_2=2$ and $h_3=1+3+2^2=8$ in the notation of
Section~\ref{sec:weil}, so Proposition~\ref{weil:test} applies.
\subsection{Two repeated summands besides the generator}\label{three:sixsetup}
For the other two groups the input has the common form
\begin{equation}\label{three:dec}
 X^2=\one+A+B,\quad XA=X+L_1+L_2+M+N,\quad
 XB=X+K+M+N .
\end{equation}
Here $K$ denotes a sum of one or two simples. The entries in each
row below are self-dual. The two products $XA$ and $XB$ are
multiplicity free and have precisely $X,M,N$ in common.
\[
\begin{array}{c|rrrrrrr}
 &X&A&B&L_1&L_2&M&N\\ \hline
 \HN&133[2]&8778[6]&8910&8778[6]&374528[22]&65835[13]&718200[28]\\
 \Th&248&30628&30875&61256&2450240&147250&4936750
\end{array}
\]
For $\HN$, $L_1=A$ and $K=35112[11]+365750$. For $\Th$, $K=2572752$.
In both cases $[\one:AB^2]=1$. We use lower case $d,a,b,m,n$
for the dimensions of $X,A,B,M,N$, respectively. In particular
$a=d(d-1)/2$ and $b=(d+2)(d-1)/2$.

The multiplicity of $\one$ in $X^5$ for $\HN$ is one, and in
$X^7$ for $\Th$ it is fifteen. Thus the self-duality of $X$ is
symmetric. Indeed the induced self-duality on an odd tensor power
has the same sign, by dualizing in reverse order. It restricts to a
nondegenerate form on the multiplicity space of $\one$, of odd
dimension in these cases.

\subsection{Rotation}
Use a cup and cap with the snake identities and loop value $d$.
Write $E,P,Q$ for the three projections onto $\one,A,B$ in
$X^2$. The quarter-turn $\rho$ interchanges $\id$ and $dE$.
It acts by a sign $\sigma$ on the line of four-point tensors
annihilated by all adjacent caps. Indeed this line is spanned by
$bP-aQ$ by the partial trace, and a half-turn fixes all three
projections by duality. Hence
\[
 \rho(P)=r_e E+r_aP+r_b Q,\qquad
 \rho(Q)=q_e E+q_aP+q_b Q,
\]
where $r_e=a/d$, $q_e=b/d$ and
\begin{equation}\label{three:r}
 r_b=\begin{cases}-1/2&\sigma=1,\\
 (d-1)/(2(d+1))&\sigma=-1,\end{cases}
 \quad r_a=r_b+\sigma,\qquad q_j=-1/d-r_j\quad(j=a,b).
\end{equation}
For example these formulas follow by rotating $P+Q=\id-E$
and $bP-aQ$ separately.

Let $u,v:X\to X^3$ insert the cup on the left and on the right,
respectively, with corresponding cap rows $\ur,\vr$.
For $i=E,P,Q$ put $d_i=\tr(i)$. On the $X$-multiplicity space
the two bases $\sqrt{d/d_i}\,i_1 v$ and
$\sqrt{d/d_j}\,j_2 u$ have as dual bases the corresponding cap
rows by partial traces. Bending gives $j_2u=(\rho j)_1 v$.
Thus the transition matrix and its inverse transpose agree, with
entries
\begin{equation}\label{three:F}
 F_{ij}=\sqrt{d_i/d_j}\,(\rho j)_i .
\end{equation}
In particular the ordinary traces of $P_1P_2$ and $Q_1P_2$ on
this block are $t_0=r_a^2$ and $h_0=(b/a)r_b^2$.

Write $t$ and $s$ for the traces of $P_1P_2$ on the multiplicity
spaces of $M$ and $N$, each of dimension two. Closing the first
strand gives
\begin{equation}\label{three:line}
 d t_0+m t+n s+\ell=a^2/d,\qquad \ell=da-d-m-n .
\end{equation}
Here $\ell$ accounts for $L_1,L_2$.

\subsection{A trace on six points}
We give the extra equation which separates $t$ and $s$.
Set
\[
\begin{aligned}
 u_0&=r_a\left(-\sigma r_a+\frac{(q_e-q_b)a}{d^2r_b}\right),
 & v_0&=r_b+\sigma h_0+(r_e-r_b)b/d^2,\\
 n_u&=b r_bu_0/r_a,
 & n_v&=b v_0 .
\end{aligned}
\]
Both denominators $n_u,n_v$ below are nonzero for either sign
by substitution.
\begin{lemma}\label{three:six}
With this notation one has
\begin{equation}\label{three:quad}
\begin{split}
 \frac{d h_0 u_0^2 + m(1-t)t^2+n(1-s)s^2}{n_u}
  =\frac{1}{n_v}\big(&d h_0 v_0^2 + m(1-t)(r_b+\sigma(1-t))^2\\
                     &{}+ n(1-s)(r_b+\sigma(1-s))^2\big).
\end{split}
\end{equation}
\end{lemma}
\begin{proof}
Identify $\mathcal H=\Hom(\one,X^6)$ with $\End(X^3)$ by
bending the last three legs. Label the outputs $1,2,3$ from left
to right and the inputs $4,5,6$ from right to left. Use adjacent
pair subscripts on the six legs as operators on $\mathcal H$.
Thus $P_1,P_2$ act by left multiplication, $P_5,P_4$ by right
multiplication by the corresponding endomorphisms on the first
and second pair. The operator $P_3$ joins the two rightmost legs
of this rectangle. For the pairing $(f,g)=\tr(fg)$ it is
self-transpose by a half-turn, while $P_1$ and $P_5$ are
transposes of one another. The same holds with $E$ or $Q$.

On $Q_5\mathcal H$,
\[
 \ot(P_2P_3)=\ot(P_2P_1).
\]
Indeed decompose first on legs $2,3,4$ and then on $1,2,3$.
The complementary factors contribute the same multiplicities
from $BX$ and $XB$. The order in the two-factor trace can be
reversed. Now decompose $P_3-P_1$ on this space according to
the first pair. It vanishes in the $E_1$ block, is $-Q_3$
in the $P_1$ block and $P_3$ in the $Q_1$ block. In the last
two cases these are signed rank-one projections since
$[\one:AB^2]=1$. For example $E_3$ is absent in the
$P_1Q_5$ block since $A\ne B$. Thus
\begin{equation}\label{three:equal}
 \ot(P_2 P_1Q_5 Q_3)=\ot(P_2 Q_1Q_5 P_3)
 \qquad\text{on }\mathcal H .
\end{equation}

For explicit matrix elements put $\omega=d E_2\in\End(X^3)$,
a cup and cap on the last two factors. Applying $P_3$ or $Q_3$
to this vector gives $R=\rho(P)_2$ or $S=\rho(Q)_2$, respectively,
by bending. From now on subscripts in $\End(X^3)$ refer to its
two adjacent pairs. Applying the rank-one projections of
\eqref{three:equal} to $\omega$ gives $P_1 S Q_1$ and $Q_1 R Q_1$.
The transpose projections give $Q_1 S P_1$ and $Q_1 R Q_1$.
Consequently \eqref{three:equal} is
\begin{equation}\label{three:ratio}
 \frac{\tr(Q_1 S P_1 P_2 P_1 S Q_1)}{\tr(Q_1\omega P_1 S Q_1)}
 =
 \frac{\tr(Q_1 R Q_1 P_2 Q_1 R Q_1)}{\tr(Q_1\omega Q_1 R Q_1)} .
\end{equation}
Here we used $\ot(TD)=(D^{\mathsf t}\omega,TD\omega)/
(\omega,D\omega)$ for a rank-one idempotent $D$ with nonzero
denominator.

Only the $X$ block contributes to the denominators. In the
first-pair basis of \eqref{three:F}, $\omega_{PQ}=\sqrt{ab}/d$,
$\omega_{QQ}=b/d$, and
\[
 S_{PQ}=S_{QP}=\sqrt{b/a}\,r_b u_0/r_a,\qquad R_{QQ}=v_0 .
\]
Thus the denominators are exactly $n_u,n_v$, and the contributions
of $X$ to the numerators are $d h_0 u_0^2,d h_0 v_0^2$.
For $M$ put $x=t$ and for $N$ put $x=s$. In either case
$P_1P_2P_1=xP_1$, $Q_1P_2Q_1=(1-x)Q_1$,
$P_1 S Q_1=-\sigma P_1P_2Q_1$ and
$Q_1 R Q_1=(r_b+\sigma(1-x))Q_1$.
These give $(1-x)x^2$ and $(1-x)(r_b+\sigma(1-x))^2$
as ordinary traces. The multiplicity-one blocks contribute zero.
This proves \eqref{three:quad}.
\end{proof}

\subsection{The two signs}
Eliminate $s$ by \eqref{three:line}. For $\sigma=1$ equation
\eqref{three:quad} reduces in both cases to $(4t-1)^2=0$, giving
$t=s=t_0=1/4$. On each of $X,M,N$ both $P_i$ have rank one,
so both cubic compressions are one quarter times the outer
projection. On the other blocks $P_1=P_2$. This proves
\eqref{cross:idem} in the positive case.

For $\sigma=-1$ the two equations read as follows after clearing
nonzero factors.
\begin{align}
 \HN:\quad &2639796851t^2-1319891692t+165022076=0,
 &s&=\tfrac{73507}{269340}-\tfrac{11}{120}t,
 \label{three:hnpoly}\\
 \Th:\quad &280193927184t^2-140096853368t+17513933205=0,
 &s&=\tfrac{10168156}{39494637}-\tfrac{19}{637}t .
 \label{three:thpoly}
\end{align}
Both discriminants are negative. In particular $t,s$ are nonreal
and distinct. We exclude these alternatives separately.

\subsection{Harada--Norton and a real three-by-three matrix}
Assume $\sigma=-1$. Put $Y=133[3]$, $D=760$, and $e=\dim D$.
The further data needed are
\begin{align*}
 YX&=D+16929, &YD&=X+35112[11]+M,\\
 DX&=Y+35112[12]+65835[14], &
 [Y:YA]&=0,\qquad [D:DA]=1 .
\end{align*}
All labels here are self-dual.
Consider $W=\Hom(D,YX^3)$ and let $R$ now denote the projection
to $D$ in the first pair $YX$. The subscripts $1,2$ still refer
to the two pairs within $X^3$. Thus $R$ commutes with $P_2,E_2$.
The three $X^3$ channels in $W$ are $X,35112[11],M$, giving
dimensions $3,1,2$. In particular $\rk P_2=2$ and $\rk RP_2=1$,
the latter by $[D:DA]=1$.

Fix an inclusion $D\to YX$ with retraction. Insert the two
normalized cups $u/\sqrt d,v/\sqrt d$ on the $X$ to get columns
$e_1,e_2\in W$ with corresponding cap rows $\bar e_1,\bar e_2$.
Then
\[
 E_i=e_i\bar e_i,\qquad \bar e_i e_i=1,\qquad
 \bar e_1 e_2=\bar e_2 e_1=1/d,\qquad Re_2=e_2,\quad \bar e_2 R=\bar e_2 .
\]
On $RW=\Hom(D,DX^2)$ use the three paths through
$T\subset DX$. We may normalize their bases so the column $e_2$
and the row $\bar e_2$ have the same entries
$\sqrt{w_T}$, where $w_T=\dim T/(ed)$. Indeed their product
in that path equals $w_T$ by the partial trace of its projection.
Only the path $T=Y$ occurs in $R e_1$ and $\bar e_1R$, since
the two $X$'s joined by the first cup cancel before the last
$X$. Their entries there are both $\sqrt r$, with $r=e/d^2$,
by pairing with $\bar e_2$ and $e_2$.

On these paths $R P_1 R$ is diagonal, say with entries $\beta_T$,
because it leaves the last $X$ untouched. Moreover $\beta_Y=0$
by $[Y:YA]=0$. Set $C=RP_2R|_{RW}$. Bending and \eqref{three:r} give
\begin{equation}\label{three:matrix}
 C R e_1=r_b e_2+\sigma R P_1 R e_2+(r_e-r_b) R e_1/d
\end{equation}
and the identical row equation with cap rows and reversed order.
Consequently the first column of $C$ is the transpose of its
first row, and the first diagonal entry is
\[
 k=\frac{r_b}{rd}+\frac{r_e-r_b}{d}=\frac{1551}{2680}.
\]
Since $C$ is a rank-one idempotent and $k\ne0$, it equals
$zz^{\mathsf t}$ with $z_Y=\sqrt k$, $z^{\mathsf t}z=1$ and
$z^{\mathsf t} e_2=0$. The last two coordinates of $z$ are real.
In fact their scalar product with the remaining two coordinates
of $e_2$ is $-\sqrt{k w_Y}$ and their sum of squares is $1-k$.
The squared length in the perpendicular direction is
$(1-k-w_Y)/(1-w_Y)>0$. This proves reality even though the
initial equations were over $\CC$. By \eqref{three:matrix} all
$\beta_T$ are real as well.

Finally $Z=P_2 E_1 P_2/\alpha$, $\alpha=a/d^2$, is the projection
onto the $X$ channel within the image of $P_2$ by \eqref{three:F}.
Thus on $W$,
\[
 P_2P_1P_2=tP_2+(t_0-t)Z .
\]
Taking the trace after multiplication by $R$ gives
\[
 \ot_{RW}(C\, R P_1 R)=t+(t_0-t)\frac{kr}{\alpha},
 \qquad \frac{kr}{\alpha}=\frac{47}{938}.
\]
Here $\ot(RZ)=\bar e_1 R P_2 R e_1/\alpha$. The left side is
real, contradicting \eqref{three:hnpoly}. Thus $\sigma=1$, proving the assertion for $\HN$.

\subsection{Thompson and seven-point invariants}
Assume $\sigma=-1$ and use $W=\Hom(\one,X^7)$. Number the
seven positions cyclically from $0$ to $6$ in this subsection, so
$P_i$ acts on $i,i+1$ modulo seven. Rotation preserves ordinary
traces. Reflection together with reversing the order of a product
does also, by the nondegenerate pairing with the dual invariant
space and the self-duality of the labels.

The multiplicities needed for disjoint pairs are
\[
 [\one:AX^5]=5,\qquad [\one:A^2X^3]=1,\qquad [\one:A^3X]=0 .
\]
The table lists all common summands of $X^3$ and $X^4$ with
their multiplicities.
\[
\begin{array}{c|rr|rrr}
 &X^3&X^4&A^2&AB&B^2\\\hline
 M&2&1&0&0&1\\
 L_2&1&1&0&0&1\\
 K&1&6&1&2&1\\
 N&2&3&0&1&1
\end{array}
\]
In particular neither $M$ nor $L_2$ occurs in $AX^2$.

\subsubsection{Two rank-one comparisons}
Work on $V=P_0W$ of dimension five. Put
\[
 T=P_0P_1P_0,\qquad D_j=P_0P_j\quad (2\le j\le5),
 \qquad D=D_2 .
\]
Let $J$ be the projection to $L_2$ on legs $0,1,2$ and $R$ the
same projection on $-1,0,1$. Both have rank one and are supported
on $P_0$. Here \emph{supported on} means that multiplying
on either side by the indicated idempotent changes nothing.
$J$ is also supported on $P_1$, and $R$ on $P_{-1}$.

By the table, $T$ acts by $1$ on $J$, by $t$ on one dimension
and by $s$ on three dimensions. Each $D_j$ has rank one.
For $j=3,4,5$ it is supported on the $s$-projection of $T$.
The pair at $j$ in the complementary four positions forces
the triple into $N$ once $P_0$ is imposed. The same observation
on adjacent pairs gives
\begin{equation}\label{three:adj}
 D_iD_{i+1}D_i=s D_i\quad (2\le i\le4).
\end{equation}
Indeed the triple at $i$ has a disjoint complementary $A$ at
$0$. More generally this holds for any two adjacent pairs with
a common disjoint $A$ pair. Nonadjacent $D_i,D_j$ with $i\ne j$
annihilate one another by $[\one:A^3X]=0$. Also
$R$ annihilates $D_2,D_3,D_4$ on both sides by $[L_2:AX^2]=0$.

Put $z=\ot(JP_2)$. By rotation and reflection this is also
$\ot(RP_1)=\ot(JP_{-1})=\ot(RP_{-2})$. Let $Z=P_{-1}P_1$
on $W$, of rank one. Then $JR=JZR$ and $RJ=RZJ$, whence
\begin{equation}\label{three:overlap}
 \ot(JR)=\ot(JZ)\ot(RZ)=z^2,\qquad \ot(RD_5)=z.
\end{equation}

Write $D_i=v_i f_i$ with $f_i v_i=1$ for $3\le i\le5$.
The matrix $G=(f_iv_j)_{3\le i,j\le5}$ is tridiagonal with
unit diagonal and products of opposite adjacent entries equal
to $s$. Its determinant is $1-2s\ne0$, so
$H=\sum_{i,j=3}^5 v_i(G^{-1})_{ij}f_j$ is exactly the
three-dimensional $s$-projection. Therefore
\[
 T=t\id_V+(1-t)J+(s-t)H .
\]
The two endpoint diagonal entries of $G^{-1}$ are $(1-s)/(1-2s)$
and the product of its opposite corners is $s^2/(1-2s)^2$.
Taking the trace against $R$ now gives
\begin{equation}\label{three:th1}
 z=t+(1-t)z^2+(s-t)z(1-s)/(1-2s) .
\end{equation}
In particular $z\ne0$.

We next claim
\begin{equation}\label{three:short}
 DTR=(s/z)DJR,\qquad RTD=(s/z)RJD .
\end{equation}
Indeed $DTR=DZR$. Set $U=P_{-1}P_2$ on $W$, of rank one.
By \eqref{three:adj} and its rotated versions,
$\ot(UD)=\ot(UZ)=s$. Also
$P_2 J P_2=zD$, since it is supported on $D$ and has trace $z$.
This gives $\ot(UJ)=zs$. Using $DUZ=DZ$, we find
\[
 U D Z U=s^2 U,\qquad
 U D J Z U=U J U=zs U .
\]
In the second equality use $UD=UP_0$, $ZU=P_1U$.
The space $D\End(W)Z$ is one-dimensional, with a nonzero
compression by $U$. Hence $DZ=(s/z)DJZ$. Multiplication by $R$
and $JZR=JR$ give the first identity in \eqref{three:short}. The same
calculation in reverse order gives the second.

Substitute the spectral decomposition of $T$ in \eqref{three:short},
using $DR=RD=0$, and multiply the resulting identities. From
\eqref{three:overlap} and $\ot(DJ)=z$ we have $DJRJD=z^3D$.
Only opposite corners of $G^{-1}$ contribute to $DHRHD$,
giving $s^3 zD/(1-2s)^2$ by $\ot(DD_3)=s$ and
$\ot(RD_5)=z$. Canceling $z$ yields
\begin{equation}\label{three:th2}
 (s-(1-t)z)^2(1-2s)^2=(s-t)^2 s^3 .
\end{equation}

\subsubsection{Incompatibility}
The resultant in $z$ of \eqref{three:th1}, multiplied through by
$1-2s$, and \eqref{three:th2} must vanish in $\mathbb Q(t)$.
The quadratic in \eqref{three:thpoly} is irreducible. Its leading
coefficient and the denominators expressing $s$ are units at
$1013$. Modulo this prime it has the root $t=6$, giving $s=493$.
With the left minus the right sides, the resultant reduces to
$26$ modulo $1013$, a contradiction. This reduction concerns
only the resultant and requires no integrality of $z$.
Thus the positive sign is forced in both groups. By
the argument following Lemma~\ref{three:six} and
Corollary~\ref{cross:recognition} this gives the conclusion for
$\Th$ as well.

% 80baby
\section{A trace formula and the Baby Monster}\label{sec:baby}
This section and the next four concern the Baby Monster, two Fischer
groups, the first Conway group and the Monster. A common feature
is that $X^2$ is multiplicity free for the chosen generator $X$.
This makes the quarter-turn on $\End(X^2)$ accessible. The
difficulty is to recover enough information about $X^3$ to
verify the braid relation. Here we do so by taking traces of
four projections. In the other four groups a trivalent vertex
is available, and we shall use five-point tensors instead.

\subsection{A four-projection formula}
Let $X$ be a simple object of dimension $d>1$
with a symmetric self-duality in $\C$.
Assume that $X^2$ is multiplicity free and all its simple
summands are self-dual. Denote them by $U_i$, of dimensions $d_i$,
with $U_0=\one$. Let $e_i$ be the corresponding projections and put
$P_i=e_i\otimes\id_X$, $Q_i=\id_X\otimes e_i$. We write $\tr$
for the unnormalized categorical trace and $\ot$ for ordinary
matrix trace. Associativity constraints are suppressed.

Let $R$ be the matrix of a quarter-turn on $\End(X^2)$ in
the $e_i$ basis, so $\rho(e_j)=\sum_i R_{ij}e_i$. We use the
cup and cap with loop value $d$. Thus
\begin{equation}\label{baby:rot}
 R^2=I,\qquad D R=R\tp D,\qquad
 R_{0j}=d_j/d,\quad R_{i0}=1/d,\qquad
 D=\operatorname{diag}(d_i).
\end{equation}
Indeed duality fixes the projections, opposite rotations are
transposes for the trace form, and $\rho(e_0)=\id/d$.

\begin{proposition}\label{baby:moment}
Put
\[
 B_{ijt}=d_i d_j\sum_s R_{is}R_{js}R_{st}/d_s.
\]
Then
\begin{equation}\label{baby:mom}
 \tr(P_i Q_k)=d_i d_k/d,\qquad
 \tr(P_i Q_k P_j Q_l)=\sum_t B_{ijt} R_{tk}R_{tl}.
\end{equation}
In particular the second expression is invariant under exchange
of $k,l$ with $i,j$ kept in place.
\end{proposition}

\begin{proof}
The first formula follows by the partial trace. For the second
use $\mathcal H=\Hom(\one,X^6)=\End(X^3)$, with the last three
legs bent to inputs in reverse order. Write $L_t$ for the action
of $e_t$ on legs $3,4$, the right output and right input. It
commutes with left multiplication by $P_i$ and right multiplication
by $P_j$. It is self-transpose for $(f,g)=\tr(fg)$ by a half-turn.
For $\omega=d Q_0$, bending gives
$L_t\omega=\sum_k R_{kt}Q_k=:W_t$. Hence
\begin{equation}\label{baby:dia}
 \tr(P_i W_s P_j W_t)=\delta_{st}\tr(P_i \omega P_j W_t).
\end{equation}
This is orthogonality for a bilinear pairing.

To evaluate the right side, let $u,v:X\to X^3$ insert a cup
on the left and on the right. On $\Hom(X,X^3)$ use the two
bases $\sqrt{d/d_i}\,P_i v$ and $\sqrt{d/d_j}\,Q_j u$. Their
dual rows are defined with the respective caps, by partial traces.
Bending gives $Q_j u=\sum_i R_{ij}P_i v$, so the transition
matrix is
\[
 F_{ij}=\sqrt{d_i/d_j}\,R_{ij}.
\]
It is symmetric and orthogonal by \eqref{baby:rot}. Square roots are
chosen once for each $d_i$. The only contribution to
$\tr(P_i \omega P_j W_t)$ comes from this block. In the first
basis $\omega_{ij}=\sqrt{d_i d_j}/d$ and
\[
 (W_t)_{ji}=\sqrt{d_i d_j}\sum_s R_{is}R_{js}R_{st}/d_s.
\]
Multiplication by the block weight $d$ gives $B_{ijt}$.
Finally $Q_k=\sum_t R_{tk}W_t$ by \eqref{baby:rot}, which proves
\eqref{baby:mom}.
\end{proof}

In particular, by \eqref{baby:rot},
\begin{equation}\label{baby:six}
 B_{ijk}=\sum_t d_tR_{ti}R_{tj}R_{tk}=0
       \qquad\text{if }\ [\one:U_iU_jU_k]=0.
\end{equation}
Indeed $B_{ijk}=\tr(P_i\omega P_j W_k)$ pairs $\omega$
with $P_i(L_k\omega)P_j$. The latter is the projection of
the six-point tensor onto the three disjoint pair labels
$i,j,k$, hence belongs to a space isomorphic to
$\Hom(\one,U_iU_jU_k)$. This also explains the symmetry in
the three indices.

\subsubsection{The choice of a negative eigenspace}
We describe the freedom left by \eqref{baby:rot} for any number
of summands. Let $\ee_i$ be coordinate columns and let $y$ have
all entries one. The involution $R$ interchanges $d\ee_0,y$.
These two vectors span a nondegenerate plane for the form with
matrix $D$, since their Gram determinant is $d^2(d^2-1)$.
On the orthogonal complement $R$ is determined by its
negative eigenspace, an arbitrary nondegenerate subspace.
For $s=\pm1$ let $R^s$ act there by $sI$. It has zeroth
row and column as in \eqref{baby:rot} and
\begin{equation}\label{baby:extreme}
 R^s_{ij}=s\big(\delta_{ij}-d_j/(d(d-s))\big)\quad(i,j\ne0).
\end{equation}
Indeed these entries give the required action on the vectors
$z$ with $z_0=y\tp Dz=0$. Hence a general solution is
\begin{equation}\label{baby:projection}
 R=R^+-2PD,\qquad P\tp=P,\quad PDP=P,\quad
 P\ee_0=PDy=0 .
\end{equation}
Here $PD$ projects onto the negative eigenspace in the
complement. The complementary projection on that space is
$(R-R^-)/2$.

\subsection{The character data and the required crossing}
Take $G=\BB$ and $X$ of degree $d=4371$. We use the following
character identities from \cite{Atlas}. All displayed
labels are self-dual. We have
\[
 X^2=\one+C+B+A,\qquad
 (c,b,a)=(96255,9458750,9550635)
\]
with lower case letters denoting dimensions. We index $U_i$
in the order $0,C,B,A$. The entries in column $U_i$ of the
table are multiplicities in $U_iX=XU_i$.
\[
\begin{array}{r|rrrr|l}
 \text{degree}&\one&C&B&A&\text{label}\\\hline
 4371&1&1&1&1&X\\
 1139374&0&1&0&1&L\\
 63532485&0&1&1&1&M\\
 356054375&0&1&1&1&N\\
 1407126890&0&0&0&1&\\
 12501781215&0&0&0&1&\\
 13508418144&0&0&1&0&\\
 27416186875&0&0&1&1&W
\end{array}
\]
Write $l,m,n,p$ for the dimensions of $L,M,N,W$.
The self-dual label of degree $3214743741$ contains $X$ once
in its tensor square. Thus $X$ has a symmetric self-duality.
Indeed the tensor square has symmetric self-duality whatever the
sign on that label, and this restricts nondegenerately to the
multiplicity-one summand.

By Corollary~\ref{cross:recognition}, since $a=d(d-1)/2$,
it suffices to show that
\begin{equation}\label{baby:braid}
 P_A Q_A P_A-Q_A P_A Q_A=(P_A-Q_A)/4.
\end{equation}
Then $\id-2e_A$ is an involutive Yang--Baxter operator of trace
$d$. The file \checkfile{verify_baby.py} checks the character
identities and the arithmetic in this section.
\subsubsection{Coordinates on the multiplicity spaces}
On a multiplicity space $\Hom(T,X^3)$ write
$t^T_{ij}=\ot(P_iQ_j)$. The matrix of $t^T$ restricted to the
indices occurring in its row of the table is symmetric by
duality, which reverses the two pairs and preserves $T$. Each
row sums to one since every nonzero projection has rank one
on this space. For $T=X$ we have
\[
 t^X_{ij}=F_{ij}^2=R_{ij}R_{ji}.
\]
For $T=L,M,N,W$ define the column
\[
 v_T=(x_T,y_T,z_T)\tp=(t^T_{CA},t^T_{CB},t^T_{BA})\tp.
\]
Write $v_L=(u,0,0)\tp$ and $v_W=(0,0,v)\tp$.
To prove \eqref{baby:braid} it suffices to establish
\begin{equation}\label{baby:target}
 R_{AA}^2=1/4,\qquad u=v=3/4,\qquad
 x_M+z_M=x_N+z_N=3/4.
\end{equation}
Indeed these are precisely the conditions $t^T_{AA}=1/4$
on the repeated summands. A rank-one idempotent $P$ satisfies
$PQP=\ot(PQ)P$. On the remaining one-dimensional spaces
$P_A=Q_A$.

\subsubsection{Moments and a complementary minor}
Let $b_1=\sum_T d_T v_T$ and $B_2=\sum_T d_T v_T v_T\tp$
over $T=L,M,N,W$. Both are known functions of $R$.
For any off-diagonal pair $i,j$ from $C,B,A$, its first
moment is $d_i d_j/d-d\, t^X_{ij}$. For any two pairs,
possibly the same, choose a common index $i$ and write them
as $ij,ik$. Their second moment is
\begin{equation}\label{baby:second}
 \sum_t B_{iit} R_{tj}R_{tk}-d\, t^X_{ij}t^X_{ik}.
\end{equation}
This follows from \eqref{baby:mom} and the rank-one compression
formula. Set $h=m+n$ and
\begin{equation}\label{baby:cov}
 \begin{split}
 b_0&=b_1-lv_L-pv_W ,\\
 G&=B_2-lv_L v_L\tp-pv_W v_W\tp-b_0 b_0\tp/h\\
  &=\frac{mn}{h}(v_M-v_N)(v_M-v_N)\tp.
 \end{split}
\end{equation}
In particular every minor of order two vanishes.

One more equation is needed. For $T=M,N$ define
\[
 \delta_T=\ot(P_C Q_C P_A Q_A)-\ot(P_C Q_A P_A Q_C)
\]
on this multiplicity space. Proposition~\ref{baby:moment} implies
$m\delta_M+n\delta_N=0$. Indeed the $X$ block contributes
zero since $F$ is symmetric orthogonal. On $L$ one has
$P_A=I-P_C$, $Q_A=I-Q_C$, so the difference is zero there
also. No other block contributes.

\begin{lemma}
For $D_4(x,y,z)=(xy+xz+yz)^2-4xyz$ one has
$\delta_T^2=D_4(v_T)$, and hence
\begin{equation}\label{baby:quart}
 m^2D_4(v_M)=n^2D_4(v_N).
\end{equation}
\end{lemma}
\begin{proof}
Let $U$ be the transition matrix between bases for the $P$ and
$Q$ lines on $T$, and $V=U^{-1}$. Then $t_{ij}=U_{ij}V_{ji}$,
where the superscript $T$ is omitted. Denote the two traces
in the definition of $\delta_T$ by $r,s$. Their product is
$t_{CC}t_{AA}t_{CA}t_{AC}$. Multiplying the principal minors
on $C,A$ of $U,V$ gives $t_{BB}$ by the complementary minor
formula. Expansion therefore gives
\[
 r+s=t_{CC}t_{AA}+t_{CA}t_{AC}-t_{BB}.
\]
Substitute $t_{CC}=1-x-y$, $t_{AA}=1-x-z$,
$t_{BB}=1-y-z$ and $t_{CA}=t_{AC}=x$ in $(r+s)^2-4rs$.
\end{proof}

\subsection{Elimination}\label{baby:elim}
We reduce to a univariate check of \eqref{baby:target}.
We use rational arithmetic except for one reduction at the end.
In \eqref{baby:projection} the complement has dimension two.
Apart from $R^\pm$, the possibilities are therefore
\begin{equation}\label{baby:param}
 R=R^+-2zz\tp D/q,\qquad q=z\tp D z\ne0,
\end{equation}
where $z=(0,1,w,-(c+bw)/a)\tp$ for $w\in\CC$, or $z=(0,0,1,-b/a)\tp$.
Indeed a nonscalar orthogonal involution on the complement has
a nonisotropic negative line. We call the second choice the
point at infinity. Set $q=1$ for $R^\pm$.

\subsubsection{Three equations}
Put $G'=q^5 G$, $H=G'_{yy}$, where the indices are $x,y,z$.
By \eqref{baby:second} and \eqref{baby:cov} these entries are polynomials
in $w,u,v$. The entry $G'_{xy}$ is affine in $u$,
$G'_{yz}$ affine in $v$, and $H$ is independent of both.
First exclude $H=0$. This would require $G'_{xy}=G'_{yz}=0$.
For the three constant matrices $H\ne0$. For the variable
matrix the two linear coefficients are coprime to $H$. Solving
the two linear equations and substituting into
$G'_{xx}G'_{zz}-(G'_{xz})^2$ gives a numerator coprime to $H$.
The check uses the unreduced common denominator given by the
square of the product of the two linear coefficients.

For $H\ne0$ we use the three equations
\begin{align*}
 f(u)&=H G'_{xx}-(G'_{xy})^2=0,\\
 g(v)&=H G'_{zz}-(G'_{yz})^2=0,\\
 A_0+B_0 v+C_0 u+E_0uv&=H G'_{xz}-G'_{xy}G'_{yz}=0.
\end{align*}
Write $f_i,g_i$ for coefficients in ascending order. Define
\[
 k(u)=(B_0+E_0u)^2 g\big(-(A_0+C_0u)/(B_0+E_0u)\big)
\]
by polynomial expansion, using formal degree two for $g$.
Thus $k(u)=0$ is necessary even if $B_0+E_0u=0$.
With $k_i$ its coefficients put
\begin{align*}
 U&=f_0k_2-f_2k_0,\quad U'=f_2k_1-f_1k_2,\\
 J&=-A_0 U'-C_0 U,\quad J'=B_0 U'+E_0 U,\\
 E&= U^2-U'(f_1k_0-f_0k_1).
\end{align*}
Then $E=0$ is necessary by the quadratic resultant.
If $U'J'\ne0$ then $u=U/U'$, $v=J/J'$.

For $R^-$ and the point at infinity, $E$ is nonzero.
For $R^+$ we have $E=0$, $U'J'\ne0$ and $u=v=3/4$.
Direct substitution gives $R_{AA}=1/2$,
$(b_0)_x+(b_0)_z=3h/4$ and $G_{xy}+G_{zy}=0$.
As $H\ne0$, \eqref{baby:cov} yields \eqref{baby:target}.

\subsubsection{The variable matrix}
For the first vector in \eqref{baby:param}, the degrees in $w$ of
$q,H,E$ are $2,10,160$ respectively. The quotient $E/(q^{24}H^4)$
is a polynomial. Let $M_0$ be its monic associate of degree $72$.
Any solution is a root of $M_0$. The coefficients of $M_0$
are integral at $1000003$, and modulo this prime we have
\begin{equation}\label{baby:cop}
 \gcd(M_0,qH U'J')=1.
\end{equation}
This suffices to justify both divisions for $u,v$ in
characteristic zero as well, since $M_0$ is monic.

Set $L_0=U'J'$ and use the indicated substitutions for $u,v$.
Define the polynomial columns
\[
 D_1=L_0 q^2 b_0,\qquad D_2=L_0 G'_{\bullet y},\qquad
 \theta^2=mnhqH.
\]
By \eqref{baby:cov}, for one choice of the sign of $\theta$,
\[
 v_M=\frac{\theta D_1+nh D_2}{h q^2 L_0\theta},\qquad
 v_N=\frac{\theta D_1-mh D_2}{h q^2 L_0\theta}.
\]
Indeed the $y$ coordinate of $v_M-v_N$ is nonzero,
and the $y$ column of $G$ gives the difference up to sign.
Substitute in \eqref{baby:quart} and multiply the difference of
its two sides by $(h q^2 L_0\theta)^4$. Reduce by the equation
for $\theta^2$ to write the result as $f_0^*+\theta f_1^*$.
The final calculation, modulo $1000003$, is
\[
 \gcd\big(M_0,(f_0^*)^2-mnhqH(f_1^*)^2\big)=1.
\]
All denominators of the coefficients are units there. As in
\eqref{baby:cop}, the reduction excludes a common root over $\CC$.
This exhausts \eqref{baby:rot} and proves \eqref{baby:target}, completing
the proof for $\BB$.

% 81five
\section{Five-point tensors and the group \texorpdfstring{$\Fi$}{Fi23}}\label{sec:five}
Suppose again that $X^2$ is multiplicity free, with self-dual
summands $U_i$ and $U_0=\one$. We now require that $U_1=X$.
The projections and rotation have the conventions of
\eqref{baby:rot}. We record a consequence of the pentagon
which works even if the trivalent tensor is not invariant under
rotation. This distinction will matter for the Monster.

\subsection{The four-point variables}
With the notation of \eqref{baby:projection}, put
\[
 t=R\ee_1,\quad a=t_1,\quad m_k=\sum_i d_i t_i^k,\quad
 M_{ij}=B_{ij1},\quad n_{ij}=[\one:U_i U_j X].
\]
Take powers of columns entrywise. By Lemma~\ref{alt:rotation}
the self-duality of $X$ is symmetric and the square of the
rotated projection $e_1$ is invariant under rotation. By \eqref{baby:rot} and \eqref{baby:six} we have
\begin{equation}\label{five:orth}
 R^2=I,\qquad DR=R\tp D,\qquad R\ee_0=y/d,\qquad Ry=d\ee_0,
\end{equation}
\begin{equation}\label{five:basic}
 Rt^2=t^2,\qquad M=R\tp D\diag(t)R,\qquad
 M_{ij}=0\quad\text{if }n_{ij}=0.
\end{equation}
In particular $t_0=1$. Pairing $t$ against $y,t,t^2$ with
weight matrix $D$ and then multiplying out $M$ gives
\begin{equation}\label{five:mom}
 \begin{gathered}
 m_1=0,\quad m_2=d,\quad m_3=da^2,\\
 My=Dy,\quad M\ee_0=D\ee_1/d,\quad M\ee_1=Dt^2,
 \quad Mt=aDt,\quad Mt^2=DRt^3.
 \end{gathered}
\end{equation}
We say $i$ and $j$ are neighbors if $n_{ij}>0$, allowing loops.
In particular, $1$ is a neighbor of every index and each
$n_{i1}$ equals one.

\subsection{The pentagon with a marked vertex}
Write $L_j=\diag(M_{\bullet j})$, $n_j=\sum_i n_{ij}$,
$B=D\diag(t)R\diag(t)$.
\begin{lemma}\label{five:pent}
There is a cube root of unity $\sigma$, equal to $1$ if $a\ne0$,
and there are symmetric matrices $H^j,K^j$, supported on pairs
of neighbors of $j$, satisfying
\begin{align}
 H^j_{1k}&=t_jM_{jk},& K^j_{1k}&=\sigma t_jM_{jk},
 & H^1&=\sigma B,\quad K^1=B,\label{five:known}\\
 H^j_{ik}&=\sum_l R_{li}K^k_{lj},&&
 &\rk\begin{pmatrix} H^j&L_j\\ \sigma L_j&K^j\end{pmatrix}
 &\le n_j .\label{five:rkeq}
\end{align}
In particular $H^0=\ee_1\ee_1\tp$, $K^0=\sigma H^0$.
\end{lemma}

\begin{proof}

The two paths in the pentagon are realized here by the square
and the inverse cube of a single rotation. We keep track of the
phase of a trivalent vertex and avoid dividing by any $M_{ij}$.
Use the splitting $f:X\to X^2$ normalized by $f^\vee f=\id$.
Such a normalization exists because the pairing by pivotal
transpose on this one-dimensional morphism space is nondegenerate.
The associated three-point tensor is a rotation eigenvector.
If $a\ne0$ it is cyclic by Lemma~\ref{alt:rotation}.

Let $\mathcal H=\Hom(\one,X^5)$ with positions numbered modulo
five starting at zero. Resolve the pairs $(0,1)$ and $(2,3)$
to write
\[
 \mathcal H=\bigoplus_{i,j}\mathcal H_{ij},\qquad
 n_{ij}=\dim\mathcal H_{ij}=[\one:U_i U_j X].
\]
Use the nondegenerate symmetric bilinear pairing obtained by
gluing in reverse order, matching position $a$ with $3-a$.
It pairs $\mathcal H_{ij}$ with $\mathcal H_{ji}$. Choose dual
bases for opposite spaces and an orthonormal basis for each
loop $i=j$.

Let $U$ rotate by minus two positions. Then $U^5=I$ and $U$ is
self-transpose for this pairing, since reversing the cyclic order
reverses rotation. The matrix of $U$ takes the summands $(i,j)$
to the summands $(j,k)$. Write $F_j$ for this matrix at fixed
middle label $j$, with column index $i$ and row index $k$,
including the respective multiplicity indices. Duality of the
bases gives $F_j\tp=F_j$. Put $G_j=F_j^{-1}$. With a suitable
choice of bases we have
\[
 F_0=(\mu),\quad \mu^3=1,\qquad
 F_1=\diag(\tau)D^{1/2}RD^{-1/2}\diag(\tau),\qquad
 \tau_i=1\quad(i\ne1).
\]
Indeed, to obtain a vector in $\mathcal H_{i1}$ start with
the four-point tensor $e_i/\sqrt{d_i}$ and apply the marked
$f$ on its third leg, producing positions $(2,3)$. Use the
reflected construction on $\mathcal H_{1i}$. The splitting
cancels against its transpose in the pairing. Under $U$ the
split pair moves to $(0,1)$, so contraction there leaves a
quarter-turn on the normalized four-point tensors, with matrix
$D^{1/2}RD^{-1/2}$. These two dual prescriptions only
need adjustment on the line $(1,1)$. Replacing the first vector
by $\tau_1$ times itself and the dual one by $\tau_1^{-1}$ times
itself gives a common orthonormal vector and the displayed
congruence. At $0$ only a rotation of the marked three-point
tensor remains, giving $\mu$. In the cyclic case $\mu=1$.

Put $b_{ij}=\sqrt{d_i} F_i(j,1)$ and
$b'_{ij}=\sqrt{d_i}G_i(j,1)$ as columns. Comparing $U^2$ with the inverse cube $U^{-3}$ from $(0,1)$ to $(i,j)$
amounts to
\[
 F_i(j,1)F_1(i,0)=G_j(i,1)G_1(j,0)\mu^{-1}.
\]
Thus
\[
 b'_{ji}=\mu\tau_i\tau_j b_{ij}.
\]
At $(0,1)$ this gives $\mu^2\tau_1^2=1$. Use the sign of the
loop basis so that $\tau_1=\mu^{-1}$. We obtain
\[
 F_i(1,1)=\mu\tau_i^{-2}t_i,\qquad
 G_i(1,1)=\mu^{-1}\tau_i^2t_i.
\]
From $(1,i)$ to $(j,1)$ the same comparison gives
\[
 \frac{b_{ij}\tp b_{ji}}{\sqrt{d_id_j}}
   =\sum_\ell G_1(j,\ell)G_\ell(1,1)G_1(\ell,i)
   =\frac{M_{ij}}{\mu\tau_i\tau_j\sqrt{d_id_j}}.
\]
Consequently $b_{ij}\tp b'_{ij}=M_{ij}$.

Define
\[
 H^j_{ik}=\mu^3\tau_i\tau_k b_{ij}\tp F_j(i,k)b_{kj},\qquad
 K^j_{ik}=\frac{\mu^2}{\tau_i\tau_k}(b'_{ij})\tp G_j(i,k)b'_{kj}.
\]
Using $F_i(1,1),G_i(1,1)$ and $b_{ij}\tp b'_{ij}=M_{ij}$
in these definitions gives the first two identities in
\eqref{five:known}. Substituting $F_1,G_1$ gives the last two,
all with $\sigma=\mu^5$.
The same comparison from $(1,i)$ to $(j,k)$ gives
\[
 F_j(k,i)b_{ij}/\sqrt{d_i}
 =\sum_l G_k(j,l)b'_{lk}G_1(l,i)/\sqrt{d_l}.
\]
Contract with $\mu^3\tau_i\tau_k\sqrt{d_i}\, b_{kj}\tp$ to get
\eqref{five:rkeq} on the left. For the rank assertion, the matrix
$\left(\begin{smallmatrix}F_j&I\\I&G_j\end{smallmatrix}\right)$
has rank $n_j$. Contract the first and second blocks by the edge
columns $b_{ij},b'_{ij}$ on both sides. Scale the two sets of
rows by $\mu^3\tau_i,\mu^5/\tau_i$ and the two sets of columns
by $\tau_i,\mu^{-3}/\tau_i$. This gives the asserted matrix.

In particular no positivity of the bilinear forms is needed.
\end{proof}

When $\sigma=1$, the equations imply
\begin{equation}\label{five:HK}
 H^j y=K^j y=d_jt_j\ee_1,\qquad
 H^j t=K^j t=L_jt,\qquad H^jR\ee_i=H^i R\ee_j.
\end{equation}
In fact the first two identities follow by summing \eqref{five:rkeq}
against $y$ and $t$ and applying \eqref{five:orth} and \eqref{five:known}.
Multiplication by $R$ on the summation index interchanges the
roles of $H$ and $K$. The final identity follows by contracting
\eqref{five:rkeq} with $R_{\bullet i}$ in its first matrix index
and using symmetry of $K^k$.

\subsection{From sign equations to a crossing}
Suppose $a\ne0$ and $M_{ij}\ne0$ for every pair of neighbors.
Then $\mu=\sigma=1$. We may normalize the bases so that for each
edge the columns $b_{ij},b'_{ij}$ of the proof have only their
first coordinate nonzero, with the same entry in both orientations.
Indeed the distinguished vectors on opposite edges have pairing
$M_{ij}\ne0$. Take the first basis vector on either side
proportional to the corresponding distinguished vector, with
complements in the annihilators. For a loop use an orthogonal
change of basis. At $1$ the bases are already normalized.

For the rest of this subsection write $b_{ij}=b_{ji}$ for the scalar
first coordinate, so $b_{ij}^2=M_{ij}$ and
$b_{i1}=\sqrt{d_i}t_i$. We have
\begin{equation}\label{five:row}
 F_j(k,1)=G_j(k,1)=b_{jk}/\sqrt{d_j}
\end{equation}
on the first coordinates, with zero on the others. In these
coordinates the contractions defining $H^j,K^j$ reduce to
\[
 H^j_{ik}=b_{ij}b_{jk} F_j(i,k),\qquad
 K^j_{ik}=b_{ij}b_{jk} G_j(i,k).
\]
Restricting to neighbors of $j$, the Schur complement bound
in \eqref{five:rkeq} becomes
\begin{equation}\label{five:rank}
 \rk(H^j L_j^{-1} K^j-L_j)\le e(j),
 \qquad e(j)=\sum_{i:n_{ij}>0}(n_{ij}-1).
\end{equation}

\begin{proposition}\label{five:signcriterion}
Suppose $a\ne0$, the entries of $t$ are distinct, and
$M_{ij}\ne0$ for every pair of neighbors. Suppose that $H^j=K^j$ and
equality holds in \eqref{five:rank} for every $j$. If a sign vector
$\epsilon$ satisfies
\[
 R\epsilon=\epsilon,\qquad\sum_i d_i\epsilon_i=d,\qquad
 H^j\epsilon=\epsilon_jL_j\epsilon\quad\text{for all }j,
\]
then $c=\sum_i\epsilon_i e_i$ is an involutive Yang--Baxter
operator of trace $d$.
\end{proposition}
\begin{proof}
We have $c^2=\id$, $\tr(c)=d$ and $\rho(c)=c$. The last
identity and involutivity give the slide past a cup or cap by
bending. We prove the slide past the vertex,
\begin{equation}\label{five:slide}
 c_2(f\otimes\id_X) = c_1(\id_X\otimes f)c,
\end{equation}
where the subscripts indicate adjacent pairs of $X^3$.

Restrict the inputs to $U_j$ by precomposing with $e_j$.
Regard the two input legs as the last two legs of a five-point
tensor. The two possible vertex insertions, divided by
$\sqrt{d_j}$, are the distinguished basis vectors indexed by
$1$ in the outgoing and incoming bases at $j$, respectively.
This follows by rotating $(j,1)$ and $(1,j)$ to place their $j$
pair on the input legs. The change from incoming to outgoing
coordinates is $F_j$. In the outgoing basis $c_1$ is diagonal
with signs $\epsilon_i$, and in the incoming basis $c_2$ has
the same diagonal. Thus \eqref{five:slide} in the incoming basis is
\begin{equation}\label{five:vector}
 G_j b^\epsilon=\epsilon_j b^\epsilon,
 \qquad b^\epsilon_i=\epsilon_i b_{ij}.
\end{equation}
Here the two copies of the column are identified by the edge
coordinates. Extra coordinates are set to zero. More explicitly,
if $E_j$ is the diagonal sign matrix including multiplicities
and $\xi$ is the coordinate vector at $1$, the equation is
$E_j G_j\xi=\epsilon_j G_j E_j F_j\xi$. Using \eqref{five:row}
gives \eqref{five:vector}.

On the retained coordinates this is the sign equation for
$K^j$, after division by the respective nonzero $b_{ij}$.
Let $C_j$ be the common retained block of $F_j,G_j$ and
$P',Q'$ the retained rows of their extra columns. Then
$I-C_j^2=P'(Q')\tp$. Multiplication on both sides by the
invertible diagonal matrix with entries $b_{ij}$ gives
$L_j-H^jL_j^{-1}K^j$. Thus $P'$ has full column rank by
equality in \eqref{five:rank}. The retained sign column is an
eigenvector of $C_j$ of eigenvalue $\epsilon_j$, so $(Q')\tp$
kills it. This supplies the omitted coordinates of
\eqref{five:vector} and proves \eqref{five:slide}.

Pivotal transpose and the inverse crossing now give the slide
relations for both orientations of the vertex. They persist
under tensor product, composition and linear combination of
the morphisms being crossed. In particular they hold for
$\rho(e_1)$, since $e_1=ff^\vee$ and rotation uses cups and
caps. Since the entries of $t$ are distinct, interpolation
expresses $c$ as a polynomial in $\rho(e_1)$. The slide past
$c$ itself is precisely the Yang--Baxter equation.
\end{proof}

\subsection{An involution class and the four-point calculation}
We first apply the criterion to $G=\Fi$, where a class of
involutions supplies extra information about $R$. For an
involution $s$ in a finite group write $Y_s=X_s$ for the
canonical summand of $I(\one)$ in \eqref{pre:ost}. We use
$\chi_V$ here for the character of an object $V$ in $\C$.
\begin{proposition}\label{five:support}
For the column $r_i=\chi_{U_i}(s)/d_i$, one has
\[
 (Rr)_i=0\qquad\text{if } [U_i:F Y_s]=0.
\]
\end{proposition}
\begin{proof}
Put $O=FY_s$, choose a splitting $\one\xrightarrow{a}O
\xrightarrow{b}\one$ and write $\beta_V:OV\to VO$ for the
half-braiding. Define a natural endomorphism
\[
 K_V=(\id_V\otimes b)\beta_V(a\otimes\id_V).
\]
For simple $V$ this acts by $\chi_V(s)/\dim V$.
Indeed $\tr(K_V)$ is additive in $V$. For $V=FZ$ with $Z$
simple in $\calZ$, take the partial trace over $Z$ of the
monodromy of $Y_s,Z$. This is the scalar $|G|S_{Y_s,Z}/\dim Y_s=\chi_{FZ}(s)$ on
$Y_s$. On restricting by $a,b$, the crossing of $Z$ past $O$
disappears by naturality against the unit splitting. The scalar
therefore equals $\tr(K_{FZ})$. The classes $[FZ]$ span the
complexified ring, since $FI$ is multiplication by the sum of
the simple classes times their duals, a function with value
$|C_G(g)|>0$ at $g$. This proves the scalar assertion.

By the half-braiding equation $K_{X^2}$ is the composite
\[
 X^2\xrightarrow{\beta_X(a\otimes\id)\otimes\id}
 X O X\xrightarrow{\id\otimes((\id\otimes b)\beta_X)}X^2.
\]
After a quarter-turn it factors through $O$ or $O^*$, by
bending the two outside strands. Since the $U_i$ are self-dual
this proves the claim.
\end{proof}

We use the ordinary data in \cite{Atlas}. The accompanying file
\checkfile{verify_fi23.py} checks the numerical calculations using
eight rows of the ordinary table.

Take $X$ of degree $d=782$. In order, the summands of $X^2$
and their values at a transposition $s$ in the class $2A$ are
\[
\begin{array}{c|rrrrrr}
 i&0&1&2&3&4&5\\\hline
 d_i&1&782&25806&30888&274482&279565\\
 \chi_{U_i}(s)&1&78&-2354&3432&-78&5005
\end{array}
\]
We have $U_0=\one$, $U_1=X$. All are self-dual. The class has size
$31671$, and
\[
 FY_s=\one+X+U_3.
\]
The unit occurs once by adjunction. The only nontrivial degrees
at most $31670$ are $782$, $3588$, $5083$, $25806$ and $30888$.
The unique decomposition of $31670$ is $782+30888$.

Put $e=\ee_0$.
By Proposition~\ref{five:support}, $v=Rr$ is supported on $0,1,3$.
Its zeroth entry is $\chi_X(s)^2/d$. The equations
$y\tp Dv=d$ and $v\tp Dv=r\tp Dr$ give
\begin{equation}\label{five:values}
 v_1\in\{352/391,-1054240/1238297\}.
\end{equation}

The three vanishing coefficients from \eqref{baby:six} we
shall use are
\begin{equation}\label{five:zero}
 B_{123}=B_{222}=B_{233}=0.
\end{equation}

\begin{lemma}\label{five:four}
The data above determine $R$ uniquely. One has
\begin{equation}\label{five:alpha}
 t=R_{\bullet 1}=(1,39/440,-5/44,49/440,-1/88,1/110)\tp,
 \qquad R\epsilon=\epsilon
\end{equation}
where $\epsilon=(1,1,-1,1,1,-1)\tp$.
\end{lemma}
\begin{proof}
For each choice in \eqref{five:values} let
\[
 A=(e,y,r,v),\qquad
 L=(A\tp D A)^{-1}A\tp D,\qquad
 C=(y/d,d e,v,r)L.
\]
The displayed inverse exists in both cases. The orthogonal
complement of the columns of $A$ has dimension two. The
possibilities are $R^\pm=C\pm(I-AL)$ and
$R^+-2zz\tp D/(z\tp D z)$ for a nonisotropic line in the
complement. Use $z=p+wq$ and $z=q$ with $p,q$ the kernel
basis of $A\tp D$ obtained by setting each free variable in
turn to one and the other to zero, in column order. The three
numerators in \eqref{five:zero} for $p+wq$ have degree six with
constant gcd for both choices of $v_1$. Of the six constant
cases only $R^+$ for $v_1=352/391$ passes \eqref{five:zero}.
This formula for $R$ gives \eqref{five:alpha}.
\end{proof}

\subsection{The sign equations for the Fischer group}
The matrix of the multiplicities is
\begin{equation}\label{five:graph}
 (n_{ij})=\begin{pmatrix}
 0&1&0&0&0&0\\
 1&1&1&1&1&1\\
 0&1&1&0&1&1\\
 0&1&0&1&1&1\\
 0&1&1&1&2&1\\
 0&1&1&1&1&2
 \end{pmatrix}.
\end{equation}
Substitution of $R$ from Lemma~\ref{five:four} gives
$M_{ij}\ne0$ precisely on this support. Since $a\ne0$,
Lemma~\ref{five:pent} has $\sigma=1$. Its linear equations become
\begin{equation}\label{five:lin}
 H^j_{ik}=\sum_r R_{ri}K^k_{rj},\quad
 H^j_{1k}=K^j_{1k}=t_j M_{jk},\quad
 H^1_{ik}=K^1_{ik}=d_i t_i t_k R_{ik}.
\end{equation}
The right-hand side in \eqref{five:rank} is one at $j=4,5$
and zero otherwise.
\begin{lemma}\label{five:answer}
The equations force $H^j=K^j$ and
\begin{equation}\label{five:sign}
 H^j\epsilon=\epsilon_j\diag(\epsilon)M_{\bullet j}
 \qquad (0\le j\le5).
\end{equation}
\end{lemma}
\begin{proof}
After substitution of the known entries, \eqref{five:lin} has rank $62$
in $64$ variables, and implies $H^j=K^j$. The free parameters
can be taken to be $u=H^4_{55}$, $v=H^5_{55}$.
The $(j,j)$ entries of the matrix in \eqref{five:rank} for $j=2,3$,
after removal of constant factors, give
\begin{align*}
 (2112u+1760v-28591875)&(103488u+86240v+259614225)=0,\\
 (880u+1056v+6999291)&(2591600u+3109920v-65473426629)=0.
\end{align*}
These give four pairs. The rank at $j=4$ is two for three
of them and one for
\[
 u=686205/11,\qquad v=-1875627/32.
\]
For this pair the ranks at $j=0,\ldots,5$ are $0,0,0,0,1,1$.
Substitution gives \eqref{five:sign}. The supplement includes
the full row reduction over $\QQ$.
\end{proof}

Thus equality holds in \eqref{five:rank} at every $j$.
The entries of $t$ in \eqref{five:alpha} are distinct and
$\sum_i d_i\epsilon_i=d$. Proposition~\ref{five:signcriterion}
and Corollary~\ref{cross:recognition} prove the assertion
for $\Fi$.

% 82co
\section{The first Conway group}\label{sec:co}
Here the sparsity of $M$ allows us to impose a further condition
on the rotation before solving the five-point system. The point
is to extract this condition without assuming in advance that
an edge has nonzero length.

\subsection{The rotation and its moments}
By \cite{Atlas}, the simple $X$ of dimension $d=299$
has $X^2=\bigoplus_{i=0}^5 U_i$ with pairwise distinct self-dual
summands. The dimensions $d_i$ and the multiplicities
$n_{ij}=[\one:U_i U_j X]$ are
\[
 \begin{gathered}
 (d_i)=(1,299,276,17250,27300,44275),\\
 n=\begin{pmatrix}
 0&1&0&0&0&0\\
 1&1&1&1&1&1\\
 0&1&1&0&0&1\\
 0&1&0&1&0&1\\
 0&1&0&0&1&1\\
 0&1&1&1&1&2
 \end{pmatrix}.
 \end{gathered}
\]
Here $U_0=\one$ and $U_1=X$. The triples of positive indices
with zero unit multiplicity include
\begin{equation}\label{co:absent}
 123,\quad124,\quad134,\quad223,\quad225,\quad234.
\end{equation}
The accompanying program \checkfile{verify_co1.py} checks these
inputs from the ordinary character rows and implements the
arithmetic in the proof.
By \eqref{baby:six} the six coefficients $B_{ijk}$ indexed
by \eqref{co:absent} vanish. To avoid ambiguity with scalar
variables write $\alpha=R\ee_1$ for the column denoted $t$
in Section~\ref{sec:five}. Put
\[
 A=D^{-1}M=R\diag(\alpha)R,\qquad a=\alpha_1,\qquad z=\alpha_5.
\]
By \eqref{five:mom},
\begin{equation}\label{co:rows}
 Ay=y,\quad A\ee_0=\ee_1/d,\quad A\ee_1=\alpha^2,\quad
 A\alpha=a\alpha.
\end{equation}
Each row indexed by $i\in S=\{2,3,4\}$ is supported on $1,i,5$.
\begin{lemma}\label{co:avoid}
None of $\alpha_1,\ldots,\alpha_5$ is $0$ or $1$.
\end{lemma}
\begin{proof}
In the notation of \eqref{five:mom}, let
$u=R\alpha^3=A\alpha^2$. We claim that
\[
 \begin{split}
 u_0&=a^2,\qquad u_1=m_4/d,\qquad \sum_i d_i u_i=d,\\
 u_i&=(z-a)t^3+a(1+a-z)t^2+z(a-1)t
 \qquad(i\in S,\ t=\alpha_i).
 \end{split}
\]
For $u_1$ use $R_{1j}=d_j\alpha_j/d$. For $i\in S$ we have
$A_{i1}=t^2$, and on the other two positions of this row the
identity $\alpha_j^2=(t+z)\alpha_j-tz$ holds. Using \eqref{co:rows}
gives the claim, including the case $t=z$. The weighted sum
fixes $u_5$. Orthogonality and \eqref{five:basic} now give
\[
 (\alpha^2)\tp D u=m_5,\qquad u\tp D u=m_6.
\]

These identities reduce the proof to a polynomial calculation.
Eliminate $z$ by $m_1=0$ and use variables
$a,\alpha_2,\alpha_3,\alpha_4$. Use the four equations
\begin{equation}\label{co:mom}
 m_2-d=m_3-da^2=(\alpha^2)\tp D u-m_5=u\tp D u-m_6=0.
\end{equation}
Their degrees are $2,3,6,8$, respectively. Over
$\FF_{1000003}$ the ideal of their highest homogeneous parts has
dimension zero. The affine quotient for \eqref{co:mom} has vector
space dimension $288$, which becomes zero upon adjoining
$\alpha_i-b$ for any $i=1,\ldots,5$ and $b=0,1$. These tests
use \texttt{dim(std(I))} for the first ideal and
\texttt{vdim(std(I))} for the other ideals in degree reverse
lexicographic order.

All denominators are units at the prime. The homogeneous test
rules out a point at infinity, so the homogenized equations with
any of the extra linear equations have no projective point over
the algebraic closure of this finite field. A complex solution
would give one over a number field. Taking integral homogeneous
coordinates at a place above the prime with one coordinate a
unit and reducing gives a contradiction.
\end{proof}

\subsection{An additional equation from the pentagon}
By Lemma~\ref{co:avoid}, $a\ne0$. The five-point equations
\eqref{five:lin} and \eqref{five:HK} therefore apply with
$t=\alpha$, regardless of the vanishing of individual $M_{ij}$.
\begin{proposition}\label{co:extra}
For distinct $i,j\in S$ we have
\begin{equation}\label{co:extraeq}
 (1-\alpha_i-\alpha_j) R_{ij}/d_j+\alpha_i\alpha_j/d=0.
\end{equation}
\end{proposition}
\begin{proof}
Say $i\in S$ is regular if $\alpha_i\ne z$ and $M_{ii}\ne0$.
At such $i$, the restriction of $H^i$ to $1,i,5$ is determined
by its values on the restrictions of $\ee_1,y,\alpha$, which
are a basis. Explicitly
\[
 H^i=L_i-\frac{w_i w_i\tp}{d_i(1-\alpha_i)},\qquad
 w_i=M_{\bullet i}-d_i\alpha_i\ee_1.
\]
This follows by applying the displayed matrix to the three
columns and using \eqref{co:rows}, \eqref{five:lin} and \eqref{five:HK}.
For $j\ne i$ in $S$, the $i$ entry of $H^i R\ee_j$ is zero
by the last identity of \eqref{five:HK} and the support of
$H^j$. Since $(MR)_{ij}=d_i R_{ij}\alpha_j$ and
$R_{1j}=d_j\alpha_j/d$, this gives \eqref{co:extraeq} after
cancelling $M_{ii}$.

We verify that at most one index in $S$ is not regular.
For any such index, with $t=\alpha_i$, the row identities
\eqref{co:rows} give
\[
 (1-t)\big((1+t)z-a t\big)=0.
\]
Indeed either $A_{ii}=0$ or the two values $t,z$ coincide.
By Lemma~\ref{co:avoid} the second factor vanishes. This
determines $t$ uniquely since $z\ne0$. Two such indices with
$t\ne z$ would give identical rows of $A$ supported on $1,5$,
contradicting invertibility by Lemma~\ref{co:avoid}.

If two such indices have $t=z$, then $z=a-1$.
Suppose first that the third index $k$ has $\alpha_k\ne z$.
The span of $\ee_0,y,\ee_1,\alpha$ is $R$-stable and contains
$\ee_k$. Its orthogonal complement for $D$ is supported on
the two indices and $5$, so $\diag(\alpha)$ acts there by $z$.
Hence $A$ also acts there by $z$. In particular the vector
$\ee_i/d_i-\ee_5/d_5$ for either of the two indices is taken
to $z$ times itself. In row $k$, since $A_{ki}=0$, this gives
$A_{k5}=0$. Equations \eqref{co:rows} then imply
$\alpha_k(1-\alpha_k)(1+\alpha_k-a)=0$, a contradiction.

It remains to exclude all four entries $2,3,4,5$ equal to
$z=a-1$. In this case
\[
 A=zI+(1-z)R\ee_0\ee_0\tp R+(a-z)R\ee_1\ee_1\tp R.
\]
For $i\ne j$ in $S$ the $(i,j)$ entry divided by $d_j$ is
$(1-z)/d^2+(a-z)z^2/d$. Since $m_1=0$ gives $z=-1/(d-1)$,
this is nonzero. Thus at least one index in each pair is
regular. Symmetry with weights $D$ gives the result.
\end{proof}

\subsection{Determination of the rotation and crossing}
\begin{lemma}\label{co:compute}
The rotation is uniquely determined. It satisfies
\[
 \alpha=(1,81/154,1/2,1/14,-1/22,-1/154)\tp,\qquad
 R\epsilon=\epsilon,\quad \epsilon=(1,1,-1,1,1,-1)\tp.
\]
\end{lemma}
\begin{proof}
Take $P$ as in \eqref{baby:projection} and write $r=\rk P$.
The cases $r=0,4$ fail $B_{123}=0$ by direct substitution.
Let $L=(R-R^-)D^{-1}/2$, of rank $4-r$.

Use ten variables for $P_{ij}$ with $1\le i\le j\le4$ in
lexicographic index order. Determine the fifth row and column by
$PDy=0$, including the diagonal entry last. For $1\le r\le3$ we form
the ideal generated by the following polynomials.
\begin{enumerate}
\item $\tr(PD)-r$ and $(PDP-P)_{ij}$ for the ten index pairs,
\item $(R\alpha^2-\alpha^2)_i$ for $1\le i\le4$ and the six
$B_{ijk}$ in \eqref{co:absent},
\item for $W=P,L$ of prescribed rank $s\le2$, all minors of order
$s+1$ in the submatrix on indices $1,\ldots,4$,
\item when $r=2$, the three equations \eqref{co:extraeq}.
For the last item the program uses the equivalent polynomials
\[
 \frac1{4d(d-1)^2}
  +\left(P_{1i}+P_{1j}+\frac{d+1}{2d(d-1)}\right)P_{ij}
  -P_{1i}P_{1j}.
\]
\end{enumerate}
With $R=R^+-2PD$, compute a standard basis over $\mathbb Q$
in degree reverse lexicographic order. The quotient dimensions
are $1,0,0$ for $r=1,2,3$. For the first, the normal forms of
the variables, in order, are
\[
 \begin{gathered}
 \frac{2700}{3430427},\quad-\frac{75}{89102},\quad
 -\frac{3}{23989},\quad\frac{3}{42614},\quad
 \frac{1925}{2138448},\\
 \frac{11}{82248},\quad-\frac7{92976},\quad\frac{143}{7196700},
 \quad-\frac1{89400},\quad\frac{161}{25568400}.
 \end{gathered}
\]
Substitution gives the assertions.
\end{proof}

For this rotation $M_{ij}$ is nonzero precisely on the edges
with $n_{ij}>0$. In \eqref{five:lin} impose the support zeros
and known entries, keeping the upper triangular entries of
each matrix as variables. Row reduction gives rank $38$ in
$38$ variables. The solution satisfies
\[
 H^j=K^j,\qquad H^j\epsilon=\epsilon_j L_j\epsilon.
\]
For $j=5$, on the nonzero neighbors, the matrix
$H^j L_j^{-1}K^j-L_j$ has rank one. These are the final
rational matrix checks in \checkfile{verify_co1.py}.

This gives equality in \eqref{five:rank} at $j=5$. At all
other indices $e(j)=0$, so equality is automatic.
The entries of $\alpha$ are distinct and
$\sum_i d_i\epsilon_i=d$. Proposition~\ref{five:signcriterion}
and Corollary~\ref{cross:recognition} prove the assertion
for $\Co$.

% 83monster
\section{The Monster}\label{sec:monster}
For the Monster there is a single missing pair of positive
indices. The four-point equations alone leave families of
rotations. We organize them by the rank of the negative
projection and use the five-point equations before imposing
any nonvanishing condition on the trivalent vertex.

\subsection{Character data and the projection equations}
Our inputs from \cite{Atlas} concern $X$ of dimension $d=196883$.
We have $X^2=\bigoplus_{i=0}^5 U_i$ with distinct
self-dual summands, $U_0=\one$, $U_1=X$. In this order the dimensions
$N_i$ and the numbers $n_{ij}=[\one:U_i U_j X]$ are
\begin{equation}\label{monster:data}
\begin{gathered}
 N=(1,196883,21296876,842609326,18538750076,19360062527),\\
 n=\begin{pmatrix}
 0&1&0&0&0&0\\
 1&1&1&1&1&1\\
 0&1&1&1&0&1\\
 0&1&1&1&1&1\\
 0&1&0&1&1&1\\
 0&1&1&1&1&2
 \end{pmatrix}.
\end{gathered}
\end{equation}
Thus $2,4$ is the only missing unordered pair among positive
indices.

The two programs \checkfile{verify_monster_one.py} and
\checkfile{verify_monster_two.py} implement the arithmetic in the proof.
Both use Python, SymPy and python-flint. The second also
uses \textsc{Singular}. The first checks \eqref{monster:data} by ordinary
character products. The second computes standard bases with
degree reverse lexicographic order except for local calculations.
An affine length is the vector space dimension of the coordinate
algebra, including multiplicities. In both programs
\[
 p=1000003.
\]
All uses of reduction concern polynomial systems, so we need no
assumption on good reduction of a fusion category. If the systems
over $\CC$ have a solution they have one over a number field.
This also applies with finitely many nonvanishing conditions.
Choose a place above $p$ and use its valuation ring.

We use the notation of Section~\ref{sec:five}, with $N_i$ for
$d_i$ and $q=t^2$. The relations \eqref{five:basic} and
\eqref{five:mom} include
\begin{equation}\label{monster:basic}
 Rq=q,\qquad M_{24}=0,\qquad
 m_1=0,\quad m_2=d,\quad m_3=da^2.
\end{equation}
In \eqref{baby:projection} set $r=\rk P$. We have $0\le r\le4$.
The endpoints fail $M_{24}=0$ by substitution.
For reference we specify the \emph{projection equations} for
a given rank. Use ten variables $P_{ij}$ with
$1\le i\le j\le4$ in lexicographic index order. Determine the
last row and column by $PDy=0$, computing $P_{55}$ last.
Impose
\begin{itemize}
\item $\tr(PD)=r$ and $PDP=P$ on those ten entries,
\item $(Rq-q)_i=0$ for $1\le i\le4$ and $M_{24}=0$,
\item for each of $P$ and $(R-R^-)D^{-1}/2$ of prescribed
rank $s\le2$ (respectively $r,4-r$), the minors of order $s+1$
on indices $1,\ldots,4$.
\end{itemize}
Over $\QQ$ a standard basis computation for $r=3$ gives the
unit ideal.
We treat $r=1,2$ separately.

\subsection{Consequences of five-point transport}
We retain the phase $\sigma$ in Lemma~\ref{five:pent}.
In particular $B=D\diag(t)R\diag(t)$ and
$L_j=\diag(M_{\bullet j})$.
It is useful to define a symmetric trilinear form by
\[
 T_{ijk}=\sum_s R_{sj}H^s_{ik}
   =\sum_{l,s}R_{li}R_{sj}K^k_{ls}.
\]
The first formula gives symmetry in $i,k$, the second in $i,j$.
With $T'$ defined by exchanging $H,K$, we have
$T'=T\circ R^{\otimes3}$. We write $T(v)$ for contraction on
one leg. Then $T(R\ee_j)=H^j$ and
\begin{equation}\label{monster:contract}
 T(\ee_0)=\sigma Y/d,\quad T(y)=dH^0,\quad
 T(\ee_1)=V,\quad T(t)=\sigma B,\qquad
 Y=dR\tp H^0 R,\quad V=R\tp B R.
\end{equation}
For $\sigma=1$, $T-T'$ vanishes on contraction with any of
$\ee_0,y,\ee_1,t$, and \eqref{five:HK} holds.
\subsubsection{Two small-rank tests}
Suppose $\sigma=1$ and $H^j=K^j=H$. Then
\begin{equation}\label{monster:sumrank}
 \rk(H-L_j)+\rk(H+L_j)\le n_j.
\end{equation}
Put $m=M_{\bullet j}$, $w=m-N_j t_j\ee_1$ and define
\[
 W=(m+N_j t_j\ee_1,L_jt),\qquad
 G=\begin{pmatrix}
 2N_j(1+t_j)&2N_j t_j a\\
 2N_j t_j a&t\tp L_jt
 \end{pmatrix}.
\]
Use the two expressions
\begin{equation}\label{monster:baselines}
 H^j_+=L_j-\frac{ww\tp}{N_j(1-t_j)},\qquad
 H^j_-=-L_j+2W G^{-1}W\tp.
\end{equation}
If $\rk(H-L_j)\le1$ then $H=H^j_+$. If
$\rk(H+L_j)\le2$ then $H=H^j_-$. Increasing either bound
by one gives the vanishing of all two-rowed minors of the
corresponding difference. These statements hold after clearing
the respective denominators, including at denominator zeros.
Indeed border each entry by $y$ in the first case and by $y,t$
in the second, on both sides. Equations \eqref{five:mom},
\eqref{five:HK} give the stated numerators by expansion of the
bordered determinants. For two-rowed minors apply the
determinant identity for a common border, so the cleared minor
is a multiple of the determinant with both new rows and columns.

\subsection{The rank-one projection}
\begin{proposition}\label{monster:rone}
If $r=1$, then
\[
 t=(13858,2697,845,155,-7,-1)\tp/13858
\]
and $R$ is uniquely determined.
\end{proposition}
\begin{proof}
We give the elimination in detail. The first program implements it.
Let $x=P\ee_1$, $v=x_1$, and put
\[
 C=\frac{d+1}{4d(d-1)},\qquad J=\frac{1}{4d(d-1)^2}.
\]
If $x=0$, all $t_i$ for $i\ge2$ equal $z=-1/(d-1)$
and $a=1+z$. Conjugating the diagonal matrix of $t$ by
$R$ gives $M_{24}/(N_2N_4)=(1-z)/d^2+z^2/d\ne0$.
Thus $x\ne0$, so $v\ne0$ and $P=xx\tp/v$ by rank one.
Eliminate $x_5$ by $\sum N_i x_i=0$. The remaining equations
are
\begin{equation}\label{monster:curve}
 \sum N_i x_i^2=v,\qquad \sum N_i x_i^3=v(v-C),\qquad
 Jv+x_2x_4(x_2+x_4-v+2C)=0.
\end{equation}
The first is idempotence. The second is $x\tp Dq=0$ from
\eqref{monster:basic}, with $t_i=\delta_{i1}-1/(d-1)-2d x_i$ for
$i>0$. In the third, expand $M_{24}=0$ and use the first two.

\smallskip\noindent
\textit{The finite algebra.}
Write $\mathscr A$ for the algebra over $\ZZ_{(p)}[v]$ defined
by \eqref{monster:curve} in $x_2,x_3,x_4$. It is free of rank $18$.
Indeed the highest forms in these three variables have
degrees $2,3,3$ and coefficients independent of $v$.
In degrees $0$ to $6$ the numbers of standard monomials are
$1,3,5,5,3,1,0$. For this test one takes all monomial multiples
of the forms in each degree and completes independent rows
by coordinate rows, with determinant a unit at $p$. The last
zero proves the forms are a regular sequence over $\QQ$.
Thus the same monomials give a basis for the inhomogeneous
quotient. Reduction gives spanning, and independence over $\QQ(v)$
follows by homogenizing, since the forms have no projective
common zero. Equivalently the affine length over $\QQ(v)$ is
$2\cdot3\cdot3$. Denote by $\mathscr N$ the determinant of
multiplication in this basis. Evaluation at a solution, on the
column of basis values, is a right eigenvector when multiplication
matrices are written by rows.

\smallskip\noindent
\textit{Eliminating the mark.}
For $i,j,k>1$, put $Z(j;i,k)=T((R-I)\ee_j,\ee_i,\ee_k)$.
Equations \eqref{monster:contract} and the rank-one formula give
\begin{equation}\label{monster:Z}
 Z(j;i,k)=\frac{N_j(1-x_j/v)}{d-1}\frac{\sigma Y_{ik}}d+
             \frac{N_jx_j}{dv}(\sigma B_{ik}-V_{ik}).
\end{equation}
Since $2,4$ is absent, $Z(2;4,2)-Z(4;2,2)=0$ by symmetry.
Write $v^3$ times this difference as $\sigma v h-g$.
Here $vB,v^2 V,vM$ have entries in $\mathscr A$, by reduction
using \eqref{monster:curve}. The program checks $vh=g$ in $\mathscr A$.
The only case in question has $a=0$, so
$v=(1-1/(d-1))/(2d)$. At this value the norm of $h$ is nonzero
modulo $p$. Thus $h$ cannot vanish there, giving $\sigma=1$.

Now $\im(R-I)$ lies in the span of $\ee_0,y,\ee_1,t$,
so $T-T'$ is fixed under simultaneous application of $R$ on
all legs. It also changes sign. Hence $H^j=K^j$ for every $j$.

\smallskip\noindent
\textit{Sign alternatives.}
Use the principal submatrix on $I=\{2,4\}$. For $j=2,4$
equation \eqref{monster:sumrank} gives the cleared equality
$H^j=H^j_{s_j}$ for one of the signs in \eqref{monster:baselines}.
For $j=3,5$ let $l=8-j$. On $I$ we have
\begin{equation}\label{monster:replace}
 (t_j-t_l)H^j = V-t_lY-(a-t_l)B
             -\sum_{i=2,4}(t_i-t_l)H^i,
\end{equation}
by \eqref{monster:contract}. Indeed $\sum H^i=Y$ and
$\sum t_i H^i=V$, while $H^0$ vanishes on $I$ and $H^1=B$.
The last sum in \eqref{monster:replace} is diagonal on $I$.
Compare this with the two baselines for $H^j$. To make
the computation unambiguous, put
\[
 k_{j,+}=vN_j(1-t_j),\quad k_{j,-}=v^2\det G,\qquad
 F_{j,s}=v k_{j,s} H^j_s,
\]
with the matrix $G$ of the corresponding index.
For each sign $s$, write $U=V-t_lY-(a-t_l)B$ and form
\begin{align*}
 A_i&=v^2 U_{ii} k_{i,s_i} k_{j,s}
 -v\big((t_i-t_l)(F_{i,s_i})_{ii} k_{j,s}
     +(t_j-t_l)(F_{j,s})_{ii} k_{i,s_i}\big),\quad i\in I,\\
 O&=v^2 U_{24}k_{j,s}-v(t_j-t_l)(F_{j,s})_{24},\\
 D_{j,s}&=A_2 A_4-O^2 k_{2,s_2}k_{4,s_4}.
\end{align*}
Use $A_i,O$ with $j,s$ understood. These are elements of
$\mathscr A$. Up to the indicated factors $A_i,O$ are entries
of $(t_j-t_l)(H^j-H^j_s)$ and $D_{j,s}$ is its determinant.
The identities follow by multiplication from \eqref{monster:replace}
and the cleared equalities for $2,4$, so no nonzero denominator
is required.

Since $n_3=5$ and $n_5=6$, \eqref{monster:sumrank} and the bordered
minors require
\begin{enumerate}
\item at $3$, either $D_{3,+}=D_{3,-}=0$ or, for one sign,
$D_{3,s}=A_2=A_4=O=0$,
\item at $5$, $D_{5,s_5}=0$ for one sign $s_5$.
\end{enumerate}
For instance if neither low-rank equality is forced at $3$,
the two ranks must be $2,3$ in that order.

\smallskip\noindent
\textit{Norm calculations.}
The pairs (order at $0$, degree) of $\mathscr N(D_{3,+})$ are
\[
\begin{array}{c|rrrr}
 (s_2,s_4)&(+,+)&(+,-)&(-,+)&(-,-)\\ \hline
 & (126,282)&(138,366)&(138,366)&(156,444).
\end{array}
\]
For $\mathscr N(O)$ with $j=3,s=-$ the pair is $(58,204)$.
Both endpoint coefficients in each case are units at $p$.
These calculations are over $\QQ$. For the low coefficient,
apply constant row operations of determinant one and divide rows
by powers of $v$ until the constant coefficient matrix is
invertible. For the high coefficient reverse the matrix entries,
replacing $f_{ij}(v)$ by $v^{b+b_i-b_j}f_{ij}(1/v)$ with
$b_i$ the basis degrees and $b$ the maximum degree of a term
of the element including its basis monomial.
The determinant acquires the factor $v^{18b}$. The indicated
norms cover every alternative, so $v$ is a unit and the other
coordinates are integral by finiteness of $\mathscr A$.

Put $r_0(v)$ equal to the monic reduction of $\mathscr N(t_3-t_5)$
with powers of $v$ removed. It is squarefree with factor degrees
$1,13$. For each of the $24$ choices above take the monic gcd of
the reduced norms of all required zero elements and remove powers
of $v$. It is $r_0^3$ in the two-determinant case and $r_0$
in either single-sign case, with one extra factor $v-v_*$ only
for the two-determinant case with $(s_2,s_4,s_5)=(-,+,-)$.
Here the tuple
\begin{equation}\label{monster:standard}
 (x_2,x_3,x_4,v)_*=
 \left(-\frac{6003}{38762718806},-\frac{1311}{46133094917},
       \frac{3}{2362387118},\frac{6699348}{3275449739107}\right)
\end{equation}
solves \eqref{monster:curve} and has $D_{3,+}=0$ for those signs.
Its $v$ is a simple root of the reduced norm of $D_{3,+}$,
prime to $r_0$. Hence a solution reducing to that $v$ has
$v=v_*$ by uniqueness of a simple lift. The multiplication matrix
at $v_*$ has rank $17$, so the normalized evaluation column is
unique. This gives \eqref{monster:standard} exactly.

\smallskip\noindent
\textit{The two exceptional residue fields.}
Reduce at either factor of $r_0$, with $v$ its residue class.
For every alternative the common kernel of the required
multiplication matrices is contained in the kernel for
$(t_3-t_5)^2$. Thus the evaluation column belongs to the
kernel for $t_3-t_5$. This kernel has dimension one, giving
the residue coordinates upon normalizing the constant monomial
to one. All denominators in \eqref{monster:baselines} for $j=2,3,4,5$
are now units.

We give the last compatibility check, allowing poles of the
remaining unknowns. For $j=3,5$, $k=2,3$, symmetry gives
\[
 H^j_{2k}=H^2_{jk}+Z(j;2,k)-Z(2;j,k).
\]
Hence these entries are integral. Also
$H^3_{33}+H^5_{33}=(Y-B-H^2-H^4)_{33}=b$ is integral.
For each $j=3,5$ at least one sign $s$ has the determinant of
$H^j-H^j_s$ on $2,3$ equal to zero. Put
\[
 p_j=(H^j-H^j_s)_{22},\qquad
 q_j=p_j(H^j_s)_{33}+\big((H^j-H^j_s)_{23}\big)^2.
\]
Then $p_j H^j_{33}=q_j$. For all $16$ sign choices in each
residue field $p_3 q_5+p_5 q_3-p_3 p_5 b\ne0$, which is
impossible. Only \eqref{monster:standard} remains. Substitution gives
the asserted $t$.
\end{proof}

\subsection{The rank-two projection}
Put $x=t_2$, $z=t_4$ in this subsection, independently of the
notation of the preceding proof. Write
\[
 \beta=R_{24}/N_4,\qquad b=R t^3,\qquad
 h=(R\diag(t)R\diag(t)R)_{24}/N_4.
\]
For $(i,j)=(2,4),(4,2)$ set
\begin{align}
 E&=(1-x-z)\beta+xz/d,\nonumber\\
 Z_i&=-\beta((1+t_i)b_i-2t_i^2a^2)
 +(b_i-2t_i^2a)t_j(\beta+t_i/d)+2t_i(1+t_i-a)h .\label{monster:minus}
\end{align}
\begin{lemma}\label{monster:factor}
For $\sigma=1$ we have $M_{ii}^2 E Z_i=0$ for $i=2,4$.
\end{lemma}
\begin{proof}
Use the block matrix of \eqref{five:rkeq} at $i$, of rank at most
four. Denote the pair $(u,\pm u)$ by $u^\pm$.
Use rows and columns $y^+,t^+,y^-$, supplementing the rows
by $\ee_i^\pm$ and the columns by $(R\ee_j)^\pm$.
All mixed-sign entries vanish. This follows from \eqref{five:HK}
and
\[
 \ee_i\tp H^i R\ee_j=\ee_i\tp H^j R\ee_i=0
\]
by the support condition, and similarly for $K$.
After dividing each row by two the minus block has determinant
$N_i N_j M_{ii} E$. The plus block is
\[
 \begin{pmatrix}
 N_i(1+t_i)&2N_i t_i a&N_iN_jt_j(\beta+t_i/d)\\
 2N_i t_i a&2N_i b_i&2N_iN_jh\\
 M_{ii}&2t_i M_{ii}&N_j\beta M_{ii}
 \end{pmatrix}.
\]
Here we used \eqref{five:mom} and $MR=DR\diag(t)$.
Its determinant is $-2N_i^2N_j M_{ii}Z_i$.
Their product is zero.
\end{proof}

Now $r=2$, so the plus eigenspace of $R$ has dimension three.
Put
\[
 U=(y+d\ee_0,\ t+\ee_1,\ q),\qquad
 C=\frac{U\tp DU}{2d}=
 \begin{pmatrix}d+1&1&1\\1&1+a&a^2\\1&a^2&m_4/(2d)\end{pmatrix},
 \qquad g=d\det C.
\]
The columns of $U$ lie in the plus eigenspace. If $g=0$ they
are dependent because the whole eigenspace is nondegenerate.
Thus $t_2,t_3,t_4,t_5$ take at most two values. Indeed either the
first two columns are dependent or the four entries satisfy
a common monic quadratic.
For each of the seven partitions of four positions into two
nonempty parts, impose equalities within the parts in the
projection equations over $\QQ$. The four partitions with
a singleton give the unit ideal. Each of the three remaining
quotients has length $16$, which becomes zero on adding any
one of $a,E,M_{22},Z_2$. This contradicts Lemmas~\ref{five:pent}
and \ref{monster:factor}. These are the last rational projection tests.

For $g\ne0$ we have
\begin{equation}\label{monster:construct}
 R=-I+U\,\operatorname{adj}(C)U\tp D/g.
\end{equation}
Conversely, on the three moment equations in \eqref{monster:basic},
with $t_0=1$, formula \eqref{monster:construct} gives an involution
satisfying \eqref{five:orth}, $R\ee_1=t$, $Rq=q$. Indeed
$\ee_0-y/d,\ee_1-t$ are orthogonal to the columns of $U$.
This identifies the two descriptions also over local Artin
algebras in residue characteristic $p$ when $g$ is invertible.
To see this, the two idempotents of an involution split over
the local ring, with ranks read off after reduction. In the
projection equations $PDP=P$ follows on the last row and column
by the centering condition. The two missing entries of
$Rq-q$ vanish using $m_2=d$ from orthogonality and pairing
with $y$. The three columns thus form a basis of the plus
summand whenever their Gram determinant is a unit. In the
opposite direction the rank minors follow from the split
idempotents. This explains the use of lengths in either set
of coordinates below.

\subsubsection{Controlling reduction}
\begin{lemma}\label{monster:integral}
Suppose $g\ne0$ and the rank-two projection equations hold, with
at least one of $a,E,M_{22},Z_2$ zero. Then $t$ and $R$ have
integral entries at the chosen place and $g$ is a unit.
\end{lemma}

\begin{proof}
Use coordinates $a,x,t_3,z$ with $t_5$ eliminated by $m_1=0$.
On $m_2=d,\ m_3=da^2$ form the polynomials
\[
 B_0=\frac{g^2 M_{24}}{N_2N_4},\quad
 E_0=gE,\quad M_0=\frac{g^2 M_{22}}{N_2^2},\quad Z_0=g^3 Z_2
\]
by \eqref{monster:construct}. Their degrees are $12,7,12,21$.
Here and throughout, in a weighted sum arising from multiplying
out \eqref{monster:construct} replace $m_1,m_2,m_3$ by $0,d,da^2$
before homogenizing. More explicitly, use
$U\tp D\diag(t^k)U$ for the inner sums with $k=1,2$, and
$U\tp Dt^3$ for $b$. This convention is implemented by
\texttt{base} in the second program.

For $F=a,E_0,M_0,Z_0$ in turn homogenize
\begin{equation}\label{monster:surface}
 m_2-d,\quad m_3-da^2,\quad B_0,\quad F
\end{equation}
in $\proj^4$ with homogenizing coordinate $s$.
The table gives the total B\'ezout number, affine length over
$\FF_p$, length at infinity, length at finite base points with
$g=0$, and remaining length.
\[
\begin{array}{c|r|rrrr}
 F&\text{total}&\text{affine}&s=0&s=1,\ g=0&s=1,\ g\ne0\\ \hline
 a   &72&66&6&0&66\\
 E_0 &504&450&54&296&154\\
 M_0 &864&792&72&608&184\\
 Z_0 &1512&1356&156&940&416
\end{array}
\]
To compare the fibers, we calculate the affine lengths by
standard bases. The last
column is computed with the projection equations over $\FF_p$,
adding the respective equation $a,E,M_{22},Z_2$ and checking that
imposing $g=0$ as well gives zero length in each case.
The identification above therefore gives the lengths on $g\ne0$.
We verify finiteness at infinity over $\FF_p$ and the two
middle boundary columns as lower bounds over characteristic
zero, at points reducing to the indicated loci.

The projective intersection over the valuation ring is then
finite by properness and the fiber dimension theorem. To see flatness,
work locally above a closed point. The uniformizer and the four
equations are a system of parameters in a regular local ring,
hence a regular sequence in either order. Thus each closed-fiber
length, after passing to a complete unramified extension splitting
the closed points, equals the sum of the geometric generic
lengths above it. Indeed the finite free algebra splits by lifting
the idempotents of the special fiber. The total length is the
B\'ezout number. Consequently the stated lower bounds exhaust
both boundary loci and no affine solution with $g\ne0$ reduces
there. Formula \eqref{monster:construct} now gives the lemma.

\smallskip\noindent
\textit{Points at infinity.}
Let $u,v,w$ be the homogenized $m_4,m_5,m_6$ and let $L=a-x-z$.
Write $c=(d+1)/(2d)$. At $s=0$ the four forms
$B_0,E_0,M_0,Z_0$ are respectively
\[
 -dc^2axzu^2 L,\quad cxzu L,\quad
 -dc^2ax^2u^2(a-2x),\quad -dc^3ax^2zu^4 L.
\]
On the two moment equations at infinity the cuts by
$a,x,z,u,L$ give disjoint sets of $6,6,6,24,6$ simple points,
respectively, over $\overline{\FF}_p$. This is checked in the
chart $x=1$ for the first cut and $a=1$ for the others, testing
the Jacobian, the omitted hyperplane and pairwise intersections.
Thus they lift to distinct characteristic-zero points at infinity.
At the cut by $u$, the values $v,a-x,a-z$ are nonzero.

Here are lower bounds on local lengths for the four choices
of $F$, with zero meaning no bound is needed.
\[
\begin{array}{c|rrrrr}
 &a&x&z&u&L\\ \hline
 a&1&0&0&0&0\\
 E_0&0&2&2&1&1\\
 M_0&2&2&0&2&0\\
 Z_0&2&4&2&4&2
\end{array}
\]
Indeed the local parameters on the moment surface are $s$ and
the indicated cut. At $a,x,z$ respectively replace the variable
by a new variable plus $-ds/(d+1),s/(d+1),s/(d+1)$.
On $B_0=0$ the new variable has order at least two in $s$
since its coefficient is a unit and the linear term in $s$ is zero. Give the new variable weight two and $s$ weight
one. The weighted orders of $E_0,M_0,Z_0$ give the displayed
bounds. At $u=0$ the coefficient of $s$ in $B_0$ is
$(d+1)^2vxz(a-z)(a-x)a^2$. Thus $s$ has order at least two
in $u$, giving the fourth column by interchanging weights.
At $L=0$, the linear part of $Z_0$ equals $cxu^2$ times
that of $B_0$. All these expansions are checked in
\texttt{boundary} with the other letters treated as coefficients.
Multiplication by the respective point counts gives the required
lower bounds at infinity.

\smallskip\noindent
\textit{Finite base points.}
We exhibit enough points at $g=0$. Write the four entries
$t_2,\ldots,t_5$ using a word in $0,1$ starting with $0$.
The word $0000$ means all entries $-1/(d-1)$ with
$a=(d-2)/(d-1)$. For each other word let the two values be
$\lambda,\eta$ and let $A_0,A_1$ be the sums of the $N_i$ in
their respective parts. Solve
\[
 A_0\lambda+A_1\eta=-1-da,\qquad
 \lambda+\eta=\frac{(d+1)a^2-1}{d+(d+1)a}.
\]
Take the four roots of the quartic obtained by clearing
\[
 \lambda\eta=-\frac{1+a-a^2}{d+(d+1)a}.
\]
These conditions express dependence of the columns of $U$.
Direct substitution verifies the moments and $g=0$.
The program checks irreducibility over $\QQ$, squarefreeness
modulo $p$ and distinctness of the two values modulo $p$.
All coordinates reduce and $a$ is a unit.

The following are lower bounds on intersection lengths at each
point, for the last three choices of $F$.
\[
\begin{array}{c|r|rrr}
 \text{word}&\text{points per word}&E_0&M_0&Z_0\\ \hline
 0000&1&24&64&108\\
 0001,\ 0100&4&8&20&28\\
 0010&4&14&20&40\\
 0111&4&14&28&40\\
 0011,\ 0101,\ 0110&4&8&16&24
\end{array}
\]
We specify the calculation to allow verification without a
primary decomposition. Within each part write its entries as
the weighted mean plus deviations of weighted sum zero. Use
all deviations except the last in each part as variables.
Eliminate the last mean by $m_1=0$. For a word with two parts,
solve $m_2=d$, $m_3=da^2$ for $a$ and the first mean as
power series in the two variables, using the constant Jacobian
\[
 \begin{pmatrix}
 2d(a-\eta)&2A_0(\lambda-\eta)\\
 d(3a^2-3\eta^2-2a)&3A_0(\lambda^2-\eta^2)
 \end{pmatrix}
\]
at the specified point. Its determinant is invertible in the
quartic field. For $0000$ use $m_2=d$ to solve for $a$ in
three variables and retain $m_3-da^2$ among the equations.
Substitute into $B_0,F$ and compute the quotient dimension after
adding all monomials of degree $k+1$, using \texttt{ds} order
in \textsc{Singular}. Take $k=18$ for $0000$, $14$ for $0010,0111$
and $11$ otherwise. This finite truncation gives lower bounds
without needing a test for stabilization. Summing gives precisely
$296,608,940$, as required.
\end{proof}

\begin{proposition}\label{monster:rtwo}
The case $r=2$ is impossible.
\end{proposition}
\begin{proof}
Lemma~\ref{monster:factor} at $2$ and the marked alternative $a=0$
allow us to apply Lemma~\ref{monster:integral}. All projections and lengths
therefore reduce. Over $\FF_p$ the projection equations give
the unit ideal on adding either $M_{22},M_{44}$ or
$M_{22},Z_4$ or $M_{44},Z_2$, in pairs as indicated.
Adding $Z_2,Z_4$ gives a quotient of dimension $84$
in which $E$ reduces to zero. Hence Lemma~\ref{monster:factor} at both
indices shows that the residue has $a=0$ or $E=0$.

For each of those two finite quotients use the linear form
on the ten projection variables with coefficients
\[
 (1,7,2,-4,5,-8,15,-2,17,18).
\]
The powers from degree zero to one less than the dimension
give a basis by reduction modulo the standard basis.
Express the next power and the ten coordinates in this basis.
Factor the resulting monic univariate polynomial and work in
the residue field of each factor. Multiplicities count only
for lengths.

Solve the linear system \eqref{five:known}, \eqref{five:rkeq} in each
field, imposing the support zeros and symmetry. It has $64$
unknowns after the known entries are removed. For $a=0$ use
each of the three values $1,499501,500501$ of $\sigma$.
The system has full column rank and the block matrix at $2$
has rank five, exceeding four. Indeed full column rank forces
integrality of the solution by a unit minor. The two quotients
have disjoint support in these tests.

For $E=0$ take $\sigma=1$. The lengths grouped by the
number $k$ of remaining free variables are
\[
\begin{array}{c|rrr}
 k&0&1&2\\ \hline
 \text{length}&70&56&28.
\end{array}
\]
We explain why a calculation in the residue field suffices
even in the last two columns. For $j=2,3,4$ for which every
neighbor length $M_{ij}$ is a unit, restrict to the neighbors.
Equation \eqref{five:rkeq} gives
\begin{equation}\label{monster:rel}
 H^j L_j^{-1} K^j=L_j
\end{equation}
by the Schur complement. Take the degree-two parts of these
equations after substituting the linear solution over the
residue field. Together their coefficient rows have rank
$k(k+1)/2$ in the quadratic monomials, for every factor.
If an entry of $H,K$ had a pole, scaling the entire solution
to have minimum valuation zero and reducing would give a
nonzero homogeneous solution of the linear equations. It would
also satisfy all these homogeneous quadratics, which force
each free coordinate to have square zero. This contradiction
proves integrality.

For $k=0,1$ at least one block in \eqref{five:rkeq} is independent
of the free variables and has rank greater than $n_j$.
For $k=2$ the coefficient rows of \eqref{monster:rel}, now including
constant and linear terms, span the constant polynomial $1$.
These tests are performed by \texttt{rank\_obstructions} in
the second program. They rule out every residue.
\end{proof}

\subsection{The crossing}
Propositions~\ref{monster:rone} and \ref{monster:rtwo} leave the rotation
from \eqref{monster:standard}. In particular $a\ne0$ and the vertex
is cyclic. Each length $M_{ij}$ is nonzero on the support
of $n$. Write $\epsilon=(1,1,-1,1,1,-1)\tp$. Substitution gives
$R\epsilon=\epsilon$ and $\sum N_i\epsilon_i=d$.

For this rotation the linear system of Lemma~\ref{five:pent} has
rank $62$ in $64$ unknowns and gives $H^j=K^j$. We give the
final calculation over $\QQ$. Use free coordinates
$u=H^4_{55}$ and $v=H^5_{55}$. In \eqref{monster:rel} at $j=2,4$
use the diagonal entry of the second neighbor in increasing
order. The two equations reduce to
\[
\begin{split}
 &(40318668u+38825384v+505409369328133)\\
 &\qquad\cdot(3104537436u+2989554568v-54006112331569759)=0,\\
 &(338u-1567315669535)(1851902u+8573162666988535)=0.
\end{split}
\]
Of the four pairs, only
\[
 u=1567315669535/338,\qquad v=-85327367467219/17672
\]
satisfies \eqref{monster:rel} at $3$. For this pair one obtains
\[
 H^j\epsilon=\epsilon_j L_j\epsilon,\qquad
 \rk(H^j L_j^{-1}K^j-L_j)=\delta_{j5},
\]
restricting to neighbors in the rank formula.

The entries of $t$ are distinct, and \eqref{monster:data} gives
$e(j)=\delta_{j5}$. These are all the conditions of
Proposition~\ref{five:signcriterion}. Corollary~\ref{cross:recognition}
now gives the assertion for $\MM$.

% 84fi
\section{The largest Fischer group \texorpdfstring{$\Fbig$}{Fi24'}}\label{sec:fi}
The seventh summand in $X^2$ gives a five-dimensional space
on which to choose the negative projection. The main difficulty
is to justify reduction of the equations for a plane. We first
eliminate all other ranks. We then use valuations to prevent
a plane from acquiring a pole, and finish with a calculation
in the residue field.

\subsection{The projection equations}
Our data are from the ordinary character table \cite{Atlas}.
Let $X$ have dimension $d=8671$. The tensor square decomposes
as $\bigoplus_{i=0}^6 U_i$ with distinct self-dual summands,
$U_0=\one$, $U_1=X$. The dimensions $N_i$ and multiplicities
$n_{ij}=[\one:U_i U_j X]$ are
\[
\begin{gathered}
 N=(1,8671,57477,1666833,4864431,32715683,35873145),\\
 n=\begin{pmatrix}
 0&1&0&0&0&0&0\\
 1&1&1&1&1&1&1\\
 0&1&0&1&0&1&0\\
 0&1&1&1&1&1&1\\
 0&1&0&1&0&1&1\\
 0&1&1&1&1&2&2\\
 0&1&0&1&1&2&1
 \end{pmatrix}.
\end{gathered}
\]
The unordered triples of positive indices with
$[\one:U_i U_j U_k]=0$ are
\begin{equation}\label{fi:missing}
 122,\quad124,\quad126,\quad144,\quad223,\quad225,\quad234.
\end{equation}

The accompanying programs \checkfile{verify_fi24_one.py} and
\checkfile{verify_fi24_two.py} implement the arithmetic.
They use Python, SymPy, python-flint and \textsc{Singular}.
The second uses \textsc{msolve} for one basis and verifies
the input multiplicities from character rows.
We again use $p=1000003$ and the reduction conventions of
Section~\ref{sec:monster}. Keep the notation of
\eqref{five:orth}--\eqref{five:mom}, with $N_i$ for $d_i$
and $\mathbf y$ for $y$. By \eqref{baby:six} and \eqref{five:basic},
\begin{equation}\label{fi:init}
 Rt^2=t^2,\qquad
 B_{ijk}:=\sum_l N_l R_{li}R_{lj}R_{lk}=0
 \quad(ijk\ \text{in \eqref{fi:missing}}).
\end{equation}
Using $R^+$ from \eqref{baby:extreme}, put
\begin{equation}\label{fi:pdef}
 P=(R^+-R)D^{-1}/2,\qquad
 A=\frac{1}{d(d-1)},\quad C=\frac{d+1}{4d(d-1)},\quad
 J=\frac{1}{4d(d-1)^2}.
\end{equation}
Then $P=P\tp$, $PDP=P$, $P\ee_0=PD\mathbf y=0$.
Its rank is between zero and five. At positive indices
$R_{ij}=\delta_{ij}-N_j(A+2P_{ij})$.
For later use we expand \eqref{fi:init}. Omitting index zero,
write $P_i=P\ee_i$, $x=P_1$, $v=x_1$ and
$[u]=\sum_{i=1}^6 N_i u_i$. The equations are
\begin{equation}\label{fi:projectioneq}
\begin{split}
 [x^2u]&=(v-C)u_1\qquad (u\in\im P),\\
 2[P_i P_j P_k]&=J+P_{ij}P_{ik}+P_{ji}P_{jk}+P_{ki}P_{kj}\\
 &\qquad-\delta_{ij}\frac{A+2P_{ik}}{4N_i}
 -\delta_{jk}\frac{A+2P_{ji}}{4N_j}
 \qquad(ijk\ \text{in \eqref{fi:missing}}).
\end{split}
\end{equation}
Indeed $t_i=\delta_{i1}-1/(d-1)-2dx_i$ for $i>0$.
Use $PDt^2=0$ for the first equation. For the second,
divide $B_{ijk}$ by $4N_i N_j N_k$ and use $PDP=P$.
There are no triples with $i=k$ in our ordered list.

\subsection{Exceptional cases and the rank-three projection}
The first program implements this subsection. We give the
degenerate cases first, as their points enter the length count.

\begin{lemma}\label{fi:low}
The five entries $t_2,\ldots,t_6$ have at least three distinct
values. The rank of $P$ is two or three.
\end{lemma}
\begin{proof}
If the five entries coincide, \eqref{five:mom} gives their common
value $z=-1/(d-1)$ with $a=1+z$. But conjugating
$\diag(t)$ by $R$ gives
$M_{24}/(N_2 N_4)=(1-z)/d^2+z^2/d\ne0$.

Suppose the five entries take two values $l,m$. Specify each
choice by a nonconstant binary word beginning with $0$ at
index $2$. Let $W,V$ be the sums of the weights at the zeros
and ones respectively. The first three moments give
\begin{equation}\label{fi:part}
 Wl+Vm=-1-da,\qquad l+m=\frac{(d+1)a^2-1}{h},\qquad
 lm=\frac{a^2-a-1}{h},\quad h=d+(d+1)a.
\end{equation}
Indeed the tail moments obey the recurrence for roots $l,m$,
with determinant $WV(l-m)^2=-dh((d-1)a-d+2)\ne0$.
The first two equations solve for $l,m$ since $W\ne V$.
Substitute in the third. For each of the fifteen words
the numerator gives an irreducible quartic over $\QQ$.

On the span of $\ee_0,\mathbf y,\ee_1,t$ the rotation exchanges
$d\ee_0,\mathbf y$ and $\ee_1,t$. Its orthogonal complement
is the three-space $L$ on the last five indices with weighted
sum zero in each part. The involution acting by $-I$ on $L$
is
\[
 R_*=-I+\frac1{dh}
  U\begin{pmatrix}1+a&-1\\-1&d+1\end{pmatrix}U\tp D,
 \qquad U=(\mathbf y+d\ee_0,\ t+\ee_1).
\]
The diagonal matrix of $t$ preserves $L$ and its complement.
Let $C_{ij}=(R_*\diag(t)R_*)_{ij}/N_j$.
For every quartic $C_{22}\ne0$. Thus scalar action on $L$
is impossible. Up to an overall sign on $L$ any remaining
involution is reflection in a nonisotropic direction $u\in L$.
Expanding the conjugation gives the conditions
\[
 C_{ij}+2c u_i u_j(2e-t_i-t_j)=0,\quad ij=22,24,26,44,
 \qquad c[u^2]=1,\quad e=c[tu^2].
\]
Normalize $u_2=1$ by $C_{22}\ne0$, which already excludes
a singleton block at $2$. Eliminate one entry from each
block by its weighted sum. The ideal in the two remaining
entries and $c,e$ is the unit ideal over each quartic field.

The three columns $\mathbf y+d\ee_0,t+\ee_1,t^2$ are now
independent, by restriction to the five entries. They are fixed
by $R$, so $\rk P\le3$. Rank zero would make those five
entries equal. For rank one $x\ne0$, as otherwise they would
again be equal. Hence $v\ne0$, $P=xx\tp/v$. Eliminate $x_6$
by $[x]=0$. In the polynomial ring over $\QQ$ in $x_1,\ldots,x_5$
standard basis reduction gives zero remainder for $v^8$ modulo
the ideal of the following six equations.
\begin{align*}
 [x^2]&=v,\qquad [x^3]=v(v-C),\\
 0&=Jv+x_i x_j(x_i+x_j-v+2C)
  -\delta_{ij}\frac{Av+2x_i^2}{4N_i},\quad ij=22,24,26,44.
\end{align*}
These follow from $PDP=P$ and \eqref{fi:projectioneq}.
\end{proof}

\begin{lemma}\label{fi:rthree}
The projection cannot have rank three.
\end{lemma}
\begin{proof}
For this lemma write $t=(1,a,x,y,z,w,h)\tp$,
$u=m_4$, $v=m_5$. The three fixed columns of the preceding
proof form a matrix $U$. They now span the positive eigenspace,
which is nondegenerate. Thus
\begin{align*}
 C_0&=\frac{U\tp D U}{2d}
 =\begin{pmatrix}d+1&1&1\\1&1+a&a^2\\1&a^2&u/(2d)\end{pmatrix},
 & g&=d\det C_0\ne0,\\
 R&=-I+U L U\tp D/g,
 &L&=\operatorname{adj}(C_0).
\end{align*}
Put $W(Y)=(1,Y,Y^2)\tp$ and
\begin{align*}
 S&=(y+w)ax(1-x)-yw(1-x^2),\\
 H(Y)&=Y W(Y)\tp L W(x)-Yx^2g/d\\
 &\qquad -W(Y)\tp L(1-x^2,ax(1-x),S)\tp.
\end{align*}
The six equations we use are
\begin{equation}\label{fi:six}
 m_2-d=m_3-da^2=H(x)-xg/N_2=H(z)=H(h)=E=0,
\end{equation}
where, putting $Z=L W(z)$,
\[
 E=Z\tp G Z-2g z W(z)\tp Z+zg^2/N_4,\quad
 G=\begin{pmatrix}
 d^2+2d&2d+da&d+da^2\\
 2d+da&3da^2+da&u+da^3\\
 d+da^2&u+da^3&v
 \end{pmatrix}.
\]
Indeed $G=U\tp D\diag(t)U$, so $E=g^2 M_{44}/N_4^2$.
The row $p_i=M_{2i}/N_2$ is supported on $1,3,5$ with
$p_1=x^2$. By \eqref{five:mom},
$p_3+p_5=1-x^2$, $yp_3+wp_5=ax(1-x)$, hence
$y^2p_3+w^2p_5=S$. Use the entries $2,4,6$ of
$R D^{-1}M\ee_2=\diag(t)R\ee_2$ and multiply by $g/N_2$.
For the term with $p_1$ use $R_{i1}=t_i$.
This gives the three equations involving $H$.

Eliminate $w$ by $m_1=0$. Homogenize \eqref{fi:six} in
$\proj^5$ with coordinate $s$ in degrees $2,3,7,7,7,12$.
Over $\FF_p$ the affine length at $s=1$ is $360$.
At $s=0$ there are no points with $h=0$.
In the chart $h=1$ the quotient dimensions after adding
$s^4$ and $s^5$ are both $360$. The equal dimensions imply
$s^4=0$ locally at every point of $s=0$, by Nakayama's lemma,
so the length supported there is $360$.
These numbers are vector space dimensions by standard bases.

The characteristic zero length is therefore at most $720$.
Indeed the projective scheme over $\ZZ_{(p)}$ has finite closed
fiber, hence is quasi-finite by properness and upper semicontinuity
of fiber dimension. Being proper it is finite. The rank of its
algebra is at most the dimension of the reduction.
We account for this entire bound without using a point with $s g\ne0$.

\smallskip\noindent
\textit{Affine contributions.}
Use the points of \eqref{fi:part} and the all-equal point of
Lemma~\ref{fi:low}, all of which have $g=0$. The following table
gives dimensions of local quotients truncated after degree $k$,
thus lower bounds for the local lengths. The word records
$t_2,\ldots,t_6$ as before.
\[
\begin{array}{c|r|r|r}
 \text{case}&\text{number of points}&k&\text{bound per point}\\ \hline
 00000&1&9&32\\
 y=w,\ \text{two values}&28&5&2\\
 00010,\ 01000&8&5&10\\
 \text{remaining words}&24&5&8
\end{array}
\]
Their total is $360$. To reproduce the calculation, write the
tail entries as their weighted means in each block plus deviations
with weighted sum zero in each block. Use the deviations as
local variables. Eliminate one mean by $m_1=0$. For two blocks
solve $m_2=d,m_3=da^2$ successively by degree for $a$ and the
other mean, over the corresponding quartic field. For the single
block solve $m_2=d$ for $a$. The constant Jacobians used here
are invertible, as checked in the program. Substitute in the
remaining equations and add the $(k+1)$-st power of the maximal
ideal in the deviations. The table is computed by local standard
bases in these three or four variables. This use of points with
$g=0$ concerns only the cleared equations \eqref{fi:six}.

\smallskip\noindent
\textit{At infinity.}
In the chart $h=1$, take $s=0$ and the leading moment equations
$m_1=m_2=m_3=0$, using only the positive indices in the sums.
The table gives disjoint sets of simple points obtained by
adding two equations in each row.
\[
\begin{array}{c|r|r|r}
 \text{cuts}&\text{points}&k&\text{lower bound per point}\\ \hline
 x,a&6&1&2\\
 x,z&6&2&4\\
 x,a-2z&6&1&2\\
 x,u&24&4&7\\
 a,u&24&3&4\\
 a-y,u&24&0&1\\
 a-w,u&24&0&1
\end{array}
\]
Here $u$ is the leading fourth moment. The lengths in the
second column, nonvanishing of the Jacobian determinants and
disjointness are checked modulo $p$. Thus at least these
simple points lift in characteristic zero by Hensel's lemma.
At each lift on the first two equations of \eqref{fi:six}, the
two cuts and $s$ are a system of local parameters.

We justify the computation of the last column with independent
parameters. For polynomials $F_i(z,c)$ in local variables $z$
and parameters $c$ over $\QQ$, the dimension modulo
$(z)^{k+1}$ and the $F_i$, computed over $\QQ(c)$,
is a lower bound after substituting any characteristic zero
power series for $c$. Indeed take a coefficient field containing
the series coefficients. Keep independent indeterminates for the
constant terms. Translation of these indeterminates by the
positive-degree parts of the series is a ring automorphism of
the truncated series ring over the rational function field
because the denominators remain units and the opposite
translation is inverse. This preserves length, which equals the indicated
dimension. Specializing the constant terms can only decrease
the rank of the matrix of monomial multiples of the equations.

Apply this to the last four equations of \eqref{fi:six}, homogenizing
with $u,v$ treated as independent of weights $4,5$. Use the
two indicated cuts and $s$ as local variables, first writing
$a$ as the corresponding linear combination for the cuts
$a-2z,a-y,a-w$. Treat all other symbols, including $h$,
as independent parameters. For each of the four equations take
its multiples by monomials of degree at most $k$ and truncate
above degree $k$. Subtract the rank of the resulting coefficient
matrix from $\binom{k+3}{3}$. These are the entries of the last
column. Substitution includes the actual moments, $h=1$ and
the eliminated coordinate $w$. This accounts for another $360$,
so a point with $s g\ne0$ is impossible.
\end{proof}

\subsection{A valuation argument for the plane}\label{fi:plane}

Fix a rank-two solution over a number field and a place above
$p$. We will prove that every coordinate of $P$ is integral.
The leading terms of a hypothetical pole constrain the reduction
of the plane $\im P$. We first exclude a pole with leading
matrix of rank two and vanishing first diagonal entry. We
then analyze planes for which the first column, after scaling,
has a unit in the first position. The remaining case will force
the whole plane to have vanishing first coordinate on reduction.

We use the columns
$P_i=P\ee_i$, the notation
\[
 [v]=\sum_{i=1}^6 N_i v_i,\qquad
 W=\im P,\quad x=P_1,\quad v=x_1,\quad
 T(u,w,z)=[uwz].
\]
All products inside brackets are entrywise. We omit the zero
coordinate. Thus $[u]=0$ for $u\in W$ and $[uP_i]=u_i$.
By \eqref{fi:projectioneq}, for $u\in W$,
\begin{equation}\label{fi:sq}
 [x^2u]=(v-C)u_1.
\end{equation}
In particular
\[
 Z=P D\diag(x)P+C P-xx\tp
\]
is symmetric with image in $W$ and $Z\ee_1=0$. We already know
$x\ne0$. The four equations indexed by
$\mathcal I=\{22,24,26,44\}$ are
\begin{equation}\label{fi:Mred}
 J+(x_i+x_j+2C)P_{ij}-x_i x_j
 -\delta_{ij}\frac{A+2x_i}{4N_i}=2Z_{ij}.
\end{equation}
For the other three equations, indexed by
$\mathcal J=\{223,225,234\}$, we use \eqref{fi:projectioneq} directly.

Write $O(b)$ for elements of absolute value at most $|b|$ and
$o(b)$ for those of strictly smaller absolute value when $b\ne0$.
We use the maximum norm for vectors. An integral vector is primitive
if it has norm one. All reductions may be taken in the algebraic
closure of the residue field. In arguments explicitly in the residue
field we often suppress bars. No nonempty subsum of the six
positive-index weights vanishes in this field. Consequently a
nonzero vector $u$ satisfying $[u]=\cdots=[u^k]=0$ has at least
$k+1$ distinct nonzero coordinates, by the Vandermonde determinant.

\begin{lemma}\label{fi:fiveiso}
On a totally isotropic plane $L$ for $[uz]$ in the centered
space $[u]=0$ on five indices, if $f\ne0$ in $L$ satisfies
$T(f,f,L)=0$, then $f$ has five distinct nonzero entries on
these indices and $L=\langle f,f^2\rangle$.
Moreover $T(f,w,w)\ne0$ for every $w$ independent of $f$ in $L$.
\end{lemma}
\begin{proof}
The centered space is nondegenerate of dimension four. Thus
$f^2$, centered and orthogonal to $L$, belongs to $L$.
It is independent of $f$ since $[f]=[f^2]=0$.
Now $[f^i]=0$ for $1\le i\le4$, hence $[f^5]\ne0$.
\end{proof}

Take the lattice of integral elements in $W$ and reduce it to
a plane $\bar W$. Indeed a basis can be chosen with a coordinate
minor equal to $1$ and all minors integral, by choosing a maximal
minor first. For any such integral basis matrix $V$,
\begin{equation}\label{fi:gram}
 P=V(V\tp D V)^{-1}V\tp.
\end{equation}
Suppose $P$ has a pole. Take a scalar $\tau=o(1)$ such that
$Q=\tau P$ is primitive. Then $\bar Q$ has rank one or two,
its image is in the radical of $\bar W$, and $\bar Q$ is symmetric.
For rank two this follows also from $Q D Q=\tau Q$.
We first handle rank two when $\bar Q_{11}=0$.

\begin{lemma}\label{fi:off}
It is impossible to have $\rk\bar Q=2$ and $\bar Q_{11}=0$.
\end{lemma}
\begin{proof}
Work first in the residue field and write $q_i=\bar Q_i$.
The plane $\bar W$ is totally isotropic. The leading equations
obtained by multiplying \eqref{fi:projectioneq} by $\tau^3$ give
\[
 T(q_i,q_j,q_k)=0\quad(ijk\in 1\mathcal I\cup\mathcal J).
\]
Also $T(q_1,q_1,\bar W)=0$ by \eqref{fi:sq}.

Suppose $u=q_1\ne0$. Then $u_1=0$, $[u^3]=0$, so at least
one of $u_2,u_4$ is nonzero. Its column is independent of $u$.
By $122$ or $144$, we have $T(u,\bar W,\bar W)=0$.
On $\bar W$ the form $T$ is therefore a multiple of the cube
of the first coordinate. This multiple is nonzero. Indeed, if
$T$ vanished identically on a totally isotropic centered plane
on six indices, the constant, linear and quadratic products
of a basis of the plane would all be perpendicular to the plane.
We give the elementary obstruction below.

If $u_2\ne0$, the equations $223,225$ force $u_3=u_5=0$,
contradicting the four distinct nonzero entries. Thus $u_2=0$,
$u_4\ne0$ and $q_2=c u$ for some $c$. In the valuation ring the
line in $W$ of first coordinate zero has a primitive generator
reducing to $u$, as the first coordinate is nonzero on $\bar W$.
The matrix $\tau^2 Z$ is a scalar times the square of this
generator. Its $44$ entry is integral by \eqref{fi:Mred}, so the
scalar is integral. Multiplying the $24$ equation by $\tau^2$
and reducing gives $c u_4^2=0$. Thus $q_2=0$, and
Lemma~\ref{fi:fiveiso} on the other five indices gives a contradiction.

Here is the promised obstruction on six indices.
Let the six points of the affine plane be the rows of a basis
matrix, with their given weights. Add the origin with negative
total weight, and merge coincident points. All remaining weights
are nonzero. If $T=0$ all polynomials of degree at most three have
weighted sum zero. These at most seven points span the plane.
If a line contains at least five of them, choose a point off it.
The line and at most one more line cover the others and miss
the chosen point. Otherwise choose any point. Partition the other
points by their lines through the chosen point. There are at most
six with no part of size greater than three. They can be put in
at most three pairs or singletons, the two members of a pair in
different parts. For instance add dummy singletons to reach six,
order by parts, then pair positions three apart. The lines through
the pairs and suitable lines through the singletons again give
a product of at most three affine linear forms separating the
chosen point. This is impossible.

Now let $q_1=0$. Lemma~\ref{fi:fiveiso} applies on $2,\ldots,6$.
Every remaining column is nonzero, since a totally isotropic
plane cannot lie in a nondegenerate centered space on four indices.
If $q_3,q_5$ are independent, $223,225$ give
$T(q_2,q_2,\bar W)=0$. By the lemma every two remaining
columns are independent (use the basis $q_2,q_2^2$), contrary
to $234$.

Otherwise a nonzero $g\in\bar W$ is supported on $2,4,6$.
Its three entries are distinct and nonzero. By orthogonality
a second basis vector $f$ can be taken constant $1$ there, since the space of triples perpendicular to $g$ is spanned by $g$
and the constant triple, and no vector in $\bar W$ can be
supported on $3,5$. Then $[g^3],[f^3]\ne0$ and
$[f^2g]=[fg^2]=0$. The columns $q_2,q_4$ are independent.
Put $l=q_3$. The equations $223,234$ give
$T(q_2,l,\bar W)=0$, so $q_2,l$ lie on opposite coordinate
axes in this basis.
If $l$ is proportional to $f$, symmetry in
$\bar Q=(f,g)B(f,g)\tp$ forces $B$ diagonal and $q_2$
has nonzero $f$ component. Hence $q_2$ is proportional to $f$,
$l$ to $g$, and $q_4$ has nonzero $g$ component.

Finally write $x=\lambda X$ with $X$ primitive. We have
$|\lambda|\ge|\tau|$. Indeed $V\tp D V$ divided by $\tau$ is invertible
over the valuation ring by \eqref{fi:gram}. Thus the maximum first
coordinate in absolute value is $|\lambda\tau|$, whereas
\eqref{fi:sq} bounds it by $|\lambda|^2$ when $|\lambda|<1$.
Multiply the four equations for $1\mathcal I$ by
$\tau^2/\lambda$ and reduce. Since $|\tau\lambda|\le1$
and $\bar Q_1=0$, this gives
$T(\bar X,q_i,q_j)=0$ for $ij\in\mathcal I$.
The $22,44$ equations force both components of $\bar X$ to
vanish.
\end{proof}

\subsubsection{Coordinates adapted to the first column}
Suppose $f=x/v$ is integral, $f_1=1$, and put $s=1/v$.
Choose $g$ primitive in $W$ with $g_1=0$. We have
\begin{gather}
 [f^2]=s,\quad [f^3]=s(1-Cs),\quad
 [fg]=[f^2g]=0,\quad [g^2]=b,\quad r=s/b,\label{fi:fg}\\
 sP=f f\tp+r g g\tp ,\qquad
 L=[fg^2],\quad G=[g^3],\quad H=2r L/b,\quad K=2r^2 G/b.
 \label{fi:fg2}
\end{gather}
In the valuation argument we use $r$ for a scalar.
The two vectors are independent modulo the maximal ideal.
The formulas follow by orthogonality and \eqref{fi:sq}.
For $ij\in\mathcal I$ put
\[
 F_{ij}=Js^2+f_i f_j(f_i+f_j-1+2Cs)
  -\delta_{ij}\frac{s(As+2f_i)}{4N_i}.
\]
Our equations after multiplication by $s^2$ are
\begin{equation}\label{fi:em}
 E_{ij}=F_{ij}+g_i g_j((f_i+f_j)r-H)=0
\end{equation}
and, with $U_{ij}=f_i f_j+r g_i g_j$,
\begin{equation}\label{fi:eb}
\begin{split}
 B'_{ijk}={}&Js^2+\sum_{\rm cyc} U_{ij} U_{ik}
  -2(1-Cs)f_i f_j f_k\\
 &-H\sum_{\rm cyc} f_i g_j g_k-Kg_i g_j g_k
  -\delta_{ij}\frac{s(As+2U_{ik})}{4N_i}=0
 \quad(ijk\in\mathcal J).
\end{split}
\end{equation}

In the following residue field checks, a set of polynomials is
tested for inconsistency by computing the reduced standard basis
and checking it contains $1$. An inequality $h\ne0$ is imposed
by adjoining $zh-1$ for a fresh variable $z$. All tests are
given in the accompanying verification program. Unless otherwise
indicated the constraints on $f,g$ in each test include
$f_1=1$, $g_1=0$, $[f]=[g]=0$ and \eqref{fi:fg}.
We write
\[
 x'=f_2,\qquad y=f_3,\qquad z=f_4,\qquad w=f_5,\qquad u=f_6.
\]
For $s=0$ we use two consequences of the moment equations.
\begin{enumerate}
\item If $x'=1/2$, then $z,u$ cannot both belong to
$\{0,1/2\}$.
\item If $x'=0$ and $z\in\{0,1/2\}$, then $y,w,u$ are
nonzero, $u\ne1$ and $y\ne w$. The last three entries
$y,w,u$ are pairwise distinct when $z=0$ by the moment count.
\end{enumerate}
For these checks one uses just $[f]=[f^2]=[f^3]=0$.

\begin{lemma}\label{fi:boundedr}
If $\bar Q_{11}\ne0$, then $P$ cannot have a pole.
\end{lemma}
\begin{proof}
We are in \eqref{fi:fg} with $s=o(1)$ and $r$ integral.
First suppose $g_2,g_4$ both reduce to zero.
If $b$ is a unit then $H$ reduces to zero. The equations imply
in the residue field $x',z\in\{0,1/2\}$ and $x'=0$ by
$E_{26}$ and the first small check. For $z=0$ the vectors
$1,f,f^2$ on $3,5,6$ are independent, contrary to $g\ne0$.
For $z=1/2$ the check of $[g]=[fg]=[f^2g]=0$ supported
on $3,5,6$ also has no nonzero solution.
If $b=o(1)$, the reduction of $g$ has three distinct
nonzero entries and $y=w=u$ by $[fg]=[f^2g]=0$.
Indeed three nonzero weights summing to zero cannot annihilate
both powers of three values unless the values agree. Thus
$1,x',z,u$ are distinct and nonzero. By $E_{26}$ the product
$Hg_2$ is integral. Consequently $Hg_2^2,Hg_2g_4$ vanish
on reduction and $E_{22},E_{24}$ give $x'=z=1/2$,
a contradiction.

So $H$ is integral by $E_{22},E_{44}$.
If $r$ is a unit, $b=o(1)$ and $L=0$ in the residue field.
We have $G\ne0$ by the six-point obstruction in the proof of
Lemma~\ref{fi:off}, since all other cubic moments vanish.
Thus $K$ has a pole. If $g_2\ne0$ in the residue field,
\eqref{fi:eb} gives $g_3=g_5=0$ there. Hence $g$ is supported
on $2,4,6$ with three distinct entries and $x'=z=u$ by
the three-weight argument. Subtraction of $E_{22},E_{24}$
forces $2x'r-H=0$, hence $x'=0$ or $1/2$, both impossible
by the moments and first small check. If $g_2=0$, then
$x'=0$ by $E_{22},E_{24},E_{26}$ and the first check.
The plane is supported on five indices and $T(f,\bar W,\bar W)=0$,
contrary to Lemma~\ref{fi:fiveiso}.

We may now take $r=o(1)$.
Suppose first that $H$ is a unit, so $b=o(1)$.
If $g_2$ is a unit, normalize it to $1$ by rescaling $g$
and changing $b,r,H,K$ accordingly. In the residue field
$H=(x')^2(2x'-1)$. The equations at $22,24,44$ give
$(x')^2 z^2 (x'-z)^2=0$ by taking a determinant.
Thus $(z,g_4)=(0,0)$ or $(x',1)$.
In both cases the moment equations with $s=b=0$ and
\[
 x'u(x'+u-1)=H g_6,\qquad H\ne0
\]
have unit ideal.

If $g_2$ is small, normalize $g_4=1$. In the residue field
$x'=0$ as above, $H=z^2(2z-1)$. Writing $U=u(u-1)$,
the equations $24,26$ are linear to first order in $x',g_2$,
with constant terms $Js^2$. The coefficient rows reduce to
\[
 (z(z-1),-H),\qquad (U,-Hg_6).
\]
If independent they imply $x',g_2=O(s^2)$, impossible by
$E_{22}$ since $J-A/(4N_2)$ is a unit.
On adding $z(z-1)g_6=U$ to the residue moment equations
we find $L\ne0$ and
\[
 \det\begin{pmatrix}
 z(z-1)&-H\\
 yz(y+z-2)-Hg_3&-H(y+zg_3)
 \end{pmatrix}\ne0.
\]
These are two unit ideal checks. Since $L$ is a unit,
$K=rHG/L=o(1)$. The second row is the linear part of $B'_{234}$
modulo the maximal ideal. This gives the same contradiction.
Here and below a linear part with small variables is used
over the valuation ring by absorbing higher terms in the
coefficients.

It remains to treat $H=o(1)$. Now $x'=0$ and $z=0$ or $1/2$
in the residue field. For $z=1/2$ there the moment equations
give the following tests. Write
\[
 \Delta=z(z-1)g_6(ub-2L)-u(u-1)g_4(zb-2L).
\]
\begin{itemize}
\item If $b=0$ then $g_2 L\ne0$.
\item If $g_2=0$ then $b L\Delta\ne0$.
\item If $g_2=1$ and $L=\Delta=0$, then
$g_i=c(f_i-1)$ for $i=3,4,5,6$, where
$c=N_2/(d^2-1-N_2)$.
\end{itemize}
In the first case $r=o(H)$, and $E_{26}$ gives $x'=O(H)$.
In $E_{22}$ only $-Hg_2^2$ then has size $|H|$.
Otherwise $b$ is a unit. When $g_2$ reduces to zero,
$E_{24},E_{26}$ as equations in $x',r g_2$ have invertible
linear part by $\Delta$, so $x',r g_2=O(s^2)$.
Again $E_{22}$ is impossible. When $g_2=1$, $E_{26}$ gives
$x'=O(r)$, $E_{22}$ gives $H=O(r^2)$, hence $L=o(1)$.
Dividing $E_{24},E_{26}$ by $r$ gives $\Delta=0$ in the
residue field. We return to this last case below.

For $z=0$ in the residue field,
$g_i=c(f_i-1)$ on $i=3,5,6$ for some $c$, by
$[fg]=[f^2g]=0$. Indeed the last two equations are independent
on those coordinates, and the displayed triple solves them.
In particular $L=0$ there. If $b=0$, then
$g_2 g_4 g_3 G\ne0$ by the moment check.

We record a first-order expansion. In the cases just described,
let $I$ be $\{2\}$ when $\bar z=1/2$ and $\{2,4\}$ when
$\bar z=0$. Lift $c$ so that on the complement of $I$ in
$2,\ldots,6$ one has
\[
 g_i=c(f_i-1)+O(\eta),\qquad
 |\eta|=\max(|s|,\max_{j\in I}|f_j|).
\]
For $I=\{2,4\}$ take $g_6=c(f_6-1)$.
The equations $[fg]=[f^2g]=0$ then bound the other two errors,
using $y,w$ distinct and nonzero. For $I=\{2\}$ and $g_2=1$,
use the fixed $c$ above. The four errors need not be determined
by the three moments alone. To see the claimed bound, first
write $c'= -x'/r$.
By $E_{24},E_{26}$ and $H=O(r^2)$ we have
$g_i=c'(f_i-1)+O(r)$ at $4,6$. The same two moment equations
then give it at $3,5$ and $[g]=0$ gives $c'=c+O(r)$.
Here $b$ is a unit. Expanding $[f(g-c(f-1))^2]$ now yields
\begin{equation}\label{fi:lexp}
 L=c^2s(1+Cs)+\sum_{i\in I}N_i f_i(g_i+c)^2+O(\eta^2).
\end{equation}

If $\bar z=\bar g_2=0$, then $g_4,b$ are units.
Thus $H=o(s)$ and $E_{26}$ gives $x'=o(s)$.
By \eqref{fi:lexp}, $H=O(s\eta)$. Consequently $E_{44}$ implies
$z=O(s)$, since otherwise $z^2$ would dominate.
Now $H=O(s^2)$, so $E_{22}$ is impossible.

In the remaining cases normalize $g_2=1$. For $\bar z=0$
the equations $E_{26},E_{22}$ first give
$|x'|\le\max(|r|,|H|)$ and then
$H=O(r^2)$, $x'=O(r)$. By $E_{44}$ also $z=O(r)$.
The equation $B'_{223}$ implies $K g_3=O(r^2)$, since
$U_{22},U_{23}=O(r)$. The check on $g_3 G$ when $\bar b=0$
shows that $b$ must be a unit.

For both values of $\bar z$, put $X_i=\overline{f_i/r}$ for
$i\in I$, and $H_0=\overline{H/r^2}$. Reducing $E_{26}/r$
gives $X_2=-c$. By \eqref{fi:lexp} we have
\begin{align*}
 b&=\sum_{i\in I}N_i g_i^2+c^2\left(d^2-1-\sum_{i\in I}N_i\right),\\
 b H_0&=2\left(c^2 b+\sum_{i\in I} N_i X_i(g_i+c)^2\right).
\end{align*}
Here all symbols are in the residue field. The remaining
conditions $[g]=0$ and $E_{ij}/r^2=0$ for $i,j\in I$ give
\begin{align*}
 \sum_{i\in I} N_i(g_i+c)&=c(d^2-1),\\
 J b^2-X_i X_j+g_i g_j(X_i+X_j-H_0)
 -\delta_{ij}\frac{b(Ab+2X_i)}{4N_i}&=0.
\end{align*}
For $I=\{2\}$ the last left hand side reduces to
$41184082275/28210804839997\ne0$. For $I=\{2,4\}$
the indicated equations with $b\ne0$ have unit ideal.
This completes the proof.
\end{proof}

\begin{lemma}\label{fi:unboundedr}
Suppose $f=x/v$ is integral and $P$ has a pole. Then
$\bar Q_{11}\ne0$.
\end{lemma}
\begin{proof}
If $\bar Q_{11}=0$, \eqref{fi:fg} gives $t=b/s=o(1)$,
$b=o(1)$, with $s$ integral. Put $q=2L/b$. Then
\begin{equation}\label{fi:slow}
 t F_{ij}+g_i g_j(f_i+f_j-q)=0.
\end{equation}
The support of $\bar g$ in $2,\ldots,6$ has at least three
elements.

We list the small residue field checks for this case.
They use $f_1=1$, $[f]=0$, $[f^2]=s$ and $[f^3]=s(1-Cs)$.
\begin{enumerate}
\item The five coordinates $f_2,\ldots,f_6$ cannot all be equal.
If four are equal with a specified exceptional index $j$, then
$s$ and all four $F_{ik}$ are nonzero.
If in addition $j\in\{3,5,6\}$, $g_2=1$, $g_1=g_j=0$
and $[g]=[g^2]=[g^3]=0$, then
$g_4^2 F_{22}-2g_4 F_{24}+F_{44}\ne0$.
\item Adding $F_{22}=F_{24}=0$ gives the unit ideal if
$f_2=f_4=f_6$ or if any three of $f_3,f_4,f_5,f_6$ are equal.
\end{enumerate}

Suppose first that $g_2$ is a unit and normalize it to $1$.
By \eqref{fi:slow}, $q=2f_2+t F_{22}$ and $f_i=f_2+O(t)$
for $i=4,6$ in the support of $\bar g$.
If $g_3$ or $g_5$ is a unit, multiplying $B'_{22j}$ for such
an index by $t^2 b$ gives $G=0$ in the residue field.
Thus the support has at least four elements. There $f$ is
constant. Indeed on $2,4,6$ in the support it has a common
value $a_0$. The remaining at most two deviations satisfy
\[
 [(f-a_0)g]=[(f-a_0)^2 g]=[(f-a_0)g^2]=0.
\]
If both deviations are nonzero, the first two equations force
them equal and the two weights times the corresponding $g_i$
to sum to zero. The last equation then contradicts nonvanishing
of the two-weight sum.
So there is exactly one exceptional index. If it is not $4$,
the first check contradicts the identity
$g_4^2 F_{22}-2g_4 F_{24}+F_{44}=0$ obtained from \eqref{fi:slow}.
If it is $4$, set $a=f_2$ in the valuation ring and
$\delta=\max(|t|,|f_3-a|,|f_5-a|)$.
Then $[(f-a)^2g]=0$ gives $|g_4|\le\delta^2$ and
$[(f-a)g^2]=b(q-2a)/2=O(bt)$.
Combining this with $[(f-a)g]=0$ gives
$\delta\le\max(|t|,\delta^2)$ as $g_3,g_5$ have distinct
nonzero residues. Thus $g_4=O(t^2)$ and $F_{24}$ reduces to zero,
again impossible.

If $g_3,g_5$ both reduce to zero, $G$ is a unit. Now
$g_j=O(t^2 b)$ for $j=3,5$. Indeed in $B'_{22j}$ the term
$-K g_j$ has coefficient of size $1/|t^2 b|$, while the
other coefficients of positive powers of $g_j$ are $O(1/t^2)$.
The constant term is integral because its only possible pole
is $f_j(2f_2-q)/t$. The differences $f_i-f_2$ for $i=4,6$
are $O(t)$. Their quotients by $t$ reduce to zero by applying $[(f-f_2)g]=[(f-f_2)^2g]=0$, dividing by $t,t^2$
respectively. The two weights $N_4g_4,N_6g_6$ have nonzero
sum on reduction. Thus by \eqref{fi:slow}
$F_{22}=F_{24}/g_4=F_{26}/g_6$ in the residue field.
As $F_{24}=F_{26}$ and $g_4\ne g_6$, this contradicts
the second check.

Suppose next that $g_2$ reduces to zero. If $\bar g$ has
support of size three, $f$ reduces to a constant there by
$[fg]=[f^2g]=0$, and $G$ is a unit.
If $q$ is integral, take $j=3$ or $5$ in the support.
The terms of $B'_{22j}$ other than $-K g_2^2 g_j$ are bounded
by $\max(1,|g_2/t|^2)$, since $H=q/t$.
Thus $g_2=o(t)$, and $F_{22},F_{24}$ reduce to zero by
\eqref{fi:slow}. If $q$ has a pole, $g_4$ is small by $44$
and $g_6$ is a unit, so $qg_2=O(t)$ by $26$. Again
$F_{22},F_{24}$ reduce to zero. Both contradict the second
check.

The remaining support is $3,4,5,6$. Then $q$ is integral by
$44$. On those four indices over the residue field use the
nondegenerate form with weights $N_i g_i$.
The constant vector is isotropic, and $f,g$ lie in its
orthogonal space. Modulo constants, $f$ is isotropic and
orthogonal to $g$, since $[f^2g]=[fg^2]=0$. This quotient has
dimension two. Either $f$ is constant there or it is a constant
plus a multiple of $g$ and $[g^3]=0$. In the latter case
the first three moments of $f$ are unchanged by dropping the
multiple of $g$. In both cases the first check for exception
$2$ gives $F_{22}\ne0$, and $f_2$ differs from the constant.
By $22$, $g_2/t$ has a pole. Now $24,26,44$ give $f_2=f_4=f_6$
on reduction. If $f$ is nonconstant on the support, this is
impossible since the four entries of $g$ are distinct. The
constant case is already excluded.
\end{proof}

\begin{lemma}\label{fi:adapt}
If $P$ has a pole, the first coordinate is zero on $\bar W$.
\end{lemma}
\begin{proof}
By the preceding lemmas it suffices to treat
$\rk\bar Q=1$, $\bar Q_{11}=0$ and $x/v$ undefined or
nonintegral. Write
\begin{equation}\label{fi:orthobasis}
 P=\frac{u u\tp}{a}+\frac{w w\tp}{b},\qquad
 [u^2]=a,\quad [w^2]=b,\quad [uw]=0,\quad a/b=o(1).
\end{equation}
Here $u,w$ are integral and independent on reduction.
To diagonalize the Gram form on the lattice, split off a vector whose norm has maximal absolute value among
the Gram entries, available by polarization since $2$ is a unit.
The reduction of $u$ spans $\im\bar Q$, so $u_1$ is small.
If the first coordinate on $\bar W$ is nonzero, normalize
$w_1=1$. Since $x$ after primitive scaling reduces to a
vector with first coordinate zero, $t=u_1\ne0$ and
$c=a/(bt)=o(1)$. Put $e=a/t=bc$, $X=e x=u+c w$.
By \eqref{fi:sq}, $[X^2u]=e(X_1-Ce)u_1$, so $[\bar u^3]=0$.
The matrix $2e^2 t Z$ is a scalar $h$ times
$(u-tw)(u-tw)\tp$. Multiplying \eqref{fi:Mred} by $e^2 t$ gives
\begin{align}
 0={}&(X_i+X_j+2Ce)(u_i u_j+c t w_i w_j)-t X_i X_j
  +Je^2t \notag\\
 &-\delta_{ij} e t(Ae+2X_i)/(4N_i)
 -h(u_i-tw_i)(u_j-tw_j).\label{fi:adaptE}
\end{align}
There are at least four distinct nonzero entries of $\bar u$.
Thus one of $u_2,u_4$ is a unit and $h$ is integral.
If $u_2$ is a unit the equations show that the nonzero
residues among $u_2,u_4,u_6$ all coincide, impossible.
So $u_2$ is small and $u_3,u_4,u_5,u_6$ have distinct nonzero
residues. Then $h$ reduces to $2u_4$.
Subtract the constants $Je^2t$ from the equations $24,26$
and view their other terms as linear forms in $u_2,t w_2$.
The coefficient rows reduce to
\[
 (u_j(u_j-h),h u_j),\quad j=4,6.
\]
Thus $u_2=O(te^2)$ and $w_2=O(e^2)$. Substitution in $22$
after division by $e^2t$ gives $J-A/(4N_2)=0$ on reduction,
a contradiction.
\end{proof}

\subsubsection{Planes with vanishing first coordinate on reduction}
Retain the decomposition \eqref{fi:orthobasis} and write
\[
 r=a/b,\qquad X=x/\lambda=\alpha u+\beta w,\quad
 \max(|\alpha|,|\beta|)=1.
\]
We have $u_1=a\lambda\alpha$, $w_1=b\lambda\beta$ and
$a\lambda=o(1)$ by Lemma~\ref{fi:adapt}. By \eqref{fi:sq}
\begin{equation}\label{fi:planesq}
 [X^2u]=a\alpha d_0,\qquad [X^2w]=b\beta d_0,\qquad
 d_0=X_1-C/\lambda.
\end{equation}
In particular $a/\lambda$ is integral, as $C$ is a unit.
Write $U=aP=u u\tp+r w w\tp$ and
\begin{equation}\label{fi:planeM}
\begin{split}
 D'&=2[Xu^2]/a,\qquad E'=2[Xuw]/b,\qquad F'=2a[Xw^2]/b^2,\\
 D'u_i u_j&+E'(u_i w_j+u_j w_i)+F'w_i w_j\\
 &=(X_i+X_j)U_{ij}+a\lambda X_i X_j
 +\frac{a}{\lambda}\left(J-\delta_{ij}\frac{A}{4N_i}\right)
 -\delta_{ij}\frac{a X_i}{2N_i},\quad ij\in\mathcal I.
\end{split}
\end{equation}
This is \eqref{fi:projectioneq} multiplied by $a/\lambda$.
If $u_2$ or $u_4$ is a unit we may normalize it to $1$
and arrange the corresponding coordinate of $w$ to be zero.
Indeed take $u=P_i/P_{ii}$ at this position and $w$ primitive
in the orthogonal line, which has $w_i=0$.
The reductions are independent and the order $|a|<|b|$
is preserved by \eqref{fi:gram}. This gives $[Xu^2]=o(1)$
by the corresponding diagonal equation.
Also
\begin{equation}\label{fi:ucube}
 [\bar u^3]\bar u_2^2\bar u_j=0\qquad(j=3,5)
\end{equation}
by multiplying the equations $22j$ by $a^3$.

\begin{lemma}\label{fi:indep}
The reductions of $X,u$ are proportional.
\end{lemma}
\begin{proof}
Otherwise $\beta$ is a unit. Then $b=o(1)$, since
$b\lambda=o(1)$ and $b/\lambda$ is integral by
\eqref{fi:planesq}. The plane is totally isotropic.
Also $a/\lambda=o(1)$, so $[X^2u]=0$ on reduction.
Work in this plane on the five indices $2,\ldots,6$.

We claim $u$ is supported on exactly three indices and $X$
is constant on its support. If $u_2=u_4=0$, this is immediate
from $[uX]=[uX^2]=0$ by the three-weight argument.
Otherwise $[u^2 X]=0$. If $[u^3]=0$, Lemma~\ref{fi:fiveiso}
contradicts $[u X^2]=0$. Thus $u$ has at least one zero
among the five entries by \eqref{fi:ucube}. The product $uX$
is centered and perpendicular to both vectors, so it belongs
to the plane. At each zero of $u$, the entry of $X$ is nonzero,
since the plane cannot be supported on four indices.
Thus $uX$ is proportional to $u$. The claim follows since $X$
has at least three distinct nonzero values.

Return to the valuation ring. The three distinct nonzero values
of $\bar X$ give $[X^3]$ a unit. Since
$[X^3]=[X^2]d_0$, $B=[X^2]$ and $\lambda$ have the same
absolute value, strictly less than one. Take $g$ primitive in
$W$ orthogonal to $X$. Its reduction spans the line of $\bar u$, since $[Xw]=\beta b$ and $[Xu]=\alpha a$ with $a/b=o(1)$.
Write $P=XX\tp/B+gg\tp/L$, $L=[g^2]$.
Since $[X^2g]=0$ by \eqref{fi:sq}, multiplying the equations
for $1\mathcal I$ by $B/(2C)$ now gives
\[
 V_{ij}+h(X_i+X_j-q)g_i g_j=0,\quad
 h=\frac{\lambda B}{2CL},\quad q=\frac{2[Xg^2]}{L},
\]
where $V_{ij}$ reduces to $\bar X_i\bar X_j$.
Indeed the term in $X_i X_j$ from the cubic contraction has
coefficient $-\lambda[X^3]/(CB)=1-\lambda X_1/C$,
and all other terms in $V_{ij}$ are small.

The identity $g_4^2 V_{22}-2g_2g_4 V_{24}+g_2^2 V_{44}=0$
forces both $g_2,g_4$ small. If both had nonzero residues,
$X$ would be constant there and the entries of $g$ distinct.
If exactly one had nonzero residue, the identity would contradict
nonvanishing of the other entry of $X$. Thus $g$ is supported
on $3,5,6$ on reduction. All $V_{ij}$ are units. We have
$g_2\ne0$ and $\overline{g_4/g_2}=\bar X_4/\bar X_2$.
Dividing $26$ by $22$ shows $q$ integral with residue
$\bar X_2+\bar X_6$, since $g_6$ is a unit and $g_2$ small.
Now dividing $24$ by $22$ gives $\bar X_4=\bar X_2$,
contradicting the three distinct values.
\end{proof}

\begin{lemma}\label{fi:lastpole}
There are no poles.
\end{lemma}
\begin{proof}
By Lemma~\ref{fi:indep} take $\alpha=1$ with $\beta=o(1)$.
The square equations give
\begin{equation}\label{fi:DE}
 D'+\beta E'/r=2d_0,\qquad E'+\beta F'/r=2\beta d_0.
\end{equation}
First suppose $u_2,u_4$ are both small. Then
$[\bar u^3]\ne0$ and $a/\lambda$ is a unit by \eqref{fi:planesq}.
Write $J_i=J-A/(4N_i)$.
The $22,24,44$ right hand sides of \eqref{fi:planeM} reduce to
$a/\lambda$ times $J_2,J,J_4$ respectively.
We have $J_2 J_4-J^2\ne0$ on reduction.
If $b$ is a unit the determinant on the left is
$(D'F'-(E')^2)(u_2w_4-u_4w_2)^2$, which is small since
$D'=O(1/a)$, $E'=O(1)$ and $F'=O(a)$.
If $b$ is small, then on $3,5,6$ the reduction of $w$ is
a constant plus a multiple of $u$, by orthogonality.
Hence its entries at $2,4$ together with that constant have
zero first and second moments for the weights
$N_2,N_4,N_3+N_5+N_6$. They are not all zero, so all
three are nonzero. The pair $(u_4,w_4)$ is an integral
combination of $(u_2,w_2),(u_6,w_6)$ with coefficients
reducing to $w_4/w_2,0$. The equations $22,26,24$ thus give
$w_4/w_2=J/J_2$ on reduction. This is impossible since, with
$t=J/J_2$,
\[
 N_2+N_4t^2+\frac{(N_2+N_4t)^2}{N_3+N_5+N_6}\ne0
 \quad\bmod p.
\]

Now $u_2$ or $u_4$ is a unit. Normalize as after
\eqref{fi:planeM}, still taking $\alpha=1$.
Then $[\bar u^3]=0$ and $a/\lambda=o(1)$ by \eqref{fi:planesq}.
We have $D'\equiv2$ by \eqref{fi:planeM}, with congruences
taken modulo the maximal ideal.

If $u_2=1,w_2=0$, we get
\[
 E'w_j\equiv u_j(u_j-1)\quad (j=4,6).
\]
These products are integral and at least one is a unit,
since $\bar u$ has at least four distinct nonzero entries.
In fact $E'$ is a unit. If $w_4,w_6$ are both small, then
$\bar w$ is supported on $3,5$, so $b$ is a unit and $E'$
is integral, impossible. Otherwise the assertion follows from
the two products.
Put $A'=2[u^3]/a$ and $B'=2[u^2w]/b$.
We have the exact relations
\begin{align}
 D'&=A'+\beta B'/r,\label{fi:Drel}\\
 A'u_j+B'w_j&=u_j^2+2u_j+Ja^2
 -a(Aa+2u_j)/(4N_2) \quad (j=3,5)\label{fi:AB}
\end{align}
by the equations $223,225$.

If $b$ is a unit, $B'\equiv E'$ and $F'=O(r)$.
At least one of $u_3,u_5$ is a unit, so $A'$ is integral
by \eqref{fi:AB}. Hence $\beta/r$ is integral by \eqref{fi:Drel}.
This makes $d_0$ integral by \eqref{fi:DE}, contradicting the
second equation there. If $b$ is small, $[u^2w]$ is small
since $b E'$ and $\beta$ are small. Lemma~\ref{fi:fiveiso} gives
five distinct nonzero entries of $\bar u$ and allows
$\bar w=\bar u^2-\bar u$ by rescaling. Thus $E'\equiv1$,
and $44$ gives $F'\equiv0$. Solving \eqref{fi:AB} at $3,5$
gives integral $A',B'$ with residues $3,1$. Again $\beta/r$
and $d_0$ are integral and the second equation of \eqref{fi:DE}
is impossible.

Finally $u_2=o(1)$, $u_4=1$, $w_4=0$. Then $u_3,u_4,u_5,u_6$
have distinct nonzero residues. If $b$ were small, $w_2$
would be a unit, as the plane cannot be totally isotropic
on four indices. The equation $24$ would give $E'\equiv0$,
hence $[u^2 w]\equiv0$, contradicting Lemma~\ref{fi:fiveiso}.
Thus $b$ is a unit, $E'$ integral and $F'=O(a)$.

If $E'$ is a unit then $w_2=o(1)$ by $24$.
By the second equation of \eqref{fi:DE}, $\beta d_0$ is a unit.
Hence $\lambda$ is small. Put $q=a/\lambda$.
The equations $24,26$ are linear in $u_2,w_2$ after
absorbing smaller terms in the coefficients, with constant
term $qJ$. Their coefficient matrix reduces to
\[
 \begin{pmatrix}
  1&E'\\
  (2-u_6)u_6+E'w_6&E'u_6
 \end{pmatrix}.
\]
It is invertible. This is the check that with $u$ supported on
$3,4,5,6$, $u_4=1$, $[u]=[u^2]=[u^3]=0$ and $w$ supported
on $3,5,6$, $[w]=[uw]=0$ and $w_3=1$, one has
\[
 2[u^2w]w_6+u_6(1-u_6)[w^2]\ne0.
\]
The normalization is valid since a nonzero such $w$ has all
three entries nonzero. Thus $u_2,w_2=O(q)$, contrary to $22$
since $J_2$ is a unit.

If $E'$ is small, then $[u^2w]$ is small.
On $3,4,5,6$ the reduction of $w$ is a multiple of $u-1$
because the two independent equations $[uw]=[u^2w]=0$ determine the
three entries at $3,5,6$ up to scale. Thus $w_2$ is a unit
by centering and the nonvanishing weight sum, and $[uw^2]$
is small. It follows that $F'=o(a)$.
Take the same two equations, now in $u_2,E'w_2$.
With $q=a/\lambda$ their inhomogeneous terms have absolute
value at most $\max(|q|,|a|)$, since $r=O(a)$ and
$\lambda\beta=o(1)$. The coefficient rows reduce to
$(1,1)$ and $((2-u_6)u_6,u_6)$, which are independent.
Thus $|u_2|,|E'|\le\max(|q|,|a|)$. If $|q|\ge|a|$,
in $22$ only $qJ_2$ has size $|q|$. Indeed the term
$a\lambda X_2^2$ is small compared to $q$, as
$\lambda$ is bounded and $X_2$ is small.
Otherwise $\lambda$ has a pole and $E'=O(a)$,
contradicting $D'\equiv2$ in the first equation of \eqref{fi:DE}.
This proves the lemma.
\end{proof}

\subsection{Determination of the rotation and the crossing}
\begin{proposition}\label{fi:finalP}
The $5$ by $5$ block of $P$ on indices $1,\ldots,5$ is
\[
\frac{1}{1134579886440}
\begin{pmatrix}
 75037424&-9628696&2466464&-1931776&267344\\
 -9628696&4986289&-1277276&-328251&51359\\
 2466464&-1277276&327184&84084&-13156\\
 -1931776&-328251&84084&138229&-20041\\
 267344&51359&-13156&-20041&2909
\end{pmatrix}.
\]
\end{proposition}
\begin{proof}
By Lemmas~\ref{fi:low} and \ref{fi:rthree} the rank is two.
Take fifteen variables $P_{ij}$ in lexicographic index order
$1\le i\le j\le5$. Complete the symmetric matrix using
$P\ee_0=0$, $PD\mathbf y=0$, determining $P_{66}$ last.
The polynomial system has three sets of generators.
\begin{enumerate}
\item $\tr(PD)-2$ and the fifteen entries of $PDP-P$
on the given upper triangle,
\item the entries of $Rt^2-t^2$ at $1,\ldots,5$ and the
seven $B_{ijk}$ in \eqref{fi:missing},
\item the $55$ minors of order $3$ of the given block, taking
each pair of triples in nondecreasing lexicographic order.
\end{enumerate}
There are $83$ equations.
The displayed rational matrix solves the equations by direct
substitution. Over $\FF_p$ the reduced Gr\"obner basis in
degree reverse lexicographic order consists of the fifteen
coordinates minus their displayed values modulo $p$.
This computation uses the exact sparse linear algebra option
of \textsc{msolve}.

To see why this determines the complex solution, any distinct
solution could be taken over a number field. The equations
suffice for the valuation argument, since the omitted entries of
$PDP-P$ vanish by centering, and $Rt^2-t^2$ has zero
coordinate at zero and weighted sum zero by \eqref{five:orth}.
Thus the solution is integral by Lemma~\ref{fi:lastpole}. It
reduces to the displayed point. At this point the reduced
ideal being the maximal ideal implies the Jacobian has rank
fifteen. If there were two distinct lifts, dividing their
difference by an entry of maximal absolute value and reducing
the first-order equations would give a nonzero kernel vector.
\end{proof}

Substitution in \eqref{fi:pdef} gives
\[
\begin{gathered}
 t=(714,-105,105,-27,21,-3,1)\tp/714,\qquad
 \epsilon=(1,-1,1,1,-1,-1,1)\tp,\\
 R\epsilon=\epsilon,\qquad \sum N_i\epsilon_i=d.
\end{gathered}
\]
Since $t_1\ne0$, Lemma~\ref{five:pent} gives $\sigma=1$.
The entry $M_{ij}$ is nonzero exactly on the support
of $n$. This time both a loop and a pair of opposite edges
have multiplicity two. Both are covered by the normalization
\eqref{five:row}. We use \eqref{five:lin} and the support zeros.
With symmetry in $i,k$ there are $98$ remaining variables.
The system is consistent of rank $98$ over $\QQ$. Its solution
has $H^j=K^j$ and
\[
 H^j\epsilon=\epsilon_j\diag(\epsilon)M_{\bullet j},\qquad
 \rk(H^j L_j^{-1}K^j-L_j)=
 \begin{cases}2&j=5,\\1&j=6,\\0&\text{otherwise},\end{cases}
\]
where the rank uses only neighbors and $L_j=\diag(M_{ij})$
on these indices. The second program checks all these identities.

The ranks agree with $e(j)$, and the entries of $t$ are distinct.
Thus Proposition~\ref{five:signcriterion} and
Corollary~\ref{cross:recognition} give the result for $\Fbig$.

% 90verification
\section{Completion of the proof and verification}\label{sec:finish}
\begin{proof}[Proof of Theorem~\ref{main}]
Section~\ref{sec:rankone} proves the assertion for the groups
$\PSL_2(q)$ and $ {}^2B_2(q)$. This includes $A_5\simeq\PSL_2(4)$
and $A_6\simeq\PSL_2(9)$. For $A_n$ with $n\ge7$ use
Section~\ref{sec:alternating}. The two alternatives for $m$ in
the fourth part of the theorem are precisely \eqref{tor:arith},
so Section~\ref{sec:applications} gives that part. The five
individual groups in Section~\ref{loc:small} and the Tits group
in Section~\ref{loc:tr:sec} account for the last part.
The linear series in the third part follows from
Theorem~\ref{lin:unitlift} and Section~\ref{sec:firsthook},
and the two remaining series follow from the Weil
representations in Section~\ref{sec:weil}.

For clarity we collect the twenty-six sporadic cases by method.
In the left column the local restrictions contradict simplicity
of the center, so Proposition~\ref{pre:recognition} applies.
In the right column we obtain the crossing of
Corollary~\ref{cross:recognition}.
\begin{center}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lr@{\qquad}lr@{}}
\toprule
Local restrictions & Section & Involutive crossing & Section\\
\midrule
$M_{11},M_{12},M_{22},J_1,J_2$ & \ref{loc:sp:sec}
  & $M_{24}$ & \ref{sec:alternating}\\
$M_{23}$ & \ref{loc:tr:sec} & $\ct$ & \ref{sec:co2}\\
$\mathrm{HS},J_3$ & \ref{loc:hs:sec} & $J_4,\HN,\Th$ & \ref{sec:three}\\
$\mathrm{McL}$ & \ref{loc:mcl:sec} & $\BB$ & \ref{sec:baby}\\
$\mathrm{He}$ & \ref{loc:he:sec} & $\Fi$ & \ref{sec:five}\\
$\mathrm{Ru}$ & \ref{loc:ru} & $\Co$ & \ref{sec:co}\\
$\mathrm{Suz},\mathrm{O'N}$ & \ref{loc:so:sec} & $\MM$ & \ref{sec:monster}\\
$\mathrm{Fi}_{22}$ & \ref{loc:fi:sec} & $\Fbig$ & \ref{sec:fi}\\
$\mathrm{Co}_3$ & \ref{loc:co:sec} & &\\
$\Ly$ & \ref{loc:ly:sec} & &\\
\bottomrule
\end{tabular*}
\end{center}
This exhausts the list in the theorem.
\end{proof}

\paragraph{Finite calculations.}
The ordinary character data are inputs. We use the
\emph{ATLAS} \cite{Atlas} and the ordinary tables in the
GAP Character Table Library \cite{CTblLib,GAP}. For example,
to check a tensor product in these tables one takes the pointwise
product of the indicated rows and pairs it with each irreducible row,
weighting the summand for $g$ by $1/|C_G(g)|$. The scripts include
the numerical data they use, so these calculations can be repeated
without installing the library.

The \href{\wgtchecks/README.md}{verification guide} gives the
installation instructions and lists the $21$ programs by section.
The driver \checkfile{verify.py} runs them all. The links in the
proofs point to the same GitHub revision as the
\href{\wgtchecks/checks/expected.txt}{recorded output}.
The programs check lists of signed divisors, certificates
for the character inequalities, resultants, matrix identities and
computations in polynomial quotient rings. In particular, the
proofs for $\Co$, $\MM$ and $\Fbig$ use computer algebra to check
relations for rotations and projections. In the last two cases a
calculation over a finite field is used only after accounting for
possible degenerations under reduction. The arguments justifying
these passages are given in Sections~\ref{sec:monster} and
\ref{sec:fi}. The checks use exact arithmetic throughout.
The software used for these calculations was Python~3.12 with
\href{https://www.sympy.org/}{SymPy}~1.14.0,
\href{https://python-flint.readthedocs.io/}{python-flint}~0.9.0,
\href{https://www.singular.uni-kl.de/}{\textsc{Singular}}~4.4.1
and \href{https://msolve.lip6.fr/}{\textsc{msolve}}~0.7.5.

% 99bibliography

\end{document}